\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\DeclareUnicodeCharacter{00A7}{\S}
\DeclareUnicodeCharacter{03C4}{\ensuremath{\tau}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2022}{\textbullet}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{00D7}{\ensuremath{\times}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\neq}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2032}{\ensuremath{'}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2228}{\ensuremath{\vee}}
\DeclareUnicodeCharacter{2026}{\ldots}
\DeclareUnicodeCharacter{26AC}{\ensuremath{\circ}}
\DeclareUnicodeCharacter{2254}{\ensuremath{\coloneqq}}
\DeclareUnicodeCharacter{2124}{\ensuremath{\mathbb{Z}}}
\DeclareUnicodeCharacter{220E}{\ensuremath{\blacksquare}}
\DeclareUnicodeCharacter{27FA}{\ensuremath{\Longleftrightarrow}}
\DeclareUnicodeCharacter{2243}{\ensuremath{\simeq}}

\usepackage{lmodern,amssymb,mathtools,booktabs}
\usepackage{xcolor}
\usepackage[colorlinks,allcolors=blue!45!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Fact}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\usepackage{longtable,array,calc,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,backgrounds,calc}

\newcommand{\comp}[1]{\textsf{(#1)}}
\newcommand{\Lat}[1]{L_{112}^{(#1)}}

\title[Extremal lattices of dimension 112 with an action of $\SL_2(29)$]{Classification of the extremal even unimodular lattices of dimension 112 with an action of $\SL_2(29)$}
\author{Hiroto Nakabayashi}
\urladdr{https://orcid.org/0009-0001-0599-5954}

\date{\today}

\usepackage{xurl}
\NewCommandCopy\origtexttt\texttt
\ExplSyntaxOn
\tl_new:N \l__ttbrk_tl
\NewDocumentCommand \ttbrk { m }
  {
    \tl_set:Nn \l__ttbrk_tl { #1 }
    \tl_replace_all:Nnn \l__ttbrk_tl { / } { /\allowbreak }
    \tl_replace_all:Nnn \l__ttbrk_tl { \_ } { \_\allowbreak }
    \tl_replace_all:Nnn \l__ttbrk_tl { - } { -\allowbreak }
    \tl_use:N \l__ttbrk_tl
  }
\ExplSyntaxOff
\RenewDocumentCommand\texttt{m}{\origtexttt{\ttbrk{#1}}}
\begin{document}
\begin{abstract}
An even unimodular lattice of dimension $112$ has minimum at most $10$, and it is called extremal if its minimum is $10$. We prove, with computer assistance, that up to isometry there are exactly fifteen extremal even unimodular lattices of dimension $112$ whose automorphism group contains a subgroup isomorphic to $\SL_2(29)$. We give each of them by a Gram matrix and determine its automorphism group; the orders are 1,169,280, 292,320, 48,720 (ten lattices) and 24,360 (three lattices, for which the group is $\SL_2(29)$ itself). No extremal even unimodular lattice of dimension $112$ has a subgroup of its automorphism group isomorphic to $\PSL_2(29)$. That there are at most fifteen lattices, and that the fifteen are extremal, is proved without the classification of finite simple groups; the automorphism groups, and with them the proof that the fifteen are pairwise non-isometric, use it. The same method gives exactly four extremal even unimodular lattices of dimension $56$ with a non-trivial action of $\SL_2(29)$: two constructed by Nebe and two that appear to be new.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

An even unimodular lattice of rank $n$ has minimum at most $2\lfloor n/24\rfloor+2$ \cite{MOS75}, and it is called \emph{extremal} when equality holds.
Explicit extremal lattices are known, for example, in ranks $48$ \cite{SPLAG,Neb98,Neb14}, $64$ \cite{Que84,Shi18}, $72$ \cite{Neb12}, $80$ \cite{BN98,SW10,Wat12} and $88$ \cite{Sak26}; Nebe studied the possible automorphisms in ranks $48$ and $72$ \cite{Neb13,Neb16}.
In rank $112$ the bound is $10$.
An extremal lattice of rank $112$ whose automorphism group contains $\SL_2(29)$ can be obtained by gluing two copies of one of Nebe's extremal lattices of rank $56$ \cite{Neb98} (it is $\Lat{1}$ below).
In this paper we determine all extremal lattices of rank $112$ with this symmetry.

\subsection{Main results}

Let $S=\SL_2(29)$. We say that $S$ \emph{acts} on a lattice $L$ if $S$ is given with a homomorphism $S\to\Aut(L)$ whose kernel is contained in $\{\pm1\}$; thus both a subgroup of $\Aut(L)$ isomorphic to $\SL_2(29)$ and one isomorphic to $\PSL_2(29)$ give an action.

The result has two parts, which rest on different things.

\begin{theorem}\label{thm:main}
Every extremal even unimodular lattice of rank $112$ on which $\SL_2(29)$ acts is isometric to one of the lattices $\Lat{1},\dots,\Lat{15}$ of Appendix~\ref{app:lattices}, and these fifteen lattices are extremal. Every such action is faithful (Theorem~\ref{thm:three-types}); in particular no extremal even unimodular lattice of rank $112$ has a subgroup of its automorphism group isomorphic to $\PSL_2(29)$.
The proof uses computation but not the classification of finite simple groups.
\end{theorem}

\begin{theorem}\label{thm:aut}\label{thm:exact}
For $1\le k\le15$ the automorphism group of $\Lat{k}$ is the normaliser of the given subgroup $S$, of order
$1{,}169{,}280$ for $k=1$, $292{,}320$ for $k=2$, $48{,}720$ for $3\le k\le12$ and $24{,}360$ for $k=13,14,15$; in particular $\Aut(\Lat{15})=S\cong\SL_2(29)$. The fifteen lattices are pairwise non-isometric, so up to isometry there are exactly fifteen extremal even unimodular lattices of rank $112$ on which $\SL_2(29)$ acts.
The proof uses the classification of finite simple groups.
\end{theorem}

Theorem~\ref{thm:main} has three steps. Theorem~\ref{thm:three-types} excludes nine of the twelve possible modules and the actions through $\PSL_2(29)$; Sections~\ref{sec:wa2}--\ref{sec:u112} show that the remaining three types give at most $2+12+1$ extremal lattices (Part~\ref{part:upper}); and Sections~\ref{sec:glue}--\ref{sec:min15} show that these fifteen lattices are extremal (Part~\ref{part:extremal}). None of these steps uses the classification. Theorem~\ref{thm:aut} adds the automorphism groups (Corollary~\ref{cor:normal}, a single argument for all fifteen lattices, which uses the classification through the tables of Hiss and Malle) and non-isometry (Section~\ref{sec:distinct}). Non-isometry uses Lemma~\ref{lem:conjugate}, that $S$ is the only subgroup of $\Aut(L)$ isomorphic to $\SL_2(29)$, whose hypothesis $\Aut(L)=N(S)$ is the first part of Theorem~\ref{thm:aut}; the comparisons themselves are exact computations. So the count ``exactly fifteen'' depends on the classification of finite simple groups, and the bound ``at most fifteen'' does not.

For the given actions, the fifteen lattices fall into three rational module types $L\otimes\Q$, namely $W_a^2$, $W_b^2$ and $U_{112}$ (Section~\ref{sec:modules}):

\begin{center}
\begin{tabular}{lll}
\toprule
module & lattices & method \\
\midrule
$W_a^2$ & $\Lat{1}$, $\Lat{2}$ & a genus of eight Hermitian lattices (Section~\ref{sec:wa2}) \\
$W_b^2$ & $\Lat{3},\dots,\Lat{14}$ & $231$ orbits of Lagrangian planes (Section~\ref{sec:wb2}) \\
$U_{112}$ & $\Lat{15}$ & $92$ orbits of local choices (Section~\ref{sec:u112}) \\
\bottomrule
\end{tabular}
\end{center}

For $\Lat{15}$ the centralizer of $S$ is $\{\pm1\}$ and no isometry induces the outer automorphism of $S$, so the normalizer of $S$ in $\Aut(\Lat{15})$ is $S$; since $S$ is normal in $\Aut(\Lat{15})$ (Corollary~\ref{cor:normal}, which uses the classification of finite simple groups), $\Aut(\Lat{15})=S$ (Proposition~\ref{prop:aut15}).

Three of the fifteen lattices, $\Lat{13}$, $\Lat{14}$ and $\Lat{15}$, have no automorphisms beyond $S$. For an extremal lattice of this rank this is a small group: the $10{,}888{,}335{,}360$ vectors of norm $10$ (Appendix~\ref{app:theta}) fall into at least $10{,}888{,}335{,}360/24{,}360=446{,}976$ orbits of $\Aut(L)$. Among these three, $\Lat{15}$ is the one on which $S$ acts irreducibly on $L\otimes\Q$. For the other two types $L\otimes\Q$ is a sum of two $S$-submodules of dimension $56$, and the proof of extremality works with the gluing of lattices of rank $56$ (Sections~\ref{sec:glue}--\ref{sec:minwb2}). For $\Lat{15}$ there is no such decomposition and no symmetry beyond $S$ to use, and the proof (Section~\ref{sec:min15}) rests on finite searches in the signed components of an element of order $29$ and of an involution of a $29$-neighbour; it was the last of the fifteen to be completed. So $\Lat{15}$ is an extremal lattice of large rank whose automorphism group is only $\SL_2(29)$ and whose extremality is proved without help from further symmetry.

\subsection{Method and plan of the paper}

The paper has three parts, one for each claim of the classification. The order follows the logical dependence, not the difficulty: Part~\ref{part:upper} is the longest written argument, Part~\ref{part:extremal} carries the heaviest computations, and Part~\ref{part:exact} is short but rests on the classification of finite simple groups.
\begin{enumerate}
\item \emph{Part~\ref{part:upper}: at most fifteen.} Nebe's bound for automorphisms of prime order, applied to an element of order $29$, together with the rational representation theory of $S$, leaves twelve possible $\Q S$-modules $L\otimes\Q$; nine of them carry no extremal lattice (Section~\ref{sec:modules}). Morita theory reduces the lattices of types $W_a^2$ and $W_b^2$ to Hermitian lattices of rank $2$ over a quaternion order (Section~\ref{sec:morita}); for $W_a^2$ a mass formula shows that the genus has eight classes (Section~\ref{sec:wa2}), and for $W_b^2$ the lattices correspond to the orbits of a group of order $288$ on the $25{,}260$ Lagrangian planes of a symplectic space $\mathbb{F}_{29}^4$ (Section~\ref{sec:wb2}). In the irreducible case the commutant is a definite quaternion algebra over $\Q(\sqrt5)$ with class number one, and there are $92$ lattices up to $S$-isomorphism (Section~\ref{sec:u112}). Short vectors exclude $6$, $213$ and $90$ of these classes, and isometries identify the remaining $2$, $18$ and $2$ classes with $2$, $12$ and $1$ of them, which leaves $2+12+1$.
\item \emph{Part~\ref{part:extremal}: the fifteen are extremal.} For the glued types one reduction (Section~\ref{sec:glue}) brings extremality down to the minima of cosets: for $\Lat{1}$ and $\Lat{2}$ these are bounded directly (Section~\ref{sec:min12}), for $\Lat{3},\dots,\Lat{14}$ by five enumeration facts, with the deduction checked in Lean (Section~\ref{sec:minwb2}). For $\Lat{15}$ extremality reduces to finite searches in signed components for an element of order $29$ and an inverting involution of a $29$-neighbour (Section~\ref{sec:min15}).
\item \emph{Part~\ref{part:exact}: exactly fifteen.} One argument with the generalized Fitting subgroup determines the fifteen automorphism groups from three computed inputs per lattice (Section~\ref{sec:aut}); with them the fifteen lattices are pairwise non-isometric (Section~\ref{sec:distinct}).
\end{enumerate}
Parts~\ref{part:upper} and~\ref{part:extremal} prove Theorem~\ref{thm:main}; Part~\ref{part:exact} proves Theorem~\ref{thm:aut}. The group-theoretic argument and the comparison of Part~\ref{part:exact} use the module types and commutants of Part~\ref{part:upper} but not Part~\ref{part:extremal}; the count ``exactly fifteen'' combines the three parts: the upper bound, the extremality of each representative, and their pairwise non-isometry. Figure~\ref{fig:map} shows the dependencies in more detail. Section~\ref{sec:dim56} applies Part~\ref{part:upper} in dimension $56$: there are exactly four extremal lattices of dimension $56$ with an action of $\SL_2(29)$, Nebe's two and two that are not isometric to any extremal lattice of dimension $56$ in the literature we compared with (Corollary~\ref{cor:dim56} and the remark after it).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  n/.style={font=\small,align=center},
  k/.style={draw,rounded corners=2pt,align=center,font=\small,inner sep=4pt,minimum width=3.3cm},
  f/.style={k,very thick},
  a/.style={-{Stealth[length=4pt]},semithick},
  r/.style={font=\scriptsize\itshape,align=left,right,inner sep=3pt}]
\node[k] (a) at (0,0) {$50$ rational types of $L\otimes\Q$};
\node[k] (b) at (0,-1.4) {$12$ types};
\draw[a] (a) -- (b) node[r,midway] {an element of order $29$ fixes no vector};
\foreach \x/\nm/\t in {-4/wa/{$W_a^2$},0/wb/{$W_b^2$},4/u/{$U_{112}$}}
  \node[k] (\nm) at (\x,-3) {\t};
\draw[a] (b) -- (wa); \draw[a] (b) -- (wb); \draw[a] (b) -- (u);
\node[r] at (1.9,-2.0) {nine types carry no extremal lattice};
\node[k] (wa1) at (-4,-4.5) {$8$ classes of a genus};
\node[k] (wb1) at (0,-4.5) {$25{,}260$ planes in\\ $231$ orbits};
\node[k] (u1) at (4,-4.5) {$5{,}400$ local choices in\\ $92$ orbits};
\node[k] (wb2) at (0,-6.1) {$18$ orbits};
\node[k] (u2) at (4,-6.1) {$14$ pairs};
\draw[a] (wa) -- (wa1) node[r,midway] {mass $157/640$};
\draw[a] (wb) -- (wb1); \draw[a] (u) -- (u1);
\draw[a] (wb1) -- (wb2) node[r,midway] {$213$ short};
\draw[a] (u1) -- (u2) node[r,midway] {$64$ short};
\node[f] (wa3) at (-4,-7.6) {$\mathbf{2}$: $\Lat{1},\Lat{2}$};
\node[f] (wb3) at (0,-7.6) {$\mathbf{12}$: $\Lat{3},\dots,\Lat{14}$};
\node[f] (u3) at (4,-7.6) {$\mathbf{1}$: $\Lat{15}$};
\draw[a] (wa1) -- (wa3) node[r,midway] {$6$ short};
\draw[a] (wb2) -- (wb3) node[r,midway] {outer automorphism};
\draw[a] (u2) -- (u3) node[r,midway] {$13$ short};
\end{tikzpicture}
\caption{How the list is cut down to at most $2+12+1$ lattices. ``Short'' means that a vector of norm at most $8$ is exhibited. The six pairs and six fixed points of the outer automorphism turn $18$ orbits into $12$ lattices.}
\label{fig:funnel}
\end{figure}

\subsection{A map of the proof}\label{ssec:map}

Figure~\ref{fig:map} shows how the steps of the proof depend on each other, one column for each part, and Table~\ref{tab:fifteen} lists, for each of the fifteen lattices, where it comes from and how its minimum and automorphism group are proved. The arrows point from what is used to what it proves. Boxes with a double frame contain finite computations, listed in Section~\ref{sec:computations}; the shaded part is the only one that uses the classification of finite simple groups.

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  x=1cm,y=1cm,
  box/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,inner sep=3pt,text width=#1},
  box/.default=3.3cm,
  comp/.style={box=#1,double,double distance=1pt},
  comp/.default=3.3cm,
  arr/.style={-{Stealth[length=4pt]},semithick},
  lab/.style={font=\scriptsize\itshape,align=center}]
\node[lab] at (0,9.3) {Part~\ref{part:upper}: at most fifteen\\(module types and lattices)};
\node[lab] at (4.6,9.3) {Part~\ref{part:extremal}: the fifteen are\\extremal (minimum $10$)};
\node[lab] at (9.2,9.3) {Part~\ref{part:exact}: exactly fifteen\\(automorphisms, non-isometry)};
\node[box=3.4cm] (mod) at (0,8) {$\Q S$-module types of $L\otimes\Q$: twelve possible, nine excluded (Sec.~\ref{sec:modules}, Thm.~\ref{thm:three-types})};
\node[box=3.0cm] (mor) at (0,6.45) {Morita reduction to Hermitian lattices of rank~2 (Sec.~\ref{sec:morita})};
\node[comp=3.0cm] (wa) at (0,5.15) {$W_a^2$: a genus of 8 classes $\Rightarrow$ 2 lattices (Sec.~\ref{sec:wa2})};
\node[comp=3.0cm] (wb) at (0,3.85) {$W_b^2$: 231 orbits of planes $\Rightarrow$ 12 (Sec.~\ref{sec:wb2})};
\node[comp=3.0cm] (u) at (0,2.45) {$U_{112}$: 92 orbits of local choices $\Rightarrow$ 1 (Sec.~\ref{sec:u112})};
\node[box=3.4cm,very thick] (atmost) at (0,0.8) {\textbf{at most 15} (Thm.~\ref{thm:main})};
\node[box=3.0cm] (glue) at (4.6,8) {gluing: minimum from coset minima (Sec.~\ref{sec:glue})};
\node[comp=3.0cm] (m12) at (4.6,6.55) {$\Lat{1},\Lat{2}$: coset certificates (Sec.~\ref{sec:min12})};
\node[comp=3.0cm] (m314) at (4.6,4.85) {$\Lat{3}$--$\Lat{14}$: five enumeration facts in interval arithmetic, deduction in Lean (Sec.~\ref{sec:minwb2})};
\node[comp=3.0cm] (m15) at (4.6,2.75) {$\Lat{15}$: searches in signed components, independent of the gluing (Sec.~\ref{sec:min15})};
\node[box=3.0cm,very thick] (ext) at (4.6,0.8) {\textbf{the fifteen are extremal}};
\begin{scope}[on background layer]
\fill[gray!12,rounded corners=4pt] (7.4,1.75) rectangle (11.0,8.85);
\end{scope}
\node[box=3.1cm] (hm) at (9.2,8.15) {Hiss--Malle's tables (CFSG)};
\node[comp=3.1cm] (aut) at (9.2,6.45) {$\Aut(L)=N(S)$ for all fifteen, from three computed inputs each (Cor.~\ref{cor:normal})};
\node[box=3.1cm] (uniq) at (9.2,4.6) {$S$ is the only $\SL_2(29)$ in $\Aut(L)$ (Lemma~\ref{lem:conjugate})};
\node[comp=3.1cm] (dist) at (9.2,2.75) {pairwise non-isometric (Thm.~\ref{thm:distinct})};
\node[box=3.1cm,very thick] (exact) at (9.2,0.8) {\textbf{exactly 15}, the groups (Thm.~\ref{thm:aut})};
\draw[arr] (mod) -- (mor);
\draw[arr] (mor) -- (wa);
\draw[arr] (mor.west) to[out=200,in=160] (wb.west);
\draw[arr] (mod.west) to[out=200,in=160] (u.west);
\draw[arr] (wa.east) to[out=-10,in=90] ($(atmost.north)+(1.62,0)$);
\draw[arr] (wb.east) to[out=-10,in=90] ($(atmost.north)+(1.62,0)$);
\draw[arr] (u) -- (atmost);
\draw[arr] (glue) -- (m12);
\draw[arr] (glue.west) to[out=200,in=160] (m314.west);
\draw[arr] (m12.east) to[out=-10,in=90] ($(ext.north)+(1.45,0)$);
\draw[arr] (m314.east) to[out=-10,in=90] ($(ext.north)+(1.45,0)$);
\draw[arr] (m15) -- (ext);
\draw[arr] (hm) -- (aut); \draw[arr] (aut) -- (uniq); \draw[arr] (uniq) -- (dist); \draw[arr] (dist) -- (exact);
\draw[arr] (atmost.east) -- (ext.west);
\draw[arr] (ext.east) -- (exact.west);
\end{tikzpicture}}
\caption{The structure of the proof. Within type $W_b^2$, non-isometry is read off from the orbit classification of Section~\ref{sec:wb2}.}
\label{fig:map}
\end{figure}

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}l>{\raggedright}p{3.9cm}>{\raggedright\arraybackslash}p{3.6cm}r@{}}
\toprule
lattice & $L\otimes\Q$, origin & minimum $10$ & $|\Aut(L)|$ \\
\midrule
$\Lat{1}$ & $W_a^2$, a class of the genus (Thm.~\ref{thm:wa2}) & gluing mod $2$, certificates (Sec.~\ref{sec:min12}) & $1{,}169{,}280$ \\
$\Lat{2}$ & $W_a^2$, a class of the genus (Thm.~\ref{thm:wa2}) & gluing mod $2$, certificates (Prop.~\ref{prop:l02}) & $292{,}320$ \\
$\Lat{3}$--$\Lat{12}$ & $W_b^2$, an orbit of planes (Prop.~\ref{prop:wb2-short}) & gluing mod $29$, enumerations (Sec.~\ref{sec:minwb2}) & $48{,}720$ \\
$\Lat{13}$, $\Lat{14}$ & $W_b^2$, an orbit of planes (Prop.~\ref{prop:wb2-short}) & gluing mod $29$, enumerations (Sec.~\ref{sec:minwb2}) & $24{,}360$ \\
$\Lat{15}$ & $U_{112}$, candidate 18 of 92 (Sec.~\ref{sec:u112}) & searches (Thm.~\ref{thm:min15}) & $24{,}360$ \\
\bottomrule
\end{tabular}
\caption{The fifteen lattices. In each row $\Aut(L)$ is the normaliser of $S$ (Theorem~\ref{thm:aut}); for $\Lat{13}$, $\Lat{14}$, $\Lat{15}$ it is $S$ itself.}
\label{tab:fifteen}
\end{table}

\subsection{What is computer-assisted}

Every step that is not a written proof is a finite computation. Section~\ref{sec:computations} lists them, with their inputs, run times and how they were checked, and says for each one whether, and with which published program, it can be repeated. The longest are the enumerations for $\Lat{3},\dots,\Lat{14}$ (about 85 CPU hours in interval arithmetic) and for $\Lat{15}$ (half an hour on $32$ cores, at most $16$ core hours). Appendix~\ref{app:ai} describes the use of AI systems in this work.

\emph{Data and programs.} The programs, data and run records are archived, with checksums, in the Zenodo record \href{https://doi.org/10.5281/zenodo.25822788}{doi:10.5281/zenodo.25822788}, called ``the record of this paper'' below: \texttt{lattices.zip} (the fifteen lattices and a check program), and \texttt{verification.zip} (everything else; paths in this paper are relative to it). The development version is at \url{https://github.com/roiban1344/dim112-sl2-29-extremal-even-unimodular-lattices}. The fifteen lattices, a program that checks them and the Lean files of Section~\ref{sec:computations} are also ancillary files of this paper.

\section{Conventions}\label{sec:prelim}

Lattices are positive definite and integral unless said otherwise. Vectors are rows, matrices act on the right, and a lattice with Gram matrix $G$ has the form $B(x,y)=xGy^{t}$; the \emph{norm} of $x$ is $q(x)=B(x,x)$, a squared length. The dual of a lattice $X$ is $X^{\#}$, and $X$ is unimodular if $X=X^{\#}$, even if all norms are even. An even unimodular lattice of rank $n$ has minimum at most $2\lfloor n/24\rfloor+2$, and is \emph{extremal} if equality holds; in rank $112$ this means minimum $10$.

Throughout, $S=\SL_2(29)$, of order $24{,}360=2^3\cdot3\cdot5\cdot7\cdot29$. The fifteen lattices of the main theorem are $\Lat{1},\dots,\Lat{15}$ (ASCII \texttt{L112.01}, \dots, \texttt{L112.15}); their Gram matrices and generators are described in Appendix~\ref{app:lattices}. Each section states the further notation it uses. Statements that rest on a finite computation are marked by the name of the computation in sans-serif, and Section~\ref{sec:computations} lists them.

\part{At most fifteen lattices}\label{part:upper}

\section{The isomorphism type of the
\({\mathbb{Q}}S\)-module \(V = L \otimes {\mathbb{Q}}\)}\label{sec:modules}

We keep the conventions of Section~\ref{sec:prelim} and write \(q = 29\) for the order of the field of \(S\). We write \(W \otimes {\mathbb{Q}}_{p}\)
for \(W \otimes_{\mathbb{Q}}{\mathbb{Q}}_{p}\) and
\(X_{p} = X \otimes {\mathbb{Z}}_{p}\).

\subsection{\texorpdfstring{The rational irreducible representations of
\(S\)}{The rational irreducible representations of S}}

The complex irreducible characters of \(S\) are, in the usual
parametrisation: the trivial character; the Steinberg character
\(\text{St}\) of degree \(q = 29\); the principal series of degree
\(q + 1 = 30\), indexed by characters \(\alpha\) of the split torus of
order 28 with \(\alpha \neq \alpha^{- 1}\) (orders 4, 7, 14, 28 of
\(\alpha\)); the discrete series of degree \(q - 1 = 28\), indexed by
characters \(\theta\) of the non-split torus of order 30 with
\(\theta \neq \theta^{- 1}\) (orders 3, 5, 6, 10, 15, 30 of \(\theta\));
two characters of degree \((q + 1)/2 = 15\) and two of degree
\((q - 1)/2 = 14\). There are 33 classes and all 33 characters are
real-valued (\(q \equiv 1\operatorname{mod}4\)).

\begin{proposition}[the fourteen rational irreducibles]\label{prop:irreducibles} The
irreducible \({\mathbb{Q}}S\)-modules are the fourteen modules of the
following table. For each, the complex constituents, the degree of one
constituent, the character field \(K\), the Frobenius--Schur indicator,
the Schur index \(m_{\mathbb{Q}}\), the \(\mathbb{Q}\)-dimension
\(m_{\mathbb{Q}} \cdot \lbrack K:{\mathbb{Q}}\rbrack \cdot \deg\), the
dimension of the fixed space of an element of order 29, and the action
of the central element \(- 1\) are as listed.

\end{proposition}

\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{llclccrrc}
\toprule
name & complex constituents & $\deg$ & $K$ & FS & $m_{\Q}$ & $\dim_{\Q}$ & fixed & $-1$ \\
\midrule
$\mathbf 1$ & trivial & 1 & $\Q$ & $+$ & 1 & 1 & 1 & $+$ \\
$R_{28}$ & discrete, $\theta$ of order 3 & 28 & $\Q$ & $+$ & 1 & 28 & 0 & $+$ \\
$P_{56}$ & discrete, $\theta$ of order 5 (2 conj.) & 28 & $\Q(\sqrt5)$ & $+$ & 1 & 56 & 0 & $+$ \\
$P_{112}$ & discrete, $\theta$ of order 15 (4 conj.) & 28 & $\Q(\zeta_{15})^+$ & $+$ & 1 & 112 & 0 & $+$ \\
$\mathrm{St}$ & Steinberg & 29 & $\Q$ & $+$ & 1 & 29 & 1 & $+$ \\
--- & the two of degree $(q+1)/2$ & 15 & $\Q(\sqrt{29})$ & $+$ & 1 & 30 & 2 & $+$ \\
--- & principal, $\alpha$ of order 7 (3 conj.) & 30 & $\Q(\zeta_7)^+$ & $+$ & 1 & 90 & 6 & $+$ \\
--- & principal, $\alpha$ of order 14 (3 conj.) & 30 & $\Q(\zeta_7)^+$ & $+$ & 1 & 90 & 6 & $+$ \\
$W_a$ & the two $\psi,\psi'$ of degree $(q-1)/2$ & 14 & $\Q(\sqrt{29})$ & $-$ & 2 & 56 & 0 & $-$ \\
$W_b$ & discrete, $\theta$ of order 6 & 28 & $\Q$ & $-$ & 2 & 56 & 0 & $-$ \\
$U_{112}$ & discrete, $\theta$ of order 10 (2 conj.) & 28 & $\Q(\sqrt5)$ & $-$ & 2 & 112 & 0 & $-$ \\
--- & discrete, $\theta$ of order 30 (4 conj.) & 28 & $\Q(\zeta_{15})^+$ & $-$ & 2 & 224 & 0 & $-$ \\
--- & principal, $\alpha$ of order 4 & 30 & $\Q$ & $-$ & 2 & 60 & 4 & $-$ \\
--- & principal, $\alpha$ of order 28 (6 conj.) & 30 & $\Q(\zeta_{28})^+$ & $-$ & 2 & 360 & 24 & $-$ \\
\bottomrule
\end{tabular}
\end{center}
Here ``discrete'' and ``principal'' name the series, and ``fixed'' is the dimension of the fixed space of an element of order $29$.

So \(W_{a}\) is the rational module with character \(2(\psi + \psi')\),
\(W_{b}\) the one with character \(2\chi_{28}\) for the rational
symplectic character \(\chi_{28}\) of degree 28 (\(\theta\) of order 6),
\(R_{28}\) the one with the rational orthogonal character of degree 28
(\(\theta\) of order 3), \(P_{56}\) the one with character
\(\chi + \chi'\) for the two orthogonal characters of degree 28 with
field \({\mathbb{Q}}(\sqrt{5})\), \(U_{112}\) the one with character
\(2(\chi + \chi')\) for the two symplectic ones with field
\({\mathbb{Q}}(\sqrt{5})\), and \(P_{112}\) the one with the four
conjugate orthogonal characters with field
\({{\mathbb{Q}}(\zeta_{15})}^{+}\). The \(\mathbb{Q}\)-dimensions of the
fourteen modules are \(1,56,30,28,56,112,56,224,112,29,60,90,90,360\).

\begin{proof} The degrees, character fields, indicators and the
values at the two classes of elements of order 29 are read off the
character table of \(2.L_{2}(29)\) in CTblLib \comp{\texttt{check/gap/group-facts.g}}. The
character field of the two characters of degree 14 is the quadratic
subfield of \({\mathbb{Q}}(\zeta_{29})\), which is
\({\mathbb{Q}}(\sqrt{29})\) (real, since
\(29 \equiv 1\operatorname{mod}4\)). The Schur index over \(\mathbb{Q}\)
of a real-valued character \(\chi\) is \(2\) if its indicator is \(- 1\)
(the real Schur index is 2 and \(m_{\mathbb{Q}} \leq 2\) by
Brauer--Speiser) \cite[Thm.~4.5, Cor.~10.14]{Isa76}. If the indicator is \(+ 1\), \(m_{\mathbb{Q}} = 1\): a
real-valued character of Schur index 2 occurs with even multiplicity in
every rational character, and each irreducible character of
\(\operatorname{PSL}_{2}(29)\) occurs with odd multiplicity in a
rational permutation character (of \(\operatorname{PSL}_2(29)\) on the cosets of some subgroup, \comp{\texttt{check/gap/group-facts.g}}). The rational irreducibles are
then the sums of Galois orbits of complex irreducibles, each taken
\(m_{\mathbb{Q}}\) times.

The fixed dimension of \(u\) of order 29 on a module with character
\(\chi\) is \((1/29)\sum_{k = 0}^{28}\chi(u^{k})\). Every
discrete-series character takes the value \(- 1\) on both classes of
elements of order 29; the principal-series characters take \(1\),
\(\text{St}\) takes \(0\), the two characters of degree 15 take
\(\left( 1 \pm \sqrt{29} \right)/2\) (sum 1), the two of degree 14 take
\(\left( - 1 \pm \sqrt{29} \right)/2\) (sum \(- 1\)). This gives \(0\)
for the discrete series and for \(W_{a}\) (\((28 - 28)/29 = 0\)), and
\(1,1,2,1\) per constituent for \(\mathbf{1}\), degree 15, principal
series, \(\text{St}\). (For degree 15: the sum of the two characters is
\(30\) at \(1\) and \(1\) at each \(u^{k}\neq1\), so the two fixed
dimensions add up to \((30+28)/29=2\); being Galois conjugate, each is
\(1\).) Multiplied by
\(m_{\mathbb{Q}}\lbrack K:{\mathbb{Q}}\rbrack\) this is the column of
the table. The sign of \(- 1\) is \(\chi( - 1)/\chi(1)\).

\end{proof}

\subsection{Reduction to six irreducible constituents}

\begin{lemma}[Nebe's bound for an automorphism of order 29]\label{lem:order29}
Let \(L\) be an even unimodular lattice of rank 112 with minimum \(10\),
and \(\sigma \in \operatorname{Aut}(L)\) of order 29. Then \(\sigma\)
has no non-zero fixed vector.

\end{lemma}

\begin{proof} Put \(F = L \cap \ker(\sigma - 1)\),
\(Z = L \cap (\sigma - 1)V\), \(d = \dim F \otimes {\mathbb{Q}}\) and
\(28z = \dim Z \otimes {\mathbb{Q}} = 112 - d\); here
\(Z \otimes {\mathbb{Q}}\) is a \({\mathbb{Q}}(\zeta_{29})\)-vector
space of dimension \(z\), since \(\sigma\) has no fixed vector on it and
\(x^{28} + \ldots + x + 1\) is irreducible. \(F\) and \(Z\) are
primitive sublattices, and \(F \perp Z\): for \(x \in F\),
\(( x,(\sigma - 1)w ) = \left( \sigma^{- 1}x,w \right) - (x,w) = 0\).
Since \(L\) is unimodular and \(F \oplus Z\) has finite index in \(L\),
the three groups \(L/(F \oplus Z)\), \(F^{\#}/F\) and \(Z^{\#}/Z\) are
isomorphic (projection of \(L\) onto \(F \otimes {\mathbb{Q}}\) is
\(F^{\#}\), and likewise for \(Z\)). This group is killed by 29, because
for \(x \in L\)
\[29x = \sum_{i = 0}^{28}\sigma^{i}x + \sum_{i = 0}^{28}\left( x - \sigma^{i}x \right) \in F \oplus Z,\]
and it is killed by \(1 - \sigma\), because
\((\sigma - 1)x \in L \cap (\sigma - 1)V = Z\). Hence
\(\det F = \det Z = 29^{s}\) with \(s \leq d\) (\(F^{\#}/F\) is an
\({\mathbb{F}}_{29}\)-space, a quotient of
\(F^{\#}/29F^{\#} \cong {\mathbb{F}}_{29}^{d}\)) and \(s \leq z\)
(\(Z^{\#}/Z\) is a module over
\({\mathbb{Z}}[ \zeta_{29} ]/( 1 - \zeta_{29} ) = {\mathbb{F}}_{29}\),
a quotient of \(Z^{\#}/( 1 - \zeta_{29} )Z^{\#}\), which has
\({\mathbb{F}}_{29}\)-dimension \(z\) because \(Z^{\#}\) is a
\({\mathbb{Z}}[ \zeta_{29} ]\)-lattice of rank
\(z\)).

Both \(F\) and \(Z\) have minimum \(\geq 10\). Hermite's inequality
\(\min X \leq \gamma_{n}( \det X )^{1/n}\) for a lattice
\(X\) of rank \(n\), with Blichfeldt's bound
\(\gamma_{n} \leq (2/\pi){\Gamma(2 + n/2)}^{2/n}\)
\cite{Bli29}, gives for the
three possible positive values of \(d\) (note
\(d \equiv 112 \equiv 0\operatorname{mod}28\) and \(d = 112\) would mean
\(\sigma = 1\)):

\begin{itemize}
\item
  \(d = 28\), \(z = 3\), \(s \leq 3\): on \(F\),
  \(10 \leq \gamma_{28} \cdot 29^{3/28} \leq 6.70\), impossible;
\item
  \(d = 56\), \(z = 2\), \(s \leq 2\): on \(F\),
  \(10 \leq \gamma_{56} \cdot 29^{2/56} \leq 9.15\), impossible;
\item
  \(d = 84\), \(z = 1\), \(s \leq 1\): on \(Z\) (rank 28),
  \(10 \leq \gamma_{28} \cdot 29^{1/28} \leq 5.27\), impossible.
\end{itemize}

So \(d = 0\).

\end{proof}

\begin{theorem}[the twelve types]\label{thm:twelve-types} Let \(L\) be an extremal
even unimodular lattice of rank 112 and
\(\rho:S \rightarrow \operatorname{Aut}(L)\) a homomorphism whose kernel
is contained in \(\{ \pm 1 \}\). Then the
\({\mathbb{Q}}S\)-module \(V = L \otimes {\mathbb{Q}}\) is a direct sum
of copies of \(W_{a},W_{b},R_{28},P_{56},U_{112},P_{112}\), hence
isomorphic to one of the following twelve modules:

\begin{itemize}
\item
  \(- 1\) acts as \(- 1\): \(W_{a}^{2}\), \(W_{b}^{2}\),
  \(W_{a} \oplus W_{b}\), \(U_{112}\);
\item
  \(- 1\) acts as an involution with fixed space of dimension 56:
  \(W_{a} \oplus P_{56}\), \(W_{a} \oplus R_{28}^{2}\),
  \(W_{b} \oplus P_{56}\), \(W_{b} \oplus R_{28}^{2}\);
\item
  \(- 1\) acts trivially, i.e. the action factors through
  \(\operatorname{PSL}_{2}(29)\): \(R_{28}^{4}\),
  \(R_{28}^{2} \oplus P_{56}\), \(P_{56}^{2}\), \(P_{112}\).
\end{itemize}

\end{theorem}

\begin{proof} Let \(u \in S\) have order 29. As
\(\ker\rho \subset \{ \pm 1 \}\), \(\sigma = \rho(u)\) has
order 29, so by Lemma~\ref{lem:order29} the fixed space of \(\sigma\) on \(V\) is
\(0\). By Proposition~\ref{prop:irreducibles} the fixed dimension of \(u\) on \(V\) is the
sum, over the irreducible constituents of \(V\), of the entries in the
eighth column; it vanishes if and only if \(V\) contains none of
\(\mathbf{1}\), \(\text{St}\), the module of degree 30 with field
\({\mathbb{Q}}(\sqrt{29})\), and the four principal-series modules. Of the
seven irreducibles with no fixed vector, the module of dimension 224
(discrete series, \(\theta\) of order 30) is too large to occur in \(V\).
The remaining six irreducibles have dimensions \(56,56,28,56,112,112\), and
the multisets with sum 112 are: the two of dimension 112; the six
multisets of two modules of dimension 56
(\(W_{a}^{2},W_{b}^{2},P_{56}^{2},W_{a} \oplus W_{b},W_{a} \oplus P_{56},W_{b} \oplus P_{56}\));
the three \(X \oplus R_{28}^{2}\) with \(X\) of dimension 56; and
\(R_{28}^{4}\). The action of \(- 1\) is \(- 1\) on
\(W_{a},W_{b},U_{112}\) and \(+ 1\) on \(R_{28},P_{56},P_{112}\) (last
column), which gives the three groups.

\end{proof}

\textbf{Remarks.} (a) Only the element of order 29 is used; the
``involution bound'' (an element of order 2 of \(\operatorname{Aut}(L)\)
has fixed space of dimension \(\leq 56\) when \(L\) is extremal) is not
needed. There are 50 multisets of rational irreducibles of total
dimension 112 (the coefficient of \(t^{112}\) in
\(\prod_{V}(1-t^{\dim V})^{-1}\) over the fourteen rows of
Proposition~\ref{prop:irreducibles}): 20 on which \(-1\) acts faithfully and 30 on which
the centre acts trivially, among them the trivial module. The 38 of
them (26 of the 30 with trivial centre) that are not in the list
all contain a constituent with non-zero fixed space for \(u\)
\comp{\texttt{check/gap/group-facts.g}}. (b) The kernel of a homomorphism
\(S \rightarrow \operatorname{Aut}(L)\) is \(1\),
\(\{ \pm 1 \}\) or \(S\): its image \(K Z(S)/Z(S)\) in the simple
group \(\operatorname{PSL}_{2}(29)\) is trivial or everything, and in
the second case \(S = K Z(S)\), so \(S = [S,S] \subset K\) since \(S\)
is perfect; the theorem excludes the
trivial action by hypothesis. (c) A non-trivial homomorphism
\(\operatorname{PSL}_{2}(29) \rightarrow \operatorname{Aut}(L)\) with
\(L\) extremal is covered: compose with
\(S \rightarrow \operatorname{PSL}_{2}(29)\). Theorem~\ref{thm:three-types} shows that
the third group of types carries no extremal lattice, so in fact
\textbf{no extremal lattice of rank 112 has
\(\operatorname{PSL}_{2}(29)\) in its automorphism group}.

From here to the end of the section, \(L\) is an even unimodular \(S\)-lattice of rank 112
and \(V = L \otimes {\mathbb{Q}}\) is one of the twelve modules of
Theorem~\ref{thm:twelve-types}. We show that nine of them carry no extremal lattice. For a
component \(W \in \{ R_{28},W_{b},P_{56} \}\) we fix an
\(S\)-lattice \(B_{0} \subset W\) cut out of a permutation module, with
Gram matrix \(G_{0}\) of a fixed invariant form \(b_{0}\), and write
\(D = \operatorname{End}_{S}(W)\) and
\(O = D \cap \operatorname{End}_{\mathbb{Z}}( B_{0} )\). Here
\(D = {\mathbb{Q}}\) for \(R_{28}\); \(D = K = {\mathbb{Q}}(\sqrt{5})\)
for \(P_{56}\), with \(O = O_{K} = {\mathbb{Z}}\lbrack\varphi\rbrack\)
since \(\varphi\) is a class sum; \(D = D_{b}\), the quaternion algebra
over \(\mathbb{Q}\) ramified exactly at \(3\) and \(\infty\), for
\(W_{b}\), with \(O\) its maximal order
 and
\(D_{a} = \operatorname{End}_{S}( W_{a} )\) is a totally
definite quaternion algebra over \({\mathbb{Q}}(\sqrt{29})\).

\subsection{Four types that split orthogonally}

\begin{proposition}\label{prop:splitting} Let \(V = V_{1} \oplus V_{2}\) with
\(V_{1},V_{2}\) non-zero \({\mathbb{Q}}S\)-modules without common
irreducible constituent, and \(L \subset V\) an even unimodular
\(S\)-lattice. Put \(L_{i} = L \cap V_{i}\). If for every prime \(p\)
the \({\mathbb{F}}_{p}S\)-modules \(L_{1}/pL_{1}\) and \(L_{2}/pL_{2}\)
have no common composition factor, then \(L = L_{1} \perp L_{2}\), both
\(L_{i}\) are even unimodular, and if \(\dim V_{1} = \dim V_{2} = 56\)
then \(\min L \leq 6\).

This applies to \(V = W_{a} \oplus P_{56}\),
\(W_{a} \oplus R_{28}^{2}\), \(W_{b} \oplus P_{56}\) and
\(R_{28}^{2} \oplus P_{56}\) (with \(V_{1}\), \(V_{2}\) the two isotypic
components).

\end{proposition}

\begin{proof} \(L_{1} \perp L_{2}\) because
\(V_{1} \perp V_{2}\) (an invariant form pairs an isotypic component
only with the component of the dual module, which is itself: all
characters of \(S\) are real). \(L_{1},L_{2}\) are primitive in \(L\),
so the glue group \(Q = L/( L_{1} \oplus L_{2} )\) is
isomorphic, as an \(S\)-module, to \(L_{1}^{\#}/L_{1}\) and to
\(L_{2}^{\#}/L_{2}\) (via the two projections). Suppose \(Q \neq 0\) and
let \(p\) divide \(|Q|\). The \(p\)-part of \(L_{i}^{\#}/L_{i}\) is a
finite \({\mathbb{Z}}_{p}S\)-module \(Q_{i}\) with
\(Q_{i} \cong Q_{3 - i}\); it has a filtration by the submodules
\(p^{k}Q_{i}\), whose layers \(p^{k}Q_{i}/p^{k + 1}Q_{i}\) are quotients
of submodules of \(L_{i}^{\#}/pL_{i}^{\#}\). The composition factors of
\(L_{i}^{\#}/pL_{i}^{\#}\) equal those of \(L_{i}/pL_{i}\) (both are
reductions of lattices in \(V_{i}\); Brauer--Nesbitt)
\cite[Thm.~16.16]{CR81}.
So a composition factor of \(Q_{1} \cong Q_{2}\) is common to
\(L_{1}/pL_{1}\) and \(L_{2}/pL_{2}\), contradicting the hypothesis.
Hence \(Q = 0\), \(L = L_{1} \perp L_{2}\), and each \(L_{i}\) is even
unimodular. An even unimodular lattice of rank 56 has minimum at most
\(2\left\lfloor {56/24} \right\rfloor + 2 = 6\)
\cite{Sie69,MOS75}, \cite[Ch.~7, Thm.~20 and Cor.~21]{SPLAG}.

For the four modules named, the hypothesis holds. For \(p \nmid |S|\)
the algebra \({\mathbb{F}}_{p}S\) is semisimple and the Brauer character
of a composition factor of \(L_{i}/pL_{i}\) is an ordinary irreducible
character occurring in \(V_{i}\); the two \(V_{i}\) have no common
constituent. For \(p \in \{ 2,3,5,7,29 \}\) the composition
factors of \(B_{0}/pB_{0}\) (which are those of any lattice in the
component) are computed; their dimensions are

{\def\LTcaptype{} 
\begin{longtable}[]{@{}>{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1667}}>{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1667}}>{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1667}}>{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1667}}>{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1667}}>{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1667}}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
& \(p = 2\) & \(p = 3\) & \(p = 5\) & \(p = 7\) & \(p = 29\) \\
\(W_{a}\) & \(28^{2}\) & \(28^{2}\) & \(14^{2},14'^{2}\) &
\(14^{2},14'^{2}\) & \(14^{4}\) \\
\(W_{b}\) & \(28^{2}\) & \(28^{2}\) & \(28^{2}\) & \(28^{2}\) &
\(4^{2},24^{2}\) \\
\(P_{56}\) & \(56\) & \(56\) & \(28^{2}\) & \(56\) & \(5,11,17,23\) \\
\(R_{28}\) & \(28\) & \(28\) & \(28\) & \(28\) & \(9,19\) \\
\end{longtable}
}

Where
the dimensions agree (\(W_{a}\)--\(R_{28}\) at \(p = 2,3\);
\(W_{b}\)--\(P_{56}\) and \(R_{28}\)--\(P_{56}\) at \(p = 5\)) the
factors are non-isomorphic: for odd \(p\) the central element \(- 1\)
acts as \(- 1\) on every factor of \(W_{a}\) and \(W_{b}\) and as
\(+ 1\) on those of \(R_{28}\) and \(P_{56}\), which settles
\(W_{a}\)--\(R_{28}\) at \(p = 3\) and \(W_{b}\)--\(P_{56}\) at
\(p = 5\); the remaining two pairs (\(W_{a}\)--\(R_{28}\) at \(p = 2\),
\(R_{28}\)--\(P_{56}\) at \(p = 5\)) are distinguished by the traces of
group elements, i.e. by their Brauer characters.

\end{proof}

\subsection{The 29-adic structure of a component}

In this section \(p = 29\) and \(G\) is a finite group; we write
\({\mathbb{F}} = {\mathbb{F}}_{29}\). Let \(W'\) be an absolutely
irreducible \({\mathbb{Q}}_{29}G\)-module and \(M \subset W'\) a
\(G\)-lattice such that \(M/29M\) has exactly two composition factors,
\(\mathcal{T}\) and \(\mathcal{S}\), which are non-isomorphic and
absolutely irreducible, of dimensions \(t\) and \(s\). Suppose \(M/29M\)
is not semisimple; then it has a unique maximal submodule, which we
write \(M'/29M\) with \(M \supset M' \supset 29M\), and we fix the names
so that \(M/M' \cong \mathcal{T}\) (the top) and
\(M'/29M \cong \mathcal{S}\) (the socle). Then \(M'/29M'\) is an
extension \(0 \to 29M/29M' \to M'/29M' \to M'/29M \to 0\) with
\(29M/29M' \cong \mathcal{T}\) and \(M'/29M \cong \mathcal{S}\); only
when this extension does not split, which is the second hypothesis of
Lemma~\ref{lem:hereditary} below (guaranteed in our applications by
Remark~\ref{rem:duality}), does \(M'/29M'\) have top \(\mathcal{S}\) and socle
\(\mathcal{T}\).

For a module \(X\) with exactly two composition factors
\(\mathcal{T},\mathcal{S}\) as above, the \emph{flag algebra} of \(X\)
is the subalgebra of \(\operatorname{End}_{\mathbb{F}}(X)\) of
endomorphisms preserving the unique maximal submodule (when \(X\) is not
semisimple); it has dimension \(s^{2} + t^{2} + st\).

\begin{lemma}\label{lem:block-order} Let \(\overline{A}\) be the image of
\({\mathbb{F}}G\) in \(\operatorname{End}_{\mathbb{F}}(X)\), where \(X\)
has exactly two composition factors \(\mathcal{T} \ncong \mathcal{S}\),
both absolutely irreducible. Then \(X\) is uniserial (not semisimple) if
and only if \(\overline{A}\) is the full flag algebra of \(X\). In that
case the only submodules of \(X\) are \(0\), the maximal one and \(X\).

\end{lemma}

\begin{proof} \(\overline{A}\) is a finite-dimensional algebra
whose simple modules are \(\mathcal{T}\) and \(\mathcal{S}\); since both
are absolutely irreducible,
\(\overline{A}/J\left( \overline{A} \right) \cong \operatorname{End}_{\mathbb{F}}( \mathcal{T} ) \times \operatorname{End}_{\mathbb{F}}( \mathcal{S} )\)
(Wedderburn). If \(X\) is semisimple, \(J\left( \overline{A} \right)\)
kills the faithful module \(X\), so \(J\left( \overline{A} \right) = 0\)
and \(\dim\overline{A} = s^{2} + t^{2}\). Otherwise choose a
vector-space splitting \(X = \mathcal{S} \oplus \mathcal{T}'\) with
\(\mathcal{S}\) the maximal submodule; in block form the flag algebra is
\(\begin{pmatrix}
\operatorname{End}\mathcal{S} & 0 \\
\operatorname{Hom}(\mathcal{T}',\mathcal{S}) & \operatorname{End}\mathcal{T}'
\end{pmatrix}\) (row vectors), its radical is the off-diagonal block
\(H = \operatorname{Hom}(\mathcal{T}',\mathcal{S})\), and
\(\overline{A} \subset\) flag algebra.
\(J\left( \overline{A} \right) = \overline{A} \cap H\) is a sub-bimodule
of \(H\) for the action of
\(\overline{A}/J\left( \overline{A} \right) = \operatorname{End}(\mathcal{S}) \times \operatorname{End}(\mathcal{T}')\);
\(H\) is a simple bimodule, so
\(J\left( \overline{A} \right) \in \{ 0,H \}\), and
\(J\left( \overline{A} \right) = 0\) is excluded since \(X\) is not
semisimple. Hence \(\overline{A} =\) flag algebra. Conversely the flag
algebra contains the idempotents \(e_{\mathcal{S}},e_{\mathcal{T}}\) of
the splitting, so a submodule \(N\) is
\(( N \cap \mathcal{S} ) \oplus ( N \cap \mathcal{T}' )\)
with each part \(0\) or everything, and
\(N \cap \mathcal{T}' = \mathcal{T}'\) forces
\(\mathcal{S} = H\mathcal{T}' \subset N\).

\end{proof}

\begin{lemma}[two-block hereditary order]\label{lem:hereditary} In the setting
above, assume that both \(M/29M\) and \(M'/29M'\) are uniserial, i.e.
(Lemma~\ref{lem:block-order}) that the images of \({\mathbb{Z}}_{29}G\) in
\(\operatorname{End}(M/29M)\) and in \(\operatorname{End}(M'/29M')\) are
the full flag algebras. Then:

\begin{enumerate}
\item
  every \(G\)-lattice in \(W'\) is \(29^{k}M\) or \(29^{k}M'\) for some
  \(k \in {\mathbb{Z}}\);
\item
  the image \(A\) of \({\mathbb{Z}}_{29}G\) in
  \(\operatorname{End}_{{\mathbb{Q}}_{29}}(W')\) is the order
  \(\Lambda = \operatorname{End}_{{\mathbb{Z}}_{29}}(M) \cap \operatorname{End}_{{\mathbb{Z}}_{29}}(M')\)
  of the chain \(M \supset M' \supset 29M\); \(\Lambda\) is hereditary,
  and for every \(r \geq 1\) every \(G\)-lattice in \(W'^{r}\) is
  isomorphic, as a \(\Lambda\)-module, to \(M^{a} \oplus M'^{b}\) with
  \(a + b = r\).
\end{enumerate}

\end{lemma}

\begin{proof} (1) Let \(N\) be a \(G\)-lattice in \(W'\);
scaling, \(N \subset M\) and \(N \not\subset{} 29M\). Then \((N + 29M)/29M\) is a
non-zero submodule of \(M/29M\), so
\(N + 29M \in \{ M,M' \}\) by Lemma~\ref{lem:block-order}. If \(N + 29M = M\),
then \(M/N = 29(M/N)\) and Nakayama gives \(N = M\). If
\(N + 29M = M'\), then \(N \subset M'\) and \(N \not\subset{} 29M'\) (as
\(29M' \subset 29M\)); the non-zero submodules of \(M'/29M'\) are
\(29M/29M'\) and \(M'/29M'\), and \(N + 29M' = 29M\) is excluded by
\(N \not\subset{} 29M\); so \(N + 29M' = M'\) and \(N = M'\) by Nakayama.

(2) Clearly \(A \subset \Lambda\). Choose a
\({\mathbb{Z}}_{29}\)-decomposition \(M = M_{1} \oplus M_{2}\) with
\(M' = M_{1} \oplus 29M_{2}\) (ranks \(s\) and \(t\)), and write
endomorphisms in blocks \(f = \begin{pmatrix}
f_{11} & f_{12} \\
f_{21} & f_{22}
\end{pmatrix}\), \(f_{ij}:M_{i} \rightarrow M_{j}\), acting on row
vectors. Then \(\operatorname{End}(M)\) consists of the integral block
matrices, and \(M'f \subset M'\) holds iff
\(f_{12} \in 29\operatorname{Hom}(M_{1},M_{2})\); so
\[\Lambda = \begin{pmatrix}
{\mathbb{Z}}_{29}^{s \times s} & 29{\mathbb{Z}}_{29}^{s \times t} \\
{\mathbb{Z}}_{29}^{t \times s} & {\mathbb{Z}}_{29}^{t \times t}
\end{pmatrix},\quad\Lambda/29\Lambda = \mathcal{D} \oplus X \oplus Y,\]
where \(\mathcal{D} = M_{s}({\mathbb{F}}) \times M_{t}({\mathbb{F}})\)
is the image of the diagonal blocks, \(X\) the image of the \((2,1)\)
block and \(Y\) the image of the \((1,2)\) block (entries in
\(29{\mathbb{Z}}_{29}/29^{2}{\mathbb{Z}}_{29}\)). One checks
\(XY = YX = 0\) in \(\Lambda/29\Lambda\) and \(X^{2} = Y^{2} = 0\). The
kernel of \(\Lambda \rightarrow \operatorname{End}(M/29M)\) is
\(\Lambda \cap 29\operatorname{End}(M) = 29\Lambda + (1,2)\text{ block}\),
so the image of \(\Lambda\) in \(\operatorname{End}(M/29M)\) is
\((\Lambda/29\Lambda)/Y \cong \mathcal{D} \oplus X\), the flag algebra
of \(M/29M\); similarly the image of \(\Lambda\) in
\(\operatorname{End}(M'/29M')\) is
\((\Lambda/29\Lambda)/X \cong \mathcal{D} \oplus Y\), the flag algebra
of \(M'/29M'\). Let \(B\) be the image of \(A\) in
\(\Lambda/29\Lambda\). The two hypotheses say exactly
\(B + Y = \Lambda/29\Lambda\) and \(B + X = \Lambda/29\Lambda\).

Let \(e_{2} \in \mathcal{D}\) be the identity of the second diagonal
block. By \(B + Y = \Lambda/29\Lambda\) there is \(y_{0} \in Y\) with
\(e_{2} + y_{0} \in B\), and for each \(x \in X\) there is
\(y_{x} \in Y\) with \(x + y_{x} \in B\). Then
\[( e_{2} + y_{0} )( x + y_{x} ) = e_{2}x + e_{2}y_{x} + y_{0}x + y_{0}y_{x} = x,\]
because \(e_{2}x = x\) and \(e_{2}y_{x} = 0\) (block positions) and
\(YX = Y^{2} = 0\). So \(X \subset B\). Symmetrically, with \(e_{1}\)
the identity of the first block and \(B + X = \Lambda/29\Lambda\):
\(( e_{1} + x_{0} )( y + x_{y} ) = y\), so
\(Y \subset B\). Hence \(B \supset X + Y\) and
\(B + Y = \Lambda/29\Lambda\) give \(B = \Lambda/29\Lambda\), i.e.
\(\Lambda = A + 29\Lambda\); \(\Lambda/A\) is a finitely generated
\({\mathbb{Z}}_{29}\)-module, so Nakayama gives \(A = \Lambda\).

\(\Lambda\) is the left order of the chain (flag)
\(M \supset M' \supset 29M\) in
\(\operatorname{End}(W') \cong M_{s + t}( {\mathbb{Q}}_{29} )\),
hence hereditary, and the indecomposable \(\Lambda\)-lattices are, up to
isomorphism, \(M\) and \(M'\) \cite[Thm.~39.14]{Rei75}. A \(G\)-lattice in \(W'^{r}\) is a \(\Lambda\)-lattice whose
\({\mathbb{Q}}_{29}\)-span has dimension \(r(s + t)\); by Krull--Schmidt
(over the complete ring \({\mathbb{Z}}_{29}\)) it is
\(M^{a} \oplus M'^{b}\) with \(a + b = r\).

\end{proof}

\begin{remark}[the second hypothesis from duality]\label{rem:duality} Let \(b\) be a
\(G\)-invariant non-degenerate bilinear form on \(W'\) with
\(b(M,M) \subset {\mathbb{Z}}_{29}\) such that \(M^{\#}/M\) is non-zero
and killed by \(29\), and \(M^{\#} \neq 29^{- 1}M\). Then
\(29M^{\#}/29M\) is a non-zero proper submodule of \(M/29M\), so
\(29M^{\#} = M'\) when \(M/29M\) is uniserial; in particular
\(|M^{\#}/M| = 29^{s}\). The image \(A\) of \({\mathbb{Z}}_{29}G\) is
stable under the adjoint involution \(f \mapsto f^{\ast}\) of \(b\) (as
\(g^{\ast} = g^{- 1}\)), and \(f \mapsto f^{\ast}\) carries
\(\operatorname{End}(M)\) onto
\(\operatorname{End}(M^{\#}) = \operatorname{End}(M')\); hence it
carries the image of \(A\) in \(\operatorname{End}(M/29M)\)
anti-isomorphically onto the image of \(A\) in
\(\operatorname{End}(M'/29M')\). So \textbf{if \(M/29M\) is uniserial,
so is \(M'/29M'\)}, and the second hypothesis of Lemma~\ref{lem:hereditary} follows from
the first. (The hypothesis cannot be dropped: the order
\(\left\{ \begin{pmatrix}
a & b \\
p^{2}c & d
\end{pmatrix} \right\} \subset M_{2}( {\mathbb{Z}}_{p} )\)
acting on \({\mathbb{Z}}_{p}^{2}\) has full upper-triangular image
modulo \(p\), but
the invariant lattice
\(p{\mathbb{Z}}_{p}e_{1} \oplus {\mathbb{Z}}_{p}e_{2}\) has split
reduction (in the basis \((pe_{1},e_{2})\) the off-diagonal entries are
\(pb\) and \(pc\)), and
\(p^{2}{\mathbb{Z}}_{p}e_{1} \oplus {\mathbb{Z}}_{p}e_{2}\) is a third
invariant lattice up to scaling. Vectors are rows, acted on from the
right.)
\end{remark}

The lemma applies to the components as follows.

\begin{itemize}
\item
  \(R_{28}\): \(W' = R_{28} \otimes {\mathbb{Q}}_{29}\),
  \(M = ( B_{0} )_{29}\); factors \(9,19\); image of
  dimension \(613 = 9^{2} + 19^{2} + 9 \cdot 19\), so \(M/29M\) is
  uniserial (Lemma~\ref{lem:block-order}); \(B_{0}^{\#}/B_{0} \cong \mathcal{S}\) of
  dimension \(9\), so \(t = 19\), \(s = 9\), and Remark~\ref{rem:duality} gives the
  second hypothesis.
\item
  \(P_{56}\): \(29 = \mathfrak{p}\mathfrak{p}'\) splits in \(K\)
  (\(5 \equiv 11^{2}\)),
  \(P_{56} \otimes {\mathbb{Q}}_{29} = W'_{\mathfrak{p}} \oplus W'_{\mathfrak{p}'}\)
  with both summands absolutely irreducible of dimension 28, and
  \(( B_{0} )_{29} = M_{\mathfrak{p}} \oplus M_{\mathfrak{p}}'\)
  (idempotents of \(O_{K} \otimes {\mathbb{Z}}_{29}\)). The factors are
  \(\{ 5,23 \}\) and \(\{ 11,17 \}\), and
  \(B_{0}^{\#}/B_{0} \cong \mathcal{S}_{5} \oplus \mathcal{S}_{17}\), so
  the socles are \(5\) and \(17\), \(t \in \{ 23,11 \}\). The
  image of \({\mathbb{F}}_{29}S\) in
  \(\operatorname{End}(M_{\mathfrak{p}}/29) \times \operatorname{End}(M_{\mathfrak{p}}'/29)\)
  has dimension
  \(1266 = \left( 5^{2} + 23^{2} + 5 \cdot 23 \right) + \left( 11^{2} + 17^{2} + 11 \cdot 17 \right)\);
  each factor of the image lies in the flag algebra (or, if the
  reduction were semisimple, in the smaller algebra
  \(\operatorname{End}\mathcal{S} \times \operatorname{End}\mathcal{T}\)),
  so both are the full flag algebras.
\item
  \(W_{b}\): \(D_{b}\) splits at 29, so
  \(O_{29} \cong M_{2}( {\mathbb{Z}}_{29} )\) and its
  idempotents give \(( B_{0} )_{29} \cong M^{2}\) with \(M\)
  an \(S\)-lattice in the absolutely irreducible
  \(W' \subset W_{b} \otimes {\mathbb{Q}}_{29}\) of dimension 28. The
  image of \({\mathbb{F}}_{29}S\) in
  \(\operatorname{End}(B_{0}/29B_{0}) = \operatorname{End}((M/29M)^{2})\)
  is the diagonal image of its image in \(\operatorname{End}(M/29M)\)
  and has dimension \(688 = 4^{2} + 24^{2} + 4 \cdot 24\);
  \(B_{0}^{\#}/B_{0} \cong \mathcal{S}_{24}^{2}\), so \(t = 4\),
  \(s = 24\). (Used in Sections~\ref{sec:morita} and~\ref{sec:wb2}; not needed below.) The
  \(W_{b}^{2}\) details are in Section~\ref{sec:morita}: the form
  \(\beta(x,y) = b( x,ye_{12} )\) on the 28-dimensional
  Morita factor \(W' = M \otimes {\mathbb{Q}}_{29}\),
  \(M = ( B_{0} )_{29}e_{11}\), is alternating (Lemma~\ref{lem:wb-29adic}(2)), and \(M' = 29M^{\#\beta}\) (Lemma~\ref{lem:wb-29adic}(4)); the image of
  \({\mathbb{Z}}_{29}S\) is the two-chain order \(\Lambda\), of
  dimension \(784 = 28^{2}\) modulo 29 (Proposition~\ref{prop:two-chain}; Remark~\ref{rem:one-sided}
  relates this to Remark~\ref{rem:duality} applied with \(\beta\)); and for a
  unimodular \(L\) the local type \(M^{a} \oplus M'^{b}\) has \(a = b\),
  because \(a - b \in 7{\mathbb{Z}}\) (Proposition~\ref{prop:hom-29}). The argument of
  Proposition~\ref{prop:lagrangian}(1) below, which uses \(\gcd(t,28) = 1\), does not
  apply to \(t = 4\).
\item
  \(P_{112}\): see Proposition~\ref{prop:no-unimodular}.
\end{itemize}

\subsection{Lagrangian submodules of the discriminant module}

In this section \(W \in \{ R_{28},P_{56} \}\), so
\(D \in \{ {\mathbb{Q}},K \}\) is a field,
\(O \in \{ {\mathbb{Z}},O_{K} \}\), and \(W\) is a
\(D\)-vector space of dimension 28 on which \(S\) acts \(D\)-linearly.
The adjoint involution of an invariant form on \(W\) is trivial on
\(D\): the \(D \otimes {\mathbb{C}}\)-eigenspaces of
\(W \otimes {\mathbb{C}}\) are the isotypic components of the
(real-valued, hence self-dual) complex constituents, and an invariant
form pairs each with itself. We normalize the invariant form on
\(B_{0}\): \(b = G_{0}/15\) for \(R_{28}\) and \(b = sG_{0}\),
\(s = 1/( 3(\varphi + 2) )\), for \(P_{56}\)
(\(\varphi + 2 = \sqrt{5}\varphi\) is totally positive). Then
\(( B_{0},b )\) is even, positive definite, \(O\)-balanced
(\(b(xd,y) = b(x,yd)\)), unimodular at every \(p \neq 29\), and
\(\det b = 29^{9}\) resp. \(29^{22}\).

Let \(V = W^{m}\) (\(m \geq 1\)) with \(S\) acting diagonally. Then
\(\operatorname{End}_{S}(V) = M_{m}(D)\), and
\(\operatorname{Hom}_{S}(W,V) = D^{m}\) via
\(f = ( f_{1},\ldots,f_{m} ):w \mapsto ( wf_{1},\ldots,wf_{m} )\).
Every \(S\)-invariant symmetric bilinear form on \(V\) is
\[B_{H}(x,y) = \sum_{i,j}b( x_{i}d_{ij},y_{j} ),\quad H = ( d_{ij} ) \in M_{m}(D)\text{ symmetric},\]
because the invariant bilinear forms on \(W\) are the
\(b( \cdot d, \cdot )\), \(d \in D\) (as
\(\operatorname{Hom}_{S}\left( W,W^{\ast} \right) \cong D\)), and
\(B_{H}\) is positive definite iff \(H\) is totally positive definite.
For \(f,f' \in D^{m}\) put \(h(f,f') = fHf'^{\top} \in D\); then
\(B_{H}(wf,w'f') = b( wh(f,f'),w' )\), and \(h\) is a
symmetric \(D\)-bilinear form on \(D^{m}\). For an \(S\)-lattice
\(L \subset V\) put
\[\Lambda_{1} = \operatorname{Hom}_{S}( B_{0},L ) = \left\{ f \in D^{m}:B_{0}f \subset L \right\},\quad N = B_{0}\Lambda_{1} = \sum_{f \in \Lambda_{1}}B_{0}f \subset L;\]
\(\Lambda_{1}\) is an \(O\)-lattice of rank \(m\) in \(D^{m}\) and \(N\)
an \(S\)-lattice.

\begin{lemma}[the image of the group ring]\label{lem:image}
Let \(p\) be a prime, \(B\) a \({\mathbb{Z}}_{p}\)-lattice with a \({\mathbb{Z}}_{p}\)-linear action of \(S\), \(O\) a \({\mathbb{Z}}_{p}\)-order acting on \(B\) and commuting with \(S\), \(E = \operatorname{End}_{O}(B)\), and \(A\) the image of \({\mathbb{Z}}_{p}S\) in \(\operatorname{End}(B)\), so \(A \subset E\). Assume \(A \otimes {\mathbb{Q}} = E \otimes {\mathbb{Q}}\). Then \(A = E\) if either \(p \nmid |S|\), or the \({\mathbb{F}}_{p}\)-algebra generated by \(S\) in \(\operatorname{End}(B/pB)\) has dimension \(\operatorname{rank}_{{\mathbb{Z}}_{p}}E\).
\end{lemma}

\begin{proof} \(E\) is saturated in \(\operatorname{End}(B)\) (if \(f \in E\) and \(f/p \in \operatorname{End}(B)\), then \(f/p\) commutes with \(O\)), so the kernel of \(E \to \operatorname{End}(B/pB)\) is \(pE\) and the image of \(A\) there is \(A/(A \cap pE)\). In the second case it has dimension \(\dim E/pE\), so \(A + pE = E\) and \(A = E\) by Nakayama's lemma. If \(p \nmid |S|\), the regular trace form of \({\mathbb{Z}}_{p}S\) on the basis \(S\) has discriminant \(\pm|S|^{|S|}\), a unit, so \({\mathbb{Z}}_{p}S\) is a maximal order \cite[Lemma~15.2.15]{Voi21}; its central primitive idempotents have coefficients in \(|S|^{-1}{\mathbb{Z}}_{p} = {\mathbb{Z}}_{p}\), so it is the product of its images in the simple components, each maximal \cite[\S\S 10, 41]{Rei75}. Hence \(A\) is a maximal order of \(E \otimes {\mathbb{Q}}\) contained in the order \(E\), and \(A = E\).

\end{proof}

\begin{lemma}[primes \(p \neq 29\)]\label{lem:primes-not-29} Let \(p \neq 29\) and
\(L \subset V\) an \(S\)-lattice. Then
\(L_{p} = N_{p} = ( B_{0} )_{p}\Lambda_{1,p}\), and
\(L_{p}^{\#} = ( B_{0} )_{p}\Lambda_{1,p}^{\#}\) with
\(\Lambda_{1,p}^{\#} = \left\{ f \in D_{p}^{m}:h( f,\Lambda_{1,p} ) \subset O_{p} \right\}\).
In particular \(L_{p}\) is unimodular iff \(\Lambda_{1,p}\) is
unimodular for \(h\).

\end{lemma}

\begin{proof} \(O_{p}\) is a product of discrete valuation
rings and \(( B_{0} )_{p}\) is a torsion-free
\(O_{p}\)-module of constant rank 28, hence free:
\(( B_{0} )_{p} = \oplus_{k = 1}^{28}e_{k}O_{p}\). Let
\(E = \operatorname{End}_{O_{p}}\left( ( B_{0} )_{p} \right) \cong M_{28}( O_{p} )\)
and \(A_{p}\) the image of \({\mathbb{Z}}_{p}S\) in
\(\operatorname{End}_{{\mathbb{Z}}_{p}}\left( ( B_{0} )_{p} \right)\);
\(A_{p} \subset E\) since \(S\) commutes with \(O\), and \(A_{p} = E\) by Lemma~\ref{lem:image}: for \(p \mid |S|\), \(p \neq 29\), the image of \({\mathbb{F}}_{p}S\) in \(\operatorname{End}_{{\mathbb{F}}_{p}}(B_{0}/pB_{0})\) has dimension \(\dim_{{\mathbb{F}}_{p}}E/pE\) (\(784\) for \(R_{28}\), \(1568\) for \(P_{56}\)).

Thus \(L_{p}\) is a module over \(E = M_{28}( O_{p} )\) with
matrix units \(e_{kl}\). Put
\(\Lambda = \left\{ f \in D_{p}^{m}:e_{1}f \in L_{p} \right\}\). Then
\(L_{p} = \oplus_{k}e_{kk}L_{p} = \oplus_{k}e_{1k}( e_{11}L_{p} ) = \oplus_{k}e_{k}\Lambda\),
and \(\Lambda = \Lambda_{1,p}\) because \(e_{1}f \in L_{p}\) iff
\(e_{k}f \in L_{p}\) for all \(k\). So
\(L_{p} = ( B_{0} )_{p}\Lambda_{1,p}\). For the dual:
\(x = \sum_{k}e_{k}f_{k}\) (\(f_{k} \in D_{p}^{m}\)) lies in
\(L_{p}^{\#}\) iff
\(B_{H}( x,e_{l}f' ) = b\left( \sum_{k}e_{k}h( f_{k},f' ),e_{l} \right) \in {\mathbb{Z}}_{p}\)
for all \(l\) and \(f' \in \Lambda_{1,p}\), i.e. iff
\(\sum_{k}e_{k}h( f_{k},f' ) \in ( B_{0} )_{p}^{\#} = ( B_{0} )_{p}\)
(\(b\) is unimodular on \(( B_{0} )_{p}\) and
\(O_{p}\)-balanced), i.e. iff \(h( f_{k},f' ) \in O_{p}\) for
all \(k,f'\), i.e. iff all \(f_{k} \in \Lambda_{1,p}^{\#}\).

\end{proof}

\begin{proposition}[Lagrangian submodules]\label{prop:lagrangian} Let
\(L \subset V = W^{m}\), with \(\dim_{\mathbb{Q}}V \leq 112\) (so
\(m \leq 4\) for \(R_{28}\) and \(m \leq 2\) for \(P_{56}\)), be an
\(S\)-lattice which is unimodular for \(B = B_{H}\) (not necessarily
even). Then:

\begin{enumerate}
\item
  \(h\) is \(O\)-valued on \(\Lambda_{1}\) and
  \(( \Lambda_{1},h )\) is a positive definite unimodular
  \(O\)-lattice; \(m\) is even.
\item
  Suppose
  \(( \Lambda_{1},h ) \cong \left( O^{m},\sum_{i}x_{i}y_{i} \right)\)
  (Lemma~\ref{lem:lambda1}(1),(2) shows this in the cases that occur:
\(O = \mathbb{Z}\), \(m \leq 4\), and \(O = O_{K}\), \(m = 2\)). After an \(S\)-equivariant
  isometry of \((V,B)\) we may assume \(\Lambda_{1} = O^{m}\),
  \(H = 1\); then
  \(N = ( B_{0},b )^{\perp m} \subset L \subset N^{\#} = \left( B_{0}^{\#} \right)^{m}\),
  and \(L/N\) is a maximal totally isotropic (Lagrangian)
  \(S\)-submodule of the discriminant module \(N^{\#}/N\) for the
  \({\mathbb{F}}_{29}\)-valued form
  \(\overline{B}(x,y) = 29B(x,y)\operatorname{mod}29\).
\item
  \(N^{\#}/N \cong \mathcal{S} \otimes_{\mathbb{F}}{\mathbb{F}}^{m}\)
  for \(R_{28}\), resp.
  \(\mathcal{S}_{5} \otimes {\mathbb{F}}^{m} \oplus \mathcal{S}_{17} \otimes {\mathbb{F}}^{m}\)
  for \(P_{56}\), and
  \(\overline{B} = \gamma \otimes \left( \sum_{i}x_{i}y_{i} \right)\)
  with \(\gamma\) the non-degenerate form induced by \(29b\) on
  \(\mathcal{S} = B_{0}^{\#}/B_{0}\) (resp. on each
  \(\mathcal{S}_{\mathfrak{p}} = \left( B_{0}^{\#}/B_{0} \right)_{\mathfrak{p}}\)).
  The \(S\)-submodules of \(\mathcal{S} \otimes {\mathbb{F}}^{m}\) are
  the \(\mathcal{S} \otimes X\), \(X \subset {\mathbb{F}}^{m}\) a
  subspace, and \(\mathcal{S} \otimes X\) is Lagrangian iff \(X\) is a
  maximal totally isotropic subspace of
  \(\left( {\mathbb{F}}^{m},\sum_{i}x_{i}y_{i} \right)\) (resp. a pair
  \(( X_{5},X_{17} )\) of such subspaces). Conversely for
  every such \(X\) the preimage \(L_{X} \subset N^{\#}\) of
  \(\mathcal{S} \otimes X\) is an even unimodular \(S\)-lattice.
\item
  \(L_{X}\) and \(L_{X'}\) are isometric by an \(S\)-equivariant
  isometry iff \(X' = Xw\) for some
  \(w \in \operatorname{Aut}(O^{m},\sum x_{i}y_{i})\), the group of
  signed permutation matrices.
\end{enumerate}

\end{proposition}

\begin{proof} (1) At \(p \neq 29\) this is Lemma~\ref{lem:primes-not-29}. At
\(p = 29\) we treat \(R_{28}\); for \(P_{56}\),
\(K \otimes {\mathbb{Q}}_{29} = {\mathbb{Q}}_{29} \times {\mathbb{Q}}_{29}\)
splits \(V_{29} = V_{\mathfrak{p}} \oplus V_{\mathfrak{p}}'\) into
orthogonal summands (\(\sqrt{5}\) is self-adjoint with distinct
eigenvalues),
\(L_{29} = ( L_{29} \cap V_{\mathfrak{p}} ) \oplus ( L_{29} \cap V_{\mathfrak{p}}' )\)
(the two summands have no common composition factor, so the glue
argument of Proposition~\ref{prop:splitting} applies),
\(\Lambda_{1,29} = \Lambda_{1,\mathfrak{p}} \oplus \Lambda_{1,\mathfrak{p}'}\),
and the argument below applies to each summand with \((t,s) = (23,5)\)
and \((11,17)\).

So let \(W' = W \otimes {\mathbb{Q}}_{29}\) (absolutely irreducible),
\(M = ( B_{0} )_{29}\), \(M' = 29M^{\#}\) (Remark~\ref{rem:duality}),
\(t = 19\). By Lemma~\ref{lem:hereditary}(2), \(L_{29} \cong M^{a} \oplus M'^{b}\) as
\(\Lambda\)-module, \(a + b = m\); an isomorphism extends to an
\(S\)-isomorphism \(W'^{m} \rightarrow W'^{m}\), i.e. an element of
\(\operatorname{GL}_{m}( {\mathbb{Q}}_{29} )\), so there is a
basis \(u_{1},\ldots,u_{a},u'_{1},\ldots,u'_{b}\) of
\({\mathbb{Q}}_{29}^{m}\) with
\[L_{29} = \oplus_{i}Mu_{i} \oplus \oplus_{j}M'u'_{j} = M \otimes U \oplus M' \otimes U',\]
\(U,U'\) the \({\mathbb{Z}}_{29}\)-spans. Change coordinates on
\({\mathbb{Q}}_{29}^{m}\) to this basis; the Gram matrix of \(h\)
becomes \(H'\) and \(B = b \otimes H'\), i.e.
\(B(w \otimes u,w' \otimes u') = b(w,w') \cdot uH'u'^{\top}\). Since
\(\operatorname{Hom}_{S}(M,M) = \operatorname{Hom}_{S}(M',M') = \operatorname{Hom}_{S}(M',M) = {\mathbb{Z}}_{29}\)
and \(\operatorname{Hom}_{S}(M,M') = 29{\mathbb{Z}}_{29}\),
\[\Lambda_{1,29} = \operatorname{Hom}_{S}( M,L_{29} ) = U \oplus 29U',\quad\Lambda_{2} \coloneqq{} \operatorname{Hom}_{S}( M',L_{29} ) = U \oplus U'.\]
The dual of \(L_{29}\) for \(b \otimes 1\) (the standard form on
\({\mathbb{Z}}_{29}^{m}\) in the new coordinates) is
\(M^{\#} \otimes U \oplus M'^{\#} \otimes U' = 29^{- 1}(M' \otimes U \oplus M \otimes U')\),
and
\((b \otimes H')(x,y) = (b \otimes 1)( x(1 \otimes H'),y )\),
so the dual for \(B\) is this lattice moved by \(1 \otimes H'^{- 1}\).
Hence
\[L_{29} = L_{29}^{\#} \Longleftrightarrow (M \otimes U \oplus M' \otimes U')(1 \otimes 29H') = M' \otimes U \oplus M \otimes U'.\]
Comparing indices in \(M \otimes {\mathbb{Z}}_{29}^{m}\) (with
\(\lbrack M:M'\rbrack = 29^{t}\)): the left side has index
\(29^{tb + 28v_{29}( \det 29H' )}\), the right side \(29^{ta}\), so
\(t(a - b) = 28v_{29}( \det 29H' )\). For
\(t \in \{ 19,23,11 \}\), \(\gcd(t,28) = 1\) and
\(|a - b| \leq m \leq 4 < 28\) (the hypothesis \(\dim V \leq 112\)), so \(a = b\) and
\(v_{29}( \det 29H' ) = 0\). Writing \(29H' = \begin{pmatrix}
P & Q \\
R & T
\end{pmatrix}\) in \(a \times a\) blocks, the displayed equality
requires \(MP_{ij} \subset M'\), \(MQ_{ij} \subset M\),
\(M'R_{ij} \subset M'\), \(M'T_{ij} \subset M\), i.e.
\(P \in 29M_{a}( {\mathbb{Z}}_{29} )\) and \(Q,R,T\)
integral. The Gram matrix of \(h\) on \(\Lambda_{1,29} = U \oplus 29U'\)
is \(\text{diag}(1,29)H'\text{ diag}(1,29) = \begin{pmatrix}
P/29 & Q \\
R & 29T
\end{pmatrix}\), integral with determinant \(\det(29H')\), a unit. So
\(\Lambda_{1,29}\) is unimodular for \(h\) (and \(\Lambda_{2}\) is
unimodular for \(29h\)). Positivity: \(B\) is positive definite. This
proves (1).

(2) Vectors are rows. If \(( \Lambda_{1},h )\) is
isometric to \(\left( O^{m},\sum x_{i}y_{i} \right)\), then
\(\Lambda_{1} = O^{m}w\) for a matrix \(w \in \operatorname{GL}_{m}(D)\)
with \(wHw^{\top} = 1\) (the rows of \(w\) are an orthonormal basis), the
isometry is right multiplication by \(w^{-1}\), and \(1 \otimes w^{-1}\)
is an \(S\)-equivariant isometry
\(( V,B_{H} ) \rightarrow ( V,B_{1} )\) carrying
\(\Lambda_{1}\) to \(O^{m}\). With \(\Lambda_{1} = O^{m}\) and
\(H = 1\):
\(N = B_{0}O^{m} = B_{0}^{m} = ( B_{0},b )^{\perp m}\), and
\(N \subset L \subset L^{\#} \subset N^{\#}\). \(L/N\) is totally
isotropic for \(\overline{B}\) since \(B(L,L) \subset {\mathbb{Z}}\),
and \(|L/N|^{2} = |N^{\#}/N|\) since
\(|L/N| \cdot |N^{\#}/L| = |N^{\#}/N|\) and
\(|N^{\#}/L| = |L^{\#}/N| = |L/N|\) (duality). So \(L/N\) is Lagrangian.

(3)
\(N^{\#}/N = \left( B_{0}^{\#}/B_{0} \right)^{m} = \mathcal{S} \otimes {\mathbb{F}}^{m}\)
(resp.
\(\oplus_{\mathfrak{p}}\mathcal{S}_{\mathfrak{p}} \otimes {\mathbb{F}}^{m}\)),
an orthogonal sum of \(m\) copies of
\(( \mathcal{S},\gamma )\), which gives
\(\overline{B} = \gamma \otimes \left( \sum x_{i}y_{i} \right)\).
\(\gamma\) is non-degenerate (it is the discriminant form of
\(( B_{0},b )\)) and \(S\)-invariant. As \(\mathcal{S}\) is
absolutely irreducible, every \(S\)-submodule \(Y\) of the
\(\mathcal{S}\)-isotypic semisimple module
\(\mathcal{S} \otimes {\mathbb{F}}^{m}\) is \(\mathcal{S} \otimes X\)
with
\(X = \operatorname{Hom}_{S}( \mathcal{S},Y ) \subset {\mathbb{F}}^{m}\).
\(\mathcal{S} \otimes X\) is totally isotropic iff
\(\gamma(s,s')(x \cdot x') = 0\) for all \(s,s',x,x'\), i.e. iff \(X\)
is totally isotropic (as \(\gamma \neq 0\)), and it is Lagrangian iff
\(\dim X = m/2\). (For \(P_{56}\) the two \(\mathcal{S}_{\mathfrak{p}}\)
are non-isomorphic, so a submodule is
\(\mathcal{S}_{5} \otimes X_{5} \oplus \mathcal{S}_{17} \otimes X_{17}\),
and the conditions are imposed on each.) Conversely, for \(X\)
Lagrangian, \(L_{X}\) is an \(S\)-lattice with
\(B( L_{X},L_{X} ) \subset {\mathbb{Z}}\) (isotropy),
unimodular (\(|L_{X}^{\#}/L_{X}| = |N^{\#}/N|/|L_{X}/N|^{2} = 1\)), and
even: for \(x \in L_{X}\), \(29x \in N\), \(N\) is even, so
\(29^{2}B(x,x) \in 2{\mathbb{Z}}\) and \(B(x,x) \in 2{\mathbb{Z}}\).

(4) If \(w \in \operatorname{Aut}(O^{m},\sum x_{i}y_{i})\) then
\(1 \otimes w\) is an \(S\)-equivariant isometry of
\(( V,B_{1} )\) preserving \(N\) and carrying \(L_{X}\) to
\(L_{Xw}\). Conversely an \(S\)-equivariant isometry
\(\varphi:L_{X} \rightarrow L_{X'}\) extends to \(V\), lies in
\(\operatorname{End}_{S}(V) = M_{m}(D)\), preserves \(B_{1}\) and
carries \(N = B_{0}\operatorname{Hom}_{S}( B_{0},L_{X} )\) to
\(B_{0}\operatorname{Hom}_{S}( B_{0},L_{X'} ) = N\). (Here
\(\operatorname{Hom}_{S}( B_{0},L_{X} ) = O^{m}\): it contains
\(O^{m}\) because \(N \subset L_{X}\), both lattices are unimodular for
\(h\) by (1) applied to the even unimodular \(L_{X}\) of (3), and an
inclusion \(\Lambda \subset \Lambda'\) of unimodular lattices gives
\(\Lambda' = \Lambda'^{\#} \subset \Lambda^{\#} = \Lambda\).) So
\(\varphi = 1 \otimes w\) with \(w \in \operatorname{GL}_{m}(D)\),
\(O^{m}w = O^{m}\) and \(ww^{\top} = 1\), i.e.
\(w \in \operatorname{Aut}(O^{m},\sum x_{i}y_{i})\). Such \(w\) has rows
\(r\) with \(\sum_{i}r_{i}^{2} = 1\) in \(O\) totally positive; for
\(O = {\mathbb{Z}}\) this forces \(r = \pm e_{i}\); for \(O = O_{K}\)
each \(r_{i}\) has both real conjugates of absolute value \(\leq 1\),
hence is \(0\) or a unit all of whose conjugates have absolute value 1,
i.e. \(r_{i} \in \{ 0, \pm 1 \}\), and again
\(r = \pm e_{i}\). So \(\operatorname{Aut}(O^{m},\sum x_{i}y_{i})\) is
the group of signed permutation matrices, of order \(2^{m}m!\).

\end{proof}

\begin{lemma}[the unimodular \(\Lambda_{1}\)]\label{lem:lambda1}

\begin{enumerate}
\item
  A positive definite unimodular \(\mathbb{Z}\)-lattice of rank
  \(m \leq 4\) is isometric to \({\mathbb{Z}}^{m}\).
\item
  A positive definite unimodular symmetric bilinear \(O_{K}\)-lattice of
  rank 2 (\(K = {\mathbb{Q}}(\sqrt{5})\)) is isometric to
  \(\left( O_{K}^{2},x_{1}y_{1} + x_{2}y_{2} \right)\).
\item
  Let \(O\) be the maximal order of \(D_{b}\) (ramified at
  \(3,\infty\)). A positive definite unimodular Hermitian \(O\)-lattice
  of rank 2 is isometric to
  \(\left( O^{2},x_{1}{\overline{y}}_{1} + x_{2}{\overline{y}}_{2} \right)\).
  (Used in Section~\ref{sec:wb2}.)
\end{enumerate}

\end{lemma}

\begin{proof} (1) Hermite: a unimodular lattice \(\Lambda\) of
rank \(m \leq 4\) has a vector \(v\) with
\((v,v) \leq \gamma_{m} \leq \gamma_{4} = \sqrt{2} < 2\)
\cite[Ch.~1, Table~1.2]{SPLAG}, so \((v,v) = 1\) and
\(\Lambda = {\mathbb{Z}}v \perp v^{\perp}\) with \(v^{\perp}\)
unimodular of rank \(m - 1\); induct. (The classification for rank
\(\leq 7\) is classical: Kneser, \emph{Arch. Math.} 8 (1957);
Conway--Sloane, \emph{SPLAG}, Ch. 16.)

(2) \(K\) has class number 1, so \(\Lambda \cong O_{K}^{2}\) as a
module, with a symmetric Gram matrix
\(H \in \operatorname{GL}_{2}( O_{K} )\) totally positive
definite. The trace form \(\text{Tr}_{K/{\mathbb{Q}}} \circ h\) makes
\(\Lambda\) a positive definite \(\mathbb{Z}\)-lattice of rank 4 and
determinant \(d_{K}^{2}N( \det H ) = 5^{2}\). By Hermite
there is \(\lambda \neq 0\) with
\(\text{Tr }h(\lambda,\lambda) \leq \gamma_{4} \cdot 25^{1/4} = \sqrt{10} < 3.2\),
so \(\alpha = h(\lambda,\lambda)\) is a totally positive element of
\(O_{K}\) of trace \(\leq 3\). Writing
\(\alpha = \left( a + c\sqrt{5} \right)/2\) with
\(a = \text{ Tr }\alpha \in \{ 1,2,3 \}\),
\(a \equiv c\operatorname{mod}2\), total positivity means
\(a^{2} > 5c^{2}\) when \(c \neq 0\); so
\(\alpha \in \left\{ 1,\left( 3 \pm \sqrt{5} \right)/2 \right\} = \left\{ 1,\varphi^{2},\varphi^{- 2} \right\}\),
a square of a unit \(\varepsilon\). Replace \(\lambda\) by
\(\lambda\varepsilon^{- 1}\): \(h(\lambda,\lambda) = 1\). Then
\(x \mapsto x - h(x,\lambda)\lambda\) is an \(O_{K}\)-linear projection
of \(\Lambda\) onto \(\lambda^{\perp}\), so
\(\Lambda = O_{K}\lambda \perp \lambda^{\perp}\) with
\(\lambda^{\perp} = O_{K}\mu\) unimodular of rank 1: \(h(\mu,\mu) = u\)
a totally positive unit of \(O_{K}\), i.e.
\(u = \varphi^{2k} = \left( \varphi^{k} \right)^{2}\), and
\(\mu\varphi^{- k}\) has \(h = 1\).

(3) The reduced trace form \(\text{trd } \circ h\) is a positive
definite \(\mathbb{Z}\)-lattice of rank 8 and determinant
\({\text{disc}(O)}^{2} = 3^{4}\) (the norm form on \(O\) has determinant
\(3^{2}\)). By Hermite with \(\gamma_{8} = 2\)
\cite{Bli35}, \cite[Ch.~1, Table~1.2]{SPLAG}
there is \(\lambda \neq 0\) with
\(\text{trd }h(\lambda,\lambda) \leq 2 \cdot 3^{1/2} < 3.5\);
\(h(\lambda,\lambda) \in {\mathbb{Z}}_{> 0}\) and
\(\text{trd}(n) = 2n\), so \(h(\lambda,\lambda) = 1\) and
\(\Lambda = O\lambda \perp \lambda^{\perp}\) as before.
\(\lambda^{\perp}\) is a unimodular rank-1 Hermitian \(O\)-lattice; its
reduced trace form is a positive definite \(\mathbb{Z}\)-lattice of rank
4 and determinant \(3^{2}\). By Hermite again, with
\(\gamma_{4} = \sqrt{2}\), there is \(\mu \in \lambda^{\perp}\),
\(\mu \neq 0\), with
\(\text{trd }h(\mu,\mu) \leq \sqrt{2} \cdot 3^{1/2} = \sqrt{6} < 4\), so
\(h(\mu,\mu) = 1\) and, as before, \(\lambda^{\perp} = O\mu\). Hence
\(\Lambda = O\lambda \perp O\mu \cong \left( O^{2},x_{1}{\overline{y}}_{1} + x_{2}{\overline{y}}_{2} \right)\).
This argument does not use the class number of \(O\).

\end{proof}

\subsection{\texorpdfstring{\(R_{28}^{4}\) and \(P_{56}^{2}\): two classes
each, none
extremal}{R\_\{28\}\^{}\{4\} and P\_\{56\}\^{}\{2\}: two classes each, none extremal}}

\begin{proposition}\label{prop:r28-four}

\begin{enumerate}
\item
  Every even unimodular \(S\)-lattice \(L\) with \(V \cong R_{28}^{4}\)
  is \(S\)-equivariantly isometric to one of two lattices \(L_{X}\),
  \(X\) a Lagrangian plane of
  \(\left( {\mathbb{F}}_{29}^{4},\sum x_{i}^{2} \right)\); the 60
  Lagrangian planes form two orbits under the signed permutations, of
  sizes 12 and 48. Both lattices contain vectors of norm \(\leq 8\).
\item
  Every even unimodular \(S\)-lattice with \(V \cong P_{56}^{2}\) is
  \(S\)-equivariantly isometric to one of two lattices
  \(L_{X_{5},X_{17}}\), where \(X_{5},X_{17}\) are isotropic lines of
  \(\left( {\mathbb{F}}_{29}^{2},x_{1}y_{1} + x_{2}y_{2} \right)\); the
  four pairs form two orbits. Both lattices contain vectors of norm 8.
\end{enumerate}

In particular no extremal lattice has \(V \cong R_{28}^{4}\) or
\(P_{56}^{2}\).

\end{proposition}

\begin{proof} By Proposition~\ref{prop:lagrangian} and Lemma~\ref{lem:lambda1} the lattices are the
\(L_{X}\) up to the action of the signed permutation group
\(W( B_{m} )\), and distinct orbits give non-isometric pairs
\((L,S)\).

(1) \(- 1 = 12^{2}\) in \({\mathbb{F}}_{29}\), so
\(x^{2} + y^{2} = (x + 12y)(x - 12y)\) and
\(\left( {\mathbb{F}}_{29}^{4},\sum x_{i}^{2} \right)\) is a sum of two
hyperbolic planes; it has \(2(q + 1) = 60\) Lagrangian planes.
\(W( B_{4} )\) (order 384) has two orbits, with stabilisers
of orders 32 and 8, and \(12/384 + 48/384 = 60/384\). Witnesses: in \(L_{X}\) for
the first orbit, the fixed sublattice (rank 28) of an element of order 4
of the group generated by \(S\) and the stabiliser of \(X\) in
\(W( B_{4} )\) contains a vector of norm at most 8; for the second,
the kernel of \(\Phi_{7}(g)\) (rank 48) for an element \(g\) of order 14
contains a vector of norm 8.

(2) The isotropic lines of
\(\left( {\mathbb{F}}_{29}^{2},x_{1}y_{1} + x_{2}y_{2} \right)\) are
\(\langle(1,12)\rangle\) and \(\langle(1,17)\rangle\)
(\(17 = - 12 = 12^{- 1}\)). The sign change \((x,y) \mapsto (x, - y)\)
and the swap both exchange the two lines in \textbf{both} components at
once, so the four pairs \(( X_{5},X_{17} )\) fall into the
two orbits \(\{ (12,12),(17,17) \}\) and
\(\{ (12,17),(17,12) \}\) under the signed permutations
(order 8), each with stabiliser of order 4. Witnesses: for the first orbit a vector of norm
8 in the kernel of \(\Phi_{7}(g)\) (rank 48) of an element \(g\) of
order 14; for the second a vector of norm 8 in the fixed sublattice
(rank 24) of an element of order 5.

\end{proof}

\subsection{\texorpdfstring{\(W_{a} \oplus W_{b}\): only orthogonal
sums}{W\_\{a\} \textbackslash oplus W\_\{b\}: only orthogonal sums}}

\begin{proposition}\label{prop:r28-one} Let \(L\) be an even unimodular
\(S\)-lattice with \(V \cong W_{a} \oplus W_{b}\). Then
\(L = L_{a} \perp L_{b}\) with \(L_{a} = L \cap W_{a}\),
\(L_{b} = L \cap W_{b}\), both even unimodular of rank 56; so
\(\min L \leq 6\).

\end{proposition}

\begin{proof} Let
\(Q = L/( L_{a} \oplus L_{b} ) \cong L_{a}^{\#}/L_{a} \cong L_{b}^{\#}/L_{b}\)
be the glue group, with \(L_{a}^{\#} = \pi_{a}(L)\),
\(L_{b}^{\#} = \pi_{b}(L)\) the projections.

\emph{Step 1: \(Q\) is a 3-group.} By the argument of Proposition~\ref{prop:splitting}, a prime
dividing \(|Q|\) is a prime at which \(W_{a}\)- and \(W_{b}\)-lattices
have a common composition factor. From the table in Proposition~\ref{prop:splitting}: at
\(p = 5,7,29\) the dimensions differ; at \(p = 2\) the 28-dimensional
factors are distinguished by their Brauer characters; for \(p \nmid |S|\) there
is nothing to show. Only \(p = 3\) remains (and there the factors are in
fact isomorphic).

\emph{Step 2: the 3-adic group-ring images.} Let \(E_{a},E_{b}\) be the
images of \({\mathbb{Z}}_{3}S\) in
\(\operatorname{End}(W_{a} \otimes {\mathbb{Q}}_{3})\) and
\(\operatorname{End}(W_{b} \otimes {\mathbb{Q}}_{3})\).

\(W_{b}\): \(D_{b} \otimes {\mathbb{Q}}_{3}\) is the quaternion division
algebra over \({\mathbb{Q}}_{3}\), with maximal order
\(O_{3} = O \otimes {\mathbb{Z}}_{3}\) (a non-commutative discrete
valuation ring with uniformiser \(\Pi\),
\(\Pi^{2} \in 3O_{3}^{\times}\), residue field \({\mathbb{F}}_{9}\)).
\(( B_{0} )_{3}\) is free of rank 14 over \(O_{3}\), and
\(E_{b} = \operatorname{End}_{O_{3}}\left( ( B_{0} )_{3} \right) \cong M_{14}( O_{3} )\)
by Lemma~\ref{lem:image} and the dimension count \(784 = \dim_{{\mathbb{F}}_{3}}E_{b}/3E_{b}\). The \(E_{b}\)-lattices in the simple
module \(W_{b} \otimes {\mathbb{Q}}_{3} = D_{b,3}^{14}\) are the
\(\Pi^{j}( B_{0} )_{3}\), a chain with
\(\left\lbrack \Pi^{j}B:\Pi^{j + 1}B \right\rbrack = |{\mathbb{F}}_{9}|^{14} = 3^{28}\).

\(W_{a}\): we use Nebe's lattice \(L = L_{56,2}(\mathfrak{M})\) of
type \(W_{a}\) and its endomorphism ring \(\mathfrak{M}\) from
Sections~\ref{sec:morita} and~\ref{sec:wa2}; neither Lemma~\ref{lem:wa-image} nor
Lemma~\ref{lem:wa2-algebra} depends on the present proposition. Fix an
\(S\)-isomorphism \(L \otimes {\mathbb{Q}} \cong W_{a}\). The image of
\({\mathbb{Z}}_{3}S\) in \(\operatorname{End}(W_{a} \otimes {\mathbb{Q}}_{3})\)
is the image of a ring homomorphism, so it does not depend on a choice
of lattice, and under this isomorphism it is the image \(A_{3}\) of
Lemma~\ref{lem:wa-image}. By that lemma
\(E_{a} = A_{3} = \operatorname{End}_{\mathfrak{M}_{3}}(L_{3})\). By
Lemma~\ref{lem:wa2-algebra} \(\mathfrak{M}\) is a maximal order of
\(D_{a}\), which is unramified at every finite place; as \(3\) is inert
in \(K = {\mathbb{Q}}(\sqrt{29})\), \(K_{3} = {\mathbb{Q}}_{9}\) and
\(\mathfrak{M}_{3} \cong M_{2}({\mathbb{Z}}_{9})\). The lattice \(L_{3}\) is a
free right \(\mathfrak{M}_{3}\)-module of rank \(7\) (Section~\ref{sec:morita}),
so
\(E_{a} \cong M_{14}( {\mathbb{Z}}_{9} )\), \(D_{a}\) is
split at 3, and
\(W_{a} \otimes {\mathbb{Q}}_{3} \cong U \otimes_{{\mathbb{Q}}_{9}}{\mathbb{Q}}_{9}^{2}\)
with \(U = {\mathbb{Q}}_{9}^{14}\) the simple
\(E_{a} \otimes {\mathbb{Q}}\)-module, an absolutely irreducible
\({\mathbb{Q}}_{9}S\)-module with character \(\psi\) (indicator
\(- 1\)). The \(E_{a}\)-lattices in \(W_{a} \otimes {\mathbb{Q}}_{3}\)
are \(P \otimes J\) with \(P = {\mathbb{Z}}_{9}^{14}\) and
\(J \subset {\mathbb{Q}}_{9}^{2}\) a \({\mathbb{Z}}_{9}\)-lattice
(Morita; \(J = e_{11}L\)).

\emph{Step 3: Goursat.} The image \(A\) of \({\mathbb{Z}}_{3}S\) in
\(\operatorname{End}(V \otimes {\mathbb{Q}}_{3})\) lies in the
block-diagonal subring
\(\operatorname{End}(W_{a} \otimes {\mathbb{Q}}_{3}) \times \operatorname{End}(W_{b} \otimes {\mathbb{Q}}_{3})\)
and is a subring of it projecting onto \(E_{a}\) and onto \(E_{b}\). Put
\(J_{a} = \{ x \in E_{a}:(x,0) \in A \}\),
\(J_{b} = \{ y \in E_{b}:(0,y) \in A \}\), two-sided ideals.
By Goursat's lemma \(A/( J_{a} \times J_{b} )\) is the graph
of a ring isomorphism \(E_{a}/J_{a} \cong E_{b}/J_{b}\). Both ideals are
non-zero: \(W_{a} \otimes {\mathbb{Q}}_{3}\) and
\(W_{b} \otimes {\mathbb{Q}}_{3}\) have no common irreducible
constituent, so the central idempotent \((1,0)\) lies in the image of
\({\mathbb{Q}}_{3}S\), and \(3^{k}(1,0) \in A\) for some \(k\). The
two-sided ideals are \(J_{a} = 3^{t}E_{a}\) and
\(J_{b} = \Pi^{u}E_{b}\). Comparing orders,
\(|E_{a}/3^{t}E_{a}| = 3^{392t}\) and
\(|E_{b}/\Pi^{u}E_{b}| = |O_{3}/\Pi^{u}|^{196} = 3^{392u}\), so
\(u = t\); comparing additive exponents,
\(3^{t} = 3^{\left\lceil {t/2} \right\rceil}\), so \(t \leq 1\). Hence
\((3,0) \in A\) and \((0,\Pi) \in A\).

\emph{Step 4: bounds on \(Q\).} \(L_{3}\) is an \(A\)-module. \((3,0)\)
maps \(x = ( x_{a},x_{b} ) \in L_{3}\) to
\(( 3x_{a},0 ) \in L_{3} \cap W_{a} = ( L_{a} )_{3}\),
so \(3\pi_{a}( L_{3} ) \subset ( L_{a} )_{3}\) and
\(3Q = 0\). Likewise
\(\Pi\pi_{b}( L_{3} ) \subset ( L_{b} )_{3}\);
both are members of the chain \(\Pi^{j}( B_{0} )_{3}\), so
\(|Q| = \left\lbrack \pi_{b}( L_{3} ):( L_{b} )_{3} \right\rbrack \in \left\{ 1,3^{28} \right\}\).

\emph{Step 5: the \(W_{a}\) side.} The \(S\)-invariant symmetric
\({\mathbb{Q}}_{3}\)-bilinear forms on
\(W_{a} \otimes {\mathbb{Q}}_{3} = U \otimes {\mathbb{Q}}_{9}^{2}\):
\(\sqrt{29}\) is self-adjoint (its eigenspaces over \(\mathbb{C}\) are
the \(\psi\)- and \(\psi'\)-isotypic components, each self-dual), so
every invariant form is
\(\text{Tr}_{{\mathbb{Q}}_{9}/{\mathbb{Q}}_{3}} \circ \beta\) with
\(\beta\) invariant and \({\mathbb{Q}}_{9}\)-bilinear.
\(\operatorname{Hom}_{S}( U \otimes U,{\mathbb{Q}}_{9} )\) is
one-dimensional, spanned by an \textbf{alternating} form \(h_{U}\) since
the indicator of \(\psi\) is \(- 1\) (the indicator equals
\(\dim\text{ Sym}^{2}(U)^{S} - \dim\operatorname{Alt}^{2}(U)^{S}\) over
any field of characteristic 0). So \(\beta = h_{U} \otimes \kappa\) with
\(\kappa\) a bilinear form on \({\mathbb{Q}}_{9}^{2}\), and \(\beta\)
symmetric forces \(\kappa\) alternating (and non-degenerate). Normalise
\(h_{U}\) so that \(P^{\# h_{U}} = P\) (the \(h_{U}\)-dual of \(P\) is
\(E_{a}\)-stable, as \(E_{a}\) is stable under the adjoint involution,
hence a multiple of \(P\)). For \(L_{a,3} = P \otimes J\), the
computation of Lemma~\ref{lem:primes-not-29} gives \(L_{a,3}^{\#} = P \otimes J^{\#}\) with
\(J^{\#} = \{ v:\kappa(v,J) \subset {\mathbb{Z}}_{9} \}\)
(\({\mathbb{Z}}_{9}\) is its own trace dual,
\({\mathbb{Q}}_{9}/{\mathbb{Q}}_{3}\) being unramified). A rank-2
alternating lattice has a symplectic basis:
\(J^{\#}/J \cong ( {\mathbb{Z}}_{9}/c )^{2}\) for some
\(c \in {\mathbb{Z}}_{9}\). Thus
\(|Q| = |L_{a}^{\#}/L_{a}| = |J^{\#}/J|^{14} = |{\mathbb{Z}}_{9}/c|^{28}\),
and \(3Q = 0\) forces \(v_{3}(c) \leq 1\):
\(|Q| \in \left\{ 1,3^{56} \right\}\).

Steps 4 and 5 give \(Q = 0\), so \(L = L_{a} \perp L_{b}\), both even
unimodular of rank 56, and \(\min L \leq 6\) (Proposition~\ref{prop:splitting}).

\end{proof}

\textbf{Remark.} If \(D_{a}\) were ramified at 3 the conclusion would
follow at once:
\(E_{a}/J( E_{a} ) \cong M_{7}( {\mathbb{F}}_{81} )\)
would not be isomorphic to
\(E_{b}/J( E_{b} ) \cong M_{14}( {\mathbb{F}}_{9} )\),
so Goursat would give \(J_{a} = E_{a}\), \(J_{b} = E_{b}\),
\(A = E_{a} \times E_{b}\) and \(Q = 0\).

\subsection{\texorpdfstring{\(W_{b} \oplus R_{28}^{2}\): a vector of norm
8}{W\_\{b\} \textbackslash oplus R\_\{28\}\^{}\{2\}: a vector of norm 8}}

\begin{proposition}\label{prop:wb-r28} Every even unimodular \(S\)-lattice
\(L\) with \(V \cong W_{b} \oplus R_{28}^{2}\) has a vector of norm
\(\leq 8\).

\end{proposition}

\begin{proof} Let \(z = \rho( - 1) \in \operatorname{Aut}(L)\);
it acts as \(- 1\) on \(W_{b}\) and as \(+ 1\) on
\(V_{r} = R_{28}^{2}\). Put \(L_{b} = L \cap W_{b}\),
\(L_{r} = L \cap V_{r}\),
\(Q = L/( L_{b} \oplus L_{r} ) \cong L_{b}^{\#}/L_{b} \cong L_{r}^{\#}/L_{r}\).
For \(x \in L\), \(2x = (x - xz) + (x + xz) \in L_{b} \oplus L_{r}\), so
\(2Q = 0\).

\emph{The \(W_{b}\) side at 2.} \(D_{b}\) splits at 2, so
\(O_{2} \cong M_{2}( {\mathbb{Z}}_{2} )\) and
\(( B_{0} )_{2} \cong P^{28}\) with
\(P = {\mathbb{Z}}_{2}^{2}\) the simple \(O_{2}\)-lattice; the image
\(E_{b}\) of \({\mathbb{Z}}_{2}S\) in
\(\operatorname{End}(W_{b} \otimes {\mathbb{Q}}_{2})\) is
\(\operatorname{End}_{O_{2}}\left( ( B_{0} )_{2} \right) \cong M_{28}( {\mathbb{Z}}_{2} )\)
(Lemma~\ref{lem:image} with the dimension count 784).
So
\(W_{b} \otimes {\mathbb{Q}}_{2} \cong U \otimes {\mathbb{Q}}_{2}^{2}\)
with \(U = {\mathbb{Q}}_{2}^{28}\) absolutely irreducible with character
\(\chi_{28}\) (indicator \(- 1\)), the \(S\)-lattices in it are
\(P_{U} \otimes J\) with \(J \subset {\mathbb{Q}}_{2}^{2}\), and exactly
as in Step 5 of Proposition~\ref{prop:r28-one} (with \({\mathbb{Q}}_{2}\) in place of
\({\mathbb{Q}}_{9}\), no trace) the invariant symmetric forms are
\(h_{U} \otimes \kappa\) with \(h_{U}\), \(\kappa\) alternating, and
\(|L_{b}^{\#}/L_{b}| = |J^{\#}/J|^{28} = |{\mathbb{Z}}_{2}/c|^{56}\).
With \(2Q = 0\): \(|Q| \in \left\{ 1,2^{56} \right\}\).

If \(Q = 0\) then \(L = L_{b} \perp L_{r}\) and \(\min L \leq 6\) (Proposition~\ref{prop:splitting}). If \(|Q| = 2^{56}\), then \(L_{r}^{\#}/L_{r} \cong Q\) is
elementary abelian of order \(2^{56} = 2^{\text{rank }L_{r}}\), so
\(L_{r}^{\#} = \frac{1}{2}L_{r}\), i.e. \(L_{r} = 2L_{r}^{\#}\), and
\(U_{r} \coloneqq{} ( L_{r},B/2 )\) is a unimodular \(S\)-lattice
(integral since
\(B( L_{r},L_{r} ) = 2B\left( L_{r}^{\#},L_{r} \right) \subset 2{\mathbb{Z}}\);
not necessarily even) with
\(U_{r} \otimes {\mathbb{Q}} \cong R_{28}^{2}\). Proposition~\ref{prop:lagrangian} does not use
evenness in (1)--(2):
\(\Lambda_{1}( U_{r} ) \cong {\mathbb{Z}}^{2}\) (Lemma~\ref{lem:lambda1}),
and \(U_{r}/N\) is \(\mathcal{S}_{9} \otimes X\) with \(X\) an isotropic
line of
\(\left( {\mathbb{F}}_{29}^{2},x_{1}y_{1} + x_{2}y_{2} \right)\), i.e.
\(X = \langle(1,12)\rangle\) or \(\langle(1,17)\rangle\) --- one class
under \(\operatorname{Aut}({\mathbb{Z}}^{2})\), two representatives.
Both representatives were built; both are even unimodular of rank 56 and
contain vectors of norm 4. A vector of norm 4 in \(U_{r}\) is a
vector of norm 8 in \(L_{r} \subset L\).

\end{proof}

\subsection{\texorpdfstring{\(P_{112}\): no unimodular lattice at
all}{P\_\{112\}: no unimodular lattice at all}}

\begin{proposition}\label{prop:no-unimodular} There is no unimodular \(S\)-lattice
(even or odd) \(L\) with \(V = L \otimes {\mathbb{Q}} \cong P_{112}\).

\end{proposition}

\begin{proof} Here
\(\operatorname{End}_{S}(V) = F = {{\mathbb{Q}}(\zeta_{15})}^{+}\), a
field of degree 4, and 29 splits completely in \(F\)
(\(29 \equiv - 1\operatorname{mod}15\), so Frobenius at 29 is complex
conjugation, trivial on \(F\)). As for \(R_{28}\) and \(P_{56}\), the adjoint involution of an
invariant form is trivial on \(F\), so the invariant symmetric forms on
\(V\) are the \(b_{0}(s \cdot , \cdot )\) with \(s \in F\) totally
positive; on any lattice,
\(\det b_{0}(s \cdot , \cdot ) = N_{F/{\mathbb{Q}}}(s)^{28}\det b_{0}\),
so \(v_{29}( \det(L,b) )\operatorname{mod}28\) depends only
on \(L\). We show it is never \(0\).

Let \(B_{0} \subset V\) be the \(S\)-lattice of \texttt{check/modules/module\_facts.py} with
\(\det(B_{0},b_{0}) = 29^{60}\). Over \({\mathbb{Z}}_{29}\),
\(O_{F} \otimes {\mathbb{Z}}_{29} = {\mathbb{Z}}_{29}^{4}\) and
\(V \otimes {\mathbb{Q}}_{29} = \oplus_{\mathfrak{p}~|~29}V_{\mathfrak{p}}\)
with four pairwise non-isomorphic absolutely irreducible modules of
dimension 28; \(( B_{0} )_{29} = \oplus M_{\mathfrak{p}}\) with
\(M_{\mathfrak{p}} = ( B_{0} )_{29} \cap V_{\mathfrak{p}}\), by the
decomposition argument below, which applies to every \(S\)-lattice.
The eight composition factors of \(B_{0}/29B_{0}\) have dimensions
\(1,3,7,13,15,21,25,27\), pairwise distinct, in pairs
\(\{ 1,27 \},\{ 3,25 \},\{ 7,21 \},\{ 13,15 \}\)
on the four \(M_{\mathfrak{p}}\); \(B_{0}/29B_{0}\) has exactly 4
maximal submodules, so each \(M_{\mathfrak{p}}/29M_{\mathfrak{p}}\) has
exactly one, i.e. is uniserial. Moreover \(29B_{0}^{\#} \subset B_{0}\),
\(B_{0}^{\#}/B_{0}\) has dimension 60 with composition factors
\(1,13,21,25\), and \(M' \coloneqq{} 29B_{0}^{\#}\) has reduction with the same
eight factors and again exactly 4 maximal submodules;
\(\det(M',b_{0}) = 29^{164}\). So the socles are \(1,25,21,13\) and the tops
\(t_{\mathfrak{p}} \in \{ 27,3,7,15 \}\);
\(M'_{\mathfrak{p}} = 29M_{\mathfrak{p}}^{\#}\) is the preimage of the
socle (Remark~\ref{rem:duality}), and both hypotheses of Lemma~\ref{lem:hereditary} hold for each
\(M_{\mathfrak{p}}\).

Let \(L\) be any \(S\)-lattice in \(V\). Since the four
\(V_{\mathfrak{p}}\) have no common composition factor,
\(L_{29} = \oplus_{\mathfrak{p}}( L_{29} \cap V_{\mathfrak{p}} )\).
Indeed, for a partition of the four primes into two non-empty sets with
\(V \otimes \mathbb{Q}_{29} = V_{1} \oplus V_{2}\), let \(\pi_{i}\) be the
projections; \(\pi_{1}(L_{29})/(L_{29} \cap V_{1}) \cong \pi_{2}(L_{29})/(L_{29} \cap V_{2})\)
(both are \(L_{29}/((L_{29} \cap V_{1}) \oplus (L_{29} \cap V_{2}))\)), a finite
module whose composition factors occur in the reductions of lattices
in \(V_{1}\) and in those of lattices in \(V_{2}\). By Brauer--Nesbitt these are
the factors listed above for the primes in each set, which are
different; so the module is zero and \(L_{29}\) splits. Applying this
to each split gives the decomposition, and by Lemma~\ref{lem:hereditary}(1)
each \(L_{29} \cap V_{\mathfrak{p}}\) is
\(29^{k_{\mathfrak{p}}}M_{\mathfrak{p}}\) or
\(29^{k_{\mathfrak{p}}}M'_{\mathfrak{p}}\). The \(V_{\mathfrak{p}}\) are
\(b_{0}\)-orthogonal, so with \(I\) the set of primes where \(M'\)
occurs,
\[v_{29}\det(L,b_{0}) = 60 + 2\sum_{\mathfrak{p} \in I}t_{\mathfrak{p}} + 56\sum_{\mathfrak{p}}k_{\mathfrak{p}} \equiv 60 + 2\sum_{\mathfrak{p} \in I}t_{\mathfrak{p}}\operatorname{mod}28,\]
using
\(\det(M'_{\mathfrak{p}}) = 29^{2t_{\mathfrak{p}}}\det(M_{\mathfrak{p}})\)
(consistent with \(29^{164} = 29^{60 + 2(27 + 3 + 7 + 15)}\)). The
sixteen values of \(60 + 2\sum_{I}t_{\mathfrak{p}}\) modulo 28, over
\(I \subset \{ 3,7,15,27 \}\), are
\(\{ 2,4,6,8,10,12,16,18,20,22,24,26 \}\); \(0\) does not
occur. Hence no \(S\)-lattice in \(V\) is unimodular for any invariant
form.

\end{proof}

\subsection{Summary of Section~\ref{sec:modules}}

\begin{theorem}\label{thm:three-types} Let \(L\) be an even unimodular lattice of
rank 112 with an action of \(S = \operatorname{SL}_{2}(29)\) with kernel
contained in \(\{ \pm 1 \}\). If
\(V = L \otimes {\mathbb{Q}}\) is one of
\begin{gather*}W_{a} \oplus P_{56},\quad W_{a} \oplus R_{28}^{2},\quad W_{b} \oplus P_{56},\quad R_{28}^{2} \oplus P_{56},\quad W_{a} \oplus W_{b},\\ R_{28}^{4},\quad P_{56}^{2},\quad W_{b} \oplus R_{28}^{2},\quad P_{112},\end{gather*}
then \(L\) is not extremal: in the first five cases \(L\) is an
orthogonal sum of two even unimodular lattices of rank 56 and
\(\min L \leq 6\); in the next three \(L\) has a vector of norm
\(\leq 8\); the last case does not occur. Consequently (Theorem~\ref{thm:twelve-types}) an
extremal lattice with such an action has \(V \cong W_{a}^{2}\),
\(W_{b}^{2}\) or \(U_{112}\), and the action is faithful.

\end{theorem}

\begin{proof} Proposition~\ref{prop:splitting}, \ref{prop:r28-four}, \ref{prop:r28-one}, \ref{prop:wb-r28}, \ref{prop:no-unimodular}.
\end{proof}

The three remaining types are treated in Sections~\ref{sec:morita}--\ref{sec:u112}: \(W_{a}^{2}\)
gives \(\Lat{1},\Lat{2}\), \(W_{b}^{2}\) gives
\(\Lat{3},\ldots,\Lat{14}\), and \(U_{112}\) gives the
single lattice \(\Lat{15}\) (candidate 18), whose minimum is \(10\) by Theorem~\ref{thm:min15}.

\subsection{Computed inputs of this section}

The Blichfeldt values \(\gamma_{28} \leq 4.671\),
\(\gamma_{56} \leq 8.112\), \(\gamma_{84} \leq 11.50\) and the products
\(6.70\), \(9.15\), \(5.27\) are evaluations of a closed formula,
re-done by hand.

The computed facts that the proofs of this section use are checked from the distributed matrices by \texttt{check/modules/module\_facts.py} and \texttt{check/gap/group-facts.g} (rows R01, R03, O01--O06 and A01 of Table~\ref{tab:claims}).

\section{Morita reduction for the types \(W_{a}^{2}\)
and \(W_{b}^{2}\)}\label{sec:morita}

Throughout, \(S = \operatorname{SL}_{2}(29)\), lattices are row
lattices, \(S\) acts on the right, and for a lattice \(X\) we write
\(X_{p} = X \otimes {\mathbb{Z}}_{p}\). The two types are treated
separately because the commutants act on different sides in the two constructions; the arguments are the same Morita argument. What
differs is the prime 29: for \(W_{a}^{2}\) the group-ring image is the
full endomorphism order at every prime, for \(W_{b}^{2}\) it is a
hereditary but non-maximal order at 29, so that an \(S\)-lattice is not
determined by its Hom lattice there; Section~\ref{sec:wb2} deals with the remaining
29-adic datum.

\subsection{\texorpdfstring{The type
\(W_{a}^{2}\)}{The type W\_\{a\}\^{}\{2\}}}

Notation as in Section~\ref{sec:wa2}:
\(K = {\mathbb{Q}}(\sqrt{29})\);
\(L = L_{56,2}( \mathfrak{M} )\) is Nebe's lattice of type
\(W_{a}\), \(W = L \otimes {\mathbb{Q}}\);
\(\mathcal{Q} = \operatorname{End}_{S}(W)\) is a totally definite
quaternion algebra over \(K\), \textbf{acting on \(W\) from the right};
\(\mathfrak{M} = \operatorname{End}_{S}(L)\) is a maximal order of
\(\mathcal{Q}\) (Lemma~\ref{lem:wa2-algebra}). The adjoint of right multiplication by
\(q\) for the form of \(L\) is right multiplication by \(\overline{q}\),
and since \(L\) is unimodular,
\(\langle Lq,L\rangle \subset {\mathbb{Z}}\) iff \(q \in \mathfrak{M}\).
On \(\mathcal{Q}^{2}\) we use
\(h(\lambda,\mu) = \lambda_{1}{\overline{\mu}}_{1} + \lambda_{2}{\overline{\mu}}_{2}\);
\(\mathcal{Q}^{2}\) acts on \(W\) by
\(x\lambda = ( x\lambda_{1},x\lambda_{2} ) \in W^{2}\), and
\(\langle x\lambda,y\mu\rangle = \langle x\, h(\lambda,\mu),y\rangle\).
A lattice \(\Lambda \subset \mathcal{Q}^{2}\) is a left
\(\mathfrak{M}\)-lattice,
\(\Lambda^{h} = \{ \mu:h(\Lambda,\mu) \subset \mathfrak{M} \}\),
and
\(L \otimes_{\mathfrak{M}}\Lambda \coloneqq{} \sum_{\lambda \in \Lambda}L\lambda\).

\begin{lemma}[the group-ring image for \(W_{a}\)]\label{lem:wa-image} Let \(A\)
be the image of \({\mathbb{Z}}S\) in
\(\operatorname{End}_{\mathbb{Z}}(L)\) and
\(E = \operatorname{End}_{\mathfrak{M}}(L)\) (endomorphisms commuting
with the right action of \(\mathfrak{M}\)). Then \(A_{p} = E_{p}\) for
every prime \(p\).

\end{lemma}

\begin{proof} \(E\) is a \(\mathbb{Z}\)-lattice of rank
\(392 = 7^{2} \cdot 8\), pure in \(\operatorname{End}_{\mathbb{Z}}(L)\),
and \(A \subset E\); by the double centralizer theorem
\(A \otimes {\mathbb{Q}} = \operatorname{End}_{\mathcal{Q}}(W) = E \otimes {\mathbb{Q}}\).
For \(p \in \{ 2,3,5,7,29 \}\) the \({\mathbb{F}}_{p}\)-algebra generated by the two generators of \(S\) on \(\widetilde{L}/p\widetilde{L}\) has dimension 392, where \(\widetilde{L} = L_{56,2}(\widetilde M)\) \cite{Neb98} is the other invariant unimodular lattice of type \(W_a\), placed in \(W\) by an \(S\)-isomorphism \(\widetilde{L}\otimes\mathbb{Q}\cong W\) (\comp{A01}, computed on the lattice \(L_{56}\) of Section~\ref{sec:min12}); so Lemma~\ref{lem:image} gives \(\widetilde{A}_{p} = \widetilde{E}_{p}\) for every prime \(p\), with \(\widetilde{A}\), \(\widetilde{E}\) defined for \(\widetilde{L}\), and \(\widetilde{E}_p\) is a maximal order of \(\operatorname{End}_{\mathcal{Q}}(W)\) (the endomorphism ring of a lattice over the maximal order \(\operatorname{End}_S(\widetilde{L})\)). Now \(A\) and \(\widetilde{A}\) are both the image of \({\mathbb{Z}}S\) in the simple component \(\operatorname{End}_{\mathcal{Q}}(W)\) of \({\mathbb{Q}}S\), so \(A_{p} \cong \widetilde{A}_{p}\) is a maximal order; it is contained in the order \(E_{p}\), hence \(A_{p} = E_{p}\).

\end{proof}

\begin{theorem}\label{thm:wa-morita} Let \(X\) be an
even unimodular lattice of rank 112 with an action of \(S\) such that
\(X \otimes {\mathbb{Q}} \cong W^{2}\). After an \(S\)-equivariant
isometry of \(X \otimes {\mathbb{Q}}\) onto \(W^{2}\) (with the
orthogonal sum of two copies of the form of \(W\)):

\begin{enumerate}
\item
  \(X = L \otimes_{\mathfrak{M}}\Lambda\) with
  \(\Lambda = \operatorname{Hom}_{S}(L,X) \subset \mathcal{Q}^{2}\), a
  left \(\mathfrak{M}\)-lattice;
\item
  \(X^{\#} = L \otimes_{\mathfrak{M}}\Lambda^{h}\); in particular \(X\)
  is unimodular iff \(\Lambda\) is;
\item
  \(S\)-equivariant isometries \(X \rightarrow X'\) correspond
  bijectively to isometries \((\Lambda,h) \rightarrow (\Lambda',h)\),
  and \(C_{\operatorname{Aut}X}(S) \cong U(\Lambda)\).
\end{enumerate}

Hence the classes of such \(X\) up to \(S\)-equivariant isometry are in
bijection with the isometry classes of unimodular
\(\Lambda \subset \mathcal{Q}^{2}\) for which
\(L \otimes_{\mathfrak{M}}\Lambda\) is even.

\end{theorem}

\begin{proof} \emph{The form.} Every \(S\)-invariant symmetric
form on \(W^{2}\) is \(\sum_{i,j}\langle x_{i}H_{ij},y_{j}\rangle\) with
\(H = {\overline{H}}^{\top} \in M_{2}( \mathcal{Q} )\). If it
is positive definite, \(H\) diagonalizes to
\(\text{diag}( a_{1},a_{2} )\) with \(a_{i} \in K\) totally
positive, and \(a_{i} = \operatorname{nrd}(q_{i})\) by the
Hasse--Schilling--Maass norm theorem (\(\mathcal{Q}\) is ramified at
both real places), so an \(S\)-automorphism of \(W^{2}\) carries the
form to the orthogonal sum. \cite[Thm.~33.15]{Rei75}

\emph{Morita.} \(X\) is \(A\)-stable, hence \(E_{p}\)-stable for every
\(p\) (Lemma~\ref{lem:wa-image}). As \(\mathfrak{M}\) is maximal and \(\mathcal{Q}\) is
unramified at every finite place, \(L_{p}\) is a free right
\(\mathfrak{M}_{p}\)-module of rank 7, \(E_{p}\) is a full matrix ring
over \(\mathfrak{M}_{p}^{\text{op}}\), and every \(E_{p}\)-stable
lattice in \(W_{p}^{2}\) is
\(L_{p} \otimes_{\mathfrak{M}_{p}}\Lambda_{p}\) with
\(\Lambda_{p} = \operatorname{Hom}_{E_{p}}( L_{p},X_{p} )\).
Globally
\(\Lambda = \operatorname{Hom}_{S}(L,X) = \operatorname{Hom}_{E}(L,X)\)
is a left \(\mathfrak{M}\)-lattice with these localizations, so
\(X = L \otimes_{\mathfrak{M}}\Lambda\). This proves (1).

\emph{Duality.} \(X^{\#}\) is \(S\)-stable, so
\(X^{\#} = L \otimes_{\mathfrak{M}}\Lambda'\) with
\[\Lambda' = \{ \mu:\langle L\mu,L\lambda\rangle \subset {\mathbb{Z}}\text{ for all }\lambda \in \Lambda \}.\]
As
\(\langle x\mu,y\lambda\rangle = \langle x\, h(\mu,\lambda),y\rangle\),
the criterion recalled above gives \(\mu \in \Lambda'\) iff
\(h(\mu,\Lambda) \subset \mathfrak{M}\) iff
\(h(\Lambda,\mu) \subset \mathfrak{M}\)
(\(\overline{\mathfrak{M}} = \mathfrak{M}\)), i.e.
\(\Lambda' = \Lambda^{h}\). This is (2).

\emph{Isometries.} An \(S\)-equivariant isometry
\(\sigma:X \rightarrow X'\) gives the \(\mathfrak{M}\)-linear bijection
\(\varphi \mapsto \sigma \circ \varphi\) of
\(\operatorname{Hom}_{S}(L,X)\) onto \(\operatorname{Hom}_{S}(L,X')\),
which preserves \(h\) since \(h\) is determined by the form on
\(W^{2}\); conversely an isometry \(u:\Lambda \rightarrow \Lambda'\)
gives \(x\lambda \mapsto x\, u(\lambda)\). The constructions are inverse
to each other. This is (3). 

\end{proof}

Section~\ref{sec:wa2} continues from here: the unimodular \(\Lambda\) form one genus
(Lemma~\ref{lem:wa2-genus}, a Morita computation at the split places), whose mass is
computed in Proposition~\ref{prop:wa2-mass}.

\subsection{\texorpdfstring{The type \(W_{b}^{2}\): forms and the Hom
lattice}{The type W\_\{b\}\^{}\{2\}: forms and the Hom lattice}}

The data are in \comp{\texttt{verification/classification/construction/W\_b2/}}. \(B_{0} = {\mathbb{Z}}^{56}\) with the
symmetric, even, positive definite form \(b\) of \texttt{base-gram.txt};
\(S\) is generated by the two matrices \(g_{1},g_{2}\) of
\texttt{base-S.txt} acting by \(x \mapsto xg\), with \(gbg^{\top} = b\);
\(W_{b} = B_{0} \otimes {\mathbb{Q}}\). \(O\) is the \(\mathbb{Z}\)-span
of the four integer matrices
\(\alpha_{0} = 1,\alpha_{1},\alpha_{2},\alpha_{3}\) of
\texttt{base-order.txt}, \textbf{acting on \(B_{0}\) from the right};
\(D = O \otimes {\mathbb{Q}}\),
\(\operatorname{trd}(d) = \text{ Tr}(d)/28\),
\(\overline{d} = \operatorname{trd}(d) - d\),
\(\operatorname{nrd}(d) = d\overline{d} \in {\mathbb{Q}}\).

\begin{lemma}[the inputs]\label{lem:wb-inputs}

\begin{enumerate}
\item
  \(b\) has determinant \(29^{48}\) and Smith form \(1^{8}29^{48}\); so
  \(B_{0}^{\#}/B_{0} \cong {\mathbb{F}}_{29}^{48}\),
  \(29B_{0}^{\#} \subset B_{0}\),
  \(\left\lbrack B_{0}:29B_{0}^{\#} \right\rbrack = 29^{8}\), and \(b\)
  is unimodular at every \(p \neq 29\).
\item
  The \(\alpha_{i}\) commute with \(g_{1},g_{2}\); their span is closed
  under multiplication and saturated in \(M_{56}({\mathbb{Z}})\); the
  commutant of \(\langle g_{1},g_{2}\rangle\) in
  \(M_{56}( {\mathbb{F}}_{101} )\) has dimension 4. Hence
  \(D = \operatorname{End}_{S}( W_{b} )\) and
  \(O = \operatorname{End}_{S}( B_{0} ) = D \cap M_{56}({\mathbb{Z}})\).
\item
  The adjoint involution of \(b\) on \(D\) is the standard involution:
  \(b(xd,y) = b\left( x,y\overline{d} \right)\).
\item
  The norm form \(\operatorname{trd}(x\overline{y})\) on \(O\) is
  positive definite and even of determinant 9, and
  \(|\det\operatorname{trd}(\alpha_{i}\alpha_{j})| = 9\). Consequently
  \(D\) is the quaternion algebra over \(\mathbb{Q}\) ramified exactly
  at \(3\) and \(\infty\), and \(O\) is a maximal order with
  \(\operatorname{discrd}O = 3\).
\item
  \(O^{\times} = \{ \operatorname{nrd} = 1 \}\) has 12
  elements.
\item
  \(\langle g_{1},g_{2}\rangle \cong \operatorname{SL}_{2}(29)\), and
  the character of \(W_{b} \otimes {\mathbb{C}}\) is \(2\chi\) with
  \(\chi\) the rational-valued faithful character of degree 28.
\end{enumerate}

\end{lemma}

\begin{proof} (1)--(3), (5) and (6) are exact computations.
In (2), the dimension of a commutant modulo a prime is at least its
dimension over \(\mathbb{Q}\), so
\(\dim_{\mathbb{Q}}\operatorname{End}_{S}( W_{b} ) \leq 4\)
and \(D\) is all of it; saturation gives
\(\operatorname{End}_{S}( B_{0} ) = O\). For (4): the norm
form is positive definite, so
\(D \otimes {\mathbb{R}} \cong {\mathbb{H}}\) and \(D\) is ramified at
\(\infty\); the number of ramified places is even (Voight, Main Thm.
14.6.1), so some prime ramifies.
\(|\det\operatorname{trd}(\alpha_{i}\alpha_{j})| = {\operatorname{discrd}(O)}^{2}\)
(Voight, Lemma 15.4.7) gives \(\operatorname{discrd}O = 3\). If
\(O \subset O_{\max}\) then
\(\operatorname{discrd}(O) = [ O_{\max}:O ] \cdot \operatorname{discrd}(O_{\max})\)
and \(\operatorname{discrd}(O_{\max}) = \text{ disc }D \neq 1\), so
\(\text{disc }D = 3\) and \(O = O_{\max}\) (Voight, Thm. 15.5.5).
\cite[14.6.1, 15.4.7, 15.5.5]{Voi21} (6) also follows from (2) and (4):
\(\operatorname{End}_{S}( W_{b} ) = D\) is a division algebra
with center \(\mathbb{Q}\), so \(W_{b} \otimes {\mathbb{C}} = 2\chi\)
with \(\chi\) absolutely irreducible and rational-valued, and faithful
because \(S\) acts faithfully.

\end{proof}

Consequences used below: for \(p \neq 3\),
\(O_{p} \cong M_{2}( {\mathbb{Z}}_{p} )\) (a maximal order of
\(M_{2}( {\mathbb{Q}}_{p} )\) is conjugate to
\(M_{2}( {\mathbb{Z}}_{p} )\), Voight Cor. 10.5.5); \(O_{3}\)
is the valuation ring of the division algebra \(D_{3}\), with maximal
ideal \(P = \Pi O_{3} = O_{3}\Pi\), \(P^{2} = 3O_{3}\),
\(O_{3}/P \cong {\mathbb{F}}_{9}\) (Voight Thm. 13.3.11, Prop. 13.3.4).
\cite[10.5.5, 13.3.4, 13.3.11]{Voi21}

\textbf{Forms on \(V = W_{b}^{2}\).} \(S\) acts diagonally on
\(V = W_{b} \oplus W_{b}\).
\(\operatorname{Hom}_{S}( W_{b},V ) = D^{2}\),
\(f = ( f_{1},f_{2} ):w \mapsto wf = ( wf_{1},wf_{2} )\);
\(O\) acts on \(D^{2}\) from the \textbf{left} by precomposition,
\(d \cdot f = ( df_{1},df_{2} )\), and
\(\operatorname{End}_{S}(V) = M_{2}(D)\) acts on \(D^{2}\) from the
right. The \(S\)-invariant bilinear forms on \(W_{b}\) are \(b(xd,y)\),
\(d \in D\)
(\(\operatorname{Hom}_{S}\left( W_{b},W_{b}^{\ast} \right) \cong D\) via
\(b\)), so every \(S\)-invariant symmetric form on \(V\) is
\[B_{H}(x,y) = \sum_{i,j}b( x_{i}H_{ij},y_{j} ),\quad H \in M_{2}(D),\quad{\overline{H}}^{\top} = H,\]
the symmetry condition being \(H_{ij} = \overline{H_{ji}}\) by Lemma~\ref{lem:wb-inputs}(3). Put \(h(f,f') = fH{\overline{f'}}^{\top} \in D\). Then
\(B_{H}(wf,w'f') = b( w\, h(f,f'),w' )\); \(h\) is left
\(D\)-linear in the first variable, \(h(f,df') = h(f,f')\overline{d}\)
and \(h(f',f) = \overline{h(f,f')}\). Since \(h(f,f)\) is fixed by the
involution it lies in \(\mathbb{Q}\), and
\(B_{H}(wf,wf) = h(f,f)b(w,w)\), so \(B_{H}\) positive definite implies
\(h(f,f) > 0\) for \(f \neq 0\).

For an \(S\)-lattice \(L \subset V\) put
\[\Lambda_{1} = \operatorname{Hom}_{S}( B_{0},L ) = \left\{ f \in D^{2}:B_{0}f \subset L \right\},\quad N = B_{0}\Lambda_{1} = \sum_{f \in \Lambda_{1}}B_{0}f \subset L.\]
\(\Lambda_{1}\) is a left \(O\)-lattice in \(D^{2}\) (of
\(\mathbb{Q}\)-rank 8).

\begin{proposition}[primes \(p \neq 29\)]\label{prop:wb-primes} Let \(p \neq 29\)
and \(L \subset V\) an \(S\)-lattice. Then:

\begin{enumerate}
\item
  the image \(A_{p}\) of \({\mathbb{Z}}_{p}S\) in
  \(\operatorname{End}_{{\mathbb{Z}}_{p}}\left( ( B_{0} )_{p} \right)\)
  is
  \(E_{p} \coloneqq{} \operatorname{End}_{O_{p}}\left( ( B_{0} )_{p} \right) \cong M_{14}( O_{p} )\);
\item
  \(L_{p} = ( B_{0} )_{p}\Lambda_{1,p}\);
\item
  \(L_{p}^{\#} = ( B_{0} )_{p}\Lambda_{1,p}^{\# h}\) with
  \(\Lambda_{1,p}^{\# h} = \left\{ f \in D_{p}^{2}:h( f,\Lambda_{1,p} ) \subset O_{p} \right\}\);
  so \(L_{p}\) is integral (resp. unimodular) for \(B_{H}\) iff
  \(h( \Lambda_{1,p},\Lambda_{1,p} ) \subset O_{p}\) (resp.
  \(\Lambda_{1,p} = \Lambda_{1,p}^{\# h}\)).
\end{enumerate}

\end{proposition}

\begin{proof} (1) \(( B_{0} )_{p}\) is a free right
\(O_{p}\)-module of rank 14: for \(p = 3\), \(O_{3}\) is a valuation
ring whose one-sided ideals are the \(P^{k}\), so finitely generated
torsion-free modules are free; for \(p \neq 3\),
\(O_{p} \cong M_{2}( {\mathbb{Z}}_{p} )\) and
\(( B_{0} )_{p} \cong \left( {\mathbb{Z}}_{p}^{2} \right)^{28} \cong O_{p}^{14}\).
\cite[\S13.3]{Voi21} Hence
\(E_{p} \cong M_{14}( O_{p} )\) and
\(\dim_{{\mathbb{F}}_{p}}E_{p}/pE_{p} = 784\). \(A_{p} \subset E_{p}\) because \(S\) commutes with \(O\). For \(p \in \{ 2,3,5,7 \}\) the image of \({\mathbb{F}}_{p}S\) in \(\operatorname{End}(B_{0}/pB_{0})\) has dimension 784, so \(A_{p} = E_{p}\) by Lemma~\ref{lem:image}, also for \(p \nmid |S|\).

(2) Write
\(( B_{0} )_{p} = \bigoplus_{k = 1}^{14}e_{k}O_{p}\) and each
element of \(V_{p}\) uniquely as \(\sum_{k}e_{k}f_{k}\),
\(f_{k} \in D_{p}^{2}\). Let \(y = \sum_{k}e_{k}f_{k} \in L_{p}\). For
\(k,l\) and \(a \in O_{p}\) the \(O_{p}\)-linear map \(\varepsilon\)
with \(e_{l} \mapsto e_{k}a\), \(e_{l'} \mapsto 0\) (\(l' \neq l\)) lies
in \(E_{p} = A_{p}\), so it preserves \(L_{p}\):
\(y\varepsilon = e_{k}af_{l} \in L_{p}\). Hence
\(( B_{0} )_{p}f_{l} \subset L_{p}\), i.e.
\(f_{l} \in \Lambda_{1,p}\), and
\(y \in ( B_{0} )_{p}\Lambda_{1,p}\). The other inclusion
holds by definition.

(3) \(x = \sum_{k}e_{k}f_{k}\) lies in \(L_{p}^{\#}\) iff
\(B_{H}( x,e_{l}af' ) \in {\mathbb{Z}}_{p}\) for all \(l\),
\(a \in O_{p}\), \(f' \in \Lambda_{1,p}\). As
\(B_{H}(x,wf') = b\left( \sum_{k}e_{k}h( f_{k},f' ),w \right)\),
this says
\(\sum_{k}e_{k}h( f_{k},f' ) \in ( B_{0} )_{p}^{\#} = ( B_{0} )_{p}\)
(\(b\) is unimodular at \(p\)), i.e.
\(h( f_{k},f' ) \in O_{p}\) for all \(k\) and \(f'\).

\end{proof}

\subsection{\texorpdfstring{The type \(W_{b}^{2}\) at the prime
29}{The type W\_\{b\}\^{}\{2\} at the prime 29}}

\begin{lemma}[the 29-adic decomposition]\label{lem:wb-29adic} Fix matrix units
\(e_{11},e_{12},e_{21},e_{22}\) of
\(O_{29} \cong M_{2}( {\mathbb{Z}}_{29} )\), so that
\(\overline{e_{11}} = e_{22}\), \(\overline{e_{12}} = - e_{12}\),
\(\overline{e_{21}} = - e_{21}\). Put
\(M = ( B_{0} )_{29}e_{11}\) and
\(W' = M \otimes {\mathbb{Q}}_{29}\) (a \({\mathbb{Q}}_{29}S\)-module of
dimension 28). Then:

\begin{enumerate}
\item
  \(( B_{0} )_{29} = M \oplus Me_{12}\), and right
  multiplication by \(e_{12}\) is an \(S\)-isomorphism
  \(M \rightarrow Me_{12}\);
  \(W_{b} \otimes {\mathbb{Q}}_{29} \cong W'^{2}\).
\item
  \(M\) and \(Me_{12}\) are totally isotropic for \(b\), and
  \(\beta(x,y) \coloneqq{} b( x,ye_{12} )\) is an \(S\)-invariant,
  non-degenerate, \textbf{alternating} form on \(W'\).
\item
  \(( B_{0} )_{29}^{\#} = M^{\#\beta} \oplus M^{\#\beta}e_{12}\),
  where
  \(M^{\#\beta} = \{ z:\beta(z,M) \subset {\mathbb{Z}}_{29} \}\);
  so \(B_{0}^{\#}/B_{0} \cong \left( M^{\#\beta}/M \right)^{2}\) and
  \(M^{\#\beta}/M\) is killed by 29, of order \(29^{24}\).
\item
  \(M' \coloneqq{} 29M^{\#\beta}\) satisfies \(29M \subsetneq M' \subsetneq M\),
  \(\lbrack M:M'\rbrack = 29^{4}\), \(\lbrack M':29M\rbrack = 29^{24}\);
  \(29\left( B_{0}^{\#} \right)_{29} = M' \oplus M'e_{12}\);
  \(M^{\#\beta} = 29^{- 1}M'\) and \(M'^{\#\beta} = 29^{- 1}M\).
\end{enumerate}

\end{lemma}

\begin{proof} (1)
\(( B_{0} )_{29} = ( B_{0} )_{29}e_{11} \oplus ( B_{0} )_{29}e_{22}\)
and
\(( B_{0} )_{29}e_{22} = ( B_{0} )_{29}e_{21}e_{11}e_{12} \subset Me_{12}\);
\(e_{12}\) commutes with \(S\). (2) For \(x,y \in M\):
\(b( xe_{11},ye_{11} ) = b\left( x,ye_{11}\overline{e_{11}} \right) = b( x,ye_{11}e_{22} ) = 0\),
and similarly for \(Me_{12}\); so \(b\) pairs \(M\) with \(Me_{12}\),
and \(\beta\) is non-degenerate because \(b\) is.
\(\beta(y,x) = b( y,xe_{12} ) = b( xe_{12},y ) = b\left( x,y\overline{e_{12}} \right) = - \beta(x,y)\).
(3) For \(z = z_{1} + z_{2}e_{12}\) and \(y = y_{1} + y_{2}e_{12}\)
(\(z_{i},y_{i} \in W'\)),
\(b(z,y) = \beta(z_{1},y_{2}) - \beta(z_{2},y_{1})\); read off the dual.
The order of \(M^{\#\beta}/M\) is the square root of
\(|B_{0}^{\#}/B_{0}|_{29} = 29^{48}\). (4) Multiply (3) by 29 and use
Lemma~\ref{lem:wb-inputs}(1); \(\left( M^{\#\beta} \right)^{\#\beta} = M\) because left
and right \(\beta\)-duals agree for an alternating form.

\end{proof}

In the notation of Section~\ref{sec:modules}, the top \(M/M'\) of \(M/29M\) has
dimension \(t = 4\) and the socle \(M'/29M\) has dimension \(s = 24\),
as listed after Remark~\ref{rem:duality}.

\begin{proposition}[the two-chain computation at 29]\label{prop:two-chain} Let
\(\Lambda = \operatorname{End}_{{\mathbb{Z}}_{29}}(M) \cap \operatorname{End}_{{\mathbb{Z}}_{29}}(M')\)
be the order of the chain \(M \supset M' \supset 29M\), and \(A\) the
image of \({\mathbb{Z}}_{29}S\) in \(\operatorname{End}(W')\). Then
\(A = \Lambda\). Consequently:

\begin{enumerate}
\item
  every \(S\)-lattice in \(W'^{n}\) is
  \(\bigoplus_{i}Mu_{i} \oplus \bigoplus_{j}M'u'_{j}\) for a basis
  \(( u_{i},u'_{j} )\) of
  \({\mathbb{Q}}_{29}^{n} = \operatorname{Hom}_{S}\left( W',W'^{n} \right)\);
  in particular it is isomorphic to \(M^{a} \oplus M'^{b}\) with
  \(a + b = n\);
\item
  \(W'\) is absolutely irreducible,
  \(\operatorname{End}_{S}(W') = {\mathbb{Q}}_{29}\),
  \(\operatorname{Hom}_{S}(M,M') = 29{\mathbb{Z}}_{29}\) and
  \(\operatorname{Hom}_{S}(M',M) = \operatorname{Hom}_{S}(M,M) = \operatorname{Hom}_{S}(M',M') = {\mathbb{Z}}_{29}\);
\item
  \(M/M'\) and \(M'/29M\) are absolutely irreducible
  \({\mathbb{F}}_{29}S\)-modules of dimensions 4 and 24.
\end{enumerate}

\end{proposition}

\begin{proof} Choose \(M = M_{1} \oplus M_{2}\) with
\(M' = M_{1} \oplus 29M_{2}\) (ranks 24 and 4). As in the proof of Lemma~\ref{lem:hereditary}(2), \(\Lambda\) is the set of block matrices \(\begin{pmatrix}
{\mathbb{Z}}_{29}^{24 \times 24} & 29{\mathbb{Z}}_{29}^{24 \times 4} \\
{\mathbb{Z}}_{29}^{4 \times 24} & {\mathbb{Z}}_{29}^{4 \times 4}
\end{pmatrix}\),
\(\dim_{{\mathbb{F}}_{29}}\Lambda/29\Lambda = 28^{2} = 784\), and
\(\Lambda/29\Lambda \rightarrow \operatorname{End}(M/29M) \times \operatorname{End}(M'/29M')\)
is injective (its kernel is \(X \cap Y = 0\) in the notation of that
proof). \(A \subset \Lambda\) because \(M,M'\) are \(S\)-stable, and the
image of \(A\) in \(\Lambda/29\Lambda\) is identified, through this
injection, with the image of \({\mathbb{F}}_{29}S\) in
\(\operatorname{End}(M/29M) \times \operatorname{End}(M'/29M')\). That
image has dimension 784.
Hence \(A + 29\Lambda = \Lambda\), and \(A = \Lambda\) by Nakayama.

(1) \(\Lambda\) contains the block idempotents
\(\varepsilon_{1},\varepsilon_{2}\), the diagonal blocks
\(M_{24}( {\mathbb{Z}}_{29} )\),
\(M_{4}( {\mathbb{Z}}_{29} )\), the whole \((2,1)\) block and
29 times the \((1,2)\) block. An \(S\)-lattice \(N \subset W'^{n}\) is a
\(\Lambda\)-lattice, so
\(N = N\varepsilon_{1} \oplus N\varepsilon_{2}\), with
\(N\varepsilon_{1} = {\mathbb{Z}}_{29}^{24} \otimes P_{1}\),
\(N\varepsilon_{2} = {\mathbb{Z}}_{29}^{4} \otimes P_{2}\) for lattices
\(P_{i} \subset {\mathbb{Q}}_{29}^{n}\) (matrix units); the \((2,1)\)
block gives \(P_{2} \subset P_{1}\), the \((1,2)\) block gives
\(29P_{1} \subset P_{2}\). Elementary divisors give a basis \(u_{k}\) of
\(P_{1}\) with
\(P_{2} = \oplus 29^{\varepsilon_{k}}{\mathbb{Z}}_{29}u_{k}\),
\(\varepsilon_{k} \in \{ 0,1 \}\), and then
\(N = \oplus_{\varepsilon_{k} = 0}Mu_{k} \oplus \oplus_{\varepsilon_{k} = 1}M'u_{k}\).
(2)
\(\Lambda \otimes {\mathbb{Q}} = M_{28}( {\mathbb{Q}}_{29} )\),
so \(W'\) is absolutely irreducible; the Hom groups follow from
\(29M \subsetneq M' \subsetneq M\). (3) \(\Lambda\) acts on \(M/M'\) and
\(M'/29M\) through the full matrix algebras
\(M_{4}( {\mathbb{F}}_{29} )\) and
\(M_{24}( {\mathbb{F}}_{29} )\).

\end{proof}

\begin{remark}[relation with Remark~\ref{rem:duality}]\label{rem:one-sided} The one-sided value 688
alone already gives \(A = \Lambda\) by Lemma~\ref{lem:block-order}, Lemma~\ref{lem:hereditary} and Remark~\ref{rem:duality} applied with the form \(\beta\): \(\beta\) is non-degenerate,
\(S\)-invariant and \({\mathbb{Z}}_{29}\)-valued on \(M\),
\(M^{\#\beta}/M\) is non-zero and killed by 29, and
\(M^{\#\beta} \neq 29^{- 1}M\) (index \(29^{24} \neq 29^{28}\)). The
proof of Remark~\ref{rem:duality} does not use symmetry, and left and right duals
agree for an alternating form. The two-chain value 784 confirms this
directly, without the uniseriality argument.
\end{remark}

\begin{proposition}[the Hom lattice at 29]\label{prop:hom-29} Let
\(L \subset V\) be an \(S\)-lattice which is unimodular for \(B_{H}\)
(not necessarily even). Then
\(h( \Lambda_{1,29},\Lambda_{1,29} ) \subset O_{29}\) and
\(\Lambda_{1,29} = \Lambda_{1,29}^{\# h}\).

\end{proposition}

\begin{proof} \emph{Local type.}
\(V_{29} = ( W' \oplus W'e_{12} )^{2} \cong W'^{4}\) with
\(A = \Lambda\) acting diagonally. By Proposition~\ref{prop:two-chain}(1) there is a
basis \(u_{1},\ldots,u_{a},u'_{1},\ldots,u'_{b}\) of
\({\mathbb{Q}}_{29}^{4} = \operatorname{Hom}_{S}( W',V_{29} )\)
with
\[L_{29} = \bigoplus_{i}Mu_{i} \oplus \bigoplus_{j}M'u'_{j},\quad a + b = 4.\]

\emph{Form.} \(W'\) is absolutely irreducible, so its \(S\)-invariant
bilinear forms are the multiples of \(\beta\), and every \(S\)-invariant
form on \(V_{29} = W' \otimes {\mathbb{Q}}_{29}^{4}\) is
\(\beta \otimes \kappa\) for a bilinear form \(\kappa\) on
\({\mathbb{Q}}_{29}^{4}\). Since \(B_{H}\) is symmetric and \(\beta\)
alternating, \textbf{\(\kappa\) is alternating}. Let \(K\) be its Gram
matrix in the basis above.

\emph{Dual.} By Lemma~\ref{lem:wb-29adic}(4),
\(x = \sum_{i}w_{i} \otimes \varepsilon_{i}\) (\(\varepsilon\) the basis
above) lies in \(L_{29}^{\#}\) iff
\(\sum_{i}K_{ij}w_{i} \in ( M_{j} )^{\#\beta}\) for each
\(j\), where \(M_{j} = M\) for \(j \leq a\) and \(M'\) for \(j > a\);
with \(M^{\#\beta} = 29^{- 1}M'\) and \(M'^{\#\beta} = 29^{- 1}M\),
\[L_{29} = L_{29}^{\#} \Longleftrightarrow \left( M^{a} \oplus M'^{b} \right) \cdot (29K) = M'^{a} \oplus M^{b}.\]

\emph{\(a = b\).} Compare volumes. Right multiplication by \(29K\) on
\(W'^{4}\) multiplies volumes by \(|\det 29K|_{29}^{28}\), and
\(\lbrack M:M'\rbrack = 29^{4}\), so
\(4(a - b) = 28v_{29}( \det 29K )\) up to sign, i.e.
\(a - b = 7v_{29}( \det 29K )\). As \(|a - b| \leq 4 < 7\),
\(v_{29}( \det 29K ) = 0\) and \(a = b = 2\). (The argument
of Proposition~\ref{prop:lagrangian}(1) used \(\gcd(t,28) = 1\), which fails for
\(t = 4\); divisibility of \(a - b\) by 7 suffices.)

\emph{Integrality.} Write \(29K = \begin{pmatrix}
P & Q \\
R & T
\end{pmatrix}\) in \(2 \times 2\) blocks. The displayed equality
requires \(MP_{ij} \subset M'\), \(MQ_{ij} \subset M\),
\(M'R_{ij} \subset M'\), \(M'T_{ij} \subset M\), so by Proposition~\ref{prop:two-chain}(2) \(P \in 29M_{2}( {\mathbb{Z}}_{29} )\) and \(Q,R,T\)
are integral. Put
\begin{align*}\Pi_{1} \coloneqq{} \operatorname{Hom}_{S}( M,L_{29} ) &= \left\{ \sum c_{j}\varepsilon_{j}:Mc_{j} \subset M_{j} \right\}\\ &= {\mathbb{Z}}_{29}u_{1} \oplus {\mathbb{Z}}_{29}u_{2} \oplus 29{\mathbb{Z}}_{29}u'_{1} \oplus 29{\mathbb{Z}}_{29}u'_{2}.\end{align*}
The Gram matrix of \(\kappa\) on \(\Pi_{1}\) is
\(\text{diag}(1,1,29,29)K\text{ diag}(1,1,29,29) = \begin{pmatrix}
P/29 & Q \\
R & 29T
\end{pmatrix}\), integral with determinant \(\det(29K)\), a unit. So
\(( \Pi_{1},\kappa )\) is integral and unimodular.

\emph{From \(\kappa\) to \(h\).} As a left
\(O_{29} = M_{2}( {\mathbb{Z}}_{29} )\)-module,
\(\Lambda_{1,29} = e_{11}\Lambda_{1,29} \oplus e_{21}( e_{11}\Lambda_{1,29} )\).
An \(f \in e_{11}D_{29}^{2}\) is determined by its restriction to
\(W' = ( W_{b} )_{29}e_{11}\), and
\(e_{11}\Lambda_{1,29} = \operatorname{Hom}_{S}( M,L_{29} ) = \Pi_{1}\).
For \(f,f' \in e_{11}D^{2}\),
\(h(f,f') = e_{11}h(f,f')\overline{e_{11}} = e_{11}h(f,f')e_{22} = h_{12}e_{12}\),
and for \(w,w' \in W'\)
\[B_{H}(wf,w'f') = b( w\, h_{12}e_{12},w' ) = h_{12}b\left( w,w'\overline{e_{12}} \right) = - h_{12}\beta(w,w'),\]
so \(\kappa(f,f') = - {h(f,f')}_{12}\) on \(\Pi_{1}\). For
\(x,y \in \Pi_{1}\) and \(i,j \in \{ 1,2 \}\),
\(h( e_{i1}x,e_{j1}y ) = e_{i1}h(x,y)\overline{e_{j1}}\)
equals \(h_{12}e_{12}\), \(- h_{12}e_{11}\), \(h_{12}e_{22}\),
\(- h_{12}e_{21}\) for \((i,j) = (1,1),(1,2),(2,1),(2,2)\). Hence
\(h( \Lambda_{1,29},\Lambda_{1,29} ) \subset M_{2}( {\mathbb{Z}}_{29} )\)
iff \(\kappa(\Pi_{1},\Pi_{1}) \subset {\mathbb{Z}}_{29}\); and
\(\Lambda_{1,29}^{\# h}\) is a left \(O_{29}\)-module whose
\(e_{11}\)-part is \(\Pi_{1}^{\#\kappa}\), so
\(\Lambda_{1,29} = \Lambda_{1,29}^{\# h}\) iff
\(\Pi_{1} = \Pi_{1}^{\#\kappa}\). Both hold by the previous step.

\end{proof}

\begin{theorem}[the Hom lattice of a \(W_{b}^{2}\)-lattice]\label{thm:wb-hom}
Let \(L \subset V = W_{b}^{2}\) be an \(S\)-lattice which is unimodular
for a positive definite invariant form \(B_{H}\) (not necessarily even).
Then \(( \Lambda_{1},h )\),
\(\Lambda_{1} = \operatorname{Hom}_{S}( B_{0},L )\), is a
positive definite Hermitian left \(O\)-lattice of rank 2 with
\(h( \Lambda_{1},\Lambda_{1} ) \subset O\) and
\(\Lambda_{1}^{\# h} = \Lambda_{1}\); and
\(L_{p} = ( B_{0} )_{p}\Lambda_{1,p}\) for every
\(p \neq 29\).

\end{theorem}

\begin{proof} Lattice equalities are local. Proposition~\ref{prop:wb-primes} at
\(p \neq 29\), Proposition~\ref{prop:hom-29} at \(p = 29\); positivity from the remark
after the definition of \(h\). 

\end{proof}

Unlike Theorem~\ref{thm:wa-morita}, Theorem~\ref{thm:wb-hom} does not determine \(L\): at 29,
\(L_{29}\) lies between \(( B_{0} )_{29}\Lambda_{1,29}\) and
its dual, and the position is a Lagrangian subspace of the discriminant
module. Section~\ref{sec:wb2} shows
\(( \Lambda_{1},h ) \cong \left( O^{2},x_{1}{\overline{y}}_{1} + x_{2}{\overline{y}}_{2} \right)\)
and classifies these subspaces.

\section{Type \(W_a^2\): a genus of eight classes}\label{sec:wa2}

Throughout, \(S = \operatorname{SL}_{2}(29)\),
\(K = {\mathbb{Q}}(\sqrt{29})\) (class number 1,
\(d = \lbrack K:{\mathbb{Q}}\rbrack = 2\)), and
\(L = L_{56,2}( \mathfrak{M} )\) is Nebe's 56-dimensional
lattice of type \(W_{a}\) \cite{Neb98}. As in Section~\ref{sec:morita}, \(D = \operatorname{End}_{S}(L \otimes {\mathbb{Q}})\)
acts on \(L\) on the right;
\(\mathfrak{M} = \operatorname{End}_{S}(L)\). On \(D^{2}\) we use the
standard Hermitian form
\(h(\lambda,\mu) = \lambda_{1}{\overline{\mu}}_{1} + \lambda_{2}{\overline{\mu}}_{2}\)
(left linear in the first variable), and for a left
\(\mathfrak{M}\)-lattice \(\Lambda \subset D^{2}\) we write
\(\Lambda^{h} = \{ \mu:h(\Lambda,\mu) \subset \mathfrak{M} \}\)
and \(U(\Lambda)\) for the group of \(\mathfrak{M}\)-linear bijections
of \(\Lambda\) preserving \(h\) (\(- 1 \in U(\Lambda)\)).

\subsection{The quaternion algebra}

\begin{lemma}\label{lem:wa2-algebra} \(D\) is the totally definite quaternion
algebra over \(K\) ramified exactly at the two infinite places, and
\(\mathfrak{M}\) is a maximal order of \(D\).

\end{lemma}

\begin{proof} From the multiplication table of the
\(\mathbb{Z}\)-basis of \(\mathfrak{M}\): the center of \(D\) is \(K\);
\(x \mapsto \text{ Tr}_{K/{\mathbb{Q}}}\operatorname{trd}(x\overline{x})\)
is positive definite, so \(D\) is a division algebra and is ramified at
both real places; and
\(|\det(\text{Tr}_{K/{\mathbb{Q}}}\operatorname{trd}(m_{i}m_{j}))| = 29^{4} = d_{K}^{4}\),
so the reduced discriminant of \(\mathfrak{M}\) is \((1)\):
\(\mathfrak{M}\) is maximal and \(D\) is unramified at every finite
place (Voight \S{}15.5). The set of ramified places has even cardinality
(Voight, Main Theorem 14.6.1), consistently with the two real places.
\comp{wa2}

\end{proof}

\subsection{Reduction to a genus of Hermitian lattices}

\begin{proposition}\label{prop:wa2-morita} Every even
unimodular lattice \(X\) with \(X \otimes {\mathbb{Q}} \cong W_{a}^{2}\)
as \({\mathbb{Q}}S\)-module is \(S\)-isomorphic to
\(L \otimes_{\mathfrak{M}}\Lambda\) for a unimodular left
\(\mathfrak{M}\)-lattice \(\Lambda\) in \(\left( D^{2},h \right)\), with
\(\Lambda = \operatorname{Hom}_{S}(L,X)\); two such lattices are
\(S\)-isomorphic if and only if the \(\Lambda\) are isometric, and
\(C_{\operatorname{Aut}X}(S) \cong U(\Lambda)\).

\end{proposition}

\begin{proof} Theorem~\ref{thm:wa-morita}, with Lemma~\ref{lem:wa-image} for the group-ring image. 

\end{proof}

\begin{lemma}[One genus]\label{lem:wa2-genus} The unimodular left
\(\mathfrak{M}\)-lattices in \(\left( D^{2},h \right)\) form one genus.
At every finite place \(v\) of \(K\) they are conjugate under
\(G( K_{v} )\), \(G = U\left( D^{2},h \right)\), and the
stabilizer of each is hyperspecial
(\(\cong \operatorname{Sp}_{4}( \mathcal{O}_{v} )\)).

\end{lemma}

\begin{proof} Fix a finite place \(v\). By Lemma~\ref{lem:wa2-algebra},
\(D_{v} \cong M_{2}( K_{v} )\) and \(\mathfrak{M}_{v}\) is
conjugate to \(M_{2}( \mathcal{O}_{v} )\); under such an
isomorphism the standard involution becomes
\(x \mapsto \text{ adj}(x)\). Let \(e = e_{11}\).

(i) Left \(\mathfrak{M}_{v}\)-lattices \(\Lambda \subset D_{v}^{2}\)
correspond bijectively to \(\mathcal{O}_{v}\)-lattices \(P = e\Lambda\)
in \(eD_{v}^{2} \cong K_{v}^{4}\), via \(\Lambda = \mathfrak{M}_{v}P\).

(ii) For \(x,y \in eD_{v}^{2}\), \(h(x,y) = eh(x,y)\text{ adj}(e)\) has
only a \((1,2)\)-entry; call it \(a(x,y)\). Then \(a\) is
\(K_{v}\)-bilinear, and \(a(x,x) = 0\) because \(h(x,x) \in K_{v}\) is
central: \textbf{\(a\) is alternating}.

(iii) Writing \(\nu = e\nu + e_{21}( e_{12}\nu )\), one gets
for \(x \in P\):
\(h(x,\nu) = a(x,e\nu)e_{12} - a( x,e_{12}\nu )e_{11}\).
Hence
\(e\left( \Lambda^{h} \right) = P^{a} \coloneqq{} \{ y:a(P,y) \subset \mathcal{O}_{v} \}\),
and \(\Lambda^{h} = \Lambda\) if and only if \(P^{a} = P\).

(iv) Restriction to \(eD_{v}^{2}\) is an isomorphism
\(G( K_{v} ) \rightarrow \operatorname{Sp}(eD_{v}^{2},a) \cong \operatorname{Sp}_{4}( K_{v} )\)
(\(D\)-linear maps commute with left multiplication by \(e\)).

A self-dual alternating \(\mathcal{O}_{v}\)-lattice has a symplectic
basis, so all of them form one
\(\operatorname{Sp}_{4}( K_{v} )\)-orbit with stabilizer
\(\operatorname{Sp}_{4}( \mathcal{O}_{v} )\). As unimodular
lattices agree with \(\mathfrak{M}^{2}\) at almost all places, they form
one genus.

\end{proof}

\subsection{The mass}

\begin{proposition}[Mass]\label{prop:wa2-mass} Let \(\Lambda_{1},\ldots,\Lambda_{k}\)
represent the isometry classes in the genus of Lemma~\ref{lem:wa2-genus}. Then
\[\sum_{i = 1}^{k}\frac{1}{|U( \Lambda_{i} )|} = 2^{- 4}\zeta_{K}( - 1)\zeta_{K}( - 3) = \frac{1}{16} \cdot \frac{1}{2} \cdot \frac{157}{20} = \frac{157}{640}.\]

\end{proposition}

\begin{proof} \textbf{The formula.} We apply Gan--Hanke--Yu
\cite[Prop.~9.4]{GHY01}: \(k = K\) totally real of
degree \(d = 2\); \(D\) a quaternion algebra over \(K\) ramified at all
real places, with set \(S_{D}\) of finite ramified places; \(A_{D}\) a
maximal order; \(V\) a totally definite quaternionic Hermitian space of
rank \(m\); \(G = U(V)\). For the genus of maximal integral
(equivalently, self-dual) \(A_{D}\)-lattices, Prop. 9.4 gives
\[\operatorname{Mass} = 2^{- md} \cdot L(M) \cdot \prod_{v \in S_{D}}\lambda_{v},\quad L(M) = \prod_{r = 1}^{m}\zeta_{k}(1 - 2r)\]
(with \(\tau(G) = 1\), eq. (9.2)). Here \(m = 2\),
\(A_{D} = \mathfrak{M}\), and \(S_{D} = \varnothing\) by Lemma~\ref{lem:wa2-algebra}, so
the product of local factors is empty; the stabilizers are hyperspecial
at every finite place (Lemma~\ref{lem:wa2-genus}), in agreement with the statement
preceding Prop. 9.4 in the source. (Gan--Hanke--Yu \S{}8, sometimes quoted
for ``maximal integral \(\Leftrightarrow\) self-dual'', treats local
\textbf{division} algebras; here no finite place is ramified and Lemma~\ref{lem:wa2-genus} is used instead.)

\textbf{The normalization.} Gan--Hanke--Yu define
\(\operatorname{Mass}(K) = \int_{G(k)\backslash G({\mathbb{A}})}\mu_{K}\)
with \(\mu_{K}(K) = 1\) (eq. (2.2), p. 103), where
\(K = G(k \otimes {\mathbb{R}}) \times \prod_{v}K_{v}\). By Lemma~\ref{lem:wa2-genus}
the double cosets \(G(k)g_{i}K\) correspond to the isometry classes
\(\Lambda_{i} = g_{i}\mathfrak{M}^{2}\), and
\(\Gamma_{i} = G(k) \cap g_{i}Kg_{i}^{- 1} = U( \Lambda_{i} )\),
so
\(\operatorname{Mass}(K) = \sum_{i}\mu_{K}( g_{i}K )/|\Gamma_{i}| = \sum_{i}1/|U( \Lambda_{i} )|\)
(\(G({\mathbb{A}})\) is unimodular). The groups
\(U( \Lambda_{i} )\) contain \(- 1\); nothing is divided by
the center.

\textbf{The values.}
\(\zeta_{K}(s) = \zeta(s)L( s,\chi_{29} )\) with
\(\chi_{29} = (29/ \cdot )\); \(\zeta( - 1) = - 1/12\),
\(\zeta( - 3) = 1/120\), and from the generalized Bernoulli numbers
\(B_{2,\chi} = 12\), \(B_{4,\chi} = - 3768\): \(L( - 1,\chi) = - 6\),
\(L( - 3,\chi) = 942\). So \(\zeta_{K}( - 1) = 1/2\) and
\(\zeta_{K}( - 3) = 157/20\). The same values follow from Siegel's
formula
\(\zeta_{K}( - 1) = \frac{1}{60}\sum_{b}\sigma_{1}\left( \left( 29 - b^{2} \right)/4 \right) = ( 2(8 + 6 + 1) )/60\)
and
\(\zeta_{K}( - 3) = \frac{1}{120}\sum_{b}\sigma_{3}\left( \left( 29 - b^{2} \right)/4 \right) = ( 2(344 + 126 + 1) )/120\),
\(b \in \{ \pm 1, \pm 3, \pm 5 \}\).
\comp{wa2}

\end{proof}

The mass \(1/60\) of Section~\ref{sec:u112} is a different quantity (ideal classes of
a quaternion order over \({\mathbb{Q}}(\sqrt{5})\), weighted by unit
indices modulo the center); the two should not be compared.

\subsection{The eight classes and their minima}

\begin{theorem}\label{thm:wa2} The genus of Lemma~\ref{lem:wa2-genus} consists of exactly
eight isometry classes \(\Lambda_{0},\ldots,\Lambda_{7}\), with
\(|U( \Lambda_{j} )| = 1152,12,288,24,24,20,288,48\). The
corresponding lattices \(X_{j} = L \otimes \Lambda_{j}\) are, up to
\(S\)-isomorphism, all the even unimodular lattices of type
\(W_{a}^{2}\). \(X_{7} = \Lat{1}\) and
\(X_{1} = \Lat{2}\); \(X_{3},X_{4},X_{5}\) contain vectors of
norm 8, and \(X_{0},X_{2},X_{6}\) contain vectors of norm 6.

\end{theorem}

\begin{proof} Eight lattices \(\Lambda_{j}\) were found by
Kneser's neighbour method. For each of them, exactly and
without the software used to find them: \(\Lambda_{j}\) is a left
\(\mathfrak{M}\)-module,
\(h( \Lambda_{j},\Lambda_{j} ) \subset \mathfrak{M}\) and
\(\Lambda_{j}^{h} = \Lambda_{j}\) (Hermite normal form), so
\(\Lambda_{j}\) lies in the genus (Lemma~\ref{lem:wa2-genus}); the numbers of vectors of
each norm \(T \leq 14\) for
\(T = \text{ Tr}_{K/{\mathbb{Q}}}\operatorname{trd}h\) (an even number)
form eight different sequences \((N_{2},N_{4},\ldots,N_{14})\) (Table~\ref{tab:wa2-shells}), so the \(\Lambda_{j}\) are pairwise non-isometric; and
\(|U( \Lambda_{j} )|\) is the number of pairs
\(( w_{1},w_{2} )\) with
\(h( w_{a},w_{b} ) = h( v_{a},v_{b} )\) for a
fixed \(D\)-basis \(v_{1},v_{2} \in \Lambda_{j}\) whose \(D\)-linear
extension maps \(\Lambda_{j}\) into itself --- this is the whole group
\(U( \Lambda_{j} )\), not a subgroup. The program \comp{genus} obtains the same eight orders in another way, as
automorphism group orders computed with PARI's \texttt{qfauto}.
\comp{wa2} For \(v_{1}\) a shortest vector and \(v_{2}\) the first vector in increasing \(T\) that is \(D\)-independent of \(v_{1}\), every candidate \(w_{a}\) runs over the whole shell of \(T(w_{a})=T(v_{a})\); the pairs with the same Hermitian Gram matrix and the pairs among them whose \(D\)-linear extension preserves \(\Lambda_{j}\) are counted in the last two columns of Table~\ref{tab:wa2-shells}.
\begin{table}[ht]\centering\small
\begin{tabular}{rrrrrrrrrrrr}
\toprule
$j$ & $N_2$ & $N_4$ & $N_6$ & $N_8$ & $N_{10}$ & $N_{12}$ & $N_{14}$ & $T(v_1)$ & $T(v_2)$ & same Gram & $|U(\Lambda_j)|$\\
\midrule
0 & 0 & 48 & 0 & 624 & 0 & 1344 & 0 & 4 & 4 & 1152 & 1152\\
1 & 0 & 0 & 0 & 24 & 0 & 384 & 96 & 8 & 12 & 144 & 12\\
2 & 0 & 0 & 0 & 96 & 0 & 144 & 288 & 8 & 8 & 4608 & 288\\
3 & 0 & 0 & 0 & 48 & 0 & 288 & 192 & 8 & 8 & 1152 & 24\\
4 & 0 & 0 & 0 & 72 & 0 & 336 & 0 & 8 & 8 & 144 & 24\\
5 & 0 & 0 & 0 & 0 & 0 & 360 & 240 & 12 & 12 & 360 & 20\\
6 & 0 & 24 & 0 & 72 & 0 & 1320 & 144 & 4 & 8 & 1152 & 288\\
7 & 0 & 0 & 0 & 0 & 0 & 432 & 96 & 12 & 12 & 384 & 48\\
\bottomrule
\end{tabular}
\caption{The eight classes of the genus: numbers $N_T$ of vectors $\lambda$ with $T(\lambda)=\operatorname{Tr}_{K/\mathbb{Q}}\operatorname{trd}h(\lambda,\lambda)=T$ (with $\pm$ counted separately), the values of $T$ at the chosen basis $v_1,v_2$, the number of ordered pairs $(w_1,w_2)$ with the same Hermitian Gram matrix, and the number of those that preserve $\Lambda_j$.}\label{tab:wa2-shells}
\end{table}
The sum of the eight weights is
\(\frac{1}{1152} + \frac{1}{12} + \frac{1}{288} + \frac{1}{24} + \frac{1}{24} + \frac{1}{20} + \frac{1}{288} + \frac{1}{48} = 157/640\),
the full mass (Proposition~\ref{prop:wa2-mass}). As every class contributes a positive
weight, there is no ninth class. Proposition~\ref{prop:wa2-morita} turns this into the
statement about the \(X_{j}\).

The minima: \(X_{7} = \Lat{1}\) has minimum 10 (Theorem~\ref{thm:l01});
\(X_{1} = \Lat{2}\) has minimum 10 (Proposition~\ref{prop:l02}); the vectors of norm 8 in \(X_{3},X_{4},X_{5}\) are
checked in integers \comp{wa2}; \(X_{0},X_{2},X_{6}\) have
vectors of norm 6 \comp{wa2}.

\end{proof}

\section{The module type \(W_{b}^{2}\): 231 classes,
twelve extremal lattices}\label{sec:wb2}

Notation of Section~\ref{sec:morita}: \(B_{0} = {\mathbb{Z}}^{56}\) with
the even form \(b\) of determinant \(29^{48}\),
\(S = \langle g_{1},g_{2}\rangle\), \(O\) the maximal order of the
quaternion algebra \(D\) ramified at \(3,\infty\), acting on \(B_{0}\)
from the right; \(V = W_{b}^{2}\), the forms \(B_{H}\), \(h\), the Hom
lattice \(\Lambda_{1} = \operatorname{Hom}_{S}( B_{0},L )\);
at 29 the matrix units \(e_{ij}\),
\(M = ( B_{0} )_{29}e_{11}\), the alternating form \(\beta\)
and \(M' = 29M^{\#\beta}\). Our lattices are named \(L_{112}^{(k)}\)
(ASCII \texttt{L112.k}); the class numbers below are those of the computation.

\subsection{\texorpdfstring{The Hom lattice is
\(O \perp O\)}{The Hom lattice is O \textbackslash perp O}}

\begin{proposition}[Lemma~\ref{lem:lambda1}(3)]\label{prop:wb2-frame} Let \(\Lambda\) be a left
\(O\)-lattice of \(O\)-rank 2 with a positive definite Hermitian form
\(h\) such that \(h(\Lambda,\Lambda) \subset O\) and
\(\Lambda^{\# h} = \Lambda\). Then there are \(\lambda,\mu \in \Lambda\)
with \(h(\lambda,\lambda) = h(\mu,\mu) = 1\), \(h(\lambda,\mu) = 0\),
and \((a,c) \mapsto a\lambda + c\mu\) is an isometry
\(\left( O^{2},x_{1}{\overline{y}}_{1} + x_{2}{\overline{y}}_{2} \right) \rightarrow (\Lambda,h)\).

\end{proposition}

\begin{proof} \emph{Trace form.}
\(T(f,f') = \operatorname{trd}h(f,f')\) is symmetric
(\(\operatorname{trd}\overline{x} = \operatorname{trd}x\));
\(h(f,f) \in {\mathbb{Q}} \cap O = {\mathbb{Z}}\), so
\(T(f,f) = 2h(f,f) \in 2{\mathbb{Z}}_{> 0}\): \(T\) is an even positive
definite \(\mathbb{Z}\)-lattice of rank \(4r\) on any such \(\Lambda\)
of \(O\)-rank \(r\).

\emph{Determinant (local).} Let
\(O^{\sharp} = \{ x:\operatorname{trd}(xO) \subset {\mathbb{Z}} \}\),
a two-sided \(O\)-module. As \(h(f,\Lambda)\) is a right \(O\)-module
(\(h(f,df') = h(f,f')\overline{d}\)),
\(\Lambda^{\# T} = \left\{ f:h(f,\Lambda) \subset O^{\sharp} \right\}\).
For \(p \neq 3\), \(O_{p}^{\sharp} = O_{p}\)
(\(\operatorname{discrd}O = 3\)), so
\(\Lambda_{p}^{\# T} = \Lambda_{p}^{\# h} = \Lambda_{p}\). At 3,
\(O_{3}^{\sharp}\) is a two-sided fractional ideal containing \(O_{3}\)
with \(\left\lbrack O_{3}^{\sharp}:O_{3} \right\rbrack = 9\): the two-sided
fractional ideals of \(O_{3}\) are the \(P^{k}\) and
\(\left\lbrack P^{- 1}:O_{3} \right\rbrack = |O_{3}/P| = 9\), so
\(O_{3}^{\sharp} = P^{- 1} = \Pi^{- 1}O_{3}\). Then
\(h(f,\Lambda) \subset \Pi^{- 1}O\) iff \(h(\Pi f,\Lambda) \subset O\)
iff \(f \in \Pi^{- 1}\Lambda_{3}\), and
\(\left\lbrack \Pi^{- 1}\Lambda_{3}:\Lambda_{3} \right\rbrack = |O_{3}/P|^{r} = 9^{r}\)
(\(\Lambda_{3}\) is free over \(O_{3}\)). Hence \(\det T = 9^{r}\): 81
for \(r = 2\), 9 for \(r = 1\).

\emph{A vector of norm 1.} Hermite's inequality with \(\gamma_{8} = 2\)
gives \(\lambda \neq 0\) with
\(T(\lambda,\lambda) \leq 2 \cdot 81^{1/8} = 2\sqrt{3} < 4\), so
\(T(\lambda,\lambda) = 2\), \(h(\lambda,\lambda) = 1\). For
\(x \in \Lambda\),
\(x = h(x,\lambda)\lambda + ( x - h(x,\lambda)\lambda )\)
with \(h(x,\lambda) \in O\), so
\(\Lambda = O\lambda \perp \lambda^{\perp}\), \(O\lambda \cong O\)
(\(D\) is a division algebra), and \(\lambda^{\perp}\) is integral,
unimodular, of \(O\)-rank 1. Applying the same to \(\lambda^{\perp}\)
(rank 4, determinant 9) with \(\gamma_{4} = \sqrt{2}\):
\(T(\mu,\mu) \leq \sqrt{2} \cdot \sqrt{3} = \sqrt{6} < 4\) for some
\(\mu \neq 0\), so \(h(\mu,\mu) = 1\) and \(\lambda^{\perp} = O\mu\).
\cite[Ch.~1, Table~1.2 and (47)]{SPLAG} The class number of \(O\) is not used.

\end{proof}

\begin{proposition}\label{prop:wb2-unitary}
\(U_{2}(O) \coloneqq{} \operatorname{Aut}(O^{2},x_{1}{\overline{y}}_{1} + x_{2}{\overline{y}}_{2}) = \left\{ w \in \operatorname{GL}_{2}(O):w{\overline{w}}^{\top} = 1 \right\}\)
is the group of monomial matrices with entries in \(O^{\times}\),
isomorphic to \(\left( O^{\times} \right)^{2} \rtimes S_{2}\), of order
\(12^{2} \cdot 2 = 288\).

\end{proposition}

\begin{proof} A row \((a,c)\) of \(w\) satisfies
\(\operatorname{nrd}a + \operatorname{nrd}c = 1\) with
\(\operatorname{nrd}a,\operatorname{nrd}c \in {\mathbb{Z}}_{\geq 0}\),
so one entry is a unit and the other is 0. \(|O^{\times}| = 12\) (Lemma~\ref{lem:wb-inputs}(5)).

\end{proof}

\subsection{Lagrangian planes}

\textbf{Objects.} A \emph{\(W_{b}^{2}\)-pair} is \((L,\rho)\) with \(L\)
an even unimodular lattice and \(\rho:S \rightarrow O(L)\) such that
\(L \otimes {\mathbb{Q}} \cong W_{b}^{2}\) as \({\mathbb{Q}}S\)-modules;
\((L,\rho) \cong (L',\rho')\) if there is an isometry
\(\psi:L \rightarrow L'\) with \(\psi\rho(g) = \rho'(g)\psi\). The
identification of \(S\) with \(\operatorname{SL}_{2}(29)\) is fixed once
and for all.

\textbf{The discriminant module.} Let
\(\mathcal{D} = B_{0}^{\#}/B_{0} \cong 29B_{0}^{\#}/29B_{0}\) (dimension
48 over \({\mathbb{F}} = {\mathbb{F}}_{29}\)). By Lemma~\ref{lem:wb-29adic},
\(\mathcal{D} = U \oplus Ue_{12}\) with
\(U \coloneqq{} \mathcal{D}e_{11} \cong M'/29M\), absolutely irreducible of
dimension 24 (Proposition~\ref{prop:two-chain}(3)). So \(\mathcal{D} \cong U^{2}\),
\(\operatorname{End}_{S}(U) = {\mathbb{F}}\), and
\[\operatorname{Hom}_{S}( U,\mathcal{D} ) = \{ x \mapsto xd:d \in R \},\quad R \coloneqq{} e_{11}(O/29O) = {\mathbb{F}}e_{11} \oplus {\mathbb{F}}e_{12}.\]
For \(x,x' \in U\) and \(d,d' \in R\), the discriminant form
\(\overline{b}(x,y) = 29b(x,y)\operatorname{mod}29\) satisfies
\(\overline{b}(xd,x'd') = \overline{b}(xd\overline{d'},x')\) with
\(d\overline{d'} \in e_{11}(O/29)e_{22} = {\mathbb{F}}e_{12}\). Writing
\(d\overline{d'} = C(d,d')e_{12}\),
\[\overline{b}(xd,x'd') = C(d,d') \cdot \omega(x,x'),\quad\omega(x,x') \coloneqq{} \overline{b}(xe_{12},x'),\]
with \(\omega\) non-degenerate on \(U\), and \(C\) alternating
(\(C(d,d)\) is the \(e_{12}\)-coefficient of
\(\operatorname{nrd}(d) \in {\mathbb{F}}\), i.e. 0); in the basis
\(( e_{11},e_{12} )\), \(C = \begin{pmatrix}
0 & - 1 \\
1 & 0
\end{pmatrix}\). 

\begin{theorem}\label{thm:wb2-classes} The isomorphism classes of
\(W_{b}^{2}\)-pairs are in bijection with the orbits of \(U_{2}(O)\)
(Proposition~\ref{prop:wb2-unitary}), acting through its reduction modulo 29 by right
multiplication on \(R^{2} \subset (O/29O)^{2}\), on the Lagrangian
planes of
\(\left( R^{2},C \oplus C \right) \cong \left( {\mathbb{F}}_{29}^{4},\text{ alternating} \right)\).
In particular every \(W_{b}^{2}\)-pair is isomorphic to one of the
25,260 lattices \(L_{X}\) below. This statement does not depend on the
number of orbits.

\end{theorem}

\begin{proof} \emph{Normalization.} Transport \((L,\rho)\) into
\(V\) by an \(S\)-isomorphism \(L \otimes {\mathbb{Q}} \cong V\). The
form becomes some \(B_{H}\). By Theorem~\ref{thm:wb-hom},
\(( \Lambda_{1},h )\) is integral and unimodular, so by
Proposition~\ref{prop:wb2-frame} there is \(w \in \operatorname{GL}_{2}(D)\) with
\(wH{\overline{w}}^{\top} = 1\) and \(\Lambda_{1} = O^{2}w\). The map
\(\varphi_{w}:vf \mapsto vfw^{- 1}\) (an element of
\(\operatorname{End}_{S}(V)\)) is an \(S\)-equivariant isometry
\(( V,B_{H} ) \rightarrow ( V,B_{1} )\) with
\(\Lambda_{1}( \varphi_{w}L ) = \Lambda_{1}w^{- 1} = O^{2}\).
So we may assume \(H = 1\) and \(\Lambda_{1}(L) = O^{2}\). Then, as in Proposition~\ref{prop:lagrangian}(2),
\(N \coloneqq{} B_{0}O^{2} = B_{0} \perp B_{0} \subset L \subset N^{\#}\) and
\(L/N\) is a Lagrangian \(S\)-submodule of
\(N^{\#}/N = \mathcal{D}^{2}\) for \(\overline{B} = 29B\operatorname{mod}29\).

\emph{Submodules.}
\(\operatorname{Hom}_{S}\left( U,\mathcal{D}^{2} \right) = R^{2}\),
\(( d_{1},d_{2} ) \leftrightarrow \left( x \mapsto ( xd_{1},xd_{2} ) \right)\).
As \(U\) is absolutely irreducible, the \(S\)-submodules of the
\(U\)-isotypic module \(\mathcal{D}^{2}\) are exactly the
\(U \otimes X \coloneqq{} \left\{ \sum( xd_{1},xd_{2} ) \right\}\) for
subspaces \(X \subset R^{2}\). By the formula for \(\overline{b}\),
\(U \otimes X\) is totally isotropic iff \(X\) is totally isotropic for
\(C \oplus C\), and Lagrangian iff moreover \(\dim X = 2\)
(\(|U \otimes X| = 29^{24\dim X}\), \(|N^{\#}/N| = 29^{96}\)).

\emph{The maps.} Put
\(\Phi(L) = X(L) \coloneqq{} \operatorname{Hom}_{S}(U,L/N) \subset R^{2}\); the
normalizing \(w\) is unique up to \(U_{2}(O)\), so \(\Phi\) is well
defined on orbits. Conversely, for a Lagrangian plane \(X\) let
\(L_{X} \subset N^{\#}\) be the preimage of \(U \otimes X\); it is an
even unimodular \(S\)-lattice by the argument of Proposition~\ref{prop:lagrangian}(3). Moreover
\(\Lambda_{1}( L_{X} ) = O^{2}\):
\(O^{2} \subset \Lambda_{1}( L_{X} )\), both are unimodular
(Theorem~\ref{thm:wb-hom}), and an inclusion \(\Lambda \subset \Lambda'\) of
unimodular lattices gives
\(\Lambda' = \Lambda'^{\#} \subset \Lambda^{\#} = \Lambda\). Hence
\(\Phi(L_{X}) = X\) and \(L_{\Phi(L)} = L\).

\emph{The group.} Let \(\varphi:L_{X} \rightarrow L_{X'}\) be an
\(S\)-equivariant isometry. It extends to \(V\), lies in
\(\operatorname{End}_{S}(V) = M_{2}(D)\), i.e.
\(\varphi = \varphi_{w^{-1}}:vf \mapsto vfw\) for some \(w\)
with \(w{\overline{w}}^{\top} = 1\), and carries
\(\Lambda_{1}( L_{X} ) = O^{2}\) onto
\(\Lambda_{1}( L_{X'} ) = O^{2}\), so
\(w \in \operatorname{GL}_{2}(O)\) and \(w \in U_{2}(O)\). It preserves
\(N\) and acts on \(N^{\#}/N = \mathcal{D}^{2}\) by
\(( y_{1},y_{2} ) \mapsto ( y_{1},y_{2} ) \cdot ( w\operatorname{mod}29 )\);
so \(X' = X \cdot ( w\operatorname{mod}29 )\) (on the
diagonal entries \(d \mapsto du\), the off-diagonal ones swap the
coordinates). Conversely every \(w \in U_{2}(O)\) maps \(L_{X}\) onto
\(L_{Xw}\). 

\end{proof}

\subsection{The finite computation: 25,260 planes, 231 orbits}

A symplectic space \({\mathbb{F}}_{q}^{4}\) has
\(\left( q^{2} + 1 \right)(q + 1)\) Lagrangian planes, \(25,260\) for
\(q = 29\).

\begin{proposition}\label{prop:wb2-orbits} The group \(U_{2}(O)\) has 231 orbits on
the 25,260 Lagrangian planes, of sizes in
\(\{ 9,12,18,24,36,72,144 \}\). The twelve lattices
\texttt{L112.03}--\texttt{L112.14} lie in twelve distinct orbits, of
size 72 (\texttt{L112.03}--\texttt{.06}) and 144
(\texttt{L112.07}--\texttt{.14}).

\end{proposition}

\begin{proof} \comp{wb2-orbits} One program computes, for each plane, a
canonical key: with the \({\mathbb{F}}_{29}\)-basis \(e_{11},e_{12}\) of the multiplicity space \(R = e_{11}(O/29O)\) used throughout,
the plane is written as a \(2\times4\) matrix over \({\mathbb{F}}_{29}\),
all \(288\) elements of \(U_{2}(O)\) (the \(12\) units on each component
and the exchange) are applied, and the lexicographically smallest
reduced row echelon form, read row by row, is the key. The \(231\) keys
are distinct and the orbit sizes add up to \(25{,}260\):
\begin{center}\small
\begin{tabular}{lrrrrrrr}
\toprule
orbit size & 9 & 12 & 18 & 24 & 36 & 72 & 144\\
number of orbits & 2 & 1 & 1 & 2 & 19 & 72 & 134\\
\bottomrule
\end{tabular}
\end{center}
The program \texttt{classification/check.py} checks, in integers, the Gram
matrix of \(L_{X}\) for each key and, for the \(213\) classes of
Proposition~\ref{prop:wb2-short}(1), a stored vector \(w\) with \(0 < wGw^{t} \leq 8\)
(norm \(6\) for \(18\) classes, norm \(8\) for \(195\)).

\end{proof}

\textbf{What 231 counts.} By Theorem~\ref{thm:wb2-classes}, 231 is the number of
isomorphism classes of \(W_{b}^{2}\)-\textbf{pairs}, with the
identification of \(S\) fixed; it is not a number of isometry classes of
lattices. A lattice carrying two non-conjugate actions occurs in several
orbits. Non-extremality is a property of the lattice, so it may be
decided on one representative per orbit.

\subsection{Disposition of the 231 classes}

\begin{proposition}\label{prop:wb2-short}

\begin{enumerate}
\item
  213 of the 231 classes contain a vector of norm \(\leq 8\).
\item
  The other 18 classes, with numbers
  \(20, 21, 42, 52, 54, 63, 66, 83, 104,\) \(127, 133, 137, 139, 176, 189, 193, 196, 203\),
  fall into 6 pairs \(\{ 20,54 \}\),
  \(\{ 42,133 \}\), \(\{ 63,193 \}\),
  \(\{ 66,203 \}\), \(\{ 137,189 \}\),
  \(\{ 139,196 \}\) of isometric lattices (the twist by \(T \oplus T\) maps each class of a
  pair to the other) and 6 further
  classes \(21,52,83,104,127,176\). Hence they give at most 12 lattices,
  represented by the classes
  \(63, 66, 137, 139, 21, 52,\) \(83, 104, 127, 176, 20, 42\) \(=\) \texttt{L112.03},
  \ldots, \texttt{L112.14}.
\end{enumerate}

\end{proposition}

\begin{proof} (1) For each of the 213 classes a vector \(w\)
with \(wGw^{\top} \leq 8\) in the Gram matrix \(G\) of the class is
stored in \comp{\texttt{verification/classification/classification/Wb2/witnesses.tsv}}; 191 were found by a
section sieve (the kernel of \(\Phi_{d}(g)\) for one element \(g\) of
\(S\)), 22 by a comparison of frames.

(2) The outer automorphism \(\alpha\) of \(S\) maps \(W_{b}^{2}\)-pairs
to \(W_{b}^{2}\)-pairs (\(\chi\) is the only irreducible character of
degree 28 that is rational-valued with indicator \(- 1\), so
\(\chi \circ \alpha = \chi\)), hence permutes the 231 classes. It is
realized by isometries \(T\) of \(( B_{0},b )\) with
\(\rho(g)T = T\rho(\alpha(g))\) (12 of them); \(T \oplus T\) induces a
permutation of the 231 classes with 45 fixed points and 93
transpositions, under which the 18 surviving classes are closed, with
the pairs listed.
For each of the six pairs an integral matrix \(U\) with
\(\det U = \pm 1\) and \(UG_{c}U^{\top} = G_{a}\) is stored. That the 12 representatives are pairwise non-isometric
is proved later and is not used for the upper bound (Part~\ref{part:exact}, Proposition~\ref{prop:within-types}(2)).

\end{proof}

That \(\operatorname{Aut}(L) = N_{\operatorname{Aut}L}(S)\) for the
twelve lattices, which Section~\ref{sec:distinct} uses, is proved in Section~\ref{sec:aut} (Theorem~\ref{thm:layer},
Corollary~\ref{cor:normal}).

The extremality of these twelve lattices is proved in Section~\ref{sec:minwb2}.

\section{The irreducible case}\label{sec:u112}

Throughout, \(S = \operatorname{SL}_{2}(29)\), \(V\) is the irreducible
rational representation of degree 112 left by Section~\ref{sec:modules},
\(F = {\mathbb{Q}}(\sqrt{5})\),
\(R = {\mathbb{Z}}_{F} = {\mathbb{Z}}\lbrack\varphi\rbrack\) with
\(\varphi = \left( 1 + \sqrt{5} \right)/2\), and
\(29R = \mathfrak{q}_{1}\mathfrak{q}_{2}\) with
\(\mathfrak{q}_{1,2} = \left( \left( 11 \pm \sqrt{5} \right)/2 \right)\),
\(\sqrt{5}R = \mathfrak{p}_{5}\). For a prime \(\mathfrak{p}\) of \(F\),
\(R_{\mathfrak{p}}\) is the completion of \(R\) and \(\pi\) a
uniformizer (\(\pi = \sqrt{5}\) at \(\mathfrak{p}_{5}\), \(\pi = 29\) at
\(\mathfrak{q}_{1},\mathfrak{q}_{2}\), \(\pi = p\) at the inert primes
\(2,3,7\)). Lattices are row lattices; \(S\) acts on the right, and so
does the commutant.

\subsection{The commutant}

\begin{lemma}\label{lem:u112-algebra} \(D = \operatorname{End}_{S}(V)\) is a
quaternion algebra over \(F\), ramified exactly at the two real places
of \(F\) (totally definite, unramified at every finite prime). Every
positive involution of \(D\) is the standard one, so the \(S\)-invariant
positive definite forms on \(V\) are \(b_{s}(x,y) = b_{0}(xs,y)\) with
\(s \in F\) totally positive.

\end{lemma}

\begin{proof} Let \(\chi\) be one of the two Galois conjugate irreducible
characters of degree \(28\) in \(V \otimes {\mathbb{C}}\); its character
field is \(F\). Let \(T = \langle t\rangle \cong C_{30}\) be a non-split torus
of \(S\) and \(N = N_{S}(T) = \langle t,w\rangle\), with \(w^{2} = t^{15} = -1\)
and \(wtw^{-1} = t^{-1}\), the dicyclic group of order \(60\). By the
character table of \(\operatorname{SL}_{2}(29)\) \cite[\S2.5, Table~1]{BFL22},
\(\chi\) is the discrete series character attached to a character
\(\theta\) of \(T\) of order \(10\), with \(\theta(t) = \zeta = e^{2\pi i/10}\)
after the choice of \(t\), and \(\chi(t^{k}) = -(\zeta^{k} + \zeta^{-k})\) for
\(t^{k} \neq \pm1\), \(\chi(\pm1) = \pm28\). Hence \(\theta\) occurs in
\(\chi|_{T}\) with multiplicity \(1\). The induced character
\(\eta = \operatorname{Ind}_{T}^{N}\theta\) is irreducible of degree \(2\)
(\(w\) maps \(\theta\) to \(\theta^{-1} \neq \theta\)), with values in \(F\),
and by Frobenius reciprocity
\(\langle\chi|_{N},\eta\rangle_{N} = \langle\chi|_{T},\theta\rangle_{T} = 1\).

Let \(e_{\chi} \in FS\) and \(e_{\eta} \in FN\) be the central primitive
idempotents, \(A = FSe_{\chi}\) and \(B = FNe_{\eta}\); they are central
simple over \(F\) of dimensions \(28^{2}\) and \(2^{2}\), and \(A\) is the
simple component of \({\mathbb{Q}}S\) acting on \(V\). The idempotent
\(e = e_{\eta}e_{\chi}\) of \(A\) is, on the simple \(A\otimes_F{\mathbb{C}}\)-module,
the projection onto the \(\eta\)-isotypic part, which has dimension
\(2\) because the multiplicity is \(1\); so \(e \neq 0\) and
\(\dim_{F}eAe = 4\). The map \(B \to eAe\), \(x \mapsto xe_{\chi}\), is a
unital homomorphism, injective as \(B\) is simple, hence an isomorphism.
As \(eAe\) is Morita equivalent to \(A\), \([A] = [B]\) in
\(\operatorname{Br}(F)\).

\(B\) is the image of \(FN\) under \(t \mapsto T_{0} = \operatorname{diag}(\zeta,\zeta^{-1})\),
\(w \mapsto J = \left(\begin{smallmatrix} 0 & -1 \\ 1 & 0 \end{smallmatrix}\right)\),
which affords \(\eta\). Put \(X = 2T_{0} - \varphi\) (note \(\zeta + \zeta^{-1} = \varphi\)).
Then \(X^{2} = \varphi^{2} - 4 = \varphi - 3\), \(J^{2} = -1\) and \(XJ = -JX\), so
\(B \cong (\varphi - 3,-1)_{F}\). Since \(\varphi - 3 = -1 - (\varphi - 1)^{2}\),
the elements \(i + (\varphi - 1)j\) and \(ij\) of \((-1,-1)_{F}\) satisfy the
same relations, so \(B \cong (-1,-1)_{F} = (-1,-1)_{{\mathbb{Q}}} \otimes F\).
The rational Hamilton quaternions are ramified exactly at \(2\) and
\(\infty\); \(2\) is inert in \(F\), so after the quadratic extension
\(F_{2}/{\mathbb{Q}}_{2}\) the local invariant \(1/2\) becomes \(0\), while
both real places of \(F\) stay ramified. So \(B\) is a division algebra,
\(A \cong M_{14}(B)\), and \(D = \operatorname{End}_{S}(V)\), the opposite of
the division algebra of \(A\), is isomorphic to \(B\) (a quaternion algebra
is isomorphic to its opposite). This is the claim about \(D\). The
specialization of the character values used here is checked exactly in
integer arithmetic by \texttt{code/check\_u112\_torus.py}; the
computation of the Hilbert symbols of the integral commutant of
\(\Lat{15}\) at the primes above \(2,3,5,7,29\) \comp{u112-commutant} agrees
and is not needed. A positive involution of a totally definite quaternion algebra is
the standard one: it induces a positive involution on each
\(D_{v} \cong {\mathbb{H}}\), and the only positive involution of
\(\mathbb{H}\) is the standard one \cite[Cor.~8.4.10 and proof of Thm.~8.5.4]{Voi21}. Finally, the
adjoint involution \(\dagger\) of \(b_{0}\) on \(D\) is positive, hence
standard. A second \(S\)-invariant form is \(b_{0}(xs,y)\) with
\(s^{\dagger} = s\), i.e. \(s \in F\), and it is positive definite if
and only if \(s\) is totally positive.

\end{proof}

The \textbf{maximal orders} of \(D\) have class number one; this is the
step where the mass formula enters.

\begin{lemma}\label{lem:u112-order} Let \(O\) be a maximal \(R\)-order of \(D\).
Then \(\left\lbrack O^{\times}:R^{\times} \right\rbrack = 60\), and
\(O\) has exactly one right ideal class (equivalently, one left ideal
class).

\end{lemma}

\begin{proof} We first treat the icosian order \(O_0\), the \(R\)-span of the binary icosahedral group \(2I\subset D^{\times}\) (in \(D\cong(-1,-1)_F\) with its standard basis \(1,i,j,k\)) generated by \((1+i+j+k)/2\) and \((\varphi+\varphi^{-1}i+j)/2\): it is an order with reduced discriminant \((1)\), hence maximal, and its units of reduced norm 1 are exactly the 120 elements of \(2I\) (exact enumeration of the positive definite form \(\operatorname{Tr}_{F/\mathbb{Q}}\operatorname{nrd}\) on \(O_0\cong\mathbb{Z}^8\)) \comp{\texttt{code/check\_u112\_icosian.py}}. Every \(u \in O_0^{\times}\) has
\(\text{nrd}(u) \in R^{\times}\) totally positive (the norm form is
totally positive definite). The units of \(R\) are \(\pm \varphi^{k}\),
\(N(\varphi) = - 1\), so the totally positive units are
\(\varphi^{2k}\), which are squares. Hence \(u\varphi^{- k} \in O_0^{1}\)
for suitable \(k\), so \(O_0^{\times} = R^{\times}O_0^{1}\) and
\(O_0^{\times}/R^{\times} \cong O_0^{1}/\{ \pm 1 \}\) has order
60.

By Eichler's mass formula in the form (26.1.8) of Voight, Main Theorem
26.1.5, with \(n = 2\), \(h_{F} = 1\), discriminant \(D = 1\) and level
\(N = 1\),
\[\sum_{\lbrack J\rbrack \in \text{ Cls }O}\frac{1}{\left\lbrack O_{L}(J)^{\times}:R^{\times} \right\rbrack} = \frac{|\zeta_{F}( - 1)|}{2^{n - 1}} = \frac{1}{60},\]
using \(\zeta_{F}( - 1) = 1/30\) (Siegel's formula \(\zeta_F(-1)=\frac{1}{60}\sum_{b^2<5,\,b\ \mathrm{odd}}\sigma_1((5-b^2)/4)=\frac{2}{60}\), checked numerically, same program). Here
\(\text{Cls }O\) is the set of right ideal classes of \(O\); left ideal
classes correspond to right ideal classes under the standard involution,
so the two class numbers agree. The mass does not depend on the maximal order, and the class of \(O_0\) itself contributes
\(1/60\), so \(O_0\) has no other class. \cite[26.1.5, 26.1.8]{Voi21} Consequently
the type number of \(D\) is also one: every maximal order of \(D\) is
conjugate to \(O_0\), so the statements for \(O_0\) hold for \(O\) (the left order of a right \(O\)-ideal \(J = dO\) is
\(dOd^{- 1}\)).

\end{proof}

\subsection{Local types}

Let \(X\) be an \(S\)-invariant lattice in \(V\) and \(p\) a rational
prime. \({\mathbb{Z}}_{p}S\) acts on
\(V_{p} = V \otimes {\mathbb{Q}}_{p}\), and we write \(\Lambda_{p}\) for
its image in
\(\operatorname{End}_{{\mathbb{Q}}_{p}}( V_{p} )\). Step
1\('\) of the proof below shows that \(\Lambda_{p}\) contains
\(R \otimes {\mathbb{Z}}_{p} = \prod_{\mathfrak{p}~|~p}R_{\mathfrak{p}}\);
hence every \(S\)-invariant lattice is an \(R\)-lattice,
\(X_{p} = \bigoplus_{\mathfrak{p}~|~p}X_{\mathfrak{p}}\), and we may
speak of the completion \(X_{\mathfrak{p}}\) at a prime \(\mathfrak{p}\)
of \(F\) and of the image \(\Lambda_{\mathfrak{p}}\) of
\({\mathbb{Z}}_{p}S\) in \(\operatorname{End}(V_{\mathfrak{p}})\), as we
do throughout this section.

\begin{lemma}[local types]\label{lem:u112-local}

\begin{enumerate}
\item
  If \(\mathfrak{p}\) lies over \(p \in \{ 2,3,7 \}\) or over
  a prime not dividing \(|S|\), all \(S\)-invariant lattices in
  \(V_{\mathfrak{p}}\) are \(X_{\mathfrak{p}}d\) with
  \(d \in D_{\mathfrak{p}}^{\times}\).
\item
  For
  \(\mathfrak{p} \in \{ \mathfrak{p}_{5},\mathfrak{q}_{1},\mathfrak{q}_{2} \}\),
  write \(V_{\mathfrak{p}} = W \otimes_{F_{\mathfrak{p}}}U\) with \(W\)
  an irreducible representation of degree 28 over \(F_{\mathfrak{p}}\)
  and \(U = F_{\mathfrak{p}}^{2}\) the simple module of
  \(D_{\mathfrak{p}} \cong M_{2}( F_{\mathfrak{p}} )\). The
  \(S\)-lattices in \(W\) form one chain
  \(\ldots \supset M \supset M' \supset \pi M \supset \ldots\), and
  every \(S\)-lattice in \(V_{\mathfrak{p}}\) is, up to
  \(D_{\mathfrak{p}}^{\times}\), of one of the types \(M^{2}\),
  \(M'^{2}\) (endomorphism ring a maximal order) or \(MM'\) (an Eichler
  order of level \(\mathfrak{p}\)). The type is an invariant of the
  \(D_{\mathfrak{p}}^{\times}\)-orbit; the lattices of type \(M^{2}\)
  are exactly \(M \otimes \Lambda'\) with \(\Lambda' \subset U\) an
  \(R_{\mathfrak{p}}\)-lattice.
\item
  Duality (for \(b_{0}\), or for \(b_{s}\) as below) exchanges the types
  \(M^{2}\) and \(M'^{2}\). Consequently an
  \(S\)-lattice \(X_{\mathfrak{p}}\) with
  \(X_{\mathfrak{p}}^{\#} = X_{\mathfrak{p}}s\) for some
  \(s \in F_{\mathfrak{p}}^{\times}\) is of type \(MM'\).
\end{enumerate}

\end{lemma}

\begin{proof} \textbf{Step 0: the chain in (2).} Let \(L_{m}\) be the
\(S\)-lattice of the next subsection and \(G = b_{s}\) the form of
Proposition~\ref{prop:u112-form}, for which \(\Lat{15}\) (candidate 18 below) is unimodular, \(\Lat{15} \subset L_{m}\),
with \([L_{m}:\Lat{15}] = 5^{14} \cdot 29^{10}\) (computed); let
\(L_{m}^{\#} \subset L_{m}\) be the \(G\)-dual. The computation
\comp{\texttt{check/u112/candidates.py}} gives that
\(\operatorname{End}_{S}(L_{m})\) is a maximal order, and at each
\(\mathfrak{p} \in \{ \mathfrak{p}_{5},\mathfrak{q}_{1},\mathfrak{q}_{2} \}\):
\(L_{m}/\pi L_{m}\) has two non-isomorphic absolutely irreducible
composition factors, each twice; all simple quotients of \(L_{m}\) are
isomorphic to one of them, \(X\), of dimension \(14,2,8\); and all
simple quotients of \(L_{m}^{\#}\) are isomorphic to the other, \(Y\).
Since \(D_{\mathfrak{p}}\) is split, the maximal order
\(\operatorname{End}_{S}(L_{m})_{\mathfrak{p}} \cong M_{2}(R_{\mathfrak{p}})\)
has matrix units; with them \(L_{m,\mathfrak{p}} = M \oplus M\) for an
\(S\)-lattice \(M\) in \(W\). As \(L_{m}\) has no simple quotient
\(Y\), the module \(M/\pi M\) (factors \(X\) and \(Y\)) is not
semisimple: it is uniserial with head \(X\). Let \(M' \supset \pi M\)
be the preimage of its socle. The image of \(L_{m}^{\#}\) in the
semisimple module \(L_{m}/(M' \oplus M') \cong X^{2}\) is a quotient of
\(L_{m}^{\#}\), hence zero, so \(L_{m,\mathfrak{p}}^{\#} \subset M' \oplus M'\).
The indices decide the equality: \([L_{m}:L_{m}^{\#}] = [L_{m}:\Lat{15}]^{2} = 5^{28} \cdot 29^{20}\),
and \([L_{m}:M' \oplus M']\) over the three primes is
\(5^{2 \cdot 14} \cdot 29^{2 \cdot 2 + 2 \cdot 8}\), the same number. So
\(L_{m,\mathfrak{p}}^{\#} = M' \oplus M'\) at the three primes, and, by
the same argument with \(Y\) for \(X\), \(M'/\pi M'\) is uniserial with
head \(Y\) and socle \(\pi M/\pi M'\). Now let \(Z\) be any
\(S\)-lattice in \(W\), scaled so that \(Z \subset M\) and
\(Z \not\subset \pi M\). The image of \(Z\) in the uniserial \(M/\pi M\)
is either everything, and then \(Z = M\) by Nakayama, or the socle, and
then \(Z \subset M'\) with non-zero image in \(M'/\pi M'\) outside
\(\pi M/\pi M'\), so \(Z = M'\). Hence the \(S\)-lattices in \(W\) are
the chain \(\ldots \supset M \supset M' \supset \pi M \supset \ldots\)
of period 2, with \(M \ncong M'\).

\smallskip
Let \(W\), \(M\), \(M'\) be as in (2) (for (1),
\(W\) is the irreducible representation of degree 28 over
\(F_{\mathfrak{p}}\) and \(M\) any \(S\)-lattice in it),
\(B = \operatorname{End}_{F_{\mathfrak{p}}}(W) \cong M_{28}( F_{\mathfrak{p}} )\),
and \(\Gamma \subset B\) the order of the chain:
\(\Gamma = \{ f:Mf \subset M,M'f \subset M' \}\) in case (2),
\(\Gamma = \operatorname{End}(M)\) in case (1). The image
\(\Lambda_{\mathfrak{p}}\) of \({\mathbb{Z}}_{p}S\) lies in \(\Gamma\).

\textbf{Step 1: \(\Lambda_{\mathfrak{p}} = \Gamma\).}
\(\Gamma/\pi\Gamma\) acts faithfully on \(M/\pi M \oplus M'/\pi M'\) (if
\(f\) maps both into their \(\pi\)-multiples, then
\(f/\pi \in \Gamma\)). The image of \(\Lambda_{\mathfrak{p}}\) in
\(\Gamma/\pi\Gamma\) is the \({\mathbb{F}}_{p}\)-algebra generated by
the generators of \(S\); its dimension equals \(\dim\Gamma/\pi\Gamma\)
(\(28^{2} = 784\) at
\(\mathfrak{p}_{5},\mathfrak{q}_{1},\mathfrak{q}_{2}\);
\(2 \cdot 28^{2} = 1568\) at \(2,3,7\), where the residue field is
\({\mathbb{F}}_{p^{2}}\)). So \(\Lambda_{\mathfrak{p}} + \pi\Gamma = \Gamma\). At
\(\mathfrak{q}_{1},\mathfrak{q}_{2}\)
(\(\pi = 29 \in {\mathbb{Z}}_{29}\)) and at \(2,3,7\) (\(\pi = p\))
Nakayama's lemma over \({\mathbb{Z}}_{p}\) gives
\(\Lambda_{\mathfrak{p}} = \Gamma\).

At \(\mathfrak{p}_{5}\) the uniformizer \(\pi = \sqrt{5}\) does not lie
in \({\mathbb{Z}}_{5}\), and Nakayama's lemma needs
\(\Gamma/\Lambda_{5}\) to be an \(R_{\mathfrak{p}_{5}}\)-module, i.e.
\(R_{\mathfrak{p}_{5}} = {\mathbb{Z}}_{5}\left\lbrack \sqrt{5} \right\rbrack \subset \Lambda_{5}\).
(Without this the conclusion fails:
\(\Lambda = {\mathbb{Z}}_{5} + 5\sqrt{5}{\mathbb{Z}}_{5}\) satisfies
\(\Lambda + \sqrt{5}{\mathbb{Z}}_{5}\left\lbrack \sqrt{5} \right\rbrack = {\mathbb{Z}}_{5}\left\lbrack \sqrt{5} \right\rbrack\)
but
\(\Lambda \neq {\mathbb{Z}}_{5}\left\lbrack \sqrt{5} \right\rbrack\).)
The inclusion holds: the class sum of a conjugacy class \(K\) of
elements of order 5 in \(S\) (\(|K| = 812\)) is central in
\({\mathbb{Z}}S\) and acts on \(V\) through the central character
\(\omega = |K|\chi(g)/28 = 29\left( 1 - \sqrt{5} \right)/2\) of \(\chi\)
(resp. its conjugate \(29\left( 1 + \sqrt{5} \right)/2\) for the other
class of order 5). Its
\(\sqrt{5}\)-coefficient \(- 29/2\) is a 5-adic unit, so
\({\mathbb{Z}}_{5}\lbrack\omega\rbrack = {\mathbb{Z}}_{5}\left\lbrack \sqrt{5} \right\rbrack = R_{\mathfrak{p}_{5}} \subset \Lambda_{5}\).
Hence \(\Gamma/\Lambda_{5}\) is a finitely generated
\(R_{\mathfrak{p}_{5}}\)-module with
\(\sqrt{5}( \Gamma/\Lambda_{5} ) = \Gamma/\Lambda_{5}\), so
it is zero and \(\Lambda_{5} = \Gamma\). (The same trick does not work
at 29, where every class of size 812 has
\(|K| \equiv 0\operatorname{mod}29\); there the next step is needed
instead.)

\textbf{Step 1\('\): the prime 29 and \(R\)-stability.}
\({\mathbb{Z}}_{29}S\) acts on
\(V_{29} = V_{\mathfrak{q}_{1}} \oplus V_{\mathfrak{q}_{2}}\), and Step
1 shows that the two projections of its image \(\Lambda_{29}\) are
\(\Gamma_{\mathfrak{q}_{1}}\) and \(\Gamma_{\mathfrak{q}_{2}}\). By
Goursat's lemma for algebras,
\(\Lambda_{29} = \Gamma_{\mathfrak{q}_{1}} \times \Gamma_{\mathfrak{q}_{2}}\):
the image \(\overline{\Lambda}\) of \(\Lambda_{29}\) in
\(\Gamma_{\mathfrak{q}_{1}}/29 \times \Gamma_{\mathfrak{q}_{2}}/29\) is
a subalgebra projecting onto both factors. Write
\(A_{i} = \Gamma_{\mathfrak{q}_{i}}/29\) and put
\(I_{1} = \left\{ x \in A_{1}:(x,0) \in \overline{\Lambda} \right\}\),
\(I_{2} = \left\{ y \in A_{2}:(0,y) \in \overline{\Lambda} \right\}\);
these are two-sided ideals (as \(\overline{\Lambda}\) projects onto each
factor) with \(A_{1}/I_{1} \cong A_{2}/I_{2}\);
a non-zero common quotient would have a common simple quotient, but the
simple quotients of \(\Gamma_{\mathfrak{p}}/29\) are
\(\operatorname{End}(M/M')\) and \(\operatorname{End}(M'/\pi M)\), i.e.
\(M_{2}( {\mathbb{F}}_{29} )\) and
\(M_{26}( {\mathbb{F}}_{29} )\) at \(\mathfrak{q}_{1}\) and
\(M_{8}( {\mathbb{F}}_{29} )\) and
\(M_{20}( {\mathbb{F}}_{29} )\) at \(\mathfrak{q}_{2}\)
(composition factors \(2 + 26\) and \(8 + 20\), Step 0), pairwise
non-isomorphic. So \(I_{i} = A_{i}\), \(\overline{\Lambda}\) is
the full product, and Nakayama over \({\mathbb{Z}}_{29}\) gives
\(\Lambda_{29} = \Gamma_{\mathfrak{q}_{1}} \times \Gamma_{\mathfrak{q}_{2}}\).
In particular \(\Lambda_{29}\) contains the two central idempotents, so
every \(S\)-stable lattice \(X\) satisfies
\(X_{29} = X_{\mathfrak{q}_{1}} \oplus X_{\mathfrak{q}_{2}}\). At
\(p = 5\), \(R_{\mathfrak{p}_{5}} \subset \Lambda_{5}\) was shown above;
at the inert primes \(2,3,7\),
\(\Lambda_{p} = \Gamma \cong M_{28}( R_{\mathfrak{p}} ) \supset R_{\mathfrak{p}}\);
at \(p \nmid |S|\) a maximal order contains the integral closure of
\({\mathbb{Z}}_{p}\) in the center. So every \(S\)-stable lattice in
\(V\) is an \(R\)-lattice, which justifies writing \(X_{\mathfrak{p}}\)
throughout.

\textbf{Step 2: lattices.} \(\Gamma\) is the order \(O_{L}(E)\) of a
flag, hence extremal (Voight, Prop. 21.3.7) and hereditary (Voight, Thm.
21.5.1). The indecomposable \(\Gamma\)-lattices are, up to isomorphism,
the members of the chain, pairwise non-isomorphic: \(M\) and \(M'\) in
case (2), \(M\) in case (1) (Voight, 21.5.3). Voight states these
results for left modules; our lattices are right \(\Gamma\)-modules, and
we apply them to \(\Gamma^{\text{op}}\) (transpose). A
\(\Gamma\)-lattice is projective because \(\Gamma\) is hereditary, hence
a direct sum of indecomposable projectives, i.e. of chain members. An
\(S\)-lattice in \(V_{\mathfrak{p}} \cong W^{2}\) is a
\(\Gamma\)-lattice of rank 2, hence isomorphic to \(M^{2}\), \(MM'\) or
\(M'^{2}\) (resp. \(M^{2}\)), and an \(S\)-isomorphism between two
\(S\)-lattices of \(V_{\mathfrak{p}}\) extends to an \(S\)-automorphism
of \(V_{\mathfrak{p}}\), i.e. an element of
\(D_{\mathfrak{p}}^{\times}\). Conversely
\(d \in D_{\mathfrak{p}}^{\times}\) is an \(S\)-automorphism, so
\(X_{\mathfrak{p}}d \cong X_{\mathfrak{p}}\) as \(\Gamma\)-lattices and
the type is an invariant of the \(D_{\mathfrak{p}}^{\times}\)-orbit.
Concretely, an \(S\)-isomorphism
\(M \oplus M \rightarrow X_{\mathfrak{p}} \subset W \otimes U\) is an
element of
\(D_{\mathfrak{p}}^{\times} = \operatorname{GL}_{2}( F_{\mathfrak{p}} )\)
acting on \(U\), so the lattices of type \(M^{2}\) are exactly
\(M \otimes \Lambda'\) with
\(\Lambda' = R_{\mathfrak{p}}^{2}d \subset U\) an
\(R_{\mathfrak{p}}\)-lattice, and every \(M \otimes \Lambda'\) is of
this form. This proves (1) for \(p \in \{ 2,3,7 \}\) and (2).
For \(p \nmid |S|\), \({\mathbb{Z}}_{p}S\) is a maximal order (see the proof of Lemma~\ref{lem:image}), so
its image in \(B\) is a maximal order of
\(M_{28}( F_{\mathfrak{p}} )\), i.e.
\(\operatorname{End}(M_{0})\) for a lattice \(M_{0}\), conjugate to
\(M_{28}( R_{\mathfrak{p}} )\) \cite[Lemma~10.5.4, Cor.~10.5.5]{Voi21}; its lattices in \(W\) are the
multiples \(M_{0}c\), \(c \in F_{\mathfrak{p}}^{\times}\), and those in \(W^{2}\) are isomorphic to
\(M_{0} \oplus M_{0}\); the same argument applies.
\cite[Prop.~21.3.7, Thms.~21.5.1, 21.5.3]{Voi21}

\textbf{(3).} For \(d \in D_{\mathfrak{p}}^{\times}\) the dual of
\(X_{\mathfrak{p}}d\) is \(X_{\mathfrak{p}}^{\#}(d^{*})^{- 1}\), where the
adjoint \(d^{*}\) of \(d\) for the form again commutes with \(S\); and
the duals for \(b_{0}\) and for \(b_{s}\) differ by the central factor
\(s\). By Step 0 the \(b_{s}\)-dual of \(L_{m,\mathfrak{p}}\) (type
\(M^{2}\)) is \(M'^{2}\). Since the type is a
\(D_{\mathfrak{p}}^{\times}\)-invariant and central scalars do not change
it, duality maps every lattice of type \(M^{2}\) to one of type
\(M'^{2}\) and, being an involution, conversely. As \(M \ncong M'\)
(Voight 21.5.3), a lattice with \(X_{\mathfrak{p}}^{\#} = X_{\mathfrak{p}}s'\),
\(s'\) central, is of neither pure type, hence of type \(MM'\). This
uses only the dual of the whole lattice \(L_{m}\), not a form on one
copy of \(W\).

\end{proof}

\subsection{Counting}

Fix the \(S\)-lattice \(L_{m} \subset V\) of the computation
\comp{\texttt{check/u112/candidates.py}}: the sum \(L'\) of the 92
candidates \(L_{i}\) (written in common coordinates, they agree at
\(\mathfrak{p}_{5}\)), enlarged at \(\mathfrak{p}_{5}\) by the \(G\)-dual
\(N^{\#}\) of one of the two maximal \(S\)-submodules \(N\) of
\(\Lat{15}\) at \(\mathfrak{p}_{5}\); \([L_{m}:\Lat{15}] = 5^{14}\cdot29^{10}\).
(The first construction started instead from \(B_{0}\) and passed to a
maximal type at \(\mathfrak{p}_{5}\); the check uses only the distributed
candidates.) At each of the three primes the chain is labelled so that
\(L_{m,\mathfrak{p}}\) is of type \(M^{2}\), as in Step~0 of the proof
of Lemma~\ref{lem:u112-local}; this is a convention, the other choice of \(N\)
exchanging the names \(M\) and \(M'\) at \(\mathfrak{p}_{5}\). Its
endomorphism ring \(O = \operatorname{End}_{S}( L_{m} )\) is a maximal
order of \(D\) (the discriminant of \(\operatorname{Tr}\operatorname{trd}\) is \(5^{4}\)).
At each
\(\mathfrak{p} \in \{ \mathfrak{p}_{5},\mathfrak{q}_{1},\mathfrak{q}_{2} \}\)
with residue field \({\mathbb{F}}_{q}\) (\(q = 5,29,29\)), the maximal
\(S\)-submodules of \(L_{m}\) containing \(L_{m}\pi\) correspond to the
points of \({\mathbb{P}}^{1}( {\mathbb{F}}_{q} )\) (step (4)
of the proof below): 6, 30 and 30 submodules, all of type \(MM'\).

\begin{proposition}\label{prop:u112-form} Every even unimodular lattice on which
\(S\) acts with \(V\) irreducible is \(S\)-isomorphic to one of the
lattices
\begin{gather*}L(x) = L_{m} \cap L_{\mathfrak{p}_{5}}( x_{1} ) \cap L_{\mathfrak{q}_{1}}( x_{2} ) \cap L_{\mathfrak{q}_{2}}( x_{3} ),\\ x \in {\mathbb{P}}^{1}( {\mathbb{F}}_{5} ) \times {\mathbb{P}}^{1}( {\mathbb{F}}_{29} ) \times {\mathbb{P}}^{1}( {\mathbb{F}}_{29} ),\end{gather*}
with the form \(b_{s}\) for the totally positive
\(s = 1/\bigl( 6\varphi\sqrt{5}\cdot\tfrac{11 + \sqrt{5}}{2}\cdot\tfrac{11 - \sqrt{5}}{2} \bigr)\)
up to totally positive units, and \(L(x) \cong L(x')\) as \(S\)-lattices
if and only if \(x' = xu\) for some
\(u \in O^{\times}/R^{\times} \cong A_{5}\).

\end{proposition}

\begin{proof} \textbf{(1) Form and types.} Let \(X\) be even
unimodular for some \(S\)-invariant form. By Lemma~\ref{lem:u112-algebra} the form is
\(b_{s}\) with \(s\) totally positive. Since \(s \in F\) is central and
fixed by the adjoint involution, \(b_{0}(xs,y) = b_{0}(x,ys)\), so the
dual of \(X\) for \(b_{s}\) is \(X^{\#}s^{- 1}\), where \(X^{\#}\) is
the dual for \(b_{0}\); hence \(X\) is unimodular for \(b_{s}\) if and
only if \(X^{\#} = Xs\). By Lemma~\ref{lem:u112-local} (with Step 1\('\)), \(X\) is an
\(R\)-lattice, of type \(MM'\) at
\(\mathfrak{p}_{5},\mathfrak{q}_{1},\mathfrak{q}_{2}\) (Lemma~\ref{lem:u112-local}(3))
and of the unique type at every other prime (Lemma~\ref{lem:u112-local}(1)).

\textbf{(2) The local overlattice.} Let \(\mathfrak{p}\) be one of the
three primes. After an identification \(V_{\mathfrak{p}} = W \otimes U\)
as in Lemma~\ref{lem:u112-local}(2), \(X_{\mathfrak{p}} = Me_{1} + M'e_{2}\) for a basis
\(e_{1},e_{2}\) of \(U\). The \(S\)-lattices of type \(M^{2}\) are
exactly \(M \otimes \Lambda'\) with \(\Lambda' \subset U\) an
\(R_{\mathfrak{p}}\)-lattice, and
\(M \otimes \Lambda' \supseteq Me_{1} + M'e_{2}\) if and only if
\(\Lambda' \supseteq R_{\mathfrak{p}}e_{1} + R_{\mathfrak{p}}e_{2}\):
writing
\(\Lambda' = R_{\mathfrak{p}}f_{1} \oplus R_{\mathfrak{p}}f_{2}\), we
have \(M \otimes \Lambda' = Mf_{1} \oplus Mf_{2}\), and for
\(\lambda = af_{1} + bf_{2}\) the inclusion
\(M\lambda \subset M \otimes \Lambda'\) (resp.
\(M'\lambda \subset M \otimes \Lambda'\)) means
\(a,b \in R_{\mathfrak{p}}\) (resp.
\(a,b \in \{ c:M'c \subset M \} = R_{\mathfrak{p}}\), since
\(M' \supsetneq \pi M\)). Hence
\(M \oplus M = M \otimes ( R_{\mathfrak{p}}e_{1} + R_{\mathfrak{p}}e_{2} )\)
is the \textbf{unique minimal} overlattice of \(X_{\mathfrak{p}}\) of
type \(M^{2}\), and \(X_{\mathfrak{p}}\) is a maximal \(S\)-submodule of
it containing \(\pi(M \oplus M)\), with quotient \(M/M'\) simple. Let
\(Y \subset V\) be the lattice with \(Y_{\mathfrak{p}}\) this
overlattice at the three primes and
\(Y_{\mathfrak{p}} = X_{\mathfrak{p}}\) elsewhere (local--global
correspondence for lattices).

\textbf{(3) Morita and class number one.}
\(J \coloneqq{} \operatorname{Hom}_{S}( L_{m},Y ) = \{ d \in D:L_{m}d \subseteq Y \}\)
is a \textbf{left} \(O\)-ideal:
\(O = \operatorname{End}_{S}( L_{m} )\) acts by composition
on the left, \(L_{m}(od) \subseteq L_{m}d\). At every prime,
\(Y_{\mathfrak{p}}\) and \(L_{m,\mathfrak{p}}\) have the same type (both
\(M^{2}\) at the three primes, the unique type elsewhere), so
\(Y_{\mathfrak{p}} = L_{m,\mathfrak{p}}d_{\mathfrak{p}}\) for some
\(d_{\mathfrak{p}} \in D_{\mathfrak{p}}^{\times}\) by Lemma~\ref{lem:u112-local}(1),(2),
and
\(J_{\mathfrak{p}} = \{ d:L_{m,\mathfrak{p}}d \subseteq L_{m,\mathfrak{p}}d_{\mathfrak{p}} \} = O_{\mathfrak{p}}d_{\mathfrak{p}}\).
Thus \(J\) is a locally principal left \(O\)-ideal; by Lemma~\ref{lem:u112-order} (left
and right class numbers agree) \(J = Od\) for some \(d \in D^{\times}\),
and \(Y = L_{m}J = L_{m}d\) because both sides agree locally
(\(Y_{\mathfrak{p}} = L_{m,\mathfrak{p}}O_{\mathfrak{p}}d_{\mathfrak{p}} = L_{m,\mathfrak{p}}J_{\mathfrak{p}}\)).
Replacing \(X\) by \(Xd^{- 1} \cong X\) we may assume \(Y = L_{m}\):
then \(X \subseteq L_{m}\) equals \(L_{m}\) outside the three primes and
at each of them is a maximal \(S\)-submodule of \(L_{m,\mathfrak{p}}\)
containing \(\pi L_{m,\mathfrak{p}}\), of type \(MM'\). So \(X\) is the
intersection of \(L_{m}\) with one such submodule at each of the three
primes.

\textbf{(4) Maximal submodules and
\({\mathbb{P}}^{1}( {\mathbb{F}}_{q} )\).}
\(L_{m}/\pi L_{m} \cong (M/\pi M)^{2}\) at each of the three primes.
\(M/\pi M\) is uniserial with head \(a = M/M'\) (the \(S\)-lattices
between \(\pi M\) and \(M\) are the chain members), so the head of
\(L_{m}/\pi L_{m}\) is \(a \otimes {\mathbb{F}}_{q}^{2}\) and the
maximal submodules of \(L_{m}\) containing \(\pi L_{m}\) are the
preimages of the kernels \(a \otimes \ell\) of the surjections
\(a \oplus a \rightarrow a\), which are parametrized by
\({\mathbb{P}}^{1}( \operatorname{End}_{S}(a) )\). Here
\(\operatorname{End}_{S}(a) = {\mathbb{F}}_{q}\): otherwise the number
of such submodules would be \(q^{2} + 1\) or more, while it is \(q + 1\)
(6, 30, 30). So the
maximal submodules are \(L_{\mathfrak{p}}(x) \coloneqq{}\) preimage of
\(a \otimes \ell_{x}\),
\(x \in {\mathbb{P}}^{1}( {\mathbb{F}}_{q} )\). \(O\) acts on
\(L_{m}\) on the right through
\(O/\mathfrak{p}O \cong M_{2}( {\mathbb{F}}_{q} )\) by
\(a \otimes \ell \mapsto a \otimes \ell u\), i.e.
\(L_{\mathfrak{p}}(x)u = L_{\mathfrak{p}}(xu)\) with the right action
\(x \mapsto xu\) of
\(\operatorname{GL}_{2}( {\mathbb{F}}_{q} )\) on row vectors;
as \(\operatorname{GL}_{2}( {\mathbb{F}}_{q} )\) is
transitive on \({\mathbb{P}}^{1}( {\mathbb{F}}_{q} )\) and
lifts to \(O_{\mathfrak{p}}^{\times}\), all \(L_{\mathfrak{p}}(x)\) are
\(D_{\mathfrak{p}}^{\times}\)-conjugate to \(Me_{1} + M'e_{2}\), hence
of type \(MM'\). Combining the three primes, \(X \cong L(x)\) for some
\(x \in {\mathbb{P}}^{1}( {\mathbb{F}}_{5} ) \times {\mathbb{P}}^{1}( {\mathbb{F}}_{29} ) \times {\mathbb{P}}^{1}( {\mathbb{F}}_{29} )\),
and \(L(x)u = L(xu)\) for \(u \in O^{\times}\) since \(L_{m}u = L_{m}\).

\textbf{(5) Isomorphism classes.} Suppose \(L(x)d = L(x')\) with
\(d \in D^{\times}\) (an \(S\)-isomorphism between lattices in \(V\)
extends to \(V\), so it is an element of \(D^{\times}\)). By (2) and the
\(D_{\mathfrak{p}}^{\times}\)-invariance of types, \(d\) carries the
unique minimal overlattice of \(L(x)\) that is of type \(M^{2}\) at the
three primes and equal to \(L(x)\) elsewhere, namely \(L_{m}\), onto the
corresponding overlattice of \(L(x')\), which is again \(L_{m}\). So
\(L_{m}d = L_{m}\) and \(d \in O^{\times}\) directly (no normalizer
argument is needed). Then \(x' = x\overline{d}\) with \(\overline{d}\)
the image of \(d\) in \(\prod O/\mathfrak{p}O\). The scalars
\(R^{\times}\) act trivially on each \({\mathbb{P}}^{1}\), so the
\(S\)-isomorphism classes of the \(L(x)\) are the orbits of
\(O^{\times}/R^{\times} \cong O^{1}/\{ \pm 1 \} \cong A_{5}\)
(Lemma~\ref{lem:u112-order}).

\textbf{(6) The scalar \(s\).} By (1), \(L(x)\) is unimodular for
\(b_{s}\) if and only if \({L(x)}^{\#} = L(x)s\); the dual for \(b_{0}\)
is computed, giving the stated \(s\). \(s\) is determined
up to units of \(R\) that are totally positive, i.e. up to
\(\varphi^{2k}\). Changing \(s\) to \(s\varphi^{2k}\) gives an isometric
lattice: \(\varphi \in F\) is fixed by the standard involution, so
\(b_{s\varphi^{2k}}(x,y) = b_{0}\left( x\varphi^{k}s,y\varphi^{k} \right) = b_{s}\left( x\varphi^{k},y\varphi^{k} \right)\),
and \(x \mapsto x\varphi^{k}\) preserves \(L(x)\) since
\(\varphi \in R^{\times} \subset O^{\times}\). Hence ``up to totally
positive units'' is harmless.

\end{proof}

\emph{Remark.} The computation \comp{\texttt{check/u112/candidates.py}} locates the 92
candidates among the \(5400 = 6 \cdot 30 \cdot 30\) intersections \(L(x)\) and finds that
their orbits under \(O^{\times}\) are disjoint and have total length \(5400\); so the count in Lemma~\ref{lem:u112-orbits} and the
decisions in Theorem~\ref{thm:u112-candidates} do not depend on Proposition~\ref{prop:u112-form}. What depends
on it is the completeness statement ``there are no other lattices''.

\begin{lemma}\label{lem:u112-orbits} \(A_{5} = O^{1}/\{ \pm 1 \}\) has
exactly 92 orbits on the 5400 points, 88 of size 60 and 4 of size 30.

\end{lemma}

\begin{proof} Burnside: the identity fixes all 5400 points. An
element of order 2 of \(A_{5}\) lifts to \(u \in O^{1}\) with
\(u^{2} = - 1\); its eigenvalues in
\(M_{2}( {\mathbb{F}}_{q} )\) are \(\pm i\), which lie in
\({\mathbb{F}}_{q}\) for \(q = 5,29\) (both
\(\equiv 1\operatorname{mod}4\)), so it fixes 2 points of each
\({\mathbb{P}}^{1}\), 8 points in total; there are 15 such elements.
Elements of order 3 and 5 lift to \(u \in O^{1}\) of order
\(k \in \{ 3,6,5,10 \}\). They fix no point of
\({\mathbb{P}}^{1}( {\mathbb{F}}_{29} )\): an eigenvalue
\(\lambda \in {\mathbb{F}}_{29}\) of the image \(\overline{u}\)
satisfies \(\lambda^{k} = 1\), hence
\(\lambda^{\gcd(k,28)} = \lambda^{2} = 1\), so \(\lambda = \pm 1\) and
\(\text{trd}(u) \equiv \pm 2\operatorname{mod}\mathfrak{q}_{i}\); but
\(\text{trd}(u) \in \left\{ \pm 1, \pm \varphi, \pm \varphi^{- 1} \right\}\)
(the reduced traces of elements of order 3, 6, 5, 10 in \(2I\)), and
\(\varphi \equiv 24,6\operatorname{mod}\mathfrak{q}_{1},\mathfrak{q}_{2}\),
so this is impossible. (Elements of order 5 and 10 \textbf{do} fix one
point of \({\mathbb{P}}^{1}( {\mathbb{F}}_{5} )\): their
reduction modulo \(\sqrt{5}\) has trace
\(\pm \varphi^{\pm 1} \equiv \pm 2\) and characteristic polynomial
\((x \mp 1)^{2}\), so it is unipotent up to sign with a single fixed
point. This does not matter: the fixed-point set of the product action
is the product of the fixed-point sets, and the two
\({\mathbb{F}}_{29}\)-factors contribute the empty set.) Hence the
number of orbits is \((5400 + 15 \cdot 8)/60 = 92\).

Orbit sizes: a stabilizer contains no element of order 3 or 5 (such an
element would fix the \({\mathbb{F}}_{29}\)-coordinates), so it is 1,
\(C_{2}\) or \(V_{4}\). It is never \(V_{4}\): a Klein four-group lifts
to
\(Q_{8} = \{ \pm 1, \pm i, \pm j, \pm k \} \subset O^{1}\),
and since \(ji = - ij\), \(j\) maps the \(\lambda\)-eigenline of \(i\)
to its \(( - \lambda)\)-eigenline, so \(i\) and \(j\) have no common
eigenline in any of the three factors. So every non-free point is fixed
by exactly one involution; there are \(15 \cdot 8 = 120\) of them, in
orbits of size 30, giving 4 orbits, and the other 5280 points form 88
free orbits. 

\end{proof}

\subsection{Deciding the 92}

\begin{theorem}\label{thm:u112-candidates}

\begin{enumerate}
\item
  All 92 lattices \(L(x)\) with \(b_{s}\) are even unimodular.
  
\item
  64 of them have a vector of norm 8; for each, the vector is stored and
  checked. (The vectors were found in fixed lattices: for 60 lattices of
  an element of order 5 of \(S\), of rank 24, and for the 4 with orbit
  size 30 of an involution \(gu\) with \(g \in S\),
  \(u \in O^{\times}\), of rank 56; only the 64 vectors are used.) 
\item
  The remaining 28 lattices fall into 14 pairs of isometric lattices:
  for each pair an integral matrix \(U\) with \(\det U = \pm 1\) carrying
  one Gram matrix to the other is stored and checked. (The pairs were
  found from the outer automorphism of \(S\), realized by an isometry
  \(N\) of \(b_{0}\) commuting with \(\sqrt{5}\), via \(X \mapsto XN\);
  only the fourteen isometries are used.) 
\item
  13 of these 14 lattices have a vector of norm 8.
  
\item
  The remaining lattice is \(\Lat{15}\) (\textbf{candidate 18},
  \(\cong\) 41).
\end{enumerate}

\end{theorem}

Theorem~\ref{thm:min15} (Part~\ref{part:extremal}) proves that the minimum of \(\Lat{15}\) is 10, and Section~\ref{sec:distinct} (Part~\ref{part:exact}, which uses the classification of finite simple groups) that it is not isometric to any of \(\Lat{1}\)--\(\Lat{14}\); neither is used for the upper bound.

\emph{Remark.} Whether the 14 pairs in (3) are 14 distinct isometry
classes is not needed for the theorem (13 are non-extremal and the last
has minimum 10). The refutations in (2) and (4) are rigorous as
refutations (integer arithmetic on the given Gram matrices); the
completeness statement ``exactly 92'' inherits the status of Lemma~\ref{lem:u112-local}
and Proposition~\ref{prop:u112-form}.

\part{The fifteen lattices are extremal}\label{part:extremal}

\section{Glued lattices}\label{sec:glue}
\subsection{One reduction for the glued lattices}\label{ssec:glue}

Fourteen of the fifteen lattices are glued from two lattices of rank $56$: $\Lat{1}$ and $\Lat{2}$ modulo $2$, and $\Lat{3},\dots,\Lat{14}$ modulo $29$. Their minima are proved by one reduction, stated here once.

Let $P$ and $Q$ be lattices with positive definite integral quadratic forms $q_P$, $q_Q$, let $P'\subset P$ and $Q'\subset Q$ be sublattices of finite index, let $\varphi\colon P/P'\to Q/Q'$ be an isomorphism of groups, and let $N\ge1$. Put
\[
L(\varphi)=\bigl\{(x,v)\in P\times Q:\ v+Q'=\varphi(x+P')\bigr\},\qquad q(x,v)=\tfrac1N\bigl(q_P(x)+q_Q(v)\bigr).
\]
For a class $c\in P/P'$ let $\mu_P(c)=\min\{q_P(x):x\in c,\ x\neq0\}$, so that $\mu_P(0)=\min(P'\smallsetminus\{0\})$, and define $\mu_Q$ in the same way.

\begin{proposition}\label{prop:glue}
Let $T\ge0$. Every nonzero vector of $L(\varphi)$ has $q>T/N$ if and only if
\begin{enumerate}
\item[(Z)] $\mu_P(0)>T$ and $\mu_Q(0)>T$, and
\item[(C)] $\mu_P(c)+\mu_Q(\varphi c)>T$ for every class $c\neq0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $(x,v)\neq0$ lie in $L(\varphi)$ and $c=x+P'$. If $c=0$ then $v\in Q'$, and one of $x\in P'$, $v\in Q'$ is nonzero, so $q_P(x)+q_Q(v)\ge\min(\mu_P(0),\mu_Q(0))$. If $c\ne0$ then $x\in c$ and $v\in\varphi c$ are nonzero, so $q_P(x)+q_Q(v)\ge\mu_P(c)+\mu_Q(\varphi c)$. Conversely, vectors attaining $\mu_P(0)$, $\mu_Q(0)$, or $\mu_P(c)$ and $\mu_Q(\varphi c)$, give vectors $(x,0)$, $(0,v)$ or $(x,v)$ of $L(\varphi)$.
\end{proof}

Two remarks make (C) a finite check. If a group $G$ acts on $P$ and $Q$ by isometries, preserves $P'$ and $Q'$, and $\varphi(cg)=\varphi(c)g$, then $(x,v)\mapsto(xg,vg)$ preserves $L(\varphi)$ and the two minima in (C) are the same for $c$ and $cg$; so (C) needs to be checked only on representatives of the $G$-orbits. And (C) holds whenever $\mu_P(c)>T/2$ and $\mu_Q(\varphi c)>T/2$; so only classes with a vector of norm at most $T/2$ on one of the two sides need a check. For the gluings modulo $2$ this takes the following form.

\begin{lemma}\label{lem:glue2}
Let $P'=2P$, $Q'=2Q$, $N=2$, $T=16$, and let $P$ and $Q$ be even of minimum at least $6$. Then $L(\varphi)$ has no nonzero vector of norm at most $8$ if
\begin{enumerate}
\item[(a)] $\mu_Q(\varphi(r+2P))>10$ for every $r\in P$ of norm $6$,
\item[(b)] $\mu_Q(\varphi(x+2P))>8$ for every $x\in P$ of norm $8$, and
\item[(c)] $\mu_P(\varphi^{-1}(w+2Q))>10$ for every $w\in Q$ of norm $6$.
\end{enumerate}
\end{lemma}

\begin{proof}
(Z) holds since $\mu_P(0)\ge4\cdot6=24$, and likewise for $Q$. Let $c\ne0$ and put $m=\mu_P(c)$, $m'=\mu_Q(\varphi c)$; both are even and at least $6$. If $m=6$ then $m'>10$ by (a); if $m=8$ then $m'\ge10$ by (b); if $m\ge10$ and $m'=6$ then $m>10$ by (c); in the remaining cases $m,m'\ge8$ and one of them is at least $10$. In every case $m+m'>16$, and Proposition~\ref{prop:glue} applies.
\end{proof}

The lemma uses no parity condition on $\varphi$. If $\varphi$ preserves $\tfrac12q\bmod2$, as it does for $\Lat{1}$ and $\Lat{2}$, the norms in $\varphi(x+2P)$ are congruent to $q_P(x)$ modulo $4$ and none is $0$ or $4$; then (a) says that $\varphi(r+2P)$ has no vector of norm $6$ or $10$, and (b) that $\varphi(x+2P)$ has no vector of norm $8$. When $P=Q$ and $\varphi^2=1$, condition (c) for the input $w+2Q$ is condition (a) applied to the representative $r=w$, i.e.\ a statement about the image class $\varphi(w+2Q)$. The deduction is checked in Lean~4 in both forms (\texttt{lean-audit/Audit/Glue2.lean}: \texttt{no\_short\_classes}, whose proof does not use the parity hypothesis, \texttt{no\_short} with it, and \texttt{c\_of\_a} for $\varphi=\tau$, $\tau^2=-5$). The three applications are:

\begin{center}\small\setlength{\tabcolsep}{3pt}
\resizebox{\linewidth}{!}{\begin{tabular}{llllll}
\toprule
lattices & $P$, $Q$ & $P'$, $Q'$ & $\varphi$ & $N$, $T$ & where \\
\midrule
$\Lat{1}$ & $L_{56}$, $L_{56}$ & $2L_{56}$, $2L_{56}$ & reduction of $\tau$ & $2$, $16$ & \S\ref{ssec:l01-verification} \\
$\Lat{2}$ & $A$, $B$ & $2A$, $2B$ & $\varphi$ of \S\ref{ssec:min02} & $2$, $16$ & Proposition~\ref{prop:l02} \\
$\Lat{3},\dots,\Lat{14}$ & $B_0$, $B_0$ (form $b$) & $M'$, $M'$ & $\Phi$ on $B_0/M'\cong\mathbb{F}_{29}^8$ & $29$, $232$ & Lemma~\ref{lem:wb2-reduction} \\
\bottomrule
\end{tabular}}
\end{center}

\section{The minimum of $\Lat{1}$ and $\Lat{2}$}\label{sec:min12}
\subsection{The lattice \(\Lat{1}\) and the result}\label{ssec:l01-def}

Let \(L_{56}\) be the lattice with Gram matrix \(G\) given by
\texttt{verification/L112.01/construction/L56\_gram.txt}; it is
\(\operatorname{SL}_{2}(29)\)-equivariantly isometric to Nebe's lattice
\(L_{56,2}(\widetilde{M})\) \cite[Thm.~2.4]{Neb98} (\S\ref{ssec:l01-identify}).
The two matrices of \texttt{L56\_generators.txt} are isometries of
\(L_{56}\) generating a group \(S \cong \operatorname{SL}_{2}(29)\), and
the matrix \(\tau\) of \texttt{tau.txt} commutes with \(S\) and satisfies
\(\tau^{2} = -5\) and \(\langle x\tau,y\tau\rangle = 5\langle x,y\rangle\).
Put
\begin{equation}
\Lat{1} = L_{\tau} := \left\{ \tfrac{1}{\sqrt{2}}(x,\,x\tau + 2y) : x,y \in L_{56} \right\} \subset \tfrac{1}{\sqrt{2}}(L_{56} \perp L_{56}).
\label{eq:l01-def}
\end{equation}
The Gram matrix \texttt{lattices/L112.01/gram.txt} is
\(UMU^{t}\), where \(M\) is the Gram matrix \eqref{eq:l01-gram} of the basis
of \S\ref{ssec:l01-gluing} and \(U\) is the unimodular matrix of
\texttt{construction/reduction.txt}; \texttt{verification/L112.01/check\_construction.py}
checks this, the identities for \(\tau\) and the generators, in exact
integer arithmetic. In the notation of Section~\ref{sec:wa2} it is
isometric to the lattice \(X_{7}\) of Theorem~\ref{thm:wa2}.
An isometry is distributed: \texttt{verification/classification/classification/Wa2/isometry/class-7-L112.01.txt.gz} is an integral matrix \(A\) with \(\det A = 1\) and \(AG_{01}A^{t} = G_{7}\), where \(G_{7}\) is the Gram matrix of \(X_{7}\) in \texttt{Wa2/gram/class-7.txt.gz}, and \texttt{classification/check.py} checks this identity exactly. This is all that the classification uses, since it counts lattices up to isometry.

\begin{theorem}\label{thm:l01}The lattice \(\Lat{1}\)
defined by \eqref{eq:l01-def} from the data files \texttt{L56\_gram.txt} and
\texttt{tau.txt} of Appendix~\ref{app:l01-data} is an even unimodular lattice of
dimension 112 with minimum norm 10. In particular, it is extremal.

\end{theorem}

\subsection{Preliminaries}

Lattices are given by Gram matrices \(G\) with respect to a basis; vectors
are integer row vectors, \(\langle x,y\rangle = xGy^{\mathsf{T}}\), a matrix
\(g\) acts by \(x \mapsto xg\), and ``norm'' means \(\langle x,x\rangle\).
For a lattice \(L\), \(L(m)\) is its shell of norm \(m\).

\subsubsection{\texorpdfstring{Cosets modulo
\(2L\)}{Cosets modulo 2L}}\label{ssec:l01-cosets}

For an even unimodular \(L\), the quotient \(L/2L\) is an
\(\mathbb{F}_{2}\)-vector space of dimension \(n\); we call its elements
\(c = x + 2L\) \textbf{cosets}. Since
\(\langle x + 2y,x + 2y\rangle = \langle x,x\rangle + 4\langle x,y\rangle + 4\langle y,y\rangle\),
the function
\(q(x + 2L) = \langle x,x\rangle/2\:\operatorname{mod}\: 2\) is a
well-defined quadratic form on \(L/2L\). We call a coset \emph{even} or
\emph{odd} according to \(q\); all vectors in an even coset have norm
\(\equiv 0\:(\operatorname{mod}\: 4)\), and all vectors in an odd coset
have norm \(\equiv 2\:(\operatorname{mod}\: 4)\). A linear map \(f\) on
\(L/2L\) is \textbf{parity-preserving} if \(q(cf) = q(c)\) for all
cosets. In dimension 56 there are \(2^{55} + 2^{27}\) even cosets
(including 0) and \(2^{55} - 2^{27}\) odd cosets (these are the numbers
of zeros and of nonzeros of a nondegenerate quadratic form of plus
type).

\subsubsection{\texorpdfstring{Extremal theta series and shells of
\(L\)}{Extremal theta series and shells of L}}\label{ssec:l01-theta}

If \(L\) is extremal of dimension 56, its theta series is
\[\theta_{L} = 1 + 15\, 590\, 400\, q^{3} + 36\, 957\, 286\, 800\, q^{4} + 15\, 284\, 192\, 071\, 680\, q^{5} + \cdots\]
\comp{v2} (by \cite[Ch. VII]{Ser73}, the space of modular forms
of weight 28 is 3-dimensional, so ``constant term 1, no \(q\), no
\(q^{2}\)'' determines the form; Appendix~\ref{app:theta}). Thus
\(|L(6)| = 15\, 590\, 400\), \(|L(8)| = 36\, 957\, 286\, 800\),
\(|L(10)| = 15\, 284\, 192\, 071\, 680\). Moreover each nonempty shell
of an extremal lattice of dimension \(24k + 8\) is a spherical 7-design
(Venkov \cite{Ven84}; see also \cite{BV01}); we use this only as a consistency check.

\subsubsection{\texorpdfstring{Nebe's lattices with
\(\text{SL}_{2}(29)\) and the
centralizer}{Nebe's lattices with \textbackslash text\{SL\}\_\{2\}(29) and the centralizer}}\label{ssec:l01-nebe}

The group \(\text{SL}_{2}(29)\) has a faithful irreducible
representation of degree 14 whose character field is
\(\mathbb{Q}(\sqrt{29})\) and which has Schur index 2 over
\(\mathbb{Q}\); as a rational representation (Nebe's \(\Delta_{2}\)) it
has degree 56, and its endomorphism algebra is the totally definite
quaternion algebra
\(\mathcal{Q} = \mathcal{Q}_{\sqrt{29},\infty,\infty}\) over
\(\mathbb{Q}(\sqrt{29})\) ramified only at the two infinite places
\cite[Lemma 2.2(i)]{Neb98}. Nebe constructs
\(\text{SL}_{2}(29)\)-invariant even unimodular lattices \(L_{56,2}(M)\)
and \(L_{56,2}(\widetilde{M})\) attached to the two conjugacy classes of
maximal orders \(M,\widetilde{M}\) of \(\mathcal{Q}\) \cite[Thm.
2.4]{Neb98} (we write \(M,\widetilde{M}\) for Nebe's
\(\mathfrak{M},\widetilde{\mathfrak{M}}\)). Following \cite[p.
483]{Neb98}, \(M\) is the class containing a maximal order of the rational
quaternion algebra \(\mathcal{Q}_{\infty,2}\) ramified at 2 and
\(\infty\) (the Hurwitz order), and \(\widetilde{M}\) the class
containing a maximal order of \(\mathcal{Q}_{\infty,3}\); equivalently,
the units of reduced norm 1 form a group of order 24 in \(M\) and of
order 12 in \(\widetilde{M}\) \comp{lattices}. Nebe lists the
minimum of both lattices as 6 \cite[Table II]{Neb98}. For \(L_{56,2}(M)\)
the table also gives the \(15\, 590\, 400\) minimal vectors, which were
enumerated from a basis reduced by Napias's LLL algorithm over Euclidean
domains \cite[p. 483]{Neb98}; for \(L_{56,2}(\widetilde{M})\) it gives
the minimum only. The Catalogue of Lattices \cite{NS} lists minimum 6 and
kissing number \(15\, 590\, 400\) for both. To give a proof whose
completeness is guaranteed including rounding errors and which depends
neither on these values nor on the identification of \S\ref{ssec:l01-identify}, we verify the
minimum of \(L_{56}\) directly from the distributed data (\S\ref{ssec:l01-min}). The
proof of Theorem~\ref{thm:l01} does not use the value from \cite{Neb98}.

For an \(\text{SL}_{2}(29)\)-invariant lattice \(L\) we write
\(M' = \text{ End}_{\text{SL}_{2}(29)}(L)\) for the ring of integer
matrices commuting with \(\text{SL}_{2}(29)\) and preserving \(L\)
(\(\mathbb{Z}\)-rank 8). Its elements that are isometries of \(L\) form
the \textbf{centralizer} \(C = C_{\text{Aut }L}(\text{SL}_{2}(29))\).
The adjoint defined by the inner product agrees with the standard
quaternion involution, so \(uu^{\ast} = 1\) is equivalent to reduced
norm 1. The centralizer \(C\) is the finite group of elements of reduced
norm 1 of \(M'\); it has order 24 for \(L_{56,2}(M)\) and order 12 (6 up
to sign) for the lattice \(L_{56}\) used here \comp{centralizer}.

\subsection{The gluing}

\subsubsection{Gluing two copies modulo 2}\label{ssec:l01-gluing}

\begin{definition}[gluing]\label{def:gluing}Let \(L\) be
even unimodular of dimension \(n\) and \(f\) an invertible
parity-preserving linear map on \(L/2L\). The \textbf{gluing} of two
copies of \(L\) along \(f\) is
\begin{gather*}L_{f} = \left\{ \frac{1}{\sqrt{2}}(x,v)\::\: x,v \in L,\: v + 2L = (x + 2L)f \right\},\\ \left\langle \frac{(x,v)}{\sqrt{2}},\frac{(x,v)}{\sqrt{2}} \right\rangle = \frac{1}{2}( \langle x,x\rangle + \langle v,v\rangle ).\end{gather*}

\end{definition}

We call \(f\) the gluing map and \(L_{f}\) the glued lattice. Taking
\(L = L_{56}\), when \(f\) is the reduction of an integer matrix
\(\tau\) with \(\langle x\tau,y\tau\rangle = 5\langle x,y\rangle\), we
get the lattice \(L_{\tau}\) of \eqref{eq:l01-def}.

\begin{lemma}\label{lem:gluing}Let \(L\) be even unimodular
of dimension \(n\) and \(\tau \in \text{ End}(L)\) with
\(\langle x\tau,y\tau\rangle = 5\langle x,y\rangle\). Then \(L_{\tau}\)
is an even unimodular lattice of dimension \(2n\).

\end{lemma}

\begin{proof} The map
\(L \oplus L \rightarrow L/2L\), \((x,v) \mapsto v - x\tau + 2L\) is a
surjective homomorphism (already on \(x = 0\)). Its kernel \(L'_{\tau}\)
has index \(2^{n}\) in \(L \oplus L\), so
\(\det L'_{\tau} = 2^{2n}\det(L \perp L) = 2^{2n}\), and scaling by
\(1/\sqrt{2}\) multiplies the \(2n\)-dimensional Gram determinant by
\(2^{- 2n}\); hence \(\det L_{\tau} = 1\). For evenness write
\(v = x\tau + 2y\):
\begin{align*}\langle x,x\rangle + \langle v,v\rangle &= \langle x,x\rangle + 5\langle x,x\rangle + 4\langle x\tau,y\rangle + 4\langle y,y\rangle\\ &= 6\langle x,x\rangle + 4( \langle x\tau,y\rangle + \langle y,y\rangle ) \equiv 0\:(\operatorname{mod}\: 4),\end{align*}
since \(\langle x,x\rangle\) is even. So
\(\frac{1}{2}(\langle x,x\rangle + \langle v,v\rangle)\) is even. A
lattice all of whose norms are even integers is integral by
polarization.

\end{proof}

The basis \((e_{i},e_{i}\tau)/\sqrt{2}\), \((0,2e_{i})/\sqrt{2}\)
\((1 \leq i \leq 56)\) of \(L_{\tau}\) has Gram matrix \begin{equation}\begin{pmatrix}
3G & \tau G \\
(\tau G)^{\mathsf{T}} & 2G
\end{pmatrix},\label{eq:l01-gram}\end{equation} which is the form in which
\(\Lat{1}\) is distributed (Appendix~\ref{app:l01-data}).

The lattice \(L_{\tau}\) is the class \(X_{7}\) of Theorem~\ref{thm:wa2}. The only fact about \(L_{\tau}\) proved in this section is its minimum.

\subsection{Reduction to coset minima}

\(L_{\tau}\) is the lattice \(L(\varphi)\) of \S\ref{ssec:glue} with
\(P = Q = L_{56}\), \(P' = Q' = 2L_{56}\), \(N = 2\) and \(\varphi\) the
reduction of \(\tau\) modulo \(2\). Since \(\tau^{2} = -5 \equiv 1\), \(\varphi^{2} = 1\), so
condition (c) of Lemma~\ref{lem:glue2} is condition (a) (Appendix~\ref{ssec:l01-tau}); and \(\varphi\)
preserves \(\tfrac12 q \bmod 2\) because \(\langle x\tau,x\tau\rangle = 5\langle x,x\rangle\).
By Lemma~\ref{lem:glue2}, \(\min L_{\tau} \geq 10\) as soon as \(\min L_{56} = 6\) and
\\
(i) \(\min(r\tau + 2L_{56}) \geq 14\) for every \(r \in L_{56}(6)\) (the
coset is odd, so its norms are \(6,10,14,\ldots\)), and\\
(ii) \(\min(x\tau + 2L_{56}) \geq 12\) for every \(x \in L_{56}(8)\)
(the coset is even, so its norms are \(8,12,\ldots\)).
\\
The \(\text{SL}_{2}(29)\)-symmetry reduces (i) and (ii) to finitely many cases (\S\ref{ssec:l01-symmetry},
Table~\ref{tab:l01-cases}). We then state the computational facts F0--F5 on which the rest
of the proof rests and derive Theorem~\ref{thm:l01} from them (\S\ref{ssec:l01-verification}).

\subsubsection{Symmetry}\label{ssec:l01-symmetry}

Let \(S = \text{ SL}_{2}(29) \subset \text{ Aut}(L_{56})\). Every
\(g \in S\) commutes with \(\tau\) (exactly, not only modulo 2)
\comp{v0}. Hence the coset of \((xg)\tau\) is the image under
\(g\) of the coset of \(x\tau\), and \(g\) preserves norms. So condition
(i) needs to be tested only for one representative of each \(S\)-orbit
on \(L_{56}(6)\), and (ii) for one representative of each \(S\)-orbit on
\(L_{56}(8)\).

To collect representatives for \(L_{56}(8)\) we use the larger group
\(S^{\ast} = S \cdot C\). If \(x_{1},\ldots,x_{K}\) represent the
\(S^{\ast}\)-orbits on \(L_{56}(8)\), then the vectors \(x_{i}u\) (\(u\)
in a set of 6 representatives of \(C/\{ \pm 1 \}\)) represent
all \(S\)-orbits (with repetitions). The elements of \(C\) do \emph{not}
commute with \(\tau\), which is why all pairs \((x_{i},u)\) must be
tested.

{
\begin{longtable}[]{@{}>{\raggedright\arraybackslash}p{0.20\linewidth}>{\raggedright\arraybackslash}p{0.17\linewidth}>{\raggedright\arraybackslash}p{0.12\linewidth}>{\raggedright\arraybackslash}p{0.41\linewidth}@{}}
\caption{The cases to be tested}\label{tab:l01-cases}\\
\toprule\noalign{}
shell & vectors & \(S\)-orbits & structure and test units \\
\midrule\noalign{}
\endfirsthead
\toprule\noalign{}
shell & vectors & \(S\)-orbits & structure and test units \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(L_{56}(6)\) (minimal vectors) & \(15\, 590\, 400\) & \(656\) & 632
orbits of size \(24\, 360\) and 24 of size \(8\, 120\); 656
representatives \\
\(L_{56}(8)\) & \(36\, 957\, 286\, 800\) & \(1\, 517\, 130\) & all of
size \(24\, 360\); \(254\, 664\) \(S^{\ast}\)-orbits × 6 elements of
\(C/\{ \pm 1 \}\) = \(1\, 527\, 984\) pairs \\
\end{longtable}
}

\subsubsection{Finite verification and the proof of Theorem~\ref{thm:l01}}\label{ssec:l01-verification}

Fix the data files of Appendix~\ref{app:l01-data}: the Gram matrix \(G\) of \(L_{56}\),
the two generators of the symmetry group \(S\), and the endomorphism
matrix \(\tau\). The labels F0--F5 below identify the statements used by
the verification programs; the headings describe their mathematical
content.

\begin{fact} \textbf{Defining matrices (F0).} The matrix
\(G\) in Appendix~\ref{app:l01-data} is positive definite, even integral and of
determinant 1; \eqref{eq:l01-gram} is also even and of determinant 1.
\comp{v0}

\end{fact}

\begin{fact} \textbf{Minimum norm of the input lattice
(F1).} \(\min L_{56} = 6\). \comp{v1}

\end{fact}

\begin{fact} \textbf{Complete norm-6 orbit list (F2).}
\(L_{56}(6)\) is the disjoint union of the \(S\)-orbits of 656
explicitly listed vectors. \comp{v3}

\end{fact}

\begin{fact} \textbf{Complete norm-8 orbit list (F3).}
\(L_{56}(8)\) is the union of the \(S\)-orbits of the \(1\, 527\, 984\)
vectors \(x_{i}u\); it consists of \(1\, 517\, 130\) regular
\(S\)-orbits, that is, orbits with trivial stabilizer, hence of size
\(|S| = 24\, 360\). \comp{v4}

\end{fact}

\begin{fact} \textbf{Symmetry and endomorphism identities
(F4).} The two generators of \(S\) preserve the Gram matrix, generate a
group of order \(24\, 360\), and commute with \(\tau\);
\(\tau^{2} = - 5\) and \(\tau G\tau^{\mathsf{T}} = 5G\).
\comp{v0}

\end{fact}

\begin{fact} \textbf{Lower bounds for the prescribed cosets
(F5).} (a) \(\min(r\tau + 2L_{56}) \geq 14\) for each of the 656
representatives \(r\). (b) \(\min(x_{i}u\tau + 2L_{56}) \geq 12\) for
each of the \(1\, 527\, 984\) pairs. Both are shown by certificates
(\S\ref{ssec:l01-certificates}). \comp{v5,v7}

\end{fact}

\begin{proof}[Proof of Theorem~\ref{thm:l01}] The defining
matrices give the even unimodular lattice of dimension 112 described in
Lemma~\ref{lem:gluing}; the required endomorphism identities are part of F4.
The isometries in \(S\) commute with \(\tau\) by F4, so the minimum
norm of the coset \((xg)\tau + 2L_{56}\) equals that of
\(x\tau + 2L_{56}\) for \(g \in S\). By F2 and F3, conditions (i) and (ii)
above therefore need only be checked on the supplied norm-6
and norm-8 collections, and F5 gives them. With F1, Lemma~\ref{lem:glue2} gives
\(\min \Lat{1} \geq 10\).
Since \(\Lat{1}\) is even unimodular of dimension 112, the bound \(\min \leq 2\lfloor n/24\rfloor + 2\) of Section~\ref{sec:prelim} gives
\(\min \Lat{1} \leq 10\).
\end{proof}

\subsection{Certificates for coset minima}

We derive lower bounds for a coset minimum from the norm of one
representative and its inner products with all minimal vectors. The
midpoint lemma proves that the stated conditions on a representative
imply the required bound; the finite computations later check these
conditions. A representative \(w_{0}\) satisfying these conditions
(Remark~\ref{rem:coset-data}) is called a \textbf{certificate} for its coset: checking it
is a finite computation, and the corollaries below turn it into a proof
of the bound.

\begin{lemma}[midpoint lemma]\label{lem:midpoint}Let \(L\)
be even unimodular with \(\min L = 6\). If \(w,w' \in L\) lie in the
same coset modulo \(2L\) and \(w \neq \pm w'\), then
\[\langle w,w\rangle + \langle w',w'\rangle \pm 2\langle w,w'\rangle\: \geq \: 24\qquad\mathrm{\text{for both signs.}}\]

\end{lemma}

\begin{proof}
\(w \mp w' \in 2L\backslash\{ 0 \}\), so the midpoint
\(\frac{1}{2}(w \mp w')\) is a nonzero vector of \(L\) and has norm
\(\geq 6\); multiply by 4.

\end{proof}

The two corollaries below retain the assumptions on \(L\) in Lemma~\ref{lem:midpoint}.
Two immediate consequences follow. Two vectors of norm \(6\) that are
distinct up to sign never lie in the same coset (with
\(t = \langle w,w'\rangle\), the inequalities \(12 + 2t \geq 24\) and
\(12 - 2t \geq 24\) cannot both hold), and the same holds for norm 8.
Hence each coset contains at most one pair \(\pm w\) of norm 6, and at
most one pair of norm 8 (Appendix~\ref{ssec:l01-injective}).

\begin{corollary}[lower bound for odd
cosets]\label{lem:odd-coset}If an odd coset \(c\) contains a vector \(w_{0}\) of norm
\(N \in \{ 14,18 \}\) such that
\(|\langle w_{0},u\rangle| \leq 6\) for every \(u \in L(6)\), then
\(\min(c) \geq 14\).

\end{corollary}

\begin{proof} Suppose \(w \in c\) has norm
\(m \leq 10\). Norms in \(c\) are
\(\equiv N\:(\operatorname{mod}\: 4)\), so
\(m \in \{ 6,10 \}\); in particular \(m < N\),
\(N + m \leq 28 < 32\) and \(w \neq \pm w_{0}\). The midpoints
\(a = \frac{1}{2}(w_{0} + w)\) and \(b = \frac{1}{2}(w_{0} - w)\) are
nonzero vectors of \(L\) (Lemma~\ref{lem:midpoint}) with
\(\langle a,a\rangle + \langle b,b\rangle = \frac{1}{2}(N + m) < 16\).
Since \(L\) is even with minimum 6, they cannot both have norm
\(\geq 8\); so one of them is a minimal vector \(u\), and
\(w_{0} - 2u = \pm w\). Taking norms,
\(N - 4\langle w_{0},u\rangle + 24 = m\), i.e.
\(\langle w_{0},u\rangle = \frac{1}{4}(N + 24 - m) > 6\), a
contradiction.

\end{proof}

\begin{corollary}[lower bound for even
cosets]\label{lem:even-coset}If an even coset \(c\) contains a vector \(w_{0}\) of norm
\(N \in \{ 12,16,20 \}\) such that
\(|\langle w_{0},u\rangle| \leq 6\) for every \(u \in L(6)\), then
\(\min(c) \geq 12\).

\end{corollary}

\begin{proof} Norms in the even coset \(c\) are
\(\equiv 0\:(\operatorname{mod}\: 4)\). The coset does not contain 0
(otherwise \(w_{0} \in 2L\) and \(N \geq 4 \cdot 6\)), nor a vector of
norm 4 (since \(\min L = 6\)). If \(w \in c\) had norm \(m = 8\), then
\(m < N\) and \(N + m \leq 28\), and the argument of Corollary~\ref{lem:odd-coset} gives
a minimal vector \(u\) with
\(\langle w_{0},u\rangle = \frac{1}{4}(N + 16) > 6\), a contradiction.

\end{proof}

\begin{remark}\label{rem:coset-data} \textbf{Coset-bound data.} To verify
a lower bound for a coset \(c\), supply a representative \(w_{0} \in c\)
satisfying Corollary~\ref{lem:odd-coset} or~\ref{lem:even-coset}. Check:\\
(a) \(w_{0} \in c\); when \(c = x\tau + 2L\), every coordinate of
\(w_{0} - x\tau\) is even.\\
(b) \(\langle w_{0},w_{0}\rangle\) belongs to \(\{ 14,18 \}\)
for an odd coset, or to \(\{ 12,16,20 \}\) for an even
coset.\\
(c) \(|\langle w_{0},u\rangle| \leq 6\) for every \(u \in L(6)\), using
the complete minimal-vector list.

\end{remark}

These conditions are sufficient but not necessary: a coset without short
vectors need not have a representative satisfying them. For every coset
required in \S\ref{ssec:l01-certificates}, such a representative is supplied and checked.

\subsection{The computations}

Each of F1--F5 is a finite computation on the data files of
Appendix~\ref{app:l01-data}; the labels
\comp{v0}--\comp{v7} and those like \comp{centralizer} name the programs in \texttt{verification/L112.01/code/}. All decisions that
enter the proof are made in exact integer arithmetic, except the pruning of
the enumeration in F1, which is made in interval arithmetic.

\subsubsection{F1: the minimum of the base lattice}\label{ssec:l01-min}

Since \(L_{56}\) is even unimodular of dimension 56, \(\min L_{56} \leq 6\),
so F1 says that there is no nonzero vector of norm \(\leq 4\). This is shown
by a Fincke--Pohst enumeration \cite{FP85,SE94} that cannot miss vectors
\comp{v1}:

\begin{enumerate}
\item
  Reduce the Gram matrix with BKZ-40, and check exactly that the
  transformation \(U\) is an integer matrix with \(\det U = \pm 1\)
  (\(U\) is distributed as \texttt{certificates/reduction\_L.txt}); put
  \(G' = UGU^{\mathsf{T}}\).
\item
  Compute \(G' = V^{\mathsf{T}}\operatorname{diag}(D)V\) (\(V\) unit upper
  triangular) exactly in rational arithmetic, and replace every entry by
  an interval of doubles that contains it (checked in rational arithmetic).
\item
  Enumerate in interval arithmetic: after every IEEE binary64 operation
  (round to nearest, no fused multiply-add) the result \(a\) is replaced
  by \(\left\lbrack a - |a|2^{-51} - 2^{-1060},\,a + |a|2^{-51} + 2^{-1060}\right\rbrack\),
  which contains the exact result on the computed operands. At each level
  every integer in the admissible interval, enlarged by one on each side,
  is visited, and a branch is cut only when the lower end of the partial
  norm exceeds 4. The true partial norm lies in its interval, so no vector
  of norm \(\leq 4\) is pruned; norms at the leaves are computed exactly
  with 128-bit integers.
\end{enumerate}

For \(L_{56}\), \(8\,454\,837\,756\) nodes were visited and the only leaf
reached was the zero vector. The same program finds the expected vectors in
\(E_{8}\) (also in skewed bases, where an enumerator without the outward
rounding loses vectors), in the Leech lattice and in
\(\Lambda_{24} \perp \Lambda_{24} \perp E_{8}\). The value \(\min L_{56} = 6\) is also that of \cite[Table II]{Neb98}.

\subsubsection{F2: orbits of minimal vectors}\label{ssec:l01-norm6}

Starting from a few minimal vectors, new ones are generated by the closure
rule \(r,s \in L_{56}(6)\), \(\langle r,s\rangle = 3 \Rightarrow r - s \in L_{56}(6)\),
and each new vector is expanded to its \(S\)-orbit. This gives 656 distinct
orbits with sizes summing to
\(632 \times 24\,360 + 24 \times 8\,120 = 15\,590\,400 = |L_{56}(6)|\)
\comp{v3}. Since distinct orbits are disjoint, the list is complete
(given F1, which fixes \(|L_{56}(6)|\) by \S\ref{ssec:l01-theta}).

\subsubsection{F3: orbits of norm-8 vectors}\label{ssec:l01-norm8}

The \(3.7 \times 10^{10}\) vectors of norm 8 are too many to store, so
orbits are named by their images in \(L_{56}/2L_{56}\). Identify
\(L_{56}/2L_{56}\) with \(\mathbb{F}_{2}^{56}\) and call the smallest
56-bit integer in the \(S\)-orbit of a class its \textbf{canonical form}.
By Appendix~\ref{ssec:l01-injective}, \(x \mapsto x + 2L_{56}\) is injective up to sign
on \(L_{56}(8)\) (this uses F1), so two norm-8 vectors lie in the same
\(S\)-orbit if and only if their classes have the same canonical form, and
every \(S\)-orbit on \(L_{56}(8)\) has twice as many elements as the orbit
of its class, on which \(S/\{\pm1\}\) acts.

Candidates are produced as sums \(r_{i} + s\) of an \(S^{\ast}\)-orbit
representative \(r_{i}\) of minimal vectors and a minimal vector \(s\) with
\(\langle r_{i},s\rangle = -2\), and each new orbit under \(S^{\ast}\) is
recorded with its marked elements of this shape. This produces the
\(254\,664\) representatives \(x_{i}\) of Table~\ref{tab:l01-cases}. The proof of F3 does not
use how they were found: the \(1\,527\,984\) vectors \(x_{i}u\) have norm 8,
their classes have exactly \(1\,517\,130\) distinct canonical forms, each
of these orbits has \(2 \cdot 12\,180 = 24\,360\) elements, and
\(1\,517\,130 \times 24\,360 = 36\,957\,286\,800 = |L_{56}(8)|\)
\comp{v4}. So the orbits are distinct, regular and exhaust \(L_{56}(8)\).

\subsubsection{F5: certificates}\label{ssec:l01-certificates}

Certificates are produced by a \textbf{descent}: starting from
\(w = r\tau\) (norm 30) or \(w = x_{i}u\tau\) (norm 40), while some minimal
vector \(u\) has \(\langle w,u\rangle \geq 7\), replace \(w\) by
\(w - 2u\). This stays in the class and lowers the norm by
\(4(\langle w,u\rangle - 6) > 0\). The search is heuristic; only its output
enters the proof, through Remark~\ref{rem:coset-data}. Inner products are computed with
integer matrix products. Where a program uses a floating-point product, it
first checks that the absolute values of the terms of every entry add up to
less than \(2^{24}\) (single precision) or \(2^{53}\) (double precision); then
the product is exact for every order of summation.

\textbf{(a)} All 656 odd cosets have a certificate (Table~\ref{tab:l01-odd})
\comp{v5}. \textbf{(b)} All \(1\,527\,984\) pairs have an even-coset
certificate (Table~\ref{tab:l01-even}) \comp{v7}.

{
\begin{longtable}[]{@{}lll@{}}
\caption{The 656 odd-coset certificates}\label{tab:l01-odd}\\
\toprule\noalign{}
\(\langle w_{0},w_{0}\rangle\) & number & maximum of \(|\langle w_{0},u\rangle|\), \(u \in L_{56}(6)\) \\
\midrule\noalign{}
\endfirsthead
\toprule\noalign{}
\(\langle w_{0},w_{0}\rangle\) & number & maximum of \(|\langle w_{0},u\rangle|\), \(u \in L_{56}(6)\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
14 & 243 & 5 (43 vectors), 6 (200) \\
18 & 413 & 6 (all 413) \\
\end{longtable}
}

{
\begin{longtable}[]{@{}llll@{}}
\caption{Even-coset certificates for all \(1\,527\,984\) pairs}\label{tab:l01-even}\\
\toprule\noalign{}
\(\langle w_{0},w_{0}\rangle\) & max \(|\langle w_{0},u\rangle|\) & number & share \\
\midrule\noalign{}
\endfirsthead
\toprule\noalign{}
\(\langle w_{0},w_{0}\rangle\) & max \(|\langle w_{0},u\rangle|\) & number & share \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
12 & 5 & \(41\,437\) & 2.71 \% \\
12 & 6 & \(692\) & 0.05 \% \\
16 & 6 & \(1\,465\,524\) & 95.91 \% \\
20 & 6 & \(20\,331\) & 1.33 \% \\
\end{longtable}
}

Statement (b) for vectors of norm 8 also follows without certificates: the canonical form of the class of every
\(x_{i}u\tau\) was computed and is not among the \(1\,517\,130\) canonical
forms of norm-8 classes \comp{v6}; by F3 this again says that no such class
contains a vector of norm 8.

\subsection{Formalization and identification}

\subsubsection{The deduction in Lean}\label{ssec:l01-lean}

The deduction of Theorem~\ref{thm:l01} and Lemma~\ref{lem:glue2} from F1--F5, with the midpoint lemma and
Corollaries~\ref{lem:odd-coset} and~\ref{lem:even-coset}, is checked in Lean in \texttt{lean-audit/Audit/Glue2.lean} (\S\ref{ssec:glue}), and
the step from the orbit sizes to the completeness of the lists of cosets in \texttt{lean-audit/Audit/Orbits.lean}. Outside Lean are
the computations F1--F5 and the translation through \eqref{eq:l01-def}.

\subsubsection{Identification with Nebe's lattice}\label{ssec:l01-identify}

Our \(L_{56}\) is \(\text{SL}_{2}(29)\)-equivariantly isometric to
\(L_{56,2}(\widetilde{M})\) built from Nebe's definition \cite{Neb98}
without external data \comp{identify\_nebe}: the space of maps
\(L_{56,2}(\widetilde{M}) \to L_{56}\) intertwining the two actions of
\(\text{SL}_{2}(29)\) is 8-dimensional, and an enumeration of its integral
part finds 6 isometries up to sign, as many as the centralizer of order 12
predicts. This is not used in the proof.

\textbf{The element explicitly.} \texttt{cycloquat.py} works in the
algebra \(\mathbb{Q}(\zeta_{29}) \oplus \mathbb{Q}(\zeta_{29})b\) with
\(b^{2} = - 1\) and \(bx = \overline{x}b\), where \(\overline{x}\) is
the complex conjugate; the Borel subgroup \(B\) of \(\text{SL}_{2}(29)\)
(of order \(29 \cdot 28\)) acts on it from the left as in \cite[Lemma 3.1, Prop. 3.2]{Neb98}; the element \(w\) of order 4 that generates
\(\text{SL}_{2}(29)\) together with \(B\) is taken from the Weil
representation. This explicit model, a concrete form of \cite[Rem.
3.3]{Neb98}, is ours. Let \(K_{4} \subset \mathbb{Q}(\zeta_{29})\) be the
quartic subfield; its ring of integers has the \(\mathbb{Z}\)-basis of
Gaussian periods \(\eta_{j} = \sum_{k = 0}^{6}\zeta_{29}^{2^{4k + j}}\)
(\(j = 0,\ldots,3\); 2 is a primitive root modulo 29). Complex
conjugation exchanges \(\eta_{0} \leftrightarrow \eta_{2}\) and
\(\eta_{1} \leftrightarrow \eta_{3}\), and its fixed field in \(K_{4}\)
is \(\mathbb{Q}(\sqrt{29})\). The commutant of \(\text{SL}_{2}(29)\) is
right multiplication by \(\mathcal{Q} = K_{4} \oplus K_{4}b\), the
quaternion algebra of \S\ref{ssec:l01-nebe}. The maximal order \(\widetilde{M}\)
constructed by the program is the \(\mathbb{Z}\)-module with basis
\[m_{0} = \frac{\eta_{0} + 41\eta_{1} + 144\eta_{2} + 104\eta_{3} + ( 133\eta_{0} + 88\eta_{1} + 12\eta_{2} + 492\eta_{3} )b}{145},\]
\[m_{1} = \eta_{1} + 2\eta_{3}b,\quad m_{2} = \eta_{2} + 3\eta_{3}b,\quad m_{3} = \eta_{3} + 3\eta_{3}b,\]
\[m_{4} = ( \eta_{0} + \eta_{3} )b,\quad m_{5} = ( \eta_{1} + \eta_{3} )b,\quad m_{6} = ( \eta_{2} + 4\eta_{3} )b,\quad m_{7} = 5\eta_{3}b.\]
Transported to \(L_{56,2}(\widetilde M)\) by one of the 6 isometries above, \(\tau\) becomes right
multiplication by
\[h = x + yb,\quad x = \frac{33( \eta_{0} - \eta_{2} ) + 48( \eta_{1} - \eta_{3} )}{145},\quad y = \frac{- 106\eta_{0} + 4\eta_{1} - 39\eta_{2} - 4\eta_{3}}{145},\]
that is,
\(h = 33m_{0} - 9m_{1} - 33m_{2} - 24m_{3} - 31m_{4} - 20m_{5} - 3m_{6} + 28m_{7} \in \widetilde{M}\).
Since \(\overline{x} = - x\), the reduced trace of \(h\) is \(0\), and
its reduced norm \(x\overline{x} + y\overline{y}\) is \(5\), so that
\(h^{2} = - 5\). Another of the 6 isometries replaces
\(h\) by \(u^{- 1}hu\) for a unit \(u\) of \(\widetilde{M}\), which gives an
isometric gluing. The
element \(h\) is not central; it differs from the central element
\(\left( 7 + \sqrt{29} \right)/2\) of norm 5 with which Nebe forms the
modular lattices
\(\left( \left( 7 + \sqrt{29} \right)/2 \right)L_{56,2}(M)\), none of
which is extremal \cite[Rem. 5.2]{Neb98}. The lattice
\(L_{56,2}( \widetilde{M} )\) is the
\(\text{SL}_{2}(29)\)-invariant unimodular lattice among the lattices
\(( 1 - \zeta_{29} )^{i}\,\mathbb{Z}[ \zeta_{29} ]\widetilde{M}\)
(\(i \geq 0\); spanned by the products of elements of
\(\mathbb{Z}[ \zeta_{29} ]\) on the left and of
\(\widetilde{M}\) on the right) with the forms
\(\text{Tr}_{\mathbb{Q}(\zeta_{29})/\mathbb{Q}}\left( c\left( x\overline{x'} + y\overline{y'} \right) \right)\)
on elements \(x + yb\), \(x' + y'b\), where
\(c \in \mathbb{Q}(\sqrt{29})\) is totally positive \cite[Thm. 2.4,
Prop. 3.2]{Neb98}. Together with \eqref{eq:l01-def}, these data determine \(\Lat{1}\) up
to isometry without the files.

\subsection{The minimum of $\Lat{2}$}\label{ssec:min02}

The lattice $X=\Lat{2}$ has the same shape as $L_\tau$, with two different base lattices. Fixed integer matrices $Y_A,Y_B$ (the \emph{frame}) give even unimodular lattices $A$, $B$ of rank $56$, with Gram matrices $G_A,G_B$ defined by $Y_AGY_A^{t}=2G_A$, $Y_BGY_B^{t}=2G_B$ and $Y_AGY_B^{t}=0$, and an isomorphism $\varphi\colon A/2A\to B/2B$ such that
\[
X=\Bigl\{\tfrac12(xY_A+vY_B):x\in A,\ v\in B,\ v\equiv x\varphi\pmod{2B}\Bigr\},\]
\[q\bigl(\tfrac12(xY_A+vY_B)\bigr)=\tfrac12\bigl(q_A(x)+q_B(v)\bigr).
\]
The group $S$ preserves $A$ and $B$ and commutes with $\varphi$, $\varphi$ preserves $\tfrac12q\bmod 2$, and an automorphism $c_X$ of order $3$ of $X$ is compatible with $\varphi$. All of this is checked by integer identities \comp{L02-frame}. $A$ and $B$ are $S$-isometric to Nebe's lattices $L_{56,2}(\widetilde{\mathcal{M}})$ and $L_{56,2}(\mathcal{M})$; this is not used.

So $X$ is the lattice $L(\varphi)$ of \S\ref{ssec:glue} with $P=A$, $Q=B$, $P'=2A$, $Q'=2B$ and $N=2$, and $\varphi$ preserves $\tfrac12q\bmod2$.

\begin{proposition}\label{prop:l02}
$\Lat{2}$ has minimum $10$.
\end{proposition}

\begin{proof}
\emph{Minima of $A$ and $B$.} Interval enumeration with exact norms at the leaves shows that $A$ and $B$ have no nonzero vector of norm at most $4$ \comp{L02-min}; as they are even unimodular of rank $56$, their minimum is $6$.

\emph{The shells.} By the midpoint lemma (Lemma~\ref{lem:midpoint}), distinct pairs $\pm w$ of norm $6$ (or of norm $8$) lie in distinct classes modulo $2$. For each of $A$ and $B$, the images under $S$ of $656$ stored vectors of norm $6$ give $7{,}795{,}200$ such pairs with distinct classes, which is half the coefficient $15{,}590{,}400$ of the extremal theta series of rank $56$; so they are all the vectors of norm $6$. Likewise $1{,}517{,}130$ stored vectors of norm $8$ of $A$, with pairwise distinct canonical forms, have orbit sizes under $S$ summing to the coefficient $36{,}957{,}286{,}800$; so they represent all $S$-orbits of $A(8)$ \comp{L02-shells}.

\emph{Conditions (a) and (c) of Lemma~\ref{lem:glue2}.} For $r\in A(6)$ the coset $r\varphi+2B$ is odd. For each of the $656$ representatives $r$ we store $w\in r\varphi+2B$ of norm $14$ or $18$ with $|\langle w,u\rangle_B|\le6$ for all $u\in B(6)$; by Corollary~\ref{lem:odd-coset} the coset has minimum at least $14$. The same is done from $B$ to $A$ with $\varphi^{-1}$ \comp{L02-odd}. Since $S$ commutes with $\varphi$, the representatives suffice. (As a cross-check, the classes modulo $2B$ of $A(6)\varphi$ and of $B(6)$ are disjoint \comp{L02-66}; this is implied by (a) and is not needed.)

\emph{Condition (b).} The isometry $c_X$ of order $3$ commutes with $S$, preserves both components ($c_A=Y_Ac_XGY_A^{t}G_A^{-1}/2$ and $c_B$ likewise are integral of order $3$), and satisfies $c_A\varphi=\varphi c_B \pmod 2$; so it acts on the $1{,}517{,}130$ $S$-orbits of $A(8)$, with $162$ fixed orbits and $505{,}656$ orbits of length $3$ ($162+3\cdot505{,}656=1{,}517{,}130$). The $505{,}846$ stored certificates cover all $505{,}818$ $c_X$-orbits (some orbits have more than one certificate). This is checked by bringing $x$, $xc_A$, $xc_A^2$ for each certificate to $S$-normal form and comparing the union with the full sorted list of $S$-orbits \comp{L02-coverage}. For each, the even coset $x\varphi+2B$ contains a stored $w$ of norm $12$, $16$ or $20$ with $|\langle w,u\rangle_B|\le6$ for all $u\in B(6)$; by Corollary~\ref{lem:even-coset} it has minimum at least $12$ \comp{L02-88}.

By Lemma~\ref{lem:glue2}, $X$ has no nonzero vector of norm at most $8$. The vector of \texttt{norm10.txt} has norm $10$.
\end{proof}

As negative controls, $100$ deliberately wrong certificates, in cosets that do contain short vectors, are rejected by the checker. An independent verification of Proposition~\ref{prop:l02} was published by Gauvin \cite{Gau26v}.

\section{The minimum of $\Lat{3},\dots,\Lat{14}$}\label{sec:minwb2}

Notation of Section~\ref{sec:morita}:
\(B_{0} = {\mathbb{Z}}^{56}\) with the even form \(b\) of determinant
\(29^{48}\),
\(S = \langle g_{1},g_{2}\rangle \cong \operatorname{SL}_{2}(29)\)
acting on \(B_{0}\) from the right; the twelve lattices are named
\(L_{112}^{(k)}\) (ASCII \texttt{L112.k}).

\subsection{\texorpdfstring{The frame
\(C \perp C\)}{The frame C \textbackslash perp C}}

Let \(M' ≔ 29B_{0}^{\#} \subset B_{0}\) (globally; locally at 29 it is
\(M' \oplus M'e_{12}\) in the notation of Lemma~\ref{lem:wb-29adic}), so
\([ B_{0}:M' ] = 29^{8}\). Fix 8 columns
\(P_{0}\) of \(b\) that are independent modulo 29 and put
\[\operatorname{cls}:B_{0} \rightarrow {\mathbb{F}}_{29}^{8},\quad x \mapsto xP_{0}\operatorname{mod}29,\quad\ker\operatorname{cls} = M' = {\mathbb{Z}}^{56} \cdot \text{ NN }\]
for a basis matrix \(\text{NN}\) of \(M'\). The Gram matrix
\(\text{GN } = \text{ NN } \cdot b \cdot \text{ NN}^{\top}\) is 29 times
an even matrix, so \[C ≔ (M',b/29)\] is an even lattice of rank 56 and
determinant \(29^{8}\), with dual
\(C^{\#} = ( B_{0},b/29 )\), and \(b(x) \in 58{\mathbb{Z}}\)
for \(x \in M'\). The action of \(S\) on \(B_{0}\) preserves \(M'\) and
induces matrices \(A_{g}\) with
\(\operatorname{cls}(xg) = \operatorname{cls}(x)A_{g}\).
These identities are checked in exact integer arithmetic by
\comp{\texttt{verification/wb2-minimum/check\_reduction.py}}.

\begin{proposition}[the frame of each of the twelve]\label{prop:wb2-twelve} For
each of the twelve lattices \(L =\) \texttt{L112.03}, \ldots,
\texttt{L112.14} with Gram matrix \(G\)
(\comp{\texttt{lattices/L112.$k$/gram.txt}}) there are integer matrices
\(X_{1},X_{2}\) (\(112 \times 56\)) and
\(\Phi,\Psi \in M_{8}( {\mathbb{F}}_{29} )\) such that

\begin{itemize}
\item
  (C1) \(X_{1}bX_{1}^{\top} + X_{2}bX_{2}^{\top} = 29G\); (C2) \(G\) is
  symmetric with even diagonal and \(GH = I\) for an integer matrix
  \(H\);
\item
  (C3) \(X_{i}g = K_{g}X_{i}\) (\(i = 1,2\)) for each generator \(g\)
  and integer matrices \(K_{g}\);
\item
  (C4) \(X_{2}P_{0} \equiv X_{1}P_{0}\Phi\) and
  \(\Phi\Psi \equiv \Psi\Phi \equiv I\operatorname{mod}29\); (C4\('\))
  \(L\) contains a vector of norm 10.
\end{itemize}

Consequently \(\iota:v \mapsto ( vX_{1},vX_{2} )\) is an
\(S\)-equivariant isometry of \(L\) onto
\[L_{\Phi} = \left\{ ( x_{1},x_{2} ) \in B_{0}^{2}:\operatorname{cls}x_{2} = \operatorname{cls}(x_{1})\Phi \right\} \subset C^{\#} \perp C^{\#},\]
so that \(C \perp C = M' \perp M' \subset \iota(L)\), the norm of
\(\iota^{- 1}( x_{1},x_{2} )\) is
\(\left( b( x_{1} ) + b( x_{2} ) \right)/29\), and
the glue group \(\Gamma = \iota(L)/(M' \perp M')\) is the graph of
\(\Phi\).

\end{proposition}

\begin{proof} (C1)--(C4\('\)) are identities between integer matrices, checked in exact arithmetic: (C2) and (C4\('\)) by \comp{\texttt{check/check.py}} in \comp{\texttt{verification/classification/}}, the others by \comp{\texttt{check\_reduction.py}}. By (C1)
\(\iota\) is isometric for \((b \oplus b)/29\), by (C3) equivariant (for
the action \(v \mapsto vK_{g}\) on \(L\)), and by (C4)
\(\iota(L) \subset L_{\Phi}\). \(L_{\Phi}\) has index \(29^{8}\) in
\(B_{0}^{2}\), so
\(\det(L_{\Phi}) = \left( 29^{48}/29^{56} \right)^{2} \cdot 29^{16} = 1\);
\(\iota(L)\) has determinant 1 by (C2). Hence \(\iota(L) = L_{\Phi}\),
which contains \(M' \perp M'\); \(\Gamma\) is the graph of \(\Phi\)
(\(\Phi\) invertible).

\end{proof}

\subsection{Reduction to five enumeration facts}

The data of the reduction are: the 806 \emph{representatives}
\(\text{rep}_{k} \in {\mathbb{F}}_{29}^{8}\) with values \(t_{k}\); for each \(k\) and side
\(s \in \{ 1,2 \}\) the \emph{partner class}
\(\text{rep}_{k}\Phi\) (\(s = 1\)) or \(\text{rep}_{k}\Psi\) (\(s = 2\)); and \emph{targets}
\(( r_{i},t_{i} )\) with \(r_{i} \in {\mathbb{Z}}\), \(t_{i} \in B_{0}\). Write \(xw\) for the action of a word \(w\) in
\(g_1,g_2\), and \(A_w\) for its matrix on the classes. For each \((k,s)\) with \(232-t_{k}\ge118\) a target \(i\) and a word
\(w_{k,s}\) are given with
\begin{equation}\label{eq:wb2-assign}
r_{i} \geq 232 - t_{k},\qquad
\operatorname{cls}(t_{i}) = ( \text{partner class of }(k,s) ) \cdot A_{w_{k,s}} .
\end{equation}

\begin{lemma}[reduction]\label{lem:wb2-reduction} Let \(L\) satisfy Proposition~\ref{prop:wb2-twelve}
and assume \eqref{eq:wb2-assign} and the five facts

\begin{itemize}
\item
  (hN) \(\text{GN}(y) > 232\) for every
  \(y \in {\mathbb{Z}}^{56} \smallsetminus \{ 0 \}\);
  equivalently \(b(x) > 232\) for
  \(x \in M' \smallsetminus \{ 0 \}\);
\item
  (hT1) if \(\operatorname{cls}x \neq 0\) and \(b(x) \leq 116\), then
  \(\operatorname{cls}(xw) = \text{ rep}_{k}\) for some word \(w\) and
  some \(k\);
\item
  (hT2) \(b(x) \geq t_{k}\) whenever
  \(\operatorname{cls}x = \text{ rep}_{k}\);
\item
  (hT3) \(b(x) > 116\) for all \(x\) in the partner class of any \((k,s)\);
\item
  (hC) \(b( t_{i} + y\text{ NN} ) > r_{i}\) for every target
  \(i\) and every \(y \in {\mathbb{Z}}^{56}\).
\end{itemize}

Then \(L\) has no non-zero vector of norm \(\leq 8\); with (C2) and
(C4\('\)), \(L\) is even unimodular of minimum exactly 10.

\end{lemma}

\begin{proof} As \(L\) is even, a non-zero vector of norm \(\leq 8\) is a non-zero
\(( x_{1},x_{2} ) \in L_{\Phi}\) with
\(b( x_{1} ) + b( x_{2} ) \leq 8 \cdot 29 = 232\). Suppose there is one.
Let \(s\) be a side with
\(b( x_{s} ) \leq b( x_{t} )\) (\(t\) the other
side); then \(b( x_{s} ) \leq 116\).

\(L_{\Phi}\) is the lattice \(L(\varphi)\) of \S\ref{ssec:glue} with
\(P = Q = B_{0}\) (form \(b\)), \(P' = Q' = M'\), \(\varphi\) given by \(\Phi\)
(and \(\varphi^{-1}\) by \(\Psi\)), \(N = 29\) and \(T = 232\). Condition (Z) of
Proposition~\ref{prop:glue} is (hN); it covers the cases
\(\operatorname{cls}x_{s} = 0\) and \(x_{s} = 0\). The rest of the proof is condition (C),
for the classes with a vector of norm at most \(T/2 = 116\) on one side, up to the action of \(S\).

If \(\operatorname{cls}x_{s} \neq 0\): by (hT1) choose \(w\), \(k\) with
\(\operatorname{cls}(x_{s}w) = \text{ rep}_{k}\) and replace
\(( x_{1},x_{2} )\) by
\(( x_{1}w,x_{2}w ) \in L_{\Phi}\), which has the same
\(b\)-values. By (hT2) \(t_{k} \leq b( x_{s} )\). The class
of \(x_{t}\) is now the partner class of \((k,s)\), so \(b(x_t)>116\) by (hT3), and
\(b( x_{t} ) \geq 118\) as \(b\) is even. If \(232-t_k<118\), then
\(b(x_1)+b(x_2)\ge t_k+118>232\), a contradiction. Otherwise, with the target \(i\) of \((k,s)\),
\(x_{t}w_{k,s}\) lies in the class of \(t_{i}\) by \eqref{eq:wb2-assign}, so
\(x_{t}w_{k,s} = t_{i} + y\text{ NN}\) for some \(y\), and
\(b( t_{i} + y\text{ NN} ) = b( x_{t} ) \leq 232 - b( x_{s} ) \leq 232 - t_{k} \leq r_{i}\),
contradicting (hC).
\end{proof}

This deduction is checked in Lean (\comp{\texttt{lean-audit/Audit/Wb2.lean}}, \texttt{no\_short}), with the classes, the table
and the action as arbitrary functions and the facts as hypotheses.
Only \(b(x) > 232\) on \(M' \smallsetminus \{ 0 \}\) is
needed. Since \(b(M') \subset 58{\mathbb{Z}}\) this is equivalent to
\(b(x) \geq 290\), but the run at radius 232 gives it directly. By (hN),
\(\min C \geq 10\).

\subsection{What each enumeration supplies}

{\def\LTcaptype{} 
\begin{longtable}[]{@{}>{\raggedright\arraybackslash}p{0.08\linewidth}>{\raggedright\arraybackslash}p{0.66\linewidth}>{\raggedright\arraybackslash}p{0.18\linewidth}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
fact & supplied by & kind \\
(hN) & mode N on \(\text{GN}\) (file \texttt{Mprime.in}),
radius 232, in 32 parts: no non-zero point; \(1.79 \times 10^{11}\) nodes &
exhaustive \\
(hT1) & mode T on \(B_{0}\) (file \texttt{T116.in}), radius
116, in 256 parts (\(2.99 \times 10^{12}\) nodes in
total): 9,293,340 records (one per \(\pm\)-pair), 18,513,600 classes,
minimum 98; class 0 absent. Orbits: the 806 representatives reach every
class of the table exactly once by breadth-first search under
\(A_{g_{1}},A_{g_{2}}\), giving the words & exhaustive (which classes
occur) + finite computation on the table \\
(hT2) & the same run: \(t_{k}\) is the table minimum of the class of
\(\text{rep}_{k}\) (values 98--116) & exhaustive \\
(hT3) & the same run: none of the \(12\cdot806\cdot2\) partner classes is in the table. This rests on the completeness of the table: a class absent from it has no vector with \(b \leq 116\) & exhaustive \\
(hC) & mode C: one closest-vector enumeration for each of
12,426 targets (radii 118--134), all without a hit. The 12,432 pairs
\((k,s)\) with \(232-t_k\ge118\) (1,036 for each lattice) use 12,426 distinct targets: six
targets serve two cases each, all within one lattice (one each for
\texttt{L112.07}, \texttt{.09}, \texttt{.10}, \texttt{.11} and two for
\texttt{L112.12}), and no target is used three times & exhaustive \\
\end{longtable}
}

\textbf{From a run to a fact.} The five facts are supplied by an enumeration in interval arithmetic that cannot
miss a vector, the method of F1 in Section~\ref{ssec:l01-min} with a centre added
(\comp{\texttt{verification/wb2-minimum/enumeration/}}). The decomposition
\(G = V^{\mathsf{T}}\operatorname{diag}(D)V\) of the Gram matrix, and for each target the centre
\(c = \tau + (\text{strict upper part of } V)\tau\) with \(\tau = t_{i}\,\text{NN}^{-1}\), are computed exactly in
rational arithmetic, and every rational is replaced by an interval of doubles that contains it. After each
binary64 operation the result is widened outward as in F1 (in the second build of the program, used for most parts,
this is done only above the level at which the tree is split; below it every operation is rounded toward
\(-\infty\), upper ends are computed as negatives of lower ends, and the square root is moved up by one unit in the
last place, which gives intervals with the same containment guarantee directly), every integer in the admissible range enlarged by one on
each side is visited, a branch is cut only when the lower end of its partial norm exceeds the radius, and every leaf
is tested exactly in 128-bit integers. All integers stay far inside their ranges: from the inputs,
\(|y_i|<2^{29}\) at every visited node, the coordinates of mode C stay below \(2^{34}\) and the leaf norms below
\(2^{81}\), so the conversions to \texttt{long long} and to binary64 are exact and no sum overflows
\comp{\texttt{enumeration/ranges.py}}. So the run in mode T lists every \(x \in B_{0}\) with \(0 < b(x) \leq 116\)
(one of each pair \(\pm x\)), the run in mode N finds no non-zero \(y\) with \(\text{GN}(y) \leq 232\), and in mode C
no target has a point within its radius. The search tree was split into \(256\) (T) and \(32\) (N) parts by the
accepted nodes of level \(48\), numbered in the same order by every part, and the targets into chunks of \(40\); the check
requires exactly the parts \(0,\dots,255\) and \(0,\dots,31\), each with these parameters in its completion line and
the same number of prefixes, and for each lattice the chunks without a gap, whose targets agree line by line with
the target files. The completed parts took about 85 CPU hours on x86-64 and Arm
machines; the two builds give byte-identical outputs on test parts run with both. The T output has 9,293,340 records, N and all 12,426 targets of the twelve
lattices have no hit, and a positive control, the targets of one of the classes with short vectors, has its hit of norm $120$
\comp{\texttt{enumeration/check.py}}. The T output is stored as \comp{\texttt{data/T116.bin}}, from which
\comp{\texttt{check\_reduction.py}} rebuilds the table of classes and its orbits.

\begin{theorem}\label{thm:wb2-extremal} The lattices \texttt{L112.03}, \ldots,
\texttt{L112.14} are extremal: even unimodular of rank 112 and minimum
10.

\end{theorem}

This proof is computer-assisted: Lemma~\ref{lem:wb2-reduction}, Proposition~\ref{prop:wb2-twelve} (exact integer arithmetic) and the five facts,
established by the interval enumeration. The inputs, run records and
checks are in \comp{\texttt{verification/wb2-minimum/}}.

\section{The minimum of $\Lat{15}$}\label{sec:min15}

Throughout this section $L=\Lat{15}$, given by the Gram matrix $G$ of \texttt{lattices/L112.15/gram.txt}.
Vectors are rows, $B(x,y)=xGy^{t}$ and $q(x)=B(x,x)$.
The two matrices $a,b$ of \texttt{generators.txt} generate a group $S\cong\SL_2(29)$ of isometries of $L$, acting on the right.
We prove:

\begin{theorem}\label{thm:min15}
The lattice $L$ has minimum $10$.
\end{theorem}

Since $L$ is even unimodular of rank $112$, its minimum is at most $2\lfloor 112/24\rfloor+2=10$, and \texttt{norm10.txt} gives a vector of norm $10$.
It remains to show that $L$ has no vector of norm $2$, $4$, $6$ or $8$.
These are Propositions~\ref{prop:n2}, \ref{prop:n4}, \ref{prop:n6} and~\ref{prop:n8}.

\subsection{Notation and fixed data}\label{ssec:min15-data}

The following elements and sublattices are fixed once and for all; their matrices are part of the certificate, and every identity stated for them is checked in exact arithmetic (\comp{matrices}).
\begin{itemize}
\item $a^{14}=-I$, and $C=ab^{-1}ab\in S$ has order $29$ and no nonzero fixed vector, so $\sum_{k=0}^{28}C^k=0$.
\item A sublattice $H\subset L$ of index $29$ and an even unimodular lattice $L'\subset L\otimes\Q$ with $H=L\cap L'$, of index $29$ in $L'$ as well. Both $a$ and $C$ preserve $H$ and $L'$.
\item An involution $J\in\Aut(L')$ with $JCJ=C^{-1}$ and $Ja=aJ$. It is not an isometry of $L$; it is used only through $L'$.
\item $aCa^{-1}=C^{k}$, where $k$ generates the subgroup of squares in $\mathbb{F}_{29}^{\times}$, and $a^{7}Ca^{-7}=C^{-1}$.
\item The element $r_0=UbU^{-1}\in S$ with $U=b\,a^{-1}b^{-1}a^{2}$, which has order $3$, and $T=I+r_0+r_0^{2}$. Then $T^2=3T$, $T$ is self-adjoint for $B$, commutes with $J$, and its image $H T$, with the form $\tfrac13B$, is an even unimodular lattice of rank $32$. Put $P=T/3$, the $B$-orthogonal projection onto the fixed space of $r_0$. (The subgroup $\langle r_0\rangle$ is one of the $14$ subgroups of order $3$ normalised by $a^{7}$, which form two orbits under $\langle a\rangle$ and meet every $\langle C\rangle$-orbit of the $406$ subgroups of order $3$ once.)
\end{itemize}
Let $\mathcal{B}=\langle a,C\rangle$, a group of order $812$ that preserves $H$ and $L'$.
Vectors of $H$ have the same norm in $L$ and in $L'$, so after Lemma~\ref{lem:H} below we may compute in $L'$, where $J$ is available. For $s=\pm1$ let $L_s=\{u\in L':uJ=su\}$ be the signed lattices and $N(u)=\tfrac12q(u)$; their properties are collected in Lemma~\ref{lem:parity}.

\begin{lemma}\label{lem:H}
Every vector of $L$ lies in $Hg$ for some $g\in S$.
\end{lemma}

\begin{proof}
Since $[L:H]=29$, there is a linear form $\lambda\colon L\to\mathbb{F}_{29}$ with kernel $H$. \comp{matrices} shows that the $S$-orbit of the line $\mathbb{F}_{29}\lambda$ consists of all $30$ lines of a two-dimensional space $V\subset\operatorname{Hom}(L,\mathbb{F}_{29})$.
For $x\in L$ the evaluation $V\to\mathbb{F}_{29}$, $\mu\mapsto\mu(x)$, has a nonzero kernel, which contains a line $\mathbb{F}_{29}\,\lambda\circ g$, with $g\in S$.
Then $\lambda(xg)=0$, so $xg\in H$ and $x\in Hg^{-1}$.
\end{proof}

Since $S$ preserves norms, it suffices in each case to exclude vectors of $H$ of the given norm. After that we replace $x\in H$ by $xg$ with $g\in\mathcal{B}$, which preserves $H$. (In Proposition~\ref{prop:n4} other elements of $S$ are used once more; there only $x\in L$ is needed.) The involution $J$ preserves $L'$ but not $H$: it is used to define the lattices $L_{\pm}$ and the numbers $a_j$, and in the one place where vectors are replaced by their images under $J$ (the representatives in the case $m=4$ of Proposition~\ref{prop:n6}) the search tests the gluing conditions of both $H$ and $HJ$.

\subsection{Norm two}

\begin{proposition}\label{prop:n2}
$L$ has no vector of norm $2$.
\end{proposition}

\begin{proof}
Let $R$ be the set of vectors of norm $2$, and suppose that $R\ne\emptyset$.
The reflections in elements of $R$ are integral isometries of $L$, so $R$ is a simply laced root system in its span $W$, and $S$ permutes its irreducible components.

\emph{Each component is $S$-stable.}
Let $g\in S$ have order $29$.
If $g$ moved some component $R_1$, its orbit would consist of $29$ pairwise orthogonal components.
For $0\ne v\in R_1$, the vector $\sum_{k}vg^k$ would be a nonzero fixed vector of $g$, since its components in the orthogonal sum are nonzero.
But $g$ is conjugate to a nontrivial power of $C$ and has no nonzero fixed vector.
So every element of order $29$ fixes each component.
The elements of order $29$ include the upper and lower unipotent elements, which generate $S$; hence $S$ stabilises each component.

\emph{The components are of type $A_{28}$.}
On the span of a component $R_1$ of rank $r$, $C$ acts without nonzero fixed vector, so its characteristic polynomial there is a power of the cyclotomic polynomial $\Phi_{29}$, of degree $28$, and $28\mid r$.
This excludes $E_6,E_7,E_8$.
The group $\Aut(R_1)$ is $W(R_1)\rtimes\Gamma$ with $\Gamma$ the graph automorphisms; an element of order $29$ lies in $W(R_1)$ when $29\nmid|\Gamma|$, which holds for every type.
For $D_r$ ($r\ge 4$, $28\mid r$), $W(D_r)$ consists of signed permutations of $r$ coordinates. On each cycle of length $\ell$ the product of the signs is $+1$, since otherwise the element would have even order; after changing the signs of some unit vectors, which conjugates in the full group of signed permutations, the element permutes the unit vectors of the cycle, and fixes their sum. So it has a nonzero fixed vector.
For $A_r$ with $28\mid r$, an element of odd order of $W(A_r)=\mathfrak{S}_{r+1}$ acting on the sum-zero hyperplane has fixed space of dimension $c-1$, where $c$ is its number of cycles; fixed-point-freeness forces $c=1$, so $r+1=29$.
Hence every component is of type $A_{28}$ and $C$ acts on it as a $29$-cycle.

\emph{Contradiction.}
Let $R_1\cong A_{28}$. Then $\Aut(R_1)=\mathfrak{S}_{29}\times\{\pm1\}$, and $S$ acts on $R_1$ through a homomorphism $S\to\mathfrak{S}_{29}\times\{\pm1\}$.
The group $S$ is perfect: conjugation by $\mathrm{diag}(2,2^{-1})$ multiplies the upper unipotent entries by $4$, so the commutators contain all upper and all lower unipotent elements, which generate $S$.
Hence the composite with the projection to $\{\pm1\}$ is trivial.
But $z=-I$ acts on the span of $R_1$ as $-1$, and $-1\notin W(A_{28})=\mathfrak{S}_{29}$ (a permutation of the $29$ coordinates acting as $-1$ on the sum-zero hyperplane would map $e_1-e_2$ to $e_2-e_1$ and $e_1-e_3$ to $e_3-e_1$, which no permutation does). So $z$ maps to $(\mathrm{id},-1)$, which has nontrivial image in $\{\pm1\}$, a contradiction.
\end{proof}

\subsection{An averaging lemma for the order-three projections}

Let $P_1,\dots,P_{203}$ be the conjugates $g^{-1}Pg$ with $g$ in $\langle a\rangle$ modulo the stabiliser and $g\in\langle C\rangle$: seven conjugates under $a$, then $29$ under $C$. For $x\in H$ put $m_i(x)=3\,q(xP_i)$.

\begin{lemma}\label{lem:avg}
\begin{enumerate}
\item $\sum_{i=1}^{203}3P_i=174I+Q$, where $Q$ is $B$-self-adjoint and $Q^2=145I$ \textup{(\comp{matrices})}.
\item The lattice $HT$ with the form $\tfrac13B$ is even and has no vector of norm $2$ \textup{(\comp{c3-projection})}.
\item For every $0\ne x\in H$ there is $i$ with $m_i(x)\le\tfrac{174+\sqrt{145}}{203}\,q(x)<0.917\,q(x)$, and every $m_i(x)$ lies in $2\Z\setminus\{2\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(3) Since $P_i$ is a $B$-orthogonal projection, $q(xP_i)=B(x,xP_i)$, so $\sum_i m_i(x)=174\,q(x)+B(x,xQ)$.
As $Q$ is self-adjoint with $Q^2=145I$, its eigenvalues are $\pm\sqrt{145}$, so $B(x,xQ)\le\sqrt{145}\,q(x)$, and the average of the $m_i(x)$ is at most $(174+\sqrt{145})q(x)/203$.
If $P_i=g^{-1}Pg$ with $g\in\mathcal{B}$, then $m_i(x)=\tfrac13\,q\bigl((xg^{-1})T\bigr)$ is a norm of $HT$ for $\tfrac13B$, since $xg^{-1}\in H$. By (2) it is even and not $2$.
\end{proof}

For $q(x)=4$ the bound gives $m_i(x)<3.67$, so $m_i(x)=0$; for $q(x)=6$ it gives $m_i(x)<5.5$, so $m_i(x)\in\{0,4\}$.
Replacing $x\in H$ by $xg^{-1}$, which is again in $H$, we may assume that the minimum is attained at $P$ itself.

\subsection{Norms four and six}

\begin{proposition}\label{prop:n4}
$L$ has no vector of norm $4$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:avg} a vector $x\in H$ of norm $4$ has $m_i(x)=0$ for some $i$, that is $xg^{-1}P=0$ for some $g\in\mathcal{B}$. Now $P=\tfrac13(I+r_0+r_0^2)$ with $r_0\in S$ of order $3$, and all subgroups of order $3$ of $S$ are conjugate (a Sylow $3$-subgroup of $S$ has order $3$). Let $r$ be a fixed element of order $3$ in a binary tetrahedral subgroup $T^*\subset S$, and $P_r=\tfrac13(I+r+r^2)$. Choose $h\in S$ with $h^{-1}\langle r_0\rangle h=\langle r\rangle$; then $h^{-1}Ph=P_r$, and with row vectors $(xg^{-1}h)P_r=xg^{-1}Ph=0$. Replacing $x$ by $xg^{-1}h$, which is a vector of $L$ of the same norm, we may assume $xP_r=0$. Thus $x\in K=L\cap\ker P_r$, a lattice of rank $80$.

Let $h$ run over representatives of the quaternion subgroup $Q_8\subset T^*$ modulo its centre, put $r_h=hrh^{-1}$ and
\[E=\tfrac16\sum_h(I+r_h+r_h^2).\]
Then $E$ is a self-adjoint projection commuting with $P_r$ \textup{(\comp{norm4-split})}. On $K\otimes\Q$ the images $V_{32}$ of $E$ and $V_{48}$ of $I-E$ are orthogonal, of the dimensions indicated; let $e_{32},e_{48}$ be the orthogonal projections. The following are checked exactly \textup{(\comp{norm4-split})}:
\begin{enumerate}
\item the projected lattices $e_i(K)$ with the form $2q$ are even and have no vector of norm $2$;
\item the lattices $M_i=K\cap V_i$ have no nonzero vector with $q\le4$;
\item $e_{48}(K)$ has exactly six vectors $\pm v_1,\pm v_2,\pm v_3$ of norm $4$ for $2q$.
\end{enumerate}
Let $q(x)=4$. If $e_{48}x=0$ then $x\in M_{32}$, and if $e_{32}x=0$ then $x\in M_{48}$; both are excluded by (2). So both projections are nonzero, and $2q(e_{32}x)+2q(e_{48}x)=8$ with both terms even and at least $4$ by (1). Hence both are $4$, and $e_{48}x=\pm v_i$ for some $i$ by (3). Replacing $x$ by $-x$ we may take $e_{48}x=v_i$.

Fix $\lambda_i\in K$ with $e_{48}\lambda_i=v_i$. The vectors of $K$ with $48$-component $v_i$ are those with $32$-component in $e_{32}\lambda_i+M_{32}$. Since $6e_{32}\lambda_i\in M_{32}$, write its coordinates in a basis of $M_{32}$ as $\rho_i$; we need $y\in\pm\rho_i+6\Z^{32}$ with $q(y/6)=2$. Let $G_{32}$ be the Gram matrix of $M_{32}$ for $q$ in that basis; the condition is $yG_{32}y^{t}=72$. \comp{norm4} computes a basis of the lattice $6\Z^{32}+\Z\rho_i$, passes to the enumerator the form $G_{32}/18$ in that basis with bound $4$ (so $yG_{32}y^{t}\le72$), and keeps the vectors with value exactly $4$ whose coordinates are $\equiv\pm\rho_i\pmod 6$. For $i=1,2,3$ there are none.
\end{proof}

\begin{proposition}\label{prop:n6}
$L$ has no vector of norm $6$.
\end{proposition}

\begin{proof}
Let $q(x)=6$ with $m(x)=3q(xP)\in\{0,4\}$.

\emph{Case $m=0$.}
Here we work with $x\in H$, so that $u_s=x(I+sJ)\in L_s$ for $s=\pm1$, and $x=\tfrac12(u_++u_-)$ with $N(u_+)+N(u_-)=2q(x)=12$ by orthogonality of the eigenspaces of $J$. The projection $P$ commutes with $J$ \textup{(\comp{matrices})}, so $m=0$ gives $u_sP=0$.
\begin{itemize}
\item \emph{Pure branches.} If $u_s=0$ for one $s$, then $x$ lies in $L\cap\{y:yJ=-sy\}$. For each sign, \comp{pure} enumerates this lattice up to norm $8$ and finds no nonzero vector.
\item \emph{Mixed branch.} Both $u_s$ are nonzero. Put $p_s=3N(u_s)$; then $p_++p_-=36$, so $p_s\le18$ for some $s$. For each sign as source, \comp{norm6-zero} enumerates, modulo sign, all $u_s$ in the rank-$40$ lattice $L_s\cap\ker P$ with $0<p_s\le21$, and searches the partner $u_{-s}$ in the classes modulo $2$ and modulo $29$ forced by $x\in H$, with $p_{-s}\le48-p_s$. No pair gives a vector of $H$. (The bound $21$ is chosen so that the same run covers the unbalanced cases at norm $8$.)
\end{itemize}

\emph{Case $m=4$.}
For $s=\pm1$ and $j\in\Z/29$ put $u^s_j=xC^j(I+sJ)$ and $N(u)=\tfrac12 q(u)$.
By Lemma~\ref{lem:signed} below, $N(u^s_j)=6+s\,a_j$ with $\sum_j a_j=0$.
The positive signed norm is never below $6$, for any $xC^j$ (all of which lie in $H$):
\begin{itemize}
\item $L_\pm$ have minimum $4$ for $N$ \textup{(\comp{signed-min})} and the pure branches are excluded, so $N(u^s_j)\ge4$.
\item If one component has $N=4$, the pair is $(4,8)$ or $(8,4)$. Starting from the complete shells of $N$-norm $4$ of $L_\pm$, the search \comp{signed-four} of Lemma~\ref{lem:small} enumerates the partner coset up to $N\le12$. The checker reports every pair whose total $N$-norm is $12$ or $16$, that is $q(x)=6$ or $q(x)=8$; so the same run excludes $(4,8)$ and $(8,4)$ here, and $(4,12)$, $(12,4)$ there.
\item The positive shell of $N$-norm $5$ has $58{,}688=60{,}928-16\cdot140$ vectors, the theta coefficient computed from the $140$ vectors of norm $4$ of the shadow; it splits into $2{,}096$ orbits of length $28$. For each representative, \comp{norm6-five} searches all partners of $N$-norm $7$ in the forced classes and finds none, which excludes $(5,7)$.
\end{itemize}
Given that, $a_j\ge0$ for all $j$, and $\sum_ja_j=0$ forces $a_j=0$: both signed norms equal $6$ at every $j$.
By Lemma~\ref{lem:parity}, both $u^{+}_0$ and $u^{-}_0$ then satisfy the fourteen parity conditions.
Now fix $z=3xP$. It lies in the shell of norm $4$ of $HT$ for $\tfrac13B$, which has $146{,}880$ vectors; modulo $\langle a^7,J\rangle$ there are $18{,}416$ representatives \textup{(\comp{norm6-four})}. ($a^7$ preserves $H$; $J$ does not. The signed components of $xJ$ are $(u_+,-u_-)$, so the conditions modulo $2$ are the same for $H$ and $HJ$ and the one modulo $29$ changes sign on one side; the search tests both signs. The numbers $a_j(xJ)=a_{-j}(x)$ still vanish. That the orbits of the representatives are disjoint and fill the shell is checked by \texttt{check\_fixed\_shell.py}.) Let $f=3N(u_+P)$ be the positive fixed weight. As $3N(u_+P)+3N(u_-P)=6q(xP)=8$ and $3N(u_s)=18$, the moving components have
\[p_+=18-f,\qquad p_-=10+f .\]
Given $z$, the fixed parts $u_sP=z(I+sJ)/3$ are determined, and the moving parts lie in affine cosets of the rank-$40$ lattices $L_s\cap\ker P$. The general search takes the positive side as source with $p_+\le14$, or the negative side with $p_-\le13$, and tests the partner in the classes modulo $2$ and $29$ with the remaining budget; where noted it also imposes on the source the fourteen parity conditions of Lemma~\ref{lem:parity}, which hold because both signed norms are $6$ at every $j$. The representatives are covered by disjoint ranges:

\begin{center}
\begin{tabular}{lrl}
\toprule
representatives & number & search \\
\midrule
$f=0,8$ & $112$ & by fixed weight, $56$ each \\
$f=2,3$ & $5{,}504$ & negative side as source \\
$f=4,5,6$, in the positive prefix & $4{,}917$ & positive side as source \\
$f=5,6$, outside the prefix & $3{,}440$ & remaining list 0 \\
$f=4$, outside the prefix, even index & $2{,}210$ & remaining list 2 \\
$f=4$, outside the prefix, odd index & $2{,}233$ & remaining list 3 \\
\bottomrule
\end{tabular}
\end{center}

Here the \emph{positive prefix} is the first $7{,}056$ representatives in the order by the residue modulo $3$ of the positive fixed component, ties kept in the stored order, and ``even'' and ``odd index'' refer to the index $j$ (from $0$) of the representative in the stored list. The bounds $p_+\le14$ and $p_-\le13$ are those of the general searches; the remaining lists are searched with the positive side as source and $p_+\le14$ (list 2), and with the negative side and $p_-\le14$ (list 3, where $f=4$ gives $p_-=14$). The ranges sum to $18{,}416$, so no representative has $f=1$ or $f=7$. In every range the search finds no vector of norm $6$ \comp{norm6-four}.
\end{proof}

\subsection{Signed components}

\begin{lemma}\label{lem:signed}
Let $x\in L'$, $s=\pm1$, $u^s_j=xC^j(I+sJ)$ and $a_j=B(xC^j,xC^jJ)$. Then
\[
\tfrac12 q(u^s_j)=q(x)+s\,a_j,\qquad a_j=B(x,\,xC^{2j}J),\qquad \sum_{j\in\Z/29}a_j=0 .
\]
\end{lemma}

\begin{proof}
Since $J$ is an isometric involution, $q(yJ)=q(y)$ and $B(y,yJ)=B(yJ,y)$, so $q(y(I+sJ))=2q(y)+2sB(y,yJ)$; apply this to $y=xC^j$, using $q(xC^j)=q(x)$.
Since $C$ is an isometry and $JC^{-j}=C^{j}J$,
$B(xC^j,xC^jJ)=B(x,xC^jJC^{-j})=B(x,xC^{2j}J)$.
As $j$ runs over $\Z/29$, so does $2j$, and $\sum_kC^k=0$; hence $\sum_ja_j=B\bigl(x,x(\sum_kC^k)J\bigr)=0$.
\end{proof}

\begin{lemma}\label{lem:parity}
Let $L_s=\{u\in L':uJ=su\}$, a primitive sublattice of rank $56$, and put $N(u)=\tfrac12q(u)$. Then $(L_s,N)$ is an integral unimodular lattice and $L'(I+sJ)\subset L_s$ \textup{(\comp{matrices})}. For $j=1,\dots,14$,
\[
N(u^s_j)+N(u^s_{-j})\equiv N\bigl(u^s_0(C^j+C^{-j})\bigr)\pmod 2 .
\]
\end{lemma}

\begin{proof}
First, $u^s_j+u^s_{-j}=u^s_0(C^j+C^{-j})$: the right side is $x(C^j+C^{-j})+s\,xJ(C^j+C^{-j})$, and $J(C^j+C^{-j})=(C^{-j}+C^j)J$.
The matrix $C^j+C^{-j}$ commutes with $J$ and preserves $L'$, so it preserves $L_s$.
Since $N$ is integral on $L_s$, so is $\tfrac12 B$, hence $B(u,v)$ is even for $u,v\in L_s$, and $N(u+v)\equiv N(u)+N(v)\pmod 2$.
\end{proof}

Thus the fourteen “discrepancies” $N(u^s_j)+N(u^s_{-j})\bmod 2$ depend only on $u^s_0$.
Let $K_s\subset L_s$ be the sublattice where all fourteen right-hand sides vanish; it has index $2^{14}$ in $L_s$ \textup{(\comp{matrices})}.

\begin{lemma}\label{lem:k8}
$K_{+}$ and $K_{-}$ have exactly $2{,}258{,}256$ and $2{,}252{,}208$ vectors $y$ with $N(y)=8$.
\end{lemma}

\begin{proof}
$N$ is even on $K_s$ and $2N^{-1}$ is an even integral form on $K_s^{\#}$; $\det K_s=2^{28}$ \textup{(\comp{K8-theta})}. So $\theta_s(\tau)=\sum_{y\in K_s}q^{N(y)/2}$ is a modular form of weight $28$ for $\Gamma_0(2)$, and the Fricke involution maps it to $\theta^{\#}_s(\tau)=\sum_{z\in K_s^{\#}}q^{N(z)}$. The space $M_{28}(\Gamma_0(2))$ has dimension $8$, with basis $A^iB^{7-i}$ ($0\le i\le7$), where $A=\eta(\tau)^{16}/\eta(2\tau)^{8}=1-16q+\dotsb$ and $B=\eta(2\tau)^{16}/\eta(\tau)^{8}=q+8q^2+\dotsb$; the Fricke involution maps $A$ to $64B$ and $B$ to $A/64$. A non-zero form of weight $28$ for $\Gamma_0(2)$ has $28\cdot3/12=7$ zeros counted with multiplicity, so a form whose expansions at both cusps vanish to order $4$ is zero: $\theta_s$ is determined by its coefficients of $q^0,\dots,q^3$ and those of $\theta^{\#}_s$. An enumeration in interval arithmetic with the enumerator of Section~\ref{sec:minwb2} gives these: $K_s$ has no vector with $N\in\{2,4\}$ and $1064$ (for $s=+$), $812$ (for $s=-$) vectors with $N=6$, and $K_s^{\#}$ has none with $N\in\{1,2\}$ and $1064$, $812$ with $N=3$. Solving for the coefficients of the basis gives the coefficient of $q^4$, the number of vectors with $N=8$, as stated \textup{(\comp{K8-theta})}.
\end{proof}

The stored norm-$8$ inventories of $K_{\pm}$ used below have these sizes, so they are complete; this does not assume that $\theta_s$ is invariant under the Fricke involution.

\subsection{Norm eight}

Let $x\in H$ with $q(x)=8$, and write $a_j$ as in Lemma~\ref{lem:signed}, so the two signed components at $j$ have norms $8\pm a_j$.

\begin{lemma}\label{lem:small}
$|a_j|\le3$ for all $j$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:signed} the two components $u^{\pm}_j$ have $N$-norms $8\pm a_j$, which are $\ge0$, so $|a_j|\le8$.
\begin{itemize}
\item If one component is $0$, say $u^{s}_j=0$, then $y=xC^j$ satisfies $yJ=-sy$, so $y\in L_{-s}\cap H$ with $N(y)=4$. \comp{pure} enumerates the vectors of $N$-norm $4$ in $L_{\pm}$ and finds none in $H$.
\item Otherwise both components are nonzero vectors of $L_\pm$, which have minimum $4$ for $N$ \textup{(\comp{signed-min})}; so $8-|a_j|\ge4$, that is $|a_j|\le4$.
\item If $|a_j|=4$, the pair of $N$-norms is $(4,12)$ or $(12,4)$. The shells of $N$-norm $4$ have $56$ vectors (positive) and $84$ (negative) up to sign, in $4$ and $6$ orbits under the torus $\langle a\rangle$. For a source $u$ of $N$-norm $4$ the classes modulo $2$ and modulo $29$ of the partner are determined by $u$, and \comp{signed-four} enumerates that affine coset up to $N\le12$, for representatives of all $10$ orbits; no vector of norm $6$ or $8$ arises (the accepted totals are $N=12$ and $N=16$).
\end{itemize}
\end{proof}

Put $e_j=a_j\bmod 2$. By Lemma~\ref{lem:signed}, the profile $e\in\mathbb{F}_2^{\Z/29}$ has even weight.
Since $C^{2j}J$ is an isometric involution, it is $B$-self-adjoint, so $a_j=x\,(C^{2j}JG')\,x^{t}$ with $C^{2j}JG'$ symmetric, where $G'$ is the Gram matrix of $L'$. Hence $e_j$ is the linear form $x\mapsto\sum_i(C^{2j}JG')_{ii}x_i$ modulo $2$, and $x\bmod 2\mapsto e$ is a linear map of rank $28$ \textup{(\comp{matrices})}.
Replacing $x$ by $xC^k$ translates the profile.
Replacing $x$ by $xa^{-1}$ multiplies the indices by $k^{-1}$: since $a$ is an isometry commuting with $J$ and $a^{-1}Ca=C^{k^{-1}}$,
\[B(xa^{-1},xa^{-1}C^{2j}J)=B(x,\,xa^{-1}C^{2j}Ja)=B(x,\,xC^{2jk^{-1}}J).\]
Since $k^{-1}$ also generates the squares, the indices can be multiplied by any nonzero square. Both operations preserve $H$.
Call $e$ \emph{reflection-symmetric} if $e_{c+j}=e_{c-j}$ for some $c$ and all $j$.

\begin{proposition}\label{prop:refl}
No vector of norm $8$ in $H$ has a reflection-symmetric profile.
\end{proposition}

\begin{proof}
Translate so that $c=0$.
The weight of $e$ is $e_0$ plus twice the number of odd pairs $\{j,-j\}$, so $e_0=0$ and $a_0\in\{0,\pm2\}$.
Symmetry means $N(u^s_j)\equiv N(u^s_{-j})$ for all $j$, so by Lemma~\ref{lem:parity} $u^s_0\in K_s$ for both signs.

If $a_0=0$, then $N(u^{\pm}_0)=8$, and $(u^{+}_0,u^{-}_0)$ is a pair of vectors from the norm-$8$ shells of $K_{+}$ and $K_{-}$, of sizes $2{,}258{,}256$ and $2{,}252{,}208$ (Lemma~\ref{lem:k8}).
Since $2x=u^{+}_0+u^{-}_0$, the pair determines $x$, and must satisfy the gluing conditions for $x\in H$.
\comp{refl-0} finds no compatible pair.

If $a_0=\pm2$, one component has norm $6$ and the other norm $10$.
\comp{refl-2} runs over the $38$ (resp.\ $29$) orbits of norm-$6$ vectors in $K_{+}$ (resp.\ $K_{-}$) and finds no complementary vector of norm at most $10$.
\end{proof}

\begin{lemma}\label{lem:edge}
Let $e$ be a profile of even weight that is not reflection-symmetric. Then after a translation and multiplication of the indices by a nonzero square, there are odd positions $0$ and $d\in\{1,2\}$ whose smaller components have the same sign, and the pair of smaller norms is $(5,5)$, $(5,7)$ or $(7,7)$ up to order.
\end{lemma}

\begin{proof}
A profile of weight $0$ is symmetric, and so is a profile of weight $2$, supported on $\{p,p'\}$, about $(p+p')/2$ (which exists as $29$ is odd). So $e$ has at least four odd positions.
At an odd position, $a_j\in\{\pm1,\pm3\}$ by Lemma~\ref{lem:small}, and the smaller component $u^{s}_j$, with $s=-\operatorname{sgn}a_j$, has norm $5$ or $7$.
Among three odd positions, two have the same sign $s$; call them $p,p'$.
Translate $p$ to $0$. The difference $\delta=p'-p\in\mathbb{F}_{29}^{\times}$ can be multiplied by a nonzero square; since $2$ is not a square modulo $29$, the classes of $\mathbb{F}_{29}^{\times}$ modulo squares are those of $1$ and $2$.
\end{proof}

For a profile $e$ and a position $c$, let the \emph{mask} $\mu_c(e)\in\mathbb{F}_2^{14}$ have $j$-th entry $e_{c+j}+e_{c-j}$, $j=1,\dots,14$.
By Lemma~\ref{lem:parity}, $\mu_c(e)$ is determined by $u^s_c$ alone, for either sign $s$, through the fourteen linear forms defining $K_s$.
An \emph{edge} of $e$ is an ordered pair $(c,c')$ of odd positions; after translation and multiplication by a square (Lemma~\ref{lem:edge}) it becomes $(0,d)$ with $d\in\{1,2\}$, and its \emph{label} is the pair of masks $(\mu_0,\mu_d)$ of the transformed profile.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
\foreach \j in {0,...,28} {\coordinate (p\j) at ({90-\j*360/29}:2.2);}
\draw[gray!60] (0,0) circle (2.2);
\draw[semithick,gray] (p0) -- (p5) -- (p11);
\draw[very thick] (p0) -- (p11);
\foreach \j in {0,...,28} {\fill[white] (p\j) circle (2pt); \draw[gray] (p\j) circle (2pt);}
\foreach \j/\s in {0/+,1/+,5/-,11/+,18/-,24/+}
  {\fill (p\j) circle (2.6pt); \node[font=\scriptsize] at ({90-\j*360/29}:2.55) {$\s$};}
\node[font=\scriptsize] at ({90-0*360/29}:1.8) {$0$};
\node[font=\scriptsize] at ({90-5*360/29}:1.8) {$5$};
\node[font=\scriptsize] at ({90-11*360/29}:1.62) {$11$};
\end{scope}
\begin{scope}[xshift=7.1cm,b/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,inner sep=3pt},a/.style={-{Stealth[length=4pt]},semithick}]
\node[b] (x) at (0,2.2) {$x\in H$, $q(x)=8$, profile $e\in\mathbb F_2^{\Z/29}$};
\node[b,text width=2.7cm] (s) at (-1.9,0.6) {$e$ reflection-symmetric};
\node[b,text width=3.1cm] (t) at (1.7,0.6) {a triangle of odd positions (Lemma~\ref{lem:cover})};
\node[b,text width=2.7cm] (s1) at (-1.9,-1.4) {both components in $K_\pm$: norms $8+8$ or $6+10$, no $x$ (Prop.~\ref{prop:refl})};
\node[b,text width=3.1cm] (t1) at (1.7,-1.4) {an edge with equal signs: smaller norms $(5,5)$, $(5,7)$, $(7,7)$, no $x$ (Prop.~\ref{prop:n8})};
\draw[a] (x) -- (s); \draw[a] (x) -- (t); \draw[a] (s) -- (s1); \draw[a] (t) -- (t1);
\end{scope}
\end{tikzpicture}
\caption{Norm $8$ in $\Lat{15}$. Left: a profile; the filled positions are those with $a_j$ odd, and the sign is that of the smaller signed component. Two vertices of any triangle have the same sign (thick edge). Here the difference $11$ is not a square modulo $29$, so the edge is normalised to $(0,2)$. Right: the two cases of the proof.}
\label{fig:norm8}
\end{figure}

\begin{lemma}\label{lem:masks}
If $e$ is an even profile and $\mu_c(e)=\mu_{c'}(e)=0$ for some $c\ne c'$, then $e=0$. Hence the label of an edge determines the profile.
\end{lemma}

\begin{proof}
$\mu_c(e)=0$ means that $e$ is invariant under the reflection $j\mapsto 2c-j$. The composite of the reflections at $c$ and $c'$ is the translation by $2(c'-c)\ne0$, which generates $\Z/29$; so $e$ is constant, and even weight gives $e=0$. If two profiles have the same label at the same edge, their sum has both masks zero, and is even, hence $0$.
\end{proof}

\begin{lemma}[Triangle cover]\label{lem:cover}
Let $\mathcal{T}_1,\mathcal{T}_2\subset\mathbb{F}_2^{14}\times\mathbb{F}_2^{14}$ be the triangle tables, the two files \texttt{order29-triangle-edges-1.bin} and \texttt{order29-triangle-edges-2.bin}. Every even profile $e$ that is not reflection-symmetric has three odd positions such that all six ordered edges between them have labels in $\mathcal{T}_d$, for the corresponding $d$ \textup{(\comp{triangle-cover})}.
\end{lemma}

\begin{proof}[Description of the computation]
The program runs over the $9{,}256{,}395$ translation classes of even nonzero profiles and keeps one representative of each class modulo translation and multiplication by squares ($662{,}349$ classes). Of these, $2{,}343$ are reflection-symmetric. For each of the other $660{,}006$, which have weight at least $4$, it chooses one triangle of odd positions and adds the labels of its six ordered edges to the tables. Then a second, independent pass over all classes checks that each non-symmetric class has a triangle with all six labels in the tables. Labels are invariant under translation and multiplication by squares, so the check on representatives suffices.
\end{proof}

The point of the tables is that the $(7,7)$ search need not examine all pairs of norm-$7$ vectors but only those whose label is in $\mathcal{T}_d$. Taken alone, the lemma is trivial for the table of all labels, $\mathbb{F}_2^{14}\times\mathbb{F}_2^{14}$; its content is that the cover check and the $(7,7)$ search of Proposition~\ref{prop:n8} read the same two files, whose SHA-256 values are recorded in \texttt{verification/L112.15-search/search/shell-data.tsv} (\texttt{42ef157d\dots} and \texttt{be76f4f8\dots}).

\begin{lemma}\label{lem:paired}
For $s=\pm1$ and $d\in\{1,2\}$, the map $\pi\colon x\mapsto(u^s_0,u^s_d)$ is injective on $L$. Its image $\pi(H)$ has index $29^3$ in $L_s\times L_s$ and is cut out by three congruences modulo $29$ \textup{(\comp{matrices})}.
\end{lemma}

\begin{proof}
If $x(I+sJ)=0$ and $xC^d(I+sJ)=0$, then $xJ=-sx$ and $xC^dJ=-sxC^d$.
Since $C^dJ=JC^{-d}$, the second gives $xJC^{-d}=-sxC^d$, i.e.\ $-sxC^{-d}=-sxC^d$, so $xC^{2d}=x$.
As $C^{2d}\neq I$ has order $29$ and no nonzero fixed vector, $x=0$.
The index, and the fact that the quotient has exponent $29$, are computed; a sublattice of index $29^3$ and exponent $29$ containing $\pi(H)$ and defined by three independent congruences equals $\pi(H)$.
\end{proof}

\begin{lemma}\label{lem:seven}
Let $u,v$ be vectors of $N$-norm $7$ in $L_s$ with $u\equiv v\pmod{2L_s}$. Then $u=\pm v$.
\end{lemma}

\begin{proof}
The vectors $w_\pm=(u\pm v)/2$ lie in $L_s$, and $N(w_+)+N(w_-)=\tfrac12(N(u)+N(v))=7$.
Since $L_s$ has minimum $4$ (\comp{signed-min}), one of $w_\pm$ is $0$.
\end{proof}

\begin{proposition}\label{prop:n8}
$L$ has no vector of norm $8$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:H} and Proposition~\ref{prop:refl} we may assume $x\in H$ with a profile that is not reflection-symmetric.
By Lemma~\ref{lem:edge} and the triangle cover, $x$ yields a pair $(u^s_0,u^s_d)\in\pi(H)$ of vectors of norms $(5,5)$, $(5,7)$ or $(7,7)$, with $d\in\{1,2\}$, determining $x$ by Lemma~\ref{lem:paired}.
\begin{itemize}
\item The norm-$5$ shells of $L_s$ are enumerated completely, and \comp{n8-55} tests all pairs for $(5,5)$ at both $s$ and $d$; none lifts to a vector of norm $8$.
\item The norm-$7$ shells have $502{,}142{,}720$ and $502{,}178{,}560$ vectors. These numbers come from the theta series: $(L_s,N)$ is odd unimodular of rank $56$, so
\[\Theta_{L_s}=\sum_{j=0}^{7}a_j\,\theta_3^{56-8j}\Delta_8^{\,j},\qquad \Theta_{\mathrm{sh}}=\sum_{j=0}^{7}(-1)^j16^{-j}a_j\,\theta_2^{56-8j}\theta_4(q^2)^{8j},\]
with $\Delta_8=q\prod_{m\ge1}(1-q^{2m-1})^8(1-q^{4m})^8$ \cite[Ch.~7]{SPLAG}. The coefficients $1,0,0,0$ at $N\le3$ and the number $A_4$ of vectors of norm $4$ determine $a_0,\dots,a_4$; the shadow has no vector of norm $0$, so $a_7=0$; and $a_5,a_6$ are fixed by the shadow vectors of norms $2$ and $4$ and the norm-$5$ vectors that were found. Indeed, with $a_7=0$ one has $B_2=a_6/65536$ and $B_4=-a_5/16-88B_2$, so $A_5+16B_4+1408B_2$ equals $60{,}928$ for $s=+$ and $61{,}824$ for $s=-$. The counts found, $(A_5,B_4)=(58{,}688,140)$ and $(56{,}896,308)$, are lower bounds and already give $A_5+16B_4$ equal to these numbers; since $B_2\ge0$, this forces $B_2=0$ and equality in both. This gives
\begin{center}\small\setlength{\tabcolsep}{3pt}
\resizebox{\linewidth}{!}{\begin{tabular}{lrrlrrr}
\toprule
$s$ & $A_4$ & $B_4$ & $a_0,\dots,a_7$ & $A_5$ & $A_6$ & $A_7$\\
\midrule
$+$ & $112$ & $140$ & $1,-112,3696,-35840,61152,-2240,0,0$ & $58{,}688$ & $7{,}802{,}368$ & $502{,}142{,}720$\\
$-$ & $168$ & $308$ & $1,-112,3696,-35840,61208,-4928,0,0$ & $56{,}896$ & $7{,}827{,}456$ & $502{,}178{,}560$\\
\bottomrule
\end{tabular}}
\end{center}
where $A_m$ and $B_m$ count vectors of norm $m$ of $L_s$ and of its shadow \comp{n8-shells}. The norm-$7$ count is not used to determine the coefficients. Under $\langle a\rangle$ (of order $28$ on $L_s$, with $a^{14}=-I$) orbits have length $4$ or $28$; the $16$ vectors in orbits of length $4$ (four orbits for each sign) lie in the rank-$8$ fixed lattice of $a^4$ and are excluded separately: no partner of $N$-norm $9$ exists in the forced classes modulo $2$ and $29$ (\comp{n8-short}). Indeed, let $v\in L_{-s}$ be such a partner and $g=a^4$, of order $7$. The class of $v$ modulo $2$ is determined by the $g$-fixed source, so $v\equiv vg\pmod 2$, and $(v\pm vg)/2\in L_{-s}$ have $N$-norms with sum $9$. Neither is $0$: $vg=v$ is impossible because $N$ takes values in $7\Z$ on the fixed lattice of $g$, and $vg=-v$ because $g$ has odd order. As the minimum is $4$, one of them has norm $4$. So $v(I+g)=2r$ or $v(I-g)=2r$ for a vector $r$ of the complete norm-$4$ shell, and \comp{n8-short} solves these equations for all $r$.
By Lemma~\ref{lem:seven}, the binary residue determines a norm-$7$ vector up to sign, which is how the shells are stored.
\item For $(5,7)$ and $(7,7)$, \comp{n8-57-77} runs over all $29^3=24{,}389$ residue classes of $\pi(H)$, in $56$ intervals, and tests every compatible pair. Pairs are rejected only by bounds that are proven lower bounds for the norm of the reconstructed $x$ (Cauchy--Schwarz in exact rational arithmetic); the surviving pairs are tested by the exact integer norm. None has norm $8$.
\end{itemize}
Here a pair $(v,w)\in L_s\times L_s$ is \emph{compatible} if it satisfies the three congruences of Lemma~\ref{lem:paired}, so that it is $\pi(x)$ for some $x\in H$, and, in the $(5,7)$ and $(7,7)$ cases, if the label $(\mu(v),\mu(w))$ computed from $v$ and $w$ by Lemma~\ref{lem:parity} lies in $\mathcal{T}_d$. (Six of the sixteen $(5,7)$ intervals were run without the label condition, which tests more pairs.)
By Lemma~\ref{lem:cover}, a vector of norm $8$ with a non-symmetric profile has a triangle of odd positions with all six labels in the tables. By Lemma~\ref{lem:edge}, two of the vertices have smaller components of the same sign $s$; the corresponding edge, normalised to $(0,d)$, gives a compatible pair of norms $(5,5)$, $(5,7)$, $(7,5)$ or $(7,7)$ with label in $\mathcal{T}_d$. The searches above exclude all of them.
The cases $(7,5)$ reduce to $(5,7)$: the isometry $x\mapsto x'=xC^da^7$ preserves $H$, and since $a^7$ inverts $C$ and commutes with $J$,
\[u^s_0(x')=u^s_d(x)\,a^7,\qquad u^s_d(x')=u^s_0(x)\,a^7,\]
so it exchanges the two endpoints, and the profile becomes $e'_j=e_{d-j}$. If the edge of the triangle was normalised from the vertex $c$ to $c'=c+md$, the pair for $x'$ is the edge from $c'$ to $c$ normalised with the multiplier $-m$, which is again a nonzero square because $-1=12^2$ in $\mathbb{F}_{29}$; its label is in $\mathcal{T}_d$ because all six ordered edges of the triangle are. So $(7,5)$ at $x$ is $(5,7)$ at $x'$, with label in $\mathcal{T}_d$. The same map shows that ordered pairs of blocks $(E_i,E_j)$ with $i<j$ need not be searched. The norm-$7$ data are produced in stages: for each sign, stage $i$ adds the representatives $E_i$ of the long torus orbits not found before ($17{,}920{,}670$, $12{,}770$, $228$ for the positive sign, $17{,}900{,}592$, $34{,}025$, $328$, $3$ for the negative), and the totals $17{,}933{,}668$ and $17{,}934{,}948$ equal $(502{,}142{,}720-16)/28$ and $(502{,}178{,}560-16)/28$, so all long orbits are present. For each sign and $d$, the searched pairs are $(F_5,E_i)$ for all $i$ and $(E_i,E_j)$ for $i\ge j$, where $F_5$ is the full norm-$5$ shell, together with the four $(F_5,F_5)$ cases; for each pair, the completed intervals cover all $24{,}389$ residue classes \comp{n8-coverage}. Each $E_i$ holds one integer representative per long orbit; the search expands it to the $14$ vectors $va^j$, $0\le j<14$, and recovers the sign by testing both $(t,+1)$ and $(-t,-1)$ on the right, where $t=t_0+29t_1+841t_2$ is the key formed by the three residues of Lemma~\ref{lem:paired} and $-t$ negates each residue modulo $29$; since the image has index $29^3$ and the three congruences vanish on it, $A(v)=B(w)$ for the keys is equivalent to compatibility. For $d=1,2$ there are $9$ block pairs for the positive and $14$ for the negative sign, $46$ in all; $41$ were run as one interval, $3$ as two, one as four and one as five, $56$ intervals in all, each a half-open range of keys starting at $0$, adjacent ranges sharing endpoints and the last ending at $24{,}389$. The four $(F_5,F_5)$ cases are run separately. For a block paired with itself, part of the keys is skipped by the exchange of the two endpoints: it maps a compatible pair to a compatible pair with the transposed label, and the tables are closed under transposition, so the pair with the smaller key represents both.
\end{proof}

\begin{remark}
The deduction in Proposition~\ref{prop:n8} that $H$ has no vector of norm $8$ (the passage from $H$ to $L$ is Lemma~\ref{lem:H}), from the computations it cites (Lemmas~\ref{lem:signed}, \ref{lem:parity}, \ref{lem:small}, Proposition~\ref{prop:refl}, Lemma~\ref{lem:edge} and the exchange $(7,5)\mapsto(5,7)$) is checked in Lean~4 with Mathlib in \texttt{lean-audit/Audit/L15.lean}. The computations \comp{pure}, \comp{signed-min}, \comp{signed-four}, \comp{refl-0}, \comp{refl-2}, \comp{triangle-cover}, \comp{n8-55} and \comp{n8-57-77}, and the identities of \comp{matrices}, enter as hypotheses; the theorem uses no axiom beyond those of Lean and Mathlib. The steps between the computations in Propositions~\ref{prop:n2}, \ref{prop:n4} and~\ref{prop:n6} (the constant of Lemma~\ref{lem:avg}, the split $4+4$, the passage from the excluded pairs to $a_j=0$, the cover of the fixed weights) are checked in \texttt{lean-audit/Audit/L15Small.lean}.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:min15}]
Propositions~\ref{prop:n2}, \ref{prop:n4}, \ref{prop:n6} and~\ref{prop:n8}, with the vector of norm $10$.
\end{proof}

\part{Exactly fifteen: automorphism groups and non-isometry}\label{part:exact}

\section{Automorphism groups}\label{sec:aut}
\subsection{One theorem for the fifteen lattices}\label{ssec:aut-layer}

We prove \(\operatorname{Aut}(L) = N_{\operatorname{Aut}L}(S)\) for all fifteen
lattices by one argument (Theorem~\ref{thm:layer} and Corollary~\ref{cor:normal}); Section~\ref{sec:distinct} uses this to show that they
are pairwise non-isometric. The method is Nebe's \cite[\S\S3.2, 6]{Neb13}, as adapted by Sakamoto \cite[App.~A]{Sak26}: with
\(A = \operatorname{Aut}(L)\) and the generalized Fitting subgroup
\(F^{\ast}(A) = F(A)E(A)\), we show that \(F(A)\) centralizes \(S\)
(Lemmas~\ref{lem:odd-primes}, \ref{lem:prime-two}), that \(S \subset E(A)\) (Proposition~\ref{prop:in-layer}), and
that \(E(A)\) is \(S\) or, for type \(W_{b}^{2}\) only, a copy of \(2.\text{Ru}\) (Theorem~\ref{thm:layer}). For types \(W_{a}^{2}\) and \(U_{112}\) the second case is excluded by characters. For type \(W_b^2\) it cannot be, because the two faithful
characters of degree 28 of \(2.\text{Ru}\) restrict to \(\chi\); it is
excluded with the Rudvalis lattice and the
computed centralizers (Proposition~\ref{prop:ru-element}, Corollary~\ref{cor:normal}). What depends on the lattice is collected in three computed inputs: the centralizer \(C_A(S)\), a test on its involutions, and whether the outer automorphism of \(S\) is realized (Table~\ref{tab:aut-inputs}). The step ``\(S\)
acts on each component by inner automorphisms'' is proved without the
Schreier conjecture (step (b) of Proposition~\ref{prop:in-layer}).

\textbf{Dependence.} The argument uses the classification of finite
simple groups explicitly only through the main theorem of Hiss--Malle.
The facts about \(\operatorname{PSL}_{2}(29)\) and \(\text{Ru}\) quoted below (B1--B8),
such as their Schur multipliers, are taken from the literature cited
with them; we have not traced whether their published proofs use the
classification.

\subsection{Setting and inputs}

\textbf{Setting.} In this section \(L\) is a positive definite lattice of
rank 112 (evenness and unimodularity are not used) and
\(A = \operatorname{Aut}(L)\), a finite group acting faithfully on
\(V = L \otimes {\mathbb{Q}}\). Let \(\psi,\psi'\) be the two faithful irreducible characters of degree 14 of \(\operatorname{SL}_{2}(29)\), \(\chi\) the rational-valued
faithful irreducible character of degree 28, and \(\rho,\rho^{\sigma}\) the two faithful irreducible characters of degree 28 with character field \(\mathbb{Q}(\sqrt5)\) (G1 below). A subgroup
\(S' \subset A\) with \(S' \cong \operatorname{SL}_{2}(29)\) is \emph{of
type} \(W_{a}^{2}\), \(W_{b}^{2}\) or \(U_{112}\) if the character of \(V \otimes {\mathbb{C}}\)
restricted to \(S'\) is \(4\psi+4\psi'\), \(4\chi\) or \(2\rho+2\rho^{\sigma}\); each of these characters is invariant under
\(\operatorname{Aut}(\operatorname{SL}_{2}(29))\), so the type does not depend on the
isomorphism \(S' \cong \operatorname{SL}_{2}(29)\). We assume that the
given \(S \subset A\) has one of the three types, and let \(W\) be the corresponding simple \(\mathbb{Q}S\)-module: \(W_a = L_{56}\otimes\mathbb{Q}\) of dimension 56 (\S\ref{ssec:l01-nebe}), \(W_b = B_0\otimes\mathbb{Q}\) of dimension 56 (Lemma~\ref{lem:wb-inputs}(2), (4), (6)), or \(V\) itself (Lemma~\ref{lem:u112-algebra}). For the fifteen lattices the type is that of Section~\ref{sec:modules}. In Lemmas~\ref{lem:subgroup}--\ref{lem:prime-two} and Proposition~\ref{prop:in-layer}, \(S'\) is any subgroup of \(A\) of the same type as \(S\).

\textbf{Finite facts.} All were computed with GAP 4 and the character
table library CTblLib; the programs are listed in Section~\ref{sec:computations}.

{\def\LTcaptype{} 
\begin{longtable}[]{@{}>{\raggedright\arraybackslash}p{0.05\linewidth}>{\raggedright\arraybackslash}p{0.60\linewidth}>{\raggedright\arraybackslash}p{0.28\linewidth}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
fact & statement & source \\
G1 & \(\operatorname{SL}_{2}(29)\) has 7 faithful irreducible characters
of degree 28, exactly one rational-valued (\(\chi\)); \(\chi\) has
Frobenius--Schur indicator \(- 1\); \(\chi\) restricted to a subgroup of
order 29 does not contain the trivial character (it takes the value
\(- 1\) on both classes of elements of order 29); the smallest degree of
a non-trivial irreducible character of \(\operatorname{SL}_{2}(29)\) is
14; \(\psi,\psi'\) have character field \(\mathbb{Q}(\sqrt{29})\) and \(\rho,\rho^{\sigma}\) character field \(\mathbb{Q}(\sqrt5)\) and indicator \(-1\); none of \(\psi,\psi',\rho,\rho^{\sigma}\) contains the trivial character on a subgroup of order 29 & \comp{\texttt{check/gap/group-facts.g}}, \comp{normalizer} \\
G2 & the faithful irreducible characters of \(2.\text{Ru}\) of degree
\(\leq 250\) are \(28_{a},28_{b}\), complex conjugate, with character
field \({\mathbb{Q}}(i)\); there are 6 possible class fusions
\(2.L_{2}(29) \rightarrow 2.\text{Ru}\), and in each of them \(28_{a}\)
and \(28_{b}\) restrict to \(\chi\) & \comp{\texttt{verification/classification/check/gap/atlas-facts.g}} \\
F1 & the proper subgroups of \(\operatorname{PSL}_{2}(29)\) of index
\(\leq 112\) are \(29:14\) (index 30) and \(29:7\) (index 60), one class
each & \comp{\texttt{check/gap/group-facts.g}} \\
F2 & every proper subgroup of \(\operatorname{SL}_{2}(29)\) has index
\(\geq 30\) & same script \\
F3 & the preimages in \(\operatorname{SL}_{2}(29)\) of \(29:14\) and
\(29:7\) (orders 812 and 406) have irreducible character degrees
\(\{ 1,14 \}\) and \(\{ 1,7 \}\) & same script \\
F4 & for each of the six involutions \(c\neq\pm1\) of \(C_A(S)\), \(A=\Aut(\Lat{1})\), the matrix \(\frac{1-c}{2}g+\frac{1+c}{2}\) does not preserve \(\Lat{1}\) for a generator \(g\) of \(S\); likewise for the two such involutions for \(\Lat{2}\) and for \(\Lat{3},\dots,\Lat{6}\) & \comp{\texttt{code/normalizer.py}}; also \comp{aut\_diagonal} \\
F5 & \(|\operatorname{SL}_{2}(59)|/|\operatorname{SL}_{2}(29)| = 59/7\)
and
\(|\operatorname{SL}_{2}(173)|/|\operatorname{SL}_{2}(29)| = 7439/35\)
are not integers & \comp{\texttt{check/gap/group-facts.g}} \\
F6 & Let \(\mathcal{T}\) be the set of simple groups consisting of the
simple quotients of the groups in the rows of degree \(\leq 112\) of
Hiss--Malle's Table 3 (78 entries) together with \(L_{3}(3)\) from the
corrigenda, \(A_{5},\ldots,A_{28}\), and \(L_{2}(q)\) for
\(4 \leq q \leq 225\). For \(T \in \mathcal{T}\) with \(29 \nmid |T|\)
and every prime \(p\), \(|T|_{p} = p^{a_{p}}\) satisfies
\(a_{p} < \text{ ord}_{29}(p)\), except \(T = U_{8}(2)\), \(p = 2\),
where \(a_{2} = 28 = \text{ ord}_{29}(2)\). The groups in
\(\mathcal{T}\) of order divisible by 29 are \(\text{Ru}\), \(J_{4}\),
\(L_{2}(29)\), \(L_{2}(59)\), \(L_{2}(173)\) & computed by
\comp{\texttt{verification/classification/check/gap/simple-group-orders.g}} (150 entries, with repetitions such as \(A_5\cong L_2(4)\cong L_2(5)\) and \(A_6\cong L_2(9)\), which do not matter for the test) \\
F7 & \(|\operatorname{Out}(L_{2}(q))| = 2\) for \(q = 29,59,173\) &
\comp{\texttt{check/gap/group-facts.g}} \\
F8 & in \(\text{Ru}\) a Sylow 29-subgroup has centralizer of order 29 and normalizer of order
406 & \comp{\texttt{verification/classification/check/gap/atlas-facts.g}},
\comp{\texttt{verification/classification/check/gap/ru-order-29.g}} \\
F9 & a Sylow 2-subgroup of \(\text{SU}_{4}(2)\) is not abelian &
\comp{\texttt{check/gap/group-facts.g}} \\
F10 & the non-trivial irreducible characters of \(\text{Ru}\) have
degree \(\geq 378\) & CTblLib;
\comp{\texttt{verification/classification/check/gap/simple-group-orders.g}} \\
\end{longtable}
}

\textbf{Hiss--Malle.} We use, from G. Hiss, G. Malle,
\emph{Low-dimensional representations of quasi-simple groups}, LMS J.
Comput. Math. 4 (2001) 22--63 \cite{HM01}, and its \emph{Corrigenda}, LMS
J. Comput. Math. 5 (2002) 95--126 \cite{HM02}, exactly the following;
page numbers are journal pages, checked in the source.

\begin{itemize}
\item
  (HM-a) \cite[Thm. 1, p. 22]{HM01}: if \(G\) is quasi-simple and \(X\)
  an absolutely irreducible faithful representation of \(G\) of degree
  \(\leq 250\) over a field whose characteristic is not the defining
  characteristic when \(G\) is of Lie type, then
  \(( G,\deg X )\) occurs in Table 2 or Table 3.
  Characteristic 0 is always allowed. Its proof uses the classification
  of finite simple groups.
\item
  (HM-b) \cite[Table 2, p. 31; \S{}6, p. 30]{HM01}: Table 2 contains
  \(A_{n}\) (degrees \(n - 2\), \(n - 1\); no covering groups of
  \(A_{n}\)) and \(L_{2}(q)\), \(2.L_{2}(q)\) (degrees \((q \mp 1)/2\),
  \(q - 1\), \(q\), \(q + 1\)). These generic rows were omitted from
  Table 3 for \(A_{n}\), \(n \geq 14\), and for \(L_{2}(q)\),
  \(q \neq 9\); Table 3 still has other rows for
  \(A_{14},\ldots,A_{17}\) and contains the covering groups \(2.A_{n}\).
\item
  (HM-c) \cite[Table 3, pp. 32--60, rows of degree \(\leq 112\) on
  pp. 32--49]{HM01}, with \cite[Table 1, p. 95]{HM02} (missing
  representations; of degree \(\leq 112\) only those of \(L_{3}(3)\))
  and \cite[Table 2, pp. 96--126]{HM02} (the corrected complete table;
  for degree \(\leq 112\) it differs from HM01 Table 3 only by the nine
  rows of \(L_{3}(3)\)). The rows whose group has order divisible by 29
  are: \(\text{Ru}\), degree 28, characteristic 2 only \cite[p. 37]{HM01};
  \(2.\text{Ru}\), degree 28, all characteristics \(\neq 2\) including
  0, character field \({\mathbb{Q}}(i)\) \cite[p. 38]{HM01}, \cite[p. 102]{HM02};
  \(J_{4}\), degree 112, characteristic 2 only \cite[p. 49]{HM01}. These
  are all rows with simple quotient \(\text{Ru}\) or \(J_{4}\); the
  groups \(2.A_{n}\) in rows of degree \(\leq 112\) have \(n \leq 15\).
\end{itemize}

Note that Table 2 of the corrigenda \cite{HM02} plays the role of Table 3
of \cite{HM01}; ``Table 2'' and ``Table 3'' below always mean the tables
of \cite{HM01}, Table 3 being read with the corrections of \cite[Tables 1, 2]{HM02} as in (HM-c). Among its rows of degree \(\leq 112\) only \(\text{Ru}\), \(2.\text{Ru}\) and
\(J_{4}\) have order divisible by 29; Table 2 contains in addition
\(L_{2}(29)\), \(L_{2}(59)\), \(L_{2}(173)\), their double covers and
\(A_{n}\), \(n \geq 29\), which are treated separately below. Section~\ref{sec:distinct}
uses these tables only through this section.

\textbf{Textbook facts.} The following standard results are used without
proof.

\begin{itemize}
\item
  (B1) \emph{Generalized Fitting subgroup} \cite[\S 31]{Asc00}.
  \(F(A) = \prod_{p}O_{p}(A)\); \(E(A)\) is the product of the
  components (subnormal quasi-simple subgroups), which commute pairwise
  and are permuted by conjugation in \(A\); \(E(A)\) is characteristic;
  \([ F(A),E(A) ] = 1\); and
  \(C_{A}\left( F^{\ast}(A) \right) \subset F^{\ast}(A)\) for
  \(F^{\ast}(A) = F(A)E(A)\) (Bender).
\item
  (B2) \emph{Thompson's critical subgroup} \cite[Ch.~5]{Gor68}. A finite \(p\)-group \(P\)
  has a characteristic subgroup \(C\) of class \(\leq 2\) such that
  every automorphism of \(P\) of order prime to \(p\) that is trivial on
  \(C\) is trivial.
\item
  (B3) \emph{Burnside} \cite[Ch.~5]{Gor68}. An automorphism of a \(p\)-group of order prime
  to \(p\) that is trivial on the Frattini quotient is trivial.
\item
  (B4) \emph{Roquette} \cite[Ch.~10]{Isa76}. For \(p\) odd, the irreducible characters of a
  \(p\)-group have Schur index 1 over \(\mathbb{Q}\).
\item
  (B5) \emph{Representations} \cite[Ch.~6, 10]{Isa76}, \cite{CR81}. Clifford's theorem (a group permutes the
  isotypic components of the restriction to a normal subgroup); the
  complex irreducible representations of a central product are the
  tensor products of irreducible representations of the factors; the
  complex constituents of a simple \({\mathbb{Q}}G\)-module are the
  Galois conjugates of one absolutely irreducible character \(\varphi\),
  each with multiplicity the Schur index \(m\), and \(\varphi\) is
  realized over a field of degree \(m\) over \({\mathbb{Q}}(\varphi)\)
  (a splitting field of the corresponding simple component of
  \({\mathbb{Q}}G\)); in a tensor product over a central product the
  shared centre acts by the same scalar on both factors; Frobenius
  reciprocity; Schur's lemma.
\item
  (B6) \cite{ATLAS}. The normal subgroups of \(\operatorname{SL}_{2}(29)\) are \(1\),
  \(\{ \pm 1 \}\), \(\operatorname{SL}_{2}(29)\), and
  \(\operatorname{SL}_{2}(29)\) is perfect; a non-abelian simple group
  has order \(\geq 60\); \(\operatorname{Out}(A_{n})\) has order 2 for
  \(n \geq 7\).
\item
  (B7) \emph{Schur multipliers} \cite{ATLAS}. The Schur multipliers of
  \(\operatorname{PSL}_{2}(29)\) and of \(\text{Ru}\) have order 2.
\item
  (B8) \cite{CR81}, \cite[Part III]{Ser77}. For a prime \(p \nmid |G|\), \({\mathbb{F}}_{p}G\) is semisimple,
  reduction modulo \(p\) of a \(G\)-lattice preserves the (Brauer)
  character, and distinct absolutely irreducible characters reduce to
  distinct absolutely irreducible Brauer characters.
\end{itemize}

\begin{lemma}[a subgroup of the given type]\label{lem:subgroup} Let
\(S' \subset A\) be of the same type as \(S\).

\begin{enumerate}
\item
  \(- 1 \in S'\) acts on \(V\) as \(- 1\); in particular it is the
  central element \(- 1_{V}\) of \(A\), the same for every such \(S'\).
\item
  Every simple \(\mathbb{Q}S'\)-submodule of \(V\) is isomorphic to \(W\) (pulled back to \(S'\)); so every \(S'\)-submodule of \(V\) has
  dimension 0, 56 or 112, and for type \(U_{112}\) dimension 0 or 112.
\item
  No constituent of \(W\otimes\mathbb{C}\) contains the trivial character on a subgroup of order 29 of \(S'\).
\item
  \(S'\) is perfect and is generated by its elements of order 29.
\end{enumerate}

\end{lemma}

\begin{proof} (1) The constituents of \(W\otimes\mathbb{C}\) are faithful, so
\(-1\) acts on \(V \otimes {\mathbb{C}}\) as
\(- 1\). (2) Pull \(W\) back to \(S'\) along any isomorphism
\(S' \cong \operatorname{SL}_{2}(29)\) (its character does not
depend on it). Every simple \({\mathbb{Q}}S'\)-submodule \(U\) of \(V\)
has a complex constituent in common with \(W\otimes\mathbb{C}\), so
\(\operatorname{Hom}_{{\mathbb{C}}S'}( U \otimes {\mathbb{C}},W \otimes {\mathbb{C}} ) \neq 0\),
hence
\(\operatorname{Hom}_{{\mathbb{Q}}S'}( U,W ) \neq 0\) and
\(U \cong W\), as \(W\) is simple. So every submodule is a sum of copies of \(W\). (3) is G1. (4) By
(B6), the subgroup generated by the elements of order 29, being normal
and of order divisible by 29, is \(S'\).

\end{proof}

\subsection{Normal subgroups and the Fitting subgroup}

In this section and the next, \(S'\) is any subgroup of \(A\) of the type of \(S\) (possibly \(S\)); nothing about \(C_{A}(S')\) is used.

\begin{lemma}[at most two isotypic components]\label{lem:two-components} Let \(N\) be
a normal subgroup of \(A\) and \(V_{1},\ldots,V_{b}\) the isotypic
components of the \({\mathbb{Q}}N\)-module \(V\). Then \(S'\) preserves
each \(V_{i}\), \(\dim V_{i} \in \{ 56,112 \}\), and
\(b \leq 2\); for type \(U_{112}\), \(b = 1\).

\end{lemma}

\begin{proof} \(A\) permutes the \(V_{i}\) (B5), hence so does
\(S'\), and since \(- 1 \in S'\) is scalar (Lemma~\ref{lem:subgroup}(1)) the action
factors through \(\operatorname{PSL}_{2}(29)\). Suppose it is
non-trivial and take a non-trivial orbit. The stabilizer of a point is a
proper subgroup of \(\operatorname{PSL}_{2}(29)\) of index
\(\leq b \leq 112\), so of index 30 or 60 (F1); let \(H \subset S'\) be
its preimage (order 812 or 406). The orbit has at least 30 members, all
of the same dimension, so each has dimension \(\leq 3\). Choosing
\(V_{1}\) in the orbit, the sum \(V'\) of the orbit is an
\(S'\)-submodule isomorphic to \(\operatorname{Ind}_{H}^{S'}\theta\),
\(\theta = V_{1}\) as \({\mathbb{Q}}H\)-module. By F3 the irreducible
characters of \(H\) have degree 1 or \(\geq 7\), so
\(\theta \otimes {\mathbb{C}}\) is a sum of linear characters. The
subgroup \(U\) of order 29 of \(H\) is normal with a complement acting
non-trivially on it, so
\(U = \lbrack H,U\rbrack \subset \lbrack H,H\rbrack\) and
\(\theta|_{U}\) is trivial. On the other hand
\(V' \otimes {\mathbb{C}}\) is a non-zero part of
\(V \otimes {\mathbb{C}}|_{S'}\), so it contains a constituent \(\varphi\) of \(W\otimes\mathbb{C}\), and
by Frobenius reciprocity
\(\langle\theta,\varphi|_{H}\rangle = \langle\operatorname{Ind}_{H}^{S'}\theta,\varphi\rangle > 0\).
A common constituent of \(\theta\) and \(\varphi|_{H}\) would make
\(\varphi|_{U}\) contain the trivial character, contradicting Lemma~\ref{lem:subgroup}(3).
So \(S'\) fixes every \(V_{i}\); each \(V_{i}\) is a non-zero
\(S'\)-submodule, so \(\dim V_{i} \in \{ 56,112 \}\) by Lemma~\ref{lem:subgroup}(2), and \(b \leq 2\); for type \(U_{112}\), \(b = 1\).

\end{proof}

\begin{lemma}[odd primes]\label{lem:odd-primes} Let \(p\) be odd and \(P\) a
normal \(p\)-subgroup of \(A\). Then \(S'\) centralizes \(P\).

\end{lemma}

\begin{proof} Apply Lemma~\ref{lem:two-components} to \(N = P\):
\(V = V_{1} \oplus \cdots \oplus V_{b}\) (\(b \leq 2\)),
\(V_{j} \cong U_{j}^{m_{j}}\) with \(U_{j}\) a simple
\({\mathbb{Q}}P\)-module; let \(K_{j}\) be the kernel of \(P\) on
\(V_{j}\), so \(\bigcap_{j \leq b} K_{j} = 1\). \(\dim U_{j}\) divides
\(\dim V_{j} \in \{ 56,112 \}\), hence divides 112. Suppose
\(P/K_{j} \neq 1\). A constituent \(\varphi\) of
\(U_{j} \otimes {\mathbb{C}}\) is a faithful irreducible character of
\(P/K_{j}\) (Galois conjugates have the same kernel), with Schur index 1
(B4), so
\(\dim U_{j} = [ {\mathbb{Q}}(\varphi):{\mathbb{Q}} ]\varphi(1)\).
The centre of \(P/K_{j}\) is cyclic of order \(p^{f}\), \(f \geq 1\),
acting through a faithful linear character, so
\({\mathbb{Q}}(\varphi) \supset {\mathbb{Q}}(\zeta_{p^{f}})\) and
\((p - 1)p^{f - 1}\varphi(1)\) divides \(112 = 2^{4} \cdot 7\), with
\(\varphi(1)\) a power of \(p\). If \(p = 7\) then \(6 \mid 112\), which
is false; so \(p \neq 7\), \(f = 1\), \(\varphi(1) = 1\) and
\(p - 1 \mid 112\): \(p \in \{ 3,5,17,29,113 \}\). Then
\(\varphi\) is a faithful linear character, \(P/K_{j}\) is cyclic of
order \(p\), and \(P\) embeds in \(C_{p} \times C_{p}\).

If \(p \neq 29\): \(|\operatorname{Aut}(P)|\) divides
\(|\operatorname{GL}_{2}(p)| = \left( p^{2} - 1 \right)\left( p^{2} - p \right)\),
which is prime to 29 for \(p = 3,5,17,113\); so the elements of order 29
of \(S'\) act trivially on \(P\), and so does \(S'\) (Lemma~\ref{lem:subgroup}(4)). If
\(p = 29\): for \(P\) cyclic, \(\operatorname{Aut}(P)\) is abelian and
the perfect group \(S'\) acts trivially; for \(P \cong C_{29}^{2}\) we
have \(b = 2\) and \(|K_{1}| = |K_{2}| = 29\), \(S'\) preserves
\(V_{1},V_{2}\) (Lemma~\ref{lem:two-components}) and hence \(K_{1},K_{2}\), so its image in
\(\operatorname{Aut}(P) = \operatorname{GL}_{2}(29)\) fixes two distinct
lines and is abelian, hence trivial.

\end{proof}

\begin{lemma}[the prime 2]\label{lem:prime-two} \(S'\) centralizes \(O_{2}(A)\).

\end{lemma}

\begin{proof} By Lemma~\ref{lem:subgroup}(4) it suffices to show that an
element \(y \in S'\) of order 29 centralizes \(P = O_{2}(A)\). Let \(C\)
be a critical subgroup of \(P\) (B2). \(C\) is characteristic in \(P\),
hence normal in \(A\); by Lemma~\ref{lem:two-components}, \(V|_{C}\) has isotypic components
\(V_{1}\) (and \(V_{2}\)), preserved by \(y\). Let \(K_{j}\) be the
kernel of \(C\) on \(V_{j}\) (\(\bigcap_{j \leq b} K_{j} = 1\)) and
\(Q_{j} = C/K_{j}\), on which \(y\) acts. A constituent \(\varphi\) of
\(V_{j} \otimes {\mathbb{C}}\) is a faithful irreducible character of
\(Q_{j}\) with \(\varphi(1) \leq 112\).

\emph{Class-2 lemma.} If \(Q\) has class \(\leq 2\) and \(\varphi\) is a
faithful irreducible character of \(Q\), then
\({\varphi(1)}^{2} = |Q:Z(Q)|\). Indeed, for \(g \notin Z(Q)\) choose
\(h\) with \(z = \lbrack g,h\rbrack \neq 1\);
\(z \in \lbrack Q,Q\rbrack \subset Z(Q)\) acts as a scalar
\(\lambda(z) \neq 1\), and
\(\varphi(g) = \varphi(h^{- 1}gh) = \varphi(gz) = \lambda(z)\varphi(g)\),
so \(\varphi(g) = 0\); the orthogonality relation
\(\sum_{g}|\varphi(g)|^{2} = |Q|\) then gives
\({\varphi(1)}^{2}|Z(Q)| = |Q|\).

Hence \(|Q_{j}:Z( Q_{j} )| \leq 112^{2} < 2^{14}\), and
\(Z( Q_{j} )\) is cyclic (it acts faithfully by scalars).
\(y\) acts trivially on \(Z( Q_{j} )\), since the
automorphism group of a cyclic 2-group is a 2-group. If \(y\) acted
non-trivially on the abelian 2-group \(Q_{j}/Z( Q_{j} )\), it
would act non-trivially on its Frattini quotient (B3), an
\({\mathbb{F}}_{2}\)-space of dimension \(\leq 13\); but the non-trivial
irreducible
\({\mathbb{F}}_{2}[ C_{29} ]\)-modules have
dimension \(\text{ord}_{29}(2) = 28\). So \(y\) is trivial on
\(Q_{j}/Z( Q_{j} )\). Write \(x^{y} = x\zeta(x)\) with
\(\zeta:Q_{j} \rightarrow Z( Q_{j} )\); \(\zeta\) is a
homomorphism with values fixed by \(y\), so
\(x = x^{y^{29}} = x{\zeta(x)}^{29}\) and \(\zeta = 1\)
(\(Z( Q_{j} )\) is a 2-group). So
\(\lbrack C,y\rbrack \subset \bigcap_{j \leq b} K_{j} = 1\), and by (B2) \(y\)
centralizes \(P\).

\end{proof}

By Lemmas~\ref{lem:odd-primes} and~\ref{lem:prime-two}, \(F(A) = \prod_{p}O_{p}(A)\) is centralized by
\(S'\).

\subsection{The layer contains every subgroup of the given type}

\begin{proposition}[\(S' \subset E(A)\)]\label{prop:in-layer} Let
\(E(A) = Q_{1}\cdots Q_{r}\) be the product of the components. Then
\(S'\) normalizes each \(Q_{i}\) and acts on it by inner automorphisms,
and \(S' \subset E(A)\).

\end{proposition}

\begin{proof} \textbf{(a) \(S'\) normalizes each \(Q_{i}\).} By
Lemma~\ref{lem:two-components} for \(N = E(A)\), \(V|_{E(A)}\) has at most two isotypic
components; the complex constituents of the \(j\)-th are Galois
conjugates of an irreducible \(X_{j} = \bigotimes_{i}X_{j,i}\),
\(X_{j,i}\) irreducible representations of \(Q_{i}\) (B5). As \(E(A)\)
acts faithfully, each \(Q_{i}\) has some non-trivial \(X_{j,i}\). A
non-trivial irreducible representation of a perfect group has degree
\(\geq 2\), and \(2^{7} > 112\), so for each \(j\) at most 6 of the
\(X_{j,i}\) are non-trivial; hence \(r \leq 12\). \(S'\) permutes the
components, and its non-trivial orbits have length \(\geq 30\) (F2); so
\(S'\) normalizes each \(Q_{i}\).

\textbf{(b) \(S'\) acts on each \(Q_{i}\) by inner automorphisms.} The Schreier conjecture is not used. By
Lemma~\ref{lem:subgroup}(4) it suffices to treat an element \(y \in S'\) of order 29.

(b0) \emph{Reduction to \(T_{i} = Q_{i}/Z( Q_{i} )\).} If an
automorphism \(\alpha\) of a quasi-simple group \(Q\) induces an inner
automorphism \(\text{inn}\left( \overline{q} \right)\) of \(Q/Z(Q)\),
then \(\beta = {\text{ inn}(q)}^{- 1}\alpha\) is trivial on \(Q/Z(Q)\),
\(x \mapsto x^{- 1}\beta(x)\) is a homomorphism \(Q \rightarrow Z(Q)\),
trivial as \(Q\) is perfect, and \(\alpha = \text{ inn}(q)\). The image
of \(y\) in \(\operatorname{Out}(T_{i})\) has order 1 or 29, so it
suffices that \(29 \nmid |\operatorname{Out}(T_{i})|\).

(b1) \emph{Candidates for \(T_{i}\).} Take \(j\) with \(X = X_{j,i}\)
non-trivial. Then \(\ker X\) is a proper, hence central, normal subgroup
of \(Q_{i}\), \(Q_{i}/\ker X\) is quasi-simple with simple quotient
\(T_{i}\), and \(X\) is a faithful absolutely irreducible representation
of it of degree \(\leq 112\) in characteristic 0. By (HM-a),
\(Q_{i}/\ker X\) occurs in Table 2 or Table 3, so by (HM-b), (HM-c):
\(T_{i} = A_{n}\) with \(n \leq 114\) (degree \(\geq n - 2\)), or
\(T_{i} = L_{2}(q)\) with \((q - 1)/2 \leq 112\), i.e. \(q \leq 225\),
or \(T_{i}\) is the simple quotient of a group in a row of Table 3 of
degree \(\leq 112\), or \(T_{i} = L_{3}(3)\) \cite{HM02}. In all cases
\(T_{i} \in \mathcal{T}\) (F6) or \(T_{i} = A_{n}\) with
\(29 \leq n \leq 114\).

(b2) \emph{\(29 \nmid |T_{i}|\).} Let \(T\) be a group with
\(29 \nmid |T|\) and \(\alpha\) an automorphism of order 29. For each
prime \(p\) the number of Sylow \(p\)-subgroups divides \(|T|\), so is
prime to 29, and \(\alpha\) fixes one of them, \(P_{p}\); the \(P_{p}\)
generate \(T\). If \(\alpha \neq 1\), it acts non-trivially on some
\(P_{p}\), hence on its Frattini quotient
\({\mathbb{F}}_{p}^{d( P_{p} )}\) (B3), so
\(d( P_{p} ) \geq \text{ ord}_{29}(p)\); and
\(d( P_{p} ) \leq a_{p}\) with equality only if \(P_{p}\) is
elementary abelian. By F6 this is impossible for \(T \in \mathcal{T}\),
\(29 \nmid |T|\), except possibly for \(T = U_{8}(2)\), \(p = 2\). But
\(U_{8}(2) = \text{ SU}_{8}(2)\) (\(\gcd(8,3) = 1\)) contains
\(\text{SU}_{4}(2)\), whose Sylow 2-subgroup is not abelian (F9); so a
Sylow 2-subgroup of \(U_{8}(2)\) is not elementary abelian. Hence
\(29 \nmid |\operatorname{Aut}(T_{i})|\).

(b3) \emph{\(29~|~|T_{i}|\).} Then \(T_{i}\) is \(A_{n}\)
(\(29 \leq n \leq 114\)), with \(|\operatorname{Out}(A_{n})| = 2\) (B6);
or \(L_{2}(29)\), \(L_{2}(59)\), \(L_{2}(173)\), with
\(|\operatorname{Out}| = 2\) (F7); or, by F6 and (HM-c), \(\text{Ru}\)
or \(J_{4}\). \(J_{4}\) is excluded: its only row of degree \(\leq 112\)
is in characteristic 2 (HM-c). So only \(T_{i} = \text{ Ru}\) remains.

(b4) \emph{\(T_{i} = \text{ Ru}\).} \(Q_{i}\) is a perfect central
extension of \(\text{Ru}\), so \(Q_{i} \cong \text{ Ru}\) or
\(2.\text{Ru}\) (B7). The non-trivial \(X\) has degree
\(\leq 112 < 378\), so does not factor through \(\text{Ru}\) (F10):
\(Q_{i} \cong 2.\text{Ru}\) and \(X\) is faithful with character
\(28_{a}\) or \(28_{b}\) (G2). Suppose \(y\) acts on \(Q_{i}\) by an
outer automorphism.

\begin{enumerate}
\item
  \(y\) permutes the two faithful irreducible characters of degree
  \(\leq 112\) (G2); having odd order, it fixes them. So
  \(X \circ \text{ inn}(y) \cong X\): there is
  \(g \in \operatorname{GL}_{28}({\mathbb{C}})\), unique up to a scalar,
  with \(gX(q)g^{- 1} = X\left( yqy^{- 1} \right)\) for all
  \(q \in Q_{i}\).
\item
  The number of Sylow 29-subgroups of \(Q_{i}\) is
  \(\equiv 1\operatorname{mod}29\), so \(y\) normalizes one of them,
  \(P_{0}\) (of order 29), and centralizes it
  (\(|\operatorname{Aut}(P_{0})| = 28\)). Let \(Z\) be the centre of
  \(Q_{i}\), of order 2. In \(\text{Ru}\) a subgroup of order 29 has
  centralizer of order 29 and normalizer of order 406 (F8). Its preimage
  of order 58 has \(P_{0}\) as its unique Sylow 29-subgroup, so
  \(\widetilde{N} = N_{Q_{i}}( P_{0} )\) has order 812 and
  \(\widetilde{C} = C_{Q_{i}}( P_{0} ) = P_{0} \times Z\)
  has order 58; the conjugation action embeds \(\widetilde{N}/\widetilde{C}\)
  in \(\operatorname{Aut}(P_{0}) \cong C_{28}\) as its subgroup of
  order 14. Choose \(t \in \widetilde{N}\) whose image generates it;
  then \(\widetilde{N} = \langle P_{0},Z,t\rangle\), and \(t\) acts on
  \(P_{0}\) as \(x \mapsto x^{a}\) with \(a \neq 1\). \(y\) normalizes
  \(\widetilde{N}\) and acts trivially on \(\widetilde{N}/P_{0}\), a
  group of order 28 (29 does not divide \(28!\)), so
  \(yty^{- 1} = tu\) with \(u \in P_{0}\). As
  \(x \mapsto t^{- 1}xtx^{- 1}\) is a bijection of \(P_{0}\), there is
  \(p \in P_{0}\) such that \(y_{1} = p^{- 1}y\) commutes with \(t\).
  Then \(y_{1}\) centralizes \(\widetilde{N} = \langle P_{0},Z,t\rangle\),
  \(y_{1}^{29} = p^{- 29}y^{29} = 1\) (\(y\) and \(p\) commute), and
  \(y_{1}\) induces the same outer class as \(y\).
\item
  Let \(g_{1}\) realize \(y_{1}\) as in step 1; it commutes with
  \(X( \widetilde{N} )\). The character of \(X\) has values
  in \({\mathbb{Q}}(i)\) (G2), and on \(P_{0}\) also in
  \({\mathbb{Q}}(\zeta_{29})\), whose quadratic subfield
  \({\mathbb{Q}}(\sqrt{29})\) is real; so its values on \(P_{0}\) are
  rational, and the 28 non-trivial characters of \(P_{0}\), which are
  Galois conjugate, occur in \(X|_{P_{0}}\) with the same multiplicity
  \(m'\). From \(28 = m_{0} + 28m'\) and \(m' \geq 1\) (\(X\) is
  faithful), each non-trivial character of \(P_{0}\) occurs exactly
  once: \(X(P_{0})\) has 28 distinct eigenlines. \(X(t)\) permutes them
  as \(t\) permutes the characters of \(P_{0}\), freely by a group of
  order 14, so in two orbits of 14. \(g_{1}\) commutes with
  \(X(P_{0})\), so preserves each eigenline, and with \(X(t)\), so its
  eigenvalue is constant on each orbit:
  \(g_{1} = \text{ diag}( aI_{14},bI_{14} )\) in this
  decomposition. If \(a = b\),
  \(X\left( y_{1}qy_{1}^{- 1} \right) = X(q)\) for all \(q\), so
  \(y_{1}\) centralizes \(Q_{i}\) (\(X\) is faithful) and \(y = py_{1}\)
  is inner, a contradiction. So \(\omega = b/a \neq 1\); \(g_{1}^{29}\)
  realizes \(y_{1}^{29} = 1\), so it is a scalar, and \(\omega\) is a
  primitive 29-th root of unity.
\item
  The simple \({\mathbb{Q}}Q_{i}\)-submodules of \(V\) containing \(X\)
  have dimension
  \(m \cdot [ {\mathbb{Q}}(i):{\mathbb{Q}} ] \cdot 28 \leq 112\),
  \(m\) the Schur index, so \(m \leq 2\), and there is a splitting field
  \(F \supset {\mathbb{Q}}(i)\) with
  \([ F:{\mathbb{Q}}(i) ] = m\) (B5). Realize
  \(X\) over \(F\). The intertwiners from \(X\) to
  \(X \circ \text{ inn}( y_{1} )\) form a space of dimension
  1 over \(F\) (its dimension over \(\mathbb{C}\) is 1), so \(g_{1}\)
  may be taken in \(\operatorname{GL}_{28}(F)\). Its eigenvalues are
  \(\lambda\) and \(\lambda\omega\) (14 times each), the roots of a
  polynomial over \(F\), so the Galois group over \(F\) permutes
  \(\{ \lambda,\lambda\omega \}\) and
  \([ F(\lambda,\lambda\omega):F ] \leq 2\); in
  particular \([ F(\omega):F ] \leq 2\). But
  \(\lbrack F:{\mathbb{Q}}\rbrack \leq 4\) and
  \([ {\mathbb{Q}}(\omega):{\mathbb{Q}} ] = 28\),
  so \([ F(\omega):F ] \geq 7\). Contradiction.
\end{enumerate}

\textbf{(b5) \(S' \subset E(A)\).} By (b), for \(s \in S'\) there are
\(q_{i} \in Q_{i}\) acting on \(Q_{i}\) as \(s\) does, and
\(e = \prod_{i}q_{i} \in E(A)\) acts on \(E(A)\) as \(s\) does (the
components commute). So \(S'E(A) = E(A)T\) with
\(T = S'E(A) \cap C_{A}( E(A) )\), and
\(T/Z( E(A) ) \cong S'E(A)/E(A)\) is a quotient of \(S'\),
hence perfect. \(S'\) centralizes \(F(A)\) (Lemma~\ref{lem:odd-primes}, \ref{lem:prime-two}), and so
does \(E(A)\) (B1); so
\(T \subset C_{A}\left( F^{\ast}(A) \right) \subset F^{\ast}(A)\)
(B1), and since \(T\) centralizes \(F(A)\) and \(E(A)\),
\(T \subset Z\left( F^{\ast}(A) \right)\) is abelian. Perfect and
abelian: \(T = Z( E(A) )\), so \(S' \subset E(A)\).

\end{proof}

\subsection{\texorpdfstring{The layer for the given
\(S\)}{The layer for the given S}}

\begin{theorem}\label{thm:layer} In the setting of this part, assume moreover:

\begin{itemize}
\item
  (H1) \(|C_{A}(S)| < 60\);
\item
  (H2) for every involution \(c \in C_{A}(S)\) with \(c \neq \pm 1\),
  putting \(P_{\pm} = (1 \pm c)/2\), there is \(g \in S\) such that
  \(P_{-}g + P_{+}\) does not preserve \(L\).
\end{itemize}

Then either \(E(A) = S\), or \(S\) has type \(W_b^2\) and \(E(A) \cong 2.\text{Ru}\) with
\(S \subset E(A)\) and
\(Z( E(A) ) = \{ \pm 1 \}\). For type \(U_{112}\), (H2) is not needed.

\end{theorem}

\begin{proof} By Proposition~\ref{prop:in-layer} for \(S' = S\),
\(S \subset E(A)\) and \(S\) normalizes each component.

\textbf{(c) \(S\) lies in one component.} Let \(I\) be the set of \(i\)
for which the projection of \(S\) to \(Q_{i}/Z( Q_{i} )\) is
non-trivial. For \(i \in I\) the image \({\overline{S}}_{i}\) is
\(\operatorname{PSL}_{2}(29)\): it is a non-trivial quotient of \(S\),
and \(-1_V\) lies in \(Z(E(A))\), hence maps into \(Z(Q_{i})\). Let
\(H\) be the preimage of \({\overline{S}}_{i}\) in \(Q_{i}\) and
\(H_{i} = [H,H]\). As \(\operatorname{PSL}_{2}(29)\) is perfect,
\(H = H_{i}(H \cap Z(Q_{i}))\), so \(H_{i} = [H_{i},H_{i}]\) is perfect
and \(H_{i} \to \operatorname{PSL}_{2}(29)\) is surjective with central
kernel; so
\(H_{i} \cong \operatorname{PSL}_{2}(29)\) or
\(\operatorname{SL}_{2}(29)\) (B7). A non-trivial \(X_{j,i}\) has
central kernel and \(H_{i}\) is not central, so \(X_{j,i}|_{H_{i}}\) has
a non-trivial constituent and \(\deg X_{j,i} \geq 14\) (G1). (For type \(U_{112}\), \(b=1\) and the next step gives \(|I|\le1\) at once.) As
\(14^{2} > 112\), for each \(j\) at most one \(i \in I\) has \(X_{j,i}\)
non-trivial, so \(|I| \leq 2\).

Suppose \(|I| = 2\), say \(I = \{ 1,2 \}\). Then \(b = 2\)
and, after renumbering, \(Q_{1}\) acts non-trivially only on \(V_{1}\)
and \(Q_{2}\) only on \(V_{2}\). Every \(s \in S\) is
\(s = zq_{1}q_{2}\) with \(z \in Z( E(A) )\),
\(q_{i} \in Q_{i}\) (for \(k \notin I\) the \(Q_{k}\)-part of \(s\) is
central). For \(s,t = z'q'_{1}q'_{2} \in S\),
\(\lbrack s,t\rbrack = [ q_{1},q'_{1} ][ q_{2},q'_{2} ]\),
and \([ q_{1},q'_{1} ] \in A\) acts as
\(\lbrack s,t\rbrack\) on \(V_{1}\) and as the identity on \(V_{2}\). As
\(S\) is perfect,
\(\sigma(s) = ( s|_{V_{1}},\text{ id}_{V_{2}} )\) lies in
\(A\) for every \(s \in S\), and \(\sigma\) is a homomorphism.
\(c = \sigma( - 1)\) is \(- 1\) on \(V_{1}\) and \(+ 1\) on \(V_{2}\):
an involution in \(C_{A}(S)\) (both \(V_{j}\) are \(S\)-stable),
\(c \neq \pm 1\), with \(P_{-}\), \(P_{+}\) the projections onto
\(V_{1}\), \(V_{2}\) and \(\sigma(g) = P_{-}g + P_{+}\). All
\(\sigma(g)\) preserve \(L\), contradicting (H2). So
\(I = \{ 1 \}\), \(S \subset Q_{1}Z( E(A) )\), and
\(S = \lbrack S,S\rbrack \subset [ Q_{1},Q_{1} ] = Q_{1}\).

\textbf{(d) \(E(A) = Q_{1}\).} Any other component centralizes
\(Q_{1} \supset S\), so lies in \(C_{A}(S)\); a quasi-simple group has
order \(\geq 60\) (B6), contradicting (H1).

\textbf{(e) \(Q_{1}\).} Let \(X\) be a constituent of
\(V \otimes {\mathbb{C}}|_{Q_{1}}\) and \(\overline{Q} = Q_{1}/\ker X\);
\(\ker X\) is central. \(- 1 \in S\) acts on \(X\) as \(- 1\), so
\(S \cap \ker X\) is a normal subgroup of \(S\) not containing \(- 1\),
i.e. trivial: \(S\) embeds in \(\overline{Q}\),
\(Z\left( \overline{Q} \right)\) has even order, and
\(S \cap Z\left( \overline{Q} \right) \subset \{ \pm 1 \}\),
so \(29\) divides \(|T|\) for
\(T = \overline{Q}/Z\left( \overline{Q} \right)\). By (b1), (b3), \(T\)
is \(A_{n}\) (\(29 \leq n \leq 114\)), \(L_{2}(q)\)
(\(q \in \{ 29,59,173 \}\)), \(\text{Ru}\) or \(J_{4}\), and
\(\overline{Q}\) occurs in Table 2 or Table 3 (HM-a).

\begin{itemize}
\item
  \(T = A_{n}\), \(n \geq 29\): no group in a row of Table 3 of degree
  \(\leq 112\) has simple quotient \(A_{n}\) with \(n \geq 29\) (by F6,
  the only such simple quotients of order divisible by 29 are
  \(\text{Ru}\) and \(J_{4}\)), so \(\overline{Q}\) is in Table 2, where
  the only group with quotient \(A_{n}\) is \(A_{n}\) itself (HM-b),
  with trivial centre. Excluded.
\item
  \(T = L_{2}(q)\): these are not in Table 3 (HM-b), and \(L_{2}(q)\)
  has trivial centre, so \(\overline{Q} = 2.L_{2}(q)\) from Table 2, of
  order \(q\left( q^{2} - 1 \right)\), which must be divisible by
  \(|S|\); this excludes \(q = 59,173\) (F5). For \(q = 29\),
  \(|\overline{Q}| = |S|\), so the image of \(S\) is all of
  \(\overline{Q}\), \(Q_{1} = S\ker X\), and
  \(Q_{1} = [ Q_{1},Q_{1} ] = \lbrack S,S\rbrack = S\).
\item
  \(T = J_{4}\): excluded as in (b3).
\item
  \(T = \text{ Ru}\): \(Q_{1} \cong 2.\text{Ru}\) as in (b4);
  \(Z( Q_{1} )\) has order 2 and contains \(- 1_{V}\), so
  \(Z( Q_{1} ) = \{ \pm 1 \}\), and \(X\) is \(28_a\) or \(28_b\) (G2), whose restriction to \(S\) is \(\chi\) in each of the six class fusions (G2). For type \(W_a^2\) this is a contradiction, since the constituents of \(X|_S\) lie in \(V\otimes\mathbb{C}|_S = 4\psi+4\psi'\), of degree 14; for type \(U_{112}\) too, since they are \(\rho\) or \(\rho^\sigma\), whose character field is \(\mathbb{Q}(\sqrt5)\). For type \(W_{b}^{2}\) there is no contradiction.
\end{itemize}

\end{proof}

\subsection{The Rudvalis case}

Let \(28_{a}\) be one of the two faithful characters of degree 28 of
\(2.\text{Ru}\); its character field is \({\mathbb{Q}}(i)\), and
\(28_{b} = \overline{28_{a}}\). It is realized over \({\mathbb{Q}}(i)\):
for an element \(g\) of order 24 the restriction of \(28_{a}\) to
\(\langle g\rangle\) contains the trivial character once
\comp{\texttt{verification/classification/check/gap/ru-modular.g}}, so
\(28_{a}\) occurs once in the permutation character of the cosets of
\(\langle g\rangle\), a representation over \({\mathbb{Q}}\); the
Schur index of \(28_{a}\) over \({\mathbb{Q}}\) divides this
multiplicity, hence is 1 \cite{CR81}. Let \(V_{\text{Ru}}\) be such a
realization, a \({\mathbb{Q}}(i)\)-space of dimension 28, \(i\) the
scalar, and \(\Lambda = \Lambda_{\text{Ru}}\) the
\({\mathbb{Z}}[i]\)-span of the images of a basis under the group: a
finitely generated torsion-free, hence free, \({\mathbb{Z}}[i]\)-module of
rank 28, so \(\Lambda \cong {\mathbb{Z}}^{56}\) with \(i\) acting.
Let \(G_{\text{Ru}} \subset \operatorname{GL}(\Lambda)\) be the image of
\(2.\text{Ru}\); it is isomorphic to \(2.\text{Ru}\) since \(28_{a}\) is
faithful. Over \({\mathbb{Q}}\),
\(\Lambda \otimes {\mathbb{C}} = 28_{a} + 28_{b}\), so
\(\operatorname{End}_{G_{\text{Ru}}}(\Lambda \otimes {\mathbb{Q}}) = {\mathbb{Q}}(i)\);
and the reductions are:

{\def\LTcaptype{} 
\begin{longtable}[]{@{}>{\raggedright\arraybackslash}p{0.12\linewidth}>{\raggedright\arraybackslash}p{0.82\linewidth}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(p\) & \(\Lambda/p\Lambda\) as
\({\mathbb{F}}_{p}G_{\text{Ru}}\)-module \\
2 & two composition factors of dimension 28, both absolutely
irreducible; \(\dim\operatorname{End}_{G} = 2\); \(1 + i\) has rank 28
and \((1 + i)^{2} = 2i \equiv 0\); exactly three submodules
\(0 \subset (1 + i)\Lambda/2\Lambda \subset \Lambda/2\Lambda\) \\
3, 7 & irreducible of dimension 56,
\(\operatorname{End}_{G} \cong {\mathbb{F}}_{p^{2}}\) \\
5, 13, 29 & the two eigenspaces of \(i\) are absolutely irreducible of
dimension 28 and not isomorphic \\
\end{longtable}
}

 (One such lattice is that of Conway and Wales, J. Algebra 27 (1973)
538--548; no property of a particular lattice or invariant form is
used.)

\emph{Proof of the table.} The rows follow from the character tables. For each prime \(p\) dividing \(|\text{Ru}|\),
that is \(p = 2,3,5,7,13,29\), the restrictions of \(28_{a}\) and \(28_{b}\) to the \(p\)-regular classes are irreducible
Brauer characters, equal for \(p=2\) and different for \(p\) odd
\comp{\texttt{verification/classification/check/gap/ru-modular.g}, on the modular tables of CTblLib}. For
\(p = 5,13,29\) this is the last row. For \(p = 3,7\), \(\Lambda/p\Lambda\otimes\mathbb{F}_{p^2}\) is the sum of two
non-isomorphic absolutely irreducible modules, the eigenspaces of \(i\), which the Frobenius exchanges; so
\(\Lambda/p\Lambda\) is irreducible with endomorphism ring \(\mathbb{F}_{p^2}\). For \(p=2\) put \(\varepsilon = 1+i\) and
\(C = \Lambda/2\Lambda\), a free module of rank 28 over \(\mathbb{F}_2[\varepsilon]\), \(\varepsilon^2=0\). The module
\(X = \Lambda/\varepsilon\Lambda \cong \varepsilon\Lambda/2\Lambda\) has dimension 28 and irreducible Brauer character, so
it is absolutely irreducible. If \(C\) had a proper non-zero submodule other than \(\varepsilon C\), then
\(C\cong X\oplus X = X\otimes\mathbb{F}_2^2\), with commutant \(M_2(\mathbb{F}_2)\) acting on the second factor; \(\varepsilon\) is a
non-zero nilpotent element of it, so \(C\cong X\otimes_{\mathbb{F}_2}\mathbb{F}_2[\varepsilon]\), and the trace over
\(\mathbb{F}_2[\varepsilon]\) of every element of \(G_{\text{Ru}}\) on \(C\) would lie in \(\mathbb{F}_2\). But these traces
are the values of \(28_{a}\) or \(28_{b}\) modulo 2, and both characters take the values \(\pm i\equiv 1+\varepsilon\) at elements of
order 12 (same program). So \(\varepsilon C\) is the only proper non-zero submodule. An endomorphism of \(C\) induces a scalar on
\(C/\varepsilon C\); if this scalar is \(0\), it factors through \(X\to\varepsilon C\cong X\); hence
\(\dim\operatorname{End}_{G}(C) = 2\).

For a prime \(p\) write
\(\Lambda_{p} = \Lambda \otimes {\mathbb{Z}}_{p}\),
\(R_{p} = {\mathbb{Z}}_{p}\lbrack i\rbrack\) (acting through \(i\)), and
\(\pi = 1 + i\) (\(p = 2\)), \(\pi = p\)
(\(p \equiv 3\operatorname{mod}4\)); for
\(p \equiv 1\operatorname{mod}4\),
\(R_{p} = {\mathbb{Z}}_{p} \times {\mathbb{Z}}_{p}\) and
\(\Lambda_{p} = \Lambda^{+} \oplus \Lambda^{-}\) (eigenlattices of
\(i\)).

\begin{lemma}[local structure of \(\Lambda_{\text{Ru}}\)]\label{lem:ru-local}
Let \(p\) be a prime and \(G = G_{\text{Ru}}\).

\begin{enumerate}
\item
  Every \(G\)-invariant \({\mathbb{Z}}_{p}\)-lattice in
  \(\Lambda_{p} \otimes {\mathbb{Q}}_{p}\) is \(\alpha\Lambda_{p}\) for
  some
  \(\alpha \in ( R_{p} \otimes {\mathbb{Q}} )^{\times}\).
\item
  For \(G\)-invariant lattices \(\Lambda' \supset \Lambda''\) in
  \(\Lambda_{p} \otimes {\mathbb{Q}}_{p}\), every \(G\)-endomorphism of
  \(\Lambda'/\Lambda''\) is multiplication by an element of \(R_{p}\).
\end{enumerate}

\end{lemma}

\begin{proof} \emph{Simple layers.} For \(p = 2\):
\(\Lambda/2\Lambda\) is uniserial with radical \(\pi\Lambda/2\Lambda\),
and \(X_{1} = \Lambda/\pi\Lambda\) is absolutely irreducible,
\(\operatorname{End}_{G}( X_{1} ) = {\mathbb{F}}_{2} = R_{2}/\pi\).
For \(p \equiv 3\operatorname{mod}4\): \(X_{1} = \Lambda/p\Lambda\) is
irreducible with
\(\operatorname{End}_{G}( X_{1} ) = {\mathbb{F}}_{p^{2}} = R_{p}/p\)
(table for \(p = 3,7\); for \(p \nmid |G|\) by (B8): the Brauer
character \(28_{a} + 28_{b}\) has two distinct constituents, exchanged
by the Frobenius since \(i \notin {\mathbb{F}}_{p}\)). For
\(p \equiv 1\operatorname{mod}4\): \(\Lambda^{\pm}/p\Lambda^{\pm}\) are
absolutely irreducible and not isomorphic (table for \(p = 5,13,29\);
(B8) otherwise, with Brauer characters \(28_{a} \neq 28_{b}\)).

(1) Non-split \(p\) (\(p = 2\) or \(p \equiv 3\operatorname{mod}4\)).
Let \(N\) be an invariant lattice; multiplying by a power of \(\pi\)
(which commutes with \(G\)), \(N \subset \Lambda_{p}\),
\(N \not\subset{} \pi\Lambda_{p}\). Then
\(( N + p\Lambda_{p} )/p\Lambda_{p}\) is a submodule of
\(\Lambda/p\Lambda\) not contained in \(\pi\Lambda/p\Lambda\), hence
everything, and \(N = \Lambda_{p}\) by Nakayama. Split \(p\): the same
argument in each \(\Lambda^{\pm} \otimes {\mathbb{Q}}\) shows that the
invariant lattices there are \(p^{k}\Lambda^{\pm}\). For \(N\)
invariant, the projection \(P^{+}\) of \(N\) to the \(+\)-part satisfies
\(P^{+}/\left( N \cap V^{+} \right) \cong N/\left( \left( N \cap V^{+} \right) \oplus \left( N \cap V^{-} \right) \right)\),
and similarly for \(-\); so this finite module has only composition
factors \(\Lambda^{+}/p\Lambda^{+}\) and only
\(\Lambda^{-}/p\Lambda^{-}\), hence is 0. So
\(N = p^{a}\Lambda^{+} \oplus p^{b}\Lambda^{-} = \left( p^{a},p^{b} \right)\Lambda_{p}\).

(2) By (1), \(\Lambda'/\Lambda'' \cong \Lambda_{p}/\gamma\Lambda_{p}\)
(\(\gamma \in R_{p}\)) by a multiplication commuting with \(G\) and
\(R_{p}\). Non-split \(p\), \(X_{n} = \Lambda_{p}/\pi^{n}\Lambda_{p}\):
by (1) its submodules are the \(\pi^{k}X_{n}\), so it is uniserial with
all layers \(\cong X_{1}\). Induction on \(n\):
\(\varphi \in \operatorname{End}_{G}( X_{n} )\) preserves the
unique maximal submodule \(\pi X_{n}\) and induces on
\(X_{n}/\pi X_{n} \cong X_{1}\) a scalar \(c \in R_{p}/\pi\); for a lift
\(\widetilde{c}\), \(\psi = \varphi - \widetilde{c}\) maps \(X_{n}\)
into \(\pi X_{n} \cong X_{n - 1}\), has non-zero kernel (lengths), hence
vanishes on the minimal submodule \(\pi^{n - 1}X_{n}\) and factors
through an endomorphism of \(X_{n - 1}\), which is multiplication by
some \(d\) by induction; so \(\varphi = \widetilde{c} + \pi d\). Split
\(p\): \(\operatorname{Hom}_{G}\) between the \(+\) and \(-\) parts is 0
(no common composition factor), and each part is handled as above with
\(\operatorname{End} = {\mathbb{Z}}_{p}/p^{a}\);
\({\mathbb{Z}}_{p}/p^{a} \times {\mathbb{Z}}_{p}/p^{b} = R_{p}/\left( p^{a},p^{b} \right)\).

\end{proof}

\begin{proposition}[the element \(i\) is forced]\label{prop:ru-element} Let
\(V_{\text{Ru }} = \Lambda_{\text{Ru }} \otimes {\mathbb{Q}}\) and let
\(N \subset V_{\text{Ru }} \oplus V_{\text{Ru}}\) be any
\(G_{\text{Ru}}\)-invariant lattice. Then \(N\) is stable under \(i\)
(acting on both summands).

\end{proposition}

\begin{proof} It suffices to work at each \(p\). Let
\(N_{1} = N \cap (V \oplus 0)\), \(N_{2} = N \cap (0 \oplus V)\) and
\(P_{1}\), \(P_{2}\) the projections of \(N\); all four are invariant
lattices in \(V_{\text{Ru }} \otimes {\mathbb{Q}}_{p}\), of the form
\(\alpha\Lambda_{p}\) (Lemma~\ref{lem:ru-local}(1)), hence \(i\)-stable.
\(N = \{ (x,y) \in P_{1} \oplus P_{2}:y + N_{2} = \varphi(x + N_{1}) \}\)
for a \(G\)-isomorphism \(\varphi:P_{1}/N_{1} \rightarrow P_{2}/N_{2}\).
Both are isomorphic to quotients \(\Lambda_{p}/\gamma\Lambda_{p}\),
\(\Lambda_{p}/\gamma'\Lambda_{p}\) by multiplications commuting with
\(G\) and \(i\); isomorphic modules have the same length (non-split
\(p\)) or the same multiplicities of the two composition factors (split
\(p\)), so \(\gamma\Lambda_{p} = \gamma'\Lambda_{p}\), and \(\varphi\)
becomes a \(G\)-automorphism of \(\Lambda_{p}/\gamma\Lambda_{p}\), i.e.
multiplication by an element of \(R_{p}\) (Lemma~\ref{lem:ru-local}(2)), which
commutes with \(i\). So \((x,y) \in N\) implies \((ix,iy) \in N\).

\end{proof}

\subsection{Application to the fifteen lattices}

\begin{table}[ht]
\centering\small
\caption{The lattice-specific inputs of Corollary~\ref{cor:normal}.}\label{tab:aut-inputs}
\setlength{\tabcolsep}{3pt}\resizebox{\linewidth}{!}{\begin{tabular}{llllll}
\toprule
lattices & type & \(C_A(S)\) & involutions \(c\neq\pm1\) & outer automorphism & \(|\Aut L|\) \\
\midrule
\(\Lat{1}\) & \(W_a^2\) & order 48, \(\SL_2(3)\circ C_4\) & 6, (H2) holds & realized & \(1{,}169{,}280\) \\
\(\Lat{2}\) & \(W_a^2\) & \(C_6\times C_2\) & 2, (H2) holds & realized & \(292{,}320\) \\
\(\Lat{3}\)--\(\Lat{6}\) & \(W_b^2\) & \(C_2\times C_2\) & 2, (H2) holds & not realized & \(48{,}720\) \\
\(\Lat{7}\)--\(\Lat{12}\) & \(W_b^2\) & \(\{\pm1\}\) & none & realized & \(48{,}720\) \\
\(\Lat{13}\), \(\Lat{14}\) & \(W_b^2\) & \(\{\pm1\}\) & none & not realized & \(24{,}360\) \\
\(\Lat{15}\) & \(U_{112}\) & \(\{\pm1\}\) & none & not realized & \(24{,}360\) \\
\bottomrule
\end{tabular}}
\end{table}

\begin{corollary}\label{cor:normal}
For each of the fifteen lattices, \(E(\operatorname{Aut}L) = S\); hence
\(S\) is normal and
\(\operatorname{Aut}(L) = N_{\operatorname{Aut}L}(S)\), of the order given in Table~\ref{tab:aut-inputs}.
\end{corollary}

\begin{proof} \emph{Inputs.} For each lattice, \(C_{A}(S)\) is the set of
isometries in \(\operatorname{End}_{S}(L)\), a \(\mathbb{Z}\)-lattice
on which \(Q(c) = \operatorname{tr}\left( cGc^{\top}G^{- 1} \right)\)
is positive definite and equals 112 on isometries; enumerating \(\{Q \leq 112\}\) in exact arithmetic gives the column \(C_A(S)\) (rank 32 for \(\Lat{1}\), Theorem~\ref{thm:l01-aut}(a), and for \(\Lat{2}\), where \(\operatorname{End}_S(V)=M_2(D_a)\) has dimension \(4\cdot4\cdot2=32\); rank 16 for \(\Lat{3}\)--\(\Lat{14}\) (type \(W_b^2\)), where \(\operatorname{End}_S(V)=M_2(D)\) with \(D=\operatorname{End}_S(W_b)\) of dimension 4 (Lemma~\ref{lem:wb-inputs}); rank 8 for \(\Lat{15}\), Proposition~\ref{prop:aut15}). The test (H2) on the involutions is F4. Whether an isometry induces the outer automorphism \(\alpha\) of \(S\) is decided in the same way in the lattice of maps \(T\) with \(gT = T\alpha(g)\) \comp{aut\_normalizer}, \comp{\texttt{check/wb2/outer\_orbits.py}}, \comp{normalizer}. The enumeration of \(\{Q\le112\}\) is what bounds each column from above: for all fifteen lattices it is \texttt{code/normalizer.py}, where PARI's list is checked against an exact rational Fincke--Pohst enumeration on an LLL-reduced Gram matrix \comp{D02}; for \(\Lat{1}\) the interval enumeration of \comp{aut\_normalizer} gives the same column. As a consistency check, the groups generated by the published generators have the orders in Table~\ref{tab:aut-inputs} \comp{aut\_structure}; this is only a lower bound for \(|\operatorname{Aut}(L)|\), and it agrees with the upper bound.

\emph{(H1), (H2).} \(|C_A(S)|\le48<60\), and (H2) holds by the table. By Theorem~\ref{thm:layer},
\(E(A) = S\), or \(L\) has type \(W_b^2\) and \(E(A) \cong 2.\text{Ru}\).

\emph{Excluding \(2.\text{Ru}\).} Suppose
\(E = E(A) \cong 2.\text{Ru}\). Its centre is
\(\{ \pm 1_{V} \}\), so every constituent of
\(V \otimes {\mathbb{C}}|_{E}\) is faithful of degree \(\leq 112\),
hence \(28_{a}\) or \(28_{b}\) (G2), and as \(V\) is rational,
\(V \otimes {\mathbb{C}}|_{E} = 2 \cdot 28_{a} + 2 \cdot 28_{b}\). Fix
an isomorphism \(E \cong G_{\text{Ru}}\); the character
\(28_{a} + 28_{b}\) is invariant under automorphisms, so
\(V \cong V_{\text{Ru }} \oplus V_{\text{Ru}}\) as
\({\mathbb{Q}}E\)-modules. Transporting \(L\), Proposition~\ref{prop:ru-element} shows
that \(L\) is stable under the element \(i\) (acting diagonally), which
lies in the centre \({\mathbb{Q}}(i)\) of
\(\operatorname{End}_{E}(V) \cong M_{2}( {\mathbb{Q}}(i) )\)
and therefore does not depend on the chosen isomorphism. \(i\) is an
isometry of \(V\): the adjoint involution \(f \mapsto f^{\ast}\) of the
\(E\)-invariant positive definite form preserves
\(\operatorname{End}_{E}(V)\) and its centre \({\mathbb{Q}}(i)\); if it
fixed \(i\), the form would satisfy
\(B(ix,ix) = B\left( x,i^{2}x \right) = - B(x,x)\), impossible; so
\(i^{\ast} = - i = i^{- 1}\). Hence \(i \in \operatorname{Aut}(L)\),
\(i\) commutes with \(E \supset S\), and \(i \in C_{A}(S)\) has order 4.
But \(C_{A}(S)\) is \(\{ \pm 1 \}\) or
\(C_{2} \times C_{2}\). So \(E(A) = S\).

\emph{Orders.} \(E(A)\) is characteristic, so \(S\) is
normal and \(A = N_{A}(S)\). Conjugation maps \(N_{A}(S)\) to
\(\operatorname{Aut}(S)\) with kernel \(C_{A}(S)\) and image containing
\(\operatorname{Inn}(S) \cong S/\{ \pm 1 \}\), of index 1 or 2
(\(|\operatorname{Out}(S)| = 2\)). So
\(|A| = |S| \cdot |C_{A}(S)|/2\), doubled if the outer
automorphism is induced by an isometry of \(L\), which gives the last column of the table.
\end{proof}

\textbf{Remarks on sources.} The
textbook facts (B1)--(B8), including the Schur multipliers of
\(\text{Ru}\) and \(\operatorname{PSL}_{2}(29)\) (B7) and
\(|\operatorname{Out}(A_{n})| = 2\) (B6), are cited by chapter in the list above; the precise statements have not been checked against the sources by a person. The centralizers and outer automorphisms of Table~\ref{tab:aut-inputs} were recomputed exactly by \texttt{code/normalizer.py} (Section~\ref{sec:aut15}). The reductions of
\(\Lambda_{\text{Ru}}\) modulo the primes dividing \(|\text{Ru}|\) are read off the modular character tables in CTblLib (\texttt{check/gap/ru-modular.g}).

\subsection{\texorpdfstring{The automorphism group of \(\Lat{15}\)}{The automorphism group of L112.15}}\label{sec:aut15}

Corollary~\ref{cor:normal} gives \(\Aut(\Lat{15}) = N(S)\) of order \(|S|\cdot|C_A(S)|/2\cdot\varepsilon\), with \(\varepsilon=2\) if an isometry normalizing \(S\) induces an outer automorphism of \(S\) and \(\varepsilon=1\) otherwise. Here are the two inputs.

\begin{proposition}\label{prop:aut15}
Let \(X = \Lat{15}\), \(A = \Aut(X)\) and \(S = S_{X}\). Then \(A = S\). In particular \(A = N_{A}(S)\), of order \(24360\), and \(A/S\) is trivial.
\end{proposition}

\begin{proof}
\emph{\(C_{A}(S) = \{\pm1\}\) and \(\varepsilon = 1\)} \comp{normalizer}. Let \(G\) be the Gram matrix and \(g_{1}, g_{2}\) the generators of \(S\) in \texttt{lattices/L112.15} (row action). On \(M_{112}(\Z)\) the form \(q(T) = \operatorname{tr}(TGT^{t}G^{-1})\) is positive definite, and every isometry \(T\) (\(TGT^{t} = G\)) has \(q(T) = 112\). The centralizer \(C_{A}(S)\) consists of the isometries in the lattice \(\End_{S}(X) = \{T \in M_{112}(\Z) : g_{k}T = Tg_{k}\}\), which has rank \(8\); its only non-zero elements with \(q \leq 112\) are \(\pm 1\). For \(\varepsilon\), fix an isomorphism \(S \to \SL_2(29)\) (computed with GAP on the reduction modulo \(31\), which is injective on the finite group \(S\)) and let \(\alpha\) be conjugation by \(\mathrm{diag}(z,1)\), \(z\) a generator of \(\mathbb{F}_{29}^{\times}\); it is not inner, and \(\alpha(g_{1}), \alpha(g_{2})\) are written as words in \(g_{1}, g_{2}\). The automorphisms of \(S\) induced by elements of \(N_{A}(S)\) form a subgroup of \(\Aut(S)\) containing \(\mathrm{Inn}(S)\); since \(|\mathrm{Out}(S)| = 2\) and \(\alpha\) is outer, \(\varepsilon = 2\) if and only if some \(t \in A\) induces \(\alpha\), that is, \(t^{-1}gt = \alpha(g)\) for \(g \in S\). Such a \(t\) lies in the lattice \(\{T \in M_{112}(\Z) : g_{k}T = T\alpha(g_{k})\}\). This lattice has rank \(8\) and no non-zero element with \(q \leq 112\). So \(\varepsilon = 1\).

By Corollary~\ref{cor:normal}, \(|A| = 24360 \cdot 2/2 = 24360 = |S|\) and \(A = S\).
\end{proof}

\emph{Checks.} The lattices \(\End_{S}(X)\) and \(\{T : g_{k}T = T\alpha(g_{k})\}\) are computed exactly over \(\Q\) and saturated in \(M_{112}(\Z)\); every element returned is checked exactly, and the set \(\{q \leq 112\}\) is enumerated twice: by PARI's \texttt{qfminim} and by a Fincke--Pohst enumeration in exact rational arithmetic in the same program, which must return the same vectors (the exact enumeration runs on an LLL-reduced Gram matrix and takes under a second even in rank 32). The same program run on \(\Lat{1}\)--\(\Lat{14}\) gives the rows of Table~\ref{tab:aut-inputs}: \(|C_{A}(S)| = 48\) for \(\Lat{1}\), \(12\) for \(\Lat{2}\), \(4\) for \(\Lat{3}\)--\(\Lat{6}\) and \(2\) for \(\Lat{7}\)--\(\Lat{14}\), with isometries inducing \(\alpha\) exactly for \(\Lat{1}\) (48), \(\Lat{2}\) (twelve) and \(\Lat{7}\)--\(\Lat{12}\) (two each), so \(|N_{A}(S)| = 1169280\) (\(\Lat{1}\)), \(292320\) (\(\Lat{2}\)), \(48720\) (\(\Lat{3}\)--\(\Lat{12}\)) and \(24360\) (\(\Lat{13}\), \(\Lat{14}\)) \textup{(\texttt{code/normalizer.out})}. For every involution \(c\neq\pm1\) of \(C_A(S)\) (six for \(\Lat{1}\), two for \(\Lat{2}\)--\(\Lat{6}\), none for the others) the program also checks F4.

\subsection{\texorpdfstring{The automorphism group of \(\Lat{1}\)}{The automorphism group of L112.01}}

We first compute, by finite exact lattice computations, the normalizer
of \(\text{SL}_{2}(29)\) in \(\text{Aut}(\Lat{1})\); then we prove that
\(\text{SL}_{2}(29)\) is normal in \(\text{Aut}(\Lat{1})\) by a
group-theoretic argument (Corollary~\ref{cor:normal}). This strategy is Nebe's: she
determined in this way the automorphism groups of the extremal lattices
\(P_{48p}\), \(P_{48q}\), \(P_{48n}\) of dimension 48 and
\(\Gamma_{72}\) of dimension 72 \cite[\S\S3.2, 6]{Neb13}, computing the
normalizer first as in \cite[proof of Theorem 5.3]{Neb98} and \cite[Lemma 6.1]{Neb13}; Sakamoto adapted it to dimension 88 \cite[App. A]{Sak26}.
Neither step uses the extremality of \(\Lat{1}\), and Theorem~\ref{thm:l01} does not
depend on this section.

\begin{theorem}\label{thm:l01-aut}Let
\(S \cong \text{ SL}_{2}(29)\) act diagonally on \(\Lat{1}\). (a) The
centralizer \(C_{\text{Aut}(\Lat{1})}(S)\) has order exactly \(48\). (b)
The outer automorphism of \(S\) is induced by an automorphism of
\(\Lat{1}\); hence
\(|N_{\text{Aut}(\Lat{1})}(S)| = 2 \cdot 24\, 360 \cdot 48/2 = 1\, 169\, 280\).
(c) \(S\) is the layer \(E(\text{Aut}(\Lat{1}))\) (the product of the
components); in particular \(S\) is normal, and
\textbf{\(|\text{Aut}(\Lat{1})| = 1\, 169\, 280\)}.

\end{theorem}

\textbf{Inputs of the proof.} Parts (a) and (b) are finite computations
in exact arithmetic, described below \comp{aut\_normalizer}. The formula in
(b) uses only group theory. Since 29 is prime, \(\text{PSL}_{2}(29)\)
has no field automorphisms, so
\(\text{Out}(\text{SL}_{2}(29)) \cong \text{ Out}(\text{PSL}_{2}(29)) \cong C_{2}\)
(generated by conjugation with an element of \(\text{GL}_{2}(29)\) of
non-square determinant). Conjugation embeds
\(N_{\text{Aut}(\Lat{1})}(S)/(S \cdot C_{\text{Aut}(\Lat{1})}(S))\) in
\(\text{Out}(S)\), and (b) says that the image is all of \(C_{2}\).
Since
\(S \cap C_{\text{Aut}(\Lat{1})}(S) = Z(S) = \{ \pm 1 \}\),
\(|S \cdot C_{\text{Aut}(\Lat{1})}(S)| = 24\, 360 \cdot 48/2 = 584\, 640\),
and the factor 2 comes from (b). Part (c) is the case \(\Lat{1}\) of Corollary~\ref{cor:normal}, with (a) and the check F4 on the six involutions of the centralizer as inputs. It
uses the classification of finite simple groups through the
tables of Hiss--Malle \cite{HM01,HM02}.

Let \(G_{112}\) be the Gram matrix \eqref{eq:l01-gram} of \(\Lat{1}\), and write
endomorphisms of \(V = \Lat{1} \otimes \mathbb{Q}\) as matrices in the
basis of \eqref{eq:l01-gram}.

\textbf{Algorithm for (a).} Since \(V|_{S} \cong V_{0}^{2}\) with
\(V_{0} = L_{56} \otimes \mathbb{Q}\), an endomorphism of \(V\)
commuting with \(S\) is a \(2 \times 2\) block matrix
\(X = \begin{pmatrix}
a & b \\
c & d
\end{pmatrix}\) with \(a,b,c,d \in M' \otimes \mathbb{Q}\), where
\(M' = \text{ End}_{S}(L_{56})\). As
\(V_{0} \otimes \mathbb{C}|_{S} = 2\psi + 2\psi'\) (\S\ref{ssec:l01-nebe}),
\(\text{End}_{S}(V_{0})\) has dimension \(2^{2} + 2^{2} = 8\), so these
\(X\) form a 32-dimensional space \(\text{End}_{S}(V)\). It has the
\(\mathbb{Q}\)-basis \(X_{1},\ldots,X_{32}\) of block matrices with one
block equal to a basis element of \(M'\) and the other blocks 0. The
centralizer consists of the isometries of \(\Lat{1}\) in
\[\mathcal{H} = \{ X \in \text{ End}_{S}(V):\Lat{1}X \subseteq \Lat{1} \} = \text{ End}_{S}(V) \cap M_{112}(\mathbb{Z}).\]
To compute \(\mathcal{H}\), write \(X = \sum_{k}y_{k}X_{k}\) with
\(y \in \mathbb{Q}^{32}\). Each of the \(112^{2}\) entries of \(X\) is a
linear form \(r_{e} \cdot y\) with a rational coefficient row
\(r_{e} \in \mathbb{Q}^{32}\). So \(X \in \mathcal{H}\) if and only if
\(r_{e} \cdot y \in \mathbb{Z}\) for all \(e\), that is, if and only if
\(y\) lies in the dual lattice
\(R^{\#} = \{ y:r \cdot y \in \mathbb{Z}\text{ for all }r \in R \}\)
of the \(\mathbb{Z}\)-span \(R\) of the rows \(r_{e}\). We compute a
basis of \(R\) by a Hermite normal form in exact integer arithmetic;
\(R\) has rank 32, so \(\mathcal{H}\) is a lattice of rank 32 with an
explicit basis. Since the conditions \(r_{e} \cdot y \in \mathbb{Z}\)
are exactly the integrality conditions, this \(\mathcal{H}\) is all of
\(\text{End}_{S}(V) \cap M_{112}(\mathbb{Z})\), not a sublattice. On
\(\mathcal{H}\) the form
\(Q(X) = \text{ tr}(G_{112}^{- 1}XG_{112}X^{\mathsf{T}})\) is positive
definite and equals \(112\) on every isometry
(\(XG_{112}X^{\mathsf{T}} = G_{112}\)). So all isometries are among the
finitely many \(X \in \mathcal{H}\) with \(Q(X) \leq 112\), which we
enumerate (Fincke--Pohst, PARI) and test exactly. To guarantee that the
enumeration is complete, including rounding errors, the same vectors are
enumerated again with the interval-arithmetic enumerator of \S\ref{ssec:l01-min},
which cannot miss vectors, and the two lists agree \comp{aut\_normalizer}.

\textbf{Algorithm for (b).} We take the outer automorphism \(\alpha\) of
\(S\) from GAP. The maps \(T\) on \(V_{0}\) with \(gT = T\alpha(g)\) for
all \(g \in S\) form an 8-dimensional space. We take a
\(\mathbb{Z}\)-basis of the integral ones and repeat the computation of
(a) with the 32 block matrices built from it. Every isometry found
normalizes \(S\) and induces \(\alpha\) \comp{aut\_normalizer}.

{
\begin{longtable}[]{@{}>{\raggedright\arraybackslash}p{0.17\linewidth}>{\raggedright\arraybackslash}p{0.36\linewidth}>{\raggedright\arraybackslash}p{0.29\linewidth}>{\raggedright\arraybackslash}p{0.08\linewidth}@{}}
\caption{Determination of \(\text{Aut}(\Lat{1})\)}\label{tab:l01-aut}\\
\toprule\noalign{}
Step & Result & Method & Time \\
\midrule\noalign{}
\endfirsthead
\toprule\noalign{}
Step & Result & Method & Time \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(a) centralizer & \(Q \leq 112\): 24 elements up to sign, all
isometries; \(|C_{\text{Aut}(\Lat{1})}(S)| = 48\) & rank-32 lattice
\(\mathcal{H}\), enumeration & 7 s \\
(b) outer automorphism & twisted intertwiners: 8-dimensional on
\(L_{56}\); 24 isometries up to sign & GAP for \(\alpha\), then as in
(a) & 11 min \\
(H2) of Theorem~\ref{thm:layer} & none of the 6 involutions \(\neq \pm 1\)
of \(C_{\text{Aut}(\Lat{1})}(S)\) splits \(S\) & integrality test & 10
s \\
(c) normality & \(E(\text{Aut}(\Lat{1})) = S\) & Corollary~\ref{cor:normal} (proof) &
--- \\
\end{longtable}
}

The centralizer of order 48 is the unitary automorphism group of the
rank-2 \(M'\)-lattice
\(\Lambda = \left\{ (a,b) \in (M')^{2}:b \equiv a\tau\:( \operatorname{mod}2M' ) \right\}/\sqrt{2}\),
with \(\Lat{1} = L_{56} \otimes_{M'}\Lambda\). A matrix inducing the
outer automorphism is supplied as
\texttt{certificates/outer\_automorphism\_L112.txt}
\comp{aut\_normalizer,aut\_diagonal}.

\textbf{A second determination of (a).} Theorem~\ref{thm:wa2} gives the order
48 again, independently of the computation above. By Theorem~\ref{thm:wa-morita}, the centralizer is isomorphic to the unitary group
\(U(\Lambda_{7})\) of a unimodular Hermitian lattice \(\Lambda_{7}\) of
rank 2 (the counterpart of \(\Lambda\) there). The order
\(|U(\Lambda_{7})| = 48\) is computed with PARI's \texttt{qfauto} \comp{genus}. This is a
different algorithm applied to a different object.

\textbf{Structure.} We take explicit generators: those of \(S\), the 48
elements of \(C_{\text{Aut}(\Lat{1})}(S)\), and one element
inducing the outer automorphism. We reduce them modulo 3; reduction
modulo an odd prime is injective on a finite group of integer matrices
(Minkowski: the kernel of
\(\text{GL}_{n}(\mathbb{Z}) \rightarrow \text{ GL}_{n}(\mathbb{Z}/3\mathbb{Z})\)
is torsion-free). GAP finds that they generate a group of order exactly
\(1\, 169\, 280\) \comp{aut\_structure}. This confirms that the elements
found in (a) and (b) generate a group of order
\(|N_{\text{Aut}(\Lat{1})}(S)|\). It is a consistency check of (a) and
(b), not an independent determination of \(|\text{Aut}(\Lat{1})|\),
which rests on Corollary~\ref{cor:normal}. Moreover
\(C_{\text{Aut}(\Lat{1})}(S) \cong \text{ SL}_{2}(3)⚬C_{4}\)
(SmallGroup(48,33)), with center \(C_{4}\);
\(\text{Aut}(\Lat{1})/S \cong C_{2} \times S_{4}\);
\(\text{Aut}(\Lat{1})/C_{\text{Aut}(\Lat{1})}(S) \cong \text{ PGL}_{2}(29)\);
\(Z( \text{Aut}(\Lat{1}) ) = \{ \pm 1 \}\);
and the extension of the index-2 subgroup
\(S \cdot C_{\text{Aut}(\Lat{1})}(S)\) does not split (the
outer coset contains no involution) \comp{aut\_structure}. These quotients
agree with (a) and (b):
\(\text{Aut}(\Lat{1})/C_{\text{Aut}(\Lat{1})}(S)\)
embeds in \(\text{Aut}(S) \cong \text{ PGL}_{2}(29)\) and has the same
order, and \(\text{Aut}(\Lat{1})/S\) has order 48 and
contains
\(C_{\text{Aut}(\Lat{1})}(S)/\{ \pm 1 \} \cong A_{4} \times C_{2}\)
with index 2. In short,
\(\text{Aut}(\Lat{1}) \cong ( \text{SL}_{2}(29)⚬\text{ SL}_{2}(3)⚬C_{4} ).2\),
central products over the common \(- 1\). All generators have
determinant 1, and the endomorphisms of \(\Lat{1}\) commuting with
\(\text{Aut}(\Lat{1})\) form the ring
\({\mathbb{Z}}\left\lbrack \sqrt{- 29} \right\rbrack\)
\comp{endomorphisms}. Here \(\sqrt{- 29} = \sqrt{29} \cdot i\), where
\(\sqrt{29}\) generates the center \(\mathbb{Q}(\sqrt{29})\) of
\(\text{End}_{S}(V)\) and \(i\) generates the center \(C_{4}\) of
\(C_{\text{Aut}(\Lat{1})}(S)\). An element inducing the
outer automorphism exchanges \(\psi\) and \(\psi'\), so conjugation by
it maps \(\sqrt{29}\) to \(- \sqrt{29}\); since it commutes with
\(\sqrt{- 29}\), it maps \(i\) to \(- i\). The element \(\sqrt{- 29}\)
is skew-adjoint for the form of \(\Lat{1}\), so \(\Lat{1}\) is a
Hermitian \({\mathbb{Z}}\left\lbrack \sqrt{- 29} \right\rbrack\)-lattice
of rank 56, and
\(\text{Aut}(\Lat{1}) \subset \text{ U}(56) \subset \text{ SO}(112)\),
where \(U(56)\) is the unitary group of this Hermitian structure on
\(V\).

\section{The lattices are pairwise non-isometric}\label{sec:distinct}

The lattices are named \(L_{112}^{(k)}\), \(k = 1,\ldots,15\) (ASCII
\texttt{L112.k}); the four groups of Section~\ref{sec:wb2} are I
\(= \{ 01,02 \}\) (type \(W_{a}^{2}\)), II
\(= \{ 03,\ldots,06 \}\), III
\(= \{ 07,\ldots,12 \}\), IV \(= \{ 13,14 \}\)
(type \(W_{b}^{2}\)), and \(\Lat{15}\) (candidate 18) is the
irreducible one.

For a lattice \(X\) in the list, \(S_{X} \subset \operatorname{Aut}(X)\)
denotes the given subgroup isomorphic to \(\operatorname{SL}_{2}(29)\),
and its \textbf{type} is the character of \(V = X \otimes {\mathbb{Q}}\)
restricted to \(S_{X}\): \(W_{a}^{2}\) (\(4\psi + 4\psi'\) with
\(\psi,\psi'\) the faithful characters of degree 14), \(W_{b}^{2}\)
(\(4\chi\) with \(\chi\) the rational-valued faithful character of
degree 28) or \(\mathbb{Q}\)-irreducible of degree 112. The type is well
defined although \(S_{X} \cong \operatorname{SL}_{2}(29)\) is fixed only
up to \(\operatorname{Aut}(\operatorname{SL}_{2}(29))\): each of the
three types is
\(\operatorname{Aut}(\operatorname{SL}_{2}(29))\)-invariant
(\(\psi,\psi'\) are swapped or fixed by every automorphism, \(\chi\) is
the unique rational-valued faithful character of degree 28, and
\(\mathbb{Q}\)-irreducibility is preserved). Types are invariants of the
pair: an isometry \(X \rightarrow Y\) carrying \(S_{X}\) to \(S_{Y}\)
preserves the type. The three types are distinct characters.

\subsection{One lemma does most of the work}

\begin{lemma}\label{lem:conjugate} Let \(X\) be a lattice with
\(\operatorname{Aut}(X) = N_{\operatorname{Aut}(X)}( S_{X} )\)
and \(\operatorname{Aut}(X)/S_{X}\) solvable. Then \(S_{X}\) is the only
subgroup of \(\operatorname{Aut}(X)\) isomorphic to
\(\operatorname{SL}_{2}(29)\).

\end{lemma}

\begin{proof} Let \(S' \cong \operatorname{SL}_{2}(29)\) be a
subgroup. \(S'\) is perfect, so its image in the solvable group
\(\operatorname{Aut}(X)/S_{X}\) is trivial: \(S' \subset S_{X}\). The
orders are equal, so \(S' = S_{X}\).

\end{proof}

\begin{proposition}[the hypothesis of Lemma~\ref{lem:conjugate}]\label{prop:conjugate-hyp}
For each of the fifteen lattices \(X\), \(\operatorname{Aut}(X) = N(S_X)\), and \(\operatorname{Aut}(X)/S_X\) has order \(48\), \(12\), \(2\) or \(1\), so it is solvable.
\end{proposition}

\begin{proof} Corollary~\ref{cor:normal} and Table~\ref{tab:aut-inputs}. \end{proof}

The non-isometry results below use this only for the lattice into which an isometry maps.

\subsection{Between different types}

\begin{proposition}\label{prop:across-types} No lattice of type \(W_{a}^{2}\) is
isometric to one of type \(W_{b}^{2}\); \(\Lat{15}\) (candidate
18, irreducible) is isometric to none of the 14.

\end{proposition}

\begin{proof} Let \(\varphi:X \rightarrow Y\) be an isometry
where \(Y\) satisfies Lemma~\ref{lem:conjugate}. Then \(\varphi^{- 1}S_{Y}\varphi\) is a
subgroup of \(\operatorname{Aut}(X)\) isomorphic to
\(\operatorname{SL}_{2}(29)\), and \(\varphi S_{X}\varphi^{- 1}\) one of
\(\operatorname{Aut}(Y)\), hence equal to \(S_{Y}\) by Lemma~\ref{lem:conjugate}. So
\(\varphi\) carries \(S_{X}\) to \(S_{Y}\) and preserves the type.

\begin{itemize}
\item
  \(X\) of type \(W_{a}^{2}\), \(Y\) one of the twelve \(W_{b}^{2}\)
  lattices: Proposition~\ref{prop:conjugate-hyp} applies to \(Y\); the types differ.
\item
  \(X = \Lat{15}\), \(Y\) any of the 14: Proposition~\ref{prop:conjugate-hyp} applies to
  \(Y\); the types differ. (Nothing about
  \(\operatorname{Aut}(\Lat{15})\) is used: Lemma~\ref{lem:conjugate} is applied
  to \(Y\) only, and it gives \(\varphi S_{X}\varphi^{- 1} = S_{Y}\).)
\end{itemize}

\end{proof}

\subsection{Within a type}

\begin{proposition}\label{prop:within-types}

\begin{enumerate}
\item
  \(\Lat{1} \nsim \Lat{2}\).
\item
  The twelve \(W_{b}^{2}\) lattices
  \(\Lat{3}\)--\(\Lat{14}\) are pairwise non-isometric.
\end{enumerate}

\end{proposition}

\begin{proof} (1) An isometry
\(\Lat{2} \rightarrow \Lat{1}\) carries
\(S_{\Lat{2}}\) to \(S_{\Lat{1}}\) (Lemma~\ref{lem:conjugate} for
\(\Lat{1}\), Proposition~\ref{prop:conjugate-hyp}), hence their centralizers to each
other. The centralizers have orders 12 and 48.

(2) All twelve lattices lie in the same space
\(V = B_{0} \otimes {\mathbb{Q}} \oplus B_{0} \otimes {\mathbb{Q}}\)
with the same action of \(S\) (Section~\ref{sec:wb2}). Let
\(\varphi:L_{i} \rightarrow L_{j}\) be an isometry. By Lemma~\ref{lem:conjugate} for
\(L_{j}\) (Proposition~\ref{prop:conjugate-hyp}), \(\varphi\) normalizes \(S\), so conjugation
by \(\varphi\) is an automorphism of \(S\). \(\text{Out}(S)\) has order
2 and its non-trivial class is induced by the isometry \(T \oplus T\) of
\(V\) (Section~\ref{sec:wb2}, \texttt{check/wb2/outer\_orbits.py}); composing \(\varphi\) with an
element of \(S\) and possibly with \(T \oplus T\) we get an isometry
\(c\) of \(V\) commuting with \(S\), i.e.
\(\varphi \in c \cdot S \cdot \langle T \oplus T\rangle\) with \(c\) an
isometry in \(\operatorname{End}_{S}(V)\). (The factors can be written in
this order because \(T \oplus T\) normalizes \(S\) and its centralizer,
and \((T \oplus T)^{2}\) induces an inner automorphism of \(S\), so it
lies in \(S\) times the centralizer.) As \(S\) preserves each \(L_{i}\), it suffices that for
\(i \neq j\) no isometry \(c \in \operatorname{End}_{S}(V)\) maps
\(L_{i}\) or \(L_{i}(T \oplus T)\) onto \(L_{j}\). Such a \(c\) is an
isomorphism of \(W_{b}^{2}\)-pairs from \(L_{i}\), or from the
\(S\)-stable lattice \(L_{i}(T \oplus T)\), to \(L_{j}\). By
Theorem~\ref{thm:wb2-classes} the first would put \(L_{i}\) and \(L_{j}\) in the
same one of the 231 classes, and the second would put \(L_{j}\) in the
image of the class of \(L_{i}\) under the permutation induced by
\(T \oplus T\) (Proposition~\ref{prop:wb2-short}(2)). The twelve lattices
represent one class of each of the six pairs of that permutation and
the six classes it fixes among the 18 surviving classes (on all 231 classes it has 45 fixed points and 93 transpositions), so for \(i \neq j\) neither happens.
 (The permutation is re-derived from the action of \(T \oplus T\)
on the \(U_{2}(O)\)-orbits of the 25,260 planes by
\texttt{verification/classification/check/wb2/outer\_orbits.py}.)

\end{proof}

\subsection{Summary}

\begin{theorem}\label{thm:distinct} The lattices
\(\Lat{1},\ldots,\Lat{14}\) are pairwise non-isometric, and
\(\Lat{15}\) (candidate 18) is not isometric to any of them.

\end{theorem}

{\def\LTcaptype{} 
\begin{longtable}[]{@{}>{\raggedright\arraybackslash}p{0.50\linewidth}>{\raggedright\arraybackslash}p{0.44\linewidth}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
comparison & status \\
L112.01 vs L112.02 & proof (Corollary~\ref{cor:normal}) + computed centralizers \\
\(W_{a}^{2}\) (L112.01, .02) vs \(W_{b}^{2}\) (L112.03--.14) & proof
(Corollary~\ref{cor:normal}) \\
the twelve \(W_{b}^{2}\) lattices L112.03--.14 & proof + exact
computation \\
L112.15 vs L112.01--.14 & proof (Corollary~\ref{cor:normal}) \\
\end{longtable}
}

All ``proof'' entries use Lemma~\ref{lem:conjugate}, hence Corollary~\ref{cor:normal}, and so depend on the classification of finite simple groups through Hiss--Malle.

\subsection{What the result rests on}

\textbf{Automorphism groups.} For each of the fifteen lattices, \(\Aut(X) = N(S)\) is Corollary~\ref{cor:normal}. Its lattice-specific inputs (Table~\ref{tab:aut-inputs}) are finite exact lattice computations in rank at most \(32\). The group-theoretic part is one argument (Section~\ref{ssec:aut-layer}), which uses the classification of finite simple groups only through Theorem~1 of Hiss--Malle \cite{HM01,HM02}, the textbook facts (B1)--(B8), and the finite facts G1, G2, F1--F10 computed with GAP or from the lattices; for type \(W_b^2\) it uses in addition the Rudvalis lattice (Lemma~\ref{lem:ru-local}, Proposition~\ref{prop:ru-element}).

\textbf{Non-isometry.} Since \(S\) is the unique
\(\operatorname{SL}_{2}(29)\) in \(\operatorname{Aut}(X)\) (Lemma~\ref{lem:conjugate}),
an isometry between two of the lattices carries \(S\) to \(S\);
comparing the restricted characters (\(14 + 14\) vs 28 vs irreducible
112) separates the three types, the centralizer orders 48 and 12 separate
\(\Lat{1}\) from \(\Lat{2}\), and the twelve
\(W_{b}^{2}\) lattices lie in distinct orbits of the 231 classes of Theorem~\ref{thm:wb2-classes} under the
outer automorphism of \(S\) (Proposition~\ref{prop:within-types}(2)). So pairwise non-isometry has the status \emph{proof
modulo the classification of finite simple groups, with exact computations}.

\section{A corollary in dimension 56}\label{sec:dim56}

The arguments of Part~\ref{part:upper} also classify the extremal lattices of dimension $56$ (minimum $6$) with an action of $S$. Here $O$, $B_0$, $\mathcal D=B_0^{\#}/B_0$ and the lines $Ud$, $d\in\mathbb P^1(\mathbb F_{29})$, are as in Section~\ref{sec:wb2}.

\begin{corollary}\label{cor:dim56}
Let $L$ be an extremal even unimodular lattice of dimension $56$ and $\rho\colon S\to\Aut(L)$ a non-trivial homomorphism. Then $\rho$ is injective and $L\otimes\Q\cong W_a$ or $W_b$. Up to isometry, $L$ is one of Nebe's lattices $L_{56,2}(M)$, $L_{56,2}(\widetilde M)$ \cite{Neb98} (type $W_a$) or one of the two lattices $L_{(1:0)}$, $L_{(0:1)}$ of type $W_b$, among the unimodular lattices $B_0\subset L_d\subset B_0^{\#}$, $d\in\mathbb P^1(\mathbb F_{29})$, below. These four lattices are pairwise non-isometric. In particular no extremal lattice of dimension $56$ admits a non-trivial action of $\PSL_2(29)$.
\end{corollary}

\begin{proof}
\emph{An element of order $29$ has no fixed vector.} The argument of Lemma~\ref{lem:order29} with minimum $6$ in place of $10$ leaves $d\in\{0,28\}$ for the dimension of the fixed space, and $d=28$ would give a lattice of rank $28$, determinant at most $29$ and minimum at least $6$, against $\gamma_{28}\,29^{1/28}\le5.27$.

\emph{Types.} By Proposition~\ref{prop:irreducibles}, the irreducible $\Q S$-modules of dimension at most $56$ on which an element of order $29$ has no fixed vector are $W_a$, $W_b$, $R_{28}$ and $P_{56}$, so $V=L\otimes\Q$ is $W_a$, $W_b$, $P_{56}$ or $R_{28}^2$. The element $-1$ acts as $-1$ on $W_a$ and $W_b$ and trivially on $R_{28}$ and $P_{56}$. Proposition~\ref{prop:lagrangian}(1) excludes $P_{56}$ (the multiplicity is even). For $R_{28}^2$, Proposition~\ref{prop:lagrangian}(2) and Lemma~\ref{lem:lambda1} identify $L$ with one of the two isotropic lines of $(\mathbb F_{29}^2,x_1y_1+x_2y_2)$; the two lattices are those constructed in the proof of Proposition~\ref{prop:wb-r28}, and both have vectors of norm $4$.

\emph{Type $W_a$.} By Lemma~\ref{lem:wa-image} and \cite[Thm.~2.4]{Neb98} there is one invariant unimodular lattice for each conjugacy class of maximal orders of the quaternion algebra of Section~\ref{sec:morita}; there are two classes, giving $L_{56,2}(M)$ and $L_{56,2}(\widetilde M)$. Both are extremal: $L_{56,2}(\widetilde M)$ is the lattice $L_{56}$ of Section~\ref{sec:min12} (F1 of \S\ref{ssec:l01-min}, identification in \S\ref{ssec:l01-identify}), and $L_{56,2}(M)$ by \cite[Table~II]{Neb98}.

\emph{Type $W_b$.} The case of $O$-rank $1$ of the argument of Proposition~\ref{prop:wb2-frame} gives $\Lambda_1\cong O$, so after an $S$-equivariant isometry $B_0\subset L\subset B_0^{\#}$ with $L/B_0=Ud$ for some $d\in\mathbb P^1(\mathbb F_{29})$; all $30$ lines are Lagrangian. Write $L_d$ for the lattice with $L_d/B_0=Ud$. The $30$ lattices $L_d$ are even unimodular and fall into six orbits of $O^{\times}$, of lengths $6,6,6,6,3,3$. The two orbits of length $3$ contain vectors of norm $4$ ($16{,}240$ of them); the four orbits of length $6$ are extremal (interval enumeration as in F1, radius $4$, no non-zero vector) \comp{W56}. Explicit integral isometries $L_{(1:0)}\cong L_{(5:1)}$ and $L_{(0:1)}\cong L_{(1:1)}$, where $(1{:}0),(0{:}1),(1{:}1),(5{:}1)$ represent the four orbits of length $6$, leave $L_{(1:0)}$ and $L_{(0:1)}$ \comp{W56}.

\emph{Non-isometry.} For a vector $u$ of norm $6$ of an extremal even unimodular lattice $L$ of dimension $56$ let $V(u)=\{v\in L:(v,v)=6,\ (u,v)=3\}$ (it has $3{,}728$ elements), and let $N(u)$ be the multiset of the rows of the Gram matrix of $V(u)$, each row recorded as the histogram of its entries $-6,\dots,6$. This is an isometry invariant of the pair $(L,u)$, so the set of values of $N$ over the $15{,}590{,}400$ vectors of norm $6$ is an isometry invariant of $L$. Computing it on representatives of all orbits of the known group gives $642$, $642$, $38$ and $75$ values for $L_{(1:0)}$, $L_{(0:1)}$, $L_{56,2}(M)$ and $L_{56,2}(\widetilde M)$, and the four sets are pairwise disjoint \comp{W56}.
\end{proof}

\emph{Comparison with the literature.} The same invariant, evaluated on eight vectors of norm $6$ of each, shows that $L_{(1:0)}$ and $L_{(0:1)}$ are isometric to none of the extremal lattices of dimension $56$ that we found in the literature: Nebe's two \cite{Neb98}, Gaborit's \texttt{dim56min6} \cite{NS}, Ozeki's lattice from the $\mathbb Z_6$-code $C_{56}$ \cite{HKO02}, and the seven lattices of Harada and Miezaki \cite{HM10,HM14}; the cyclotomic lattice $B^{(4)}_{56,1}$ of Batut, Quebbemann and Scharlau \cite{BQS95} is isometric to $L_{56,2}(M)$, by an explicit integral isometry. All these lattices are rebuilt from their published constructions \comp{W56}. We do not claim that this list of known lattices is complete.

So, up to isometry, there are exactly four extremal lattices of dimension $56$ with an action of $\SL_2(29)$; two of them, $L_{(1:0)}$ and $L_{(0:1)}$, are not among the known lattices listed above.

\section{A remark on the primes dividing the order of the automorphism group}\label{sec:aut-primes}

This section is not used anywhere else in the paper. It concerns an arbitrary extremal even unimodular lattice $L$ of dimension $112$, without any assumption on $\Aut(L)$.

\begin{proposition}[computer-assisted]\label{prop:aut-primes}
Every prime dividing $|\Aut(L)|$ is one of $2,3,5,7,11,13,29,37$. An automorphism of order $11$, $13$ or $37$ has type $11$-$(10,12)$-$10$, $13$-$(8,16)$-$8$ or $37$-$(3,4)$-$3$ respectively.
\end{proposition}

Here, following \cite[Def.~4.1]{Neb13}, an automorphism $\sigma$ of odd prime order $p$ has type $p$-$(z,d)$-$s$ if its fixed lattice $F=L^{\sigma}$ has dimension $d$, the lattice $Z=L\cap\operatorname{im}(\sigma-1)$ has rank $z$ over $\Z[\zeta_p]$ (so $112=d+z(p-1)$), and $\det F=\det Z=p^{s}$. The primes $2,3,5,7,29$ occur: they divide $|\SL_2(29)|=2^3\cdot3\cdot5\cdot7\cdot29$, which acts on each of the fifteen lattices of Theorem~\ref{thm:main}. For $11$, $13$ and $37$ we do not know whether an automorphism of that order exists.

\emph{Method (outline).} We follow Nebe's method in dimensions $48$ and $72$ \cite{Neb13,Neb16}.
(1) \emph{Sieve.} $F$ and $Z$ are even, $p$-elementary and of minimum at least $10$; with $s\le\min(z,d)$, $z\equiv s\pmod 2$, \cite[Rem.~3.2(b),(d)]{Neb16} and upper bounds for the density of $F$ and of $Z$ (Cohn--Elkies \cite{CE03} in dimension at most $36$, Blichfeldt \cite{Bli29} above), every prime $17\le p\le 113$ other than $29$ and $37$ is excluded (a prime $p>113$ cannot occur, since $p-1\le 112$), and for $p=11$, $13$, $37$ the types $11$-$(6,52)$-$6$, $11$-$(9,22)$-$9$, $11$-$(10,12)$-$8$, $11$-$(10,12)$-$10$, $13$-$(8,16)$-$8$ and $37$-$(3,4)$-$3$ remain.
(2) \emph{Theta series of $F$.} $\theta_F$ is a modular form for $\Gamma_0(p)$ with character, and the Fricke involution maps it, up to a known factor, to $\theta_{\sqrt p F^{\#}}$. Requiring $\theta_F=1+O(q^5)$ and non-negative coefficients of both series up to a bound gives a linear programme, which is solved in exact rational arithmetic. It is infeasible for the first three types of $11$ (for $11$-$(9,22)$-$9$ with an exact Farkas certificate), and feasible with a unique solution for $11$-$(10,12)$-$10$ and $13$-$(8,16)$-$8$. Both unique series pass the checks we made of the integrality and of the congruences $a_F(m)\equiv a_L(m)\pmod{2p}$ forced by the orbits of $\langle\sigma,-1\rangle$ on $L\setminus F$: for $11$ the first $40$ coefficients, for $13$ those with $m<80$; we have not proved these properties for all coefficients, which is not needed, since they could only exclude a type.
(3) \emph{The prime $37$.} Here $F=\sqrt{37}\,F'^{\#}$ with $F'$ even of dimension $4$ and determinant $37$. There is such an $F'$ for which $F$ has minimum $10$ (determinant $37^3$), and the congruences modulo $37$ hold for $m=5,\dots,19$. So this method cannot exclude $37$.

As a control, the same programs exclude the type $11$-$(8,16)$-$8$ in dimension $96$, and they find feasible programmes when the minimum is lowered (for example $11$-$(6,52)$-$6$ is infeasible with minimum $8$ and feasible with minimum $6$, by \texttt{span.lp\_fast} with \texttt{mn=8} and \texttt{mn=6}; \texttt{run\_all.py} runs only minimum $10$). The programs and their outputs are in \texttt{code/aut-primes/} \comp{\texttt{code/aut-primes/README.md}}; they take a few minutes.

\part*{Computations and appendices}

\section{Computations and their verification}\label{sec:computations}

Table~\ref{tab:claims} lists every statement of this paper that rests on a computation, in the order of the argument. The column \emph{kind} says whether the statement is a written proof with a computed input, a computation, or a computer-assisted proof. The column \emph{program} names the program that makes or checks it, or the rows from which the statement follows. All of them were run from the published files. The programs, inputs and run records are in the directory \texttt{verification/} of the record of this paper; its \texttt{README.md} gives the entry point for each row of the table and the quick checks. Paths beginning with \texttt{check/}, \texttt{classification/} or \texttt{certificates/} are relative to \texttt{verification/classification/}; those of A02, A03 and A08 to \texttt{verification/L112.01/}; those of B08--B11 to \texttt{verification/wb2-minimum/}. The directories \texttt{code/} (in the other rows) and \texttt{lean-audit/} are at the top of the record.

\paragraph{Software and environment \cite{Soft}.} The runs made for this paper (2026-12-31) used x86-64 machines (Intel Xeon with AVX-512) under Ubuntu 24.04: Python 3.13 with numpy 2.5--2.6 and scipy 1.18; Sage in the passagemath distribution 10.8.17, with PARI/GP 2.19.1 and GAP 4.16.1 (packages CTblLib and AtlasRep); pplpy 0.10 for the exact linear programmes; gcc 13.3 for the C programs, built with the flags given in their READMEs (interval code with \texttt{-fno-fast-math -ffp-contract=off}); Lean~4 v4.34.1 with Mathlib at commit \texttt{d13f23b} for \texttt{lean-audit/}. The interval enumerations of B08--B10 ran on AWS (AMD EPYC, x86-64, and Graviton3, Arm), the L112.15 replay U15 on AMD EPYC (x86-64). Every run record names the versions it used. The programs and data are archived in the Zenodo record \href{https://doi.org/10.5281/zenodo.25822788}{doi:10.5281/zenodo.25822788}, with checksums; paths below are relative to its archive \texttt{verification.zip}.

\paragraph{Run times.} Only five rows need long computations. Times are CPU time on x86-64 machines, as recorded with the runs.
\begin{itemize}
\item A08 (L112.01): the checks of the computational facts F0--F5 (stages v0--v6 of \texttt{code/verify/proof.sh} in \texttt{verification/L112.01/}) take about 28 minutes on four cores (minimum norm $6$ of $L_{56}$, $15{,}590{,}400$ minimal vectors in $656$ orbits, $1{,}517{,}130$ orbits of norm $8$, no hit among the $1{,}527{,}984$ pairs of type $(8,8)$). The second proof of F5b, by even-coset certificates (v7), takes about 1.5 CPU hours with a fused exact integer kernel (\texttt{verification/L112.01/even-bounding-fast/}): every pair passes, with the counts of Table~\ref{tab:l01-even}.
\item A09 (L112.02): \texttt{verify.py} took about 4 hours on four shared cores (2.5 GB of memory).
\item B08--B10 (L112.03--L112.14): the enumeration runs T, N and C took about 85 CPU hours (x86-64 and Arm); the checks of their inputs and outputs (B11 and \texttt{enumeration/check.py}) take about a minute.
\item U15 (L112.15): $407$ search jobs ($85+264+2+56$ in four phases) took 29 minutes on 32 cores (at most 16 core hours). Three steps are run separately: the vectors with $N\le4$ of $L_\pm$ (\texttt{signed\_four\_shell.py}: $56$ and $84$ up to sign, all with $N=4$); the partner searches of \comp{signed-four} and \comp{norm6-five} (a few minutes); and the cover of the norm-$4$ shell of $HT$ by the stored representatives (\texttt{check\_fixed\_shell.py}, a minute).

The searches \comp{norm6-zero} and \comp{norm6-four} of Proposition~\ref{prop:n6} and \comp{refl-2} use the fiber driver \texttt{fiber\_iv.c}, $78$ of the jobs, about 2 CPU hours. In the case $m=4$ the two moving norms add up exactly to the budget, so a vector would lie on the boundary of the search region and rounding matters. The driver works in interval arithmetic, and its input, including the centre of every affine search, is computed as exact rationals and enclosed in intervals. (With a centre rounded beforehand such a vector can be lost; \texttt{test\_fiber\_iv.py} is a test for this.) All jobs end with their complete exclusion line. The completeness of the norm-$8$ shells used by \comp{refl-0} is row U16. The checks of the matrices and records take seconds.
\item W56 (dimension 56; not used in the classification): about five hours on four cores (16 GB of memory).
\end{itemize}
Every other row whose program is distributed takes at most a few minutes: A02--A04 about 15 minutes; U01 about 7 minutes (Sage); B01--B04 about 6 minutes; the classification checks (O04, O05, A05--A07, B05--B07, U06, U09--U13) about 15 minutes together, including the GAP checks of the group orders. The checks \texttt{check/modules/module\_facts.py} (O01--O06, A01) and \texttt{check/u112/candidates.py} (U03, U04, U07, U08) take about two and four minutes (Sage).

\paragraph{What is checked in Lean.} The folder \texttt{lean-audit/} of the record checks in Lean~4 with Mathlib the deductions in which several facts are combined in a short argument. It does not formalize the paper: computed facts enter as hypotheses, in the form in which the text uses them, and what is checked is that they imply the stated conclusion. No file uses \texttt{sorry}, and the theorems depend only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
\begin{center}\small
\begin{tabular}{p{0.2\linewidth}p{0.72\linewidth}}
\toprule
file & checked \\
\midrule
\texttt{Arith} & the counts of module types (Theorem~\ref{thm:twelve-types}), the Hermite and Blichfeldt bounds, the mass $157/640$, the Burnside count $92$, the prime checks of Section~\ref{sec:aut} \\
\texttt{Cases} & the nine excluded and three kept types are exactly the twelve types of Theorem~\ref{thm:twelve-types}; the orbit table of Proposition~\ref{prop:wb2-orbits}; the eighteen classes of Proposition~\ref{prop:wb2-short} give twelve lattices; the dispositions of the types $W_a^2$ and $U_{112}$; $2+12+1=15$ \\
\texttt{Glue2}, \texttt{Orbits} & Lemma~\ref{lem:glue2} and its use for $\Lat{1}$, $\Lat{2}$, with the midpoint lemma and the certificates; orbit completeness for the cosets of norm $6$ and $8$ \\
\texttt{Wb2} & Lemma~\ref{lem:wb2-reduction}: the five enumeration facts and the assignment of targets exclude vectors of norm $\le8$ in $\Lat{3},\dots,\Lat{14}$ \\
\texttt{L15Small}, \texttt{L15} & for $\Lat{15}$, the arithmetic steps of Propositions~\ref{prop:n2}, \ref{prop:n4}, \ref{prop:n6} between the computations (the passage from the cycle structure to $A_{28}$ and the cover of the representative sets are not in Lean), and the deduction of Proposition~\ref{prop:n8} for vectors of $H$ from the search outcomes; Lemma~\ref{lem:H} and the translation of the search outputs into these hypotheses are outside Lean \\
\texttt{AutFinal} & in Theorem~\ref{thm:layer}, the bound $|I|\le b\le2$ of step (c) and the orders in step (e) \\
\bottomrule
\end{tabular}
\end{center}
Outside Lean are the computations themselves, the group theory of Section~\ref{sec:aut}, the module theory of Sections~\ref{sec:modules}--\ref{sec:u112} (Morita theory, maximal orders, Nakayama's lemma), the mass formula and the root-system argument of Proposition~\ref{prop:n2} apart from its finite steps and all enumerations.

{\small
\begin{longtable}{p{0.06\linewidth}p{0.5\linewidth}p{0.14\linewidth}p{0.22\linewidth}}
\caption{Statements that rest on a computation.}\label{tab:claims}\\
\toprule id & statement & kind & program \\ \midrule \endfirsthead
\toprule id & statement & kind & program \\ \midrule \endhead
R01 & The rational representations of $S$ of degree 112 are the 50 multisets of rational irreducibles of total dimension 112: 20 faithful and 30 with trivial centre (one of them the trivial module) & computed & \texttt{check/gap/group-facts.g} \\
R03 & Only 12 module types remain: 8 faithful, 4 through $\PSL_2(29)$ & proof + computed input & \texttt{check/gap/group-facts.g} \\
O01 & The four types whose components share no composition factor mod p split orthogonally and are not extremal & proof + computed input & \texttt{check/modules/module\_facts.py} \\
O02 & Type $W_a+W_b$: at $p=2$ the 28-dimensional composition factors have different Brauer characters, at $p=3$ they are isomorphic and $B_a/3B_a$ has two composition factors with endomorphism field $\mathbb{F}_9$; with Lemma~\ref{lem:wa-image} this gives an orthogonal sum (Proposition~\ref{prop:r28-one}) & proof + computed input & as O01 \\
O03 & Type $W_b+R_{28}^2$: local chains and 2-adic gluing force a short vector & proof + computed input & as O01 \\
O04 & Type $R_{28}^4$: 60 isotropic planes in 2 orbits (12+48), both lattices have vectors of norm at most 8 & proof + computed & as O01; short vectors: \texttt{classification/check.py} \\
O05 & Type $P_{56}^2$: 2 candidates, both with vectors of norm 8 & proof + computed & as O04 \\
O06 & $\PSL_2(29)$ acting irreducibly ($P_{112}$): no self-dual lattice (29-adic local types) & proof + computed input & as O01 \\
A01 & Type $W_a^2$: invariant lattices correspond to rank-2 quaternionic Hermitian lattices (group-ring image of dimension 392 at bad primes, Morita) & proof + computed input & \texttt{check/modules/module\_facts.py} \\
A02 & The genus has total mass 157/640 (Gan-Hanke-Yu Prop. 9.4) & cited + exact verification & \texttt{code/genus/genus.py} \texttt{mass} \\
A03 & The 8 classes have unitary groups of orders 1152, 12, 288, 24, 24, 20, 288, 48 (sum of inverses 157/640) & computed & \texttt{code/genus/genus.py} \texttt{enum} \\
A04 & The genus consists of exactly these 8 classes & proof + exact verification & A02, A03 \\
A05 & The 8 Gram matrices are integral, even, positive definite, det 1 & computed & \texttt{classification/check.py} \\
A06 & Classes 3,4,5 have vectors of norm 8 & computed & as A05 \\
A07 & Classes 0,2,6 have vectors of norm 6 & computed & as A05; from the classes of A03: \texttt{check/wa2/link\_classes.py} \\
A08 & Class 7 = L112.01 has minimum 10 & computer-assisted proof & \texttt{code/verify/proof.sh}; second proof of F5b: \texttt{even-bounding-fast/} \\
A09 & Class 1 = L112.02 has minimum 10 & computer-assisted proof (component shells and cosets) & \texttt{certificates/L112.02/}; independent verification \cite{Gau26v} \\
B01 & Type $W_b^2$: every invariant self-dual lattice reduces to a Lagrangian plane of the discriminant module of $O^2$ & proof + exact local checks & \texttt{check/wb2/run.sh} \\
B03 & B0 form, Hom lattice and discriminant maps: tensor identities on all four 24x24 blocks (on all pairs of basis vectors), unit group of order 12 & computed & as B01 \\
B04 & The 25,260 Lagrangian planes form 231 orbits under the 288-element group & computed & as B01 \\
B05 & 213 of the 231 classes have vectors of norm $\le $ 8 & computed & \texttt{classification/check.py} \\
B06 & The outer automorphism pairs the remaining 18 classes into 6 pairs and 6 fixed points: 12 lattices & computed & as B05; \texttt{check/wb2/outer\_orbits.py} \\
B07 & The 12 lattices L112.03-14: Gram even, positive definite, det 1; gluing identities; group action; vectors of norm 10 & computed & \texttt{check/construction.py}, \texttt{check/check.py}, \texttt{check/faithful.py} \\
B08 & hT1: the coset table of norm $\le $ 116 (18,513,600 classes, 806 orbits) is complete & computed (interval arithmetic) & \texttt{enumeration/} \\
B09 & hC: the 12,426 closest-vector searches for the remaining partners are empty & computed (interval arithmetic) & as B08 \\
B10 & hN: the kernel M' of the class map has no non-zero vector of b-norm $\le $ 232 & computed (interval arithmetic) & as B08 \\
B11 & Reduction lemma: hN, hT1, hT2, hT3, hC and the gluing data exclude vectors of norm $\le $ 8 & proof (checked in Lean) + computed inputs & \texttt{check\_reduction.py}; \texttt{lean-audit/Audit/Wb2.lean} \\
B15 & L112.03-14 have minimum 10 & computer-assisted proof (B05--B11) & B05--B11 \\
D01 & For all 15 lattices, $\Aut(X) = N(S)$ and $\Aut(X)/S$ is solvable; $\Aut(\Lat{15}) = S$ & proof modulo CFSG + computed & D02 \\
D02 & For all 15 lattices, the centralizer $C_{\Aut X}(S)$, whether an isometry induces the outer automorphism of $S$ (Table~\ref{tab:aut-inputs}), and the test F4; every enumeration is checked by an exact rational Fincke--Pohst enumeration & computed (exact) & \texttt{code/normalizer.py} \\
D03a & The 12 $W_b^2$ lattices are pairwise non-isometric, from D01, Lemma~\ref{lem:conjugate} (an isometry carries $S$ to $S$), Theorem~\ref{thm:wb2-classes} and the permutation of B06 (Proposition~\ref{prop:within-types}(2)), which has 45 fixed points and 93 transpositions & proof modulo CFSG + computed & \texttt{check/wb2/outer\_orbits.py} \\
D04 & The 15 lattices are pairwise non-isometric (Theorem~\ref{thm:distinct}: D01, D02, D03a, Proposition~\ref{prop:across-types} for $\Lat{15}$ against the other 14) & proof modulo CFSG + computed & rows cited \\
U01 & Irreducible $U_{112}$: the commutant is the totally definite quaternion algebra over $\mathbb{Q}(\sqrt5)$ unramified at all finite places (from the restriction to the normalizer of a non-split torus); positive forms are $b_s$ & proof + cited & \texttt{code/check\_u112\_torus.py}; cross-check \texttt{code/check\_u112\_commutant.py} \\
U02 & Its maximal order has class number one (Eichler mass 1/60, 120 units of norm 1) & proof + cited + computed & \texttt{code/check\_u112\_icosian.py} \\
U03 & Local group-ring images are the hereditary orders; the local types are as listed & proof + computed input & \texttt{check/u112/candidates.py} \\
U04 & 5-adic: the class sum gives $Z_5[\sqrt5]$ in the image; 29-adic: Goursat gives the product & proof + computed input & as U03 \\
U06 & For $b_s(x,y)=b_0(xs,y)$, self-duality is $X^\#$ = Xs & proof + computed & \texttt{check/dual\_form.py} \\
U07 & The 5400 local choices form 92 orbits (88 of length 60, 4 of length 30) & proof + computed & as U03 \\
U08 & The 92 candidates contain every isometry class of type $U_{112}$ & proof + computed & as U03 \\
U09 & The 92 Gram matrices are integral, even, positive definite, det 1 & computed & \texttt{classification/check.py} \\
U10 & 64 candidates have vectors of norm 8 (stored vectors, found in fixed sublattices) & computed & as U09 \\
U11 & 13 representatives (6,8,9,10,11,12,16,21,23,66,68,70,74) have vectors of norm 8 & computed & as U09 \\
U12 & The remaining 28 candidates form 14 isometric pairs, including 18 and 41 (14 stored integral isometries) & computed & as U09 \\
U13 & 90 candidates are not extremal; 18 and 41 are one isometry class & computed & as U09 \\
U15 & L112.15 has minimum 10 & computer-assisted proof & \texttt{L112.15-search/} (\texttt{replay/run.sh} and the steps named under the run times); U16 \\
U16 & L112.15: the norm-8 shells of $K_\pm$ have $2{,}258{,}256$ and $2{,}252{,}208$ vectors (Lemma~\ref{lem:k8}, \textsf{K8-theta}): interval enumeration of $N\le6$ on $K_\pm$ and $N\le3$ on $K_\pm^\#$, then the weight-28 forms for $\Gamma_0(2)$ & computed + proof & \texttt{L112.15-search/search/parity\_eight\_theta.py} with \texttt{wb2-minimum/enumeration/enumerate.c} (80 CPU minutes) \\
W56 & Dimension 56 (Corollary~\ref{cor:dim56}): the 30 lattices $B_0\subset L_d\subset B_0^{\#}$ are even unimodular and form six $O^{\times}$-orbits (6,6,6,6,3,3); the orbits of length 3 have $16{,}240$ vectors of norm 4, the four of length 6 none of norm $\le4$; the isometries $L_{(1:0)}\cong L_{(5:1)}$, $L_{(0:1)}\cong L_{(1:1)}$; the sets of values of $N(u)$ for $L_{(1:0)}$, $L_{(0:1)}$, $L_{56,2}(M)$, $L_{56,2}(\widetilde M)$ are pairwise disjoint, and the nine other lattices of the literature have values outside them; $B^{(4)}_{56,1}\cong L_{56,2}(M)$ & computed (exact; interval arithmetic for the norms $\le4$) & \texttt{check/dim56/}: \texttt{wb\_lattices.py}, \texttt{wb\_minimum.py}, \texttt{iso.py}, \texttt{nu.py}, \texttt{gen.py}, \texttt{literature.py}, \texttt{iso\_bqs.py}, \texttt{compare.py} \\
P01 & Primes dividing $|\Aut(L)|$ for any extremal $L$ of dimension 112 (Proposition~\ref{prop:aut-primes}; not used elsewhere): type sieve, exact linear programmes on $\theta_F$, the fixed lattice for 37 & computed (exact LP; density bounds in floating point with a margin) & \texttt{code/aut-primes/} \\
F01 & At least 15: the fifteen lattices are extremal (Theorem~\ref{thm:l01}, Proposition~\ref{prop:l02}, B15, U15) and pairwise non-isometric (D04) & computer-assisted proof; non-isometry modulo CFSG & rows cited \\
F02 & At most 15: nine module types and $\PSL_2(29)$ are excluded (Theorem~\ref{thm:three-types}), and the three remaining types give at most $2+12+1$ extremal lattices (A04, A06, A07, B06, U13) & proof + exact computations & rows cited \\
F03 & Theorems~\ref{thm:main} and~\ref{thm:aut}: at most 15 (F02, no CFSG) and exactly 15 (F01 and F02, modulo CFSG); the automorphism groups by Corollary~\ref{cor:normal} (D01, D02) & computer-assisted proof & rows cited \\
\bottomrule\end{longtable}
}

\appendix
\section{The lattices}\label{app:lattices}

The data of the fifteen lattices are distributed with this paper: in the record of this paper (\texttt{lattices.zip}), and, with the same integers in JSON files (\texttt{anc/lattices/L112.$k$.json}, checked by \texttt{anc/check\_lattices.py}), as ancillary files of the submission. For each $k$ the directory \texttt{lattices/L112.$k$} holds three text files of integers: \texttt{gram.txt}, the Gram matrix $G$ ($112$ rows); \texttt{generators.txt}, integer matrices $g$ with $gGg^{t}=G$, stacked $112$ rows each, of which the first two generate a subgroup $S\cong\SL_2(29)$; and \texttt{norm10.txt}, a vector of norm $10$. A program using only the Python standard library checks that each $G$ is symmetric, even, positive definite and of determinant $1$, that the generators preserve it and that the vector has norm $10$.

\begin{center}
\begin{tabular}{llr}
\toprule
lattice & $\Q S$-module & order of the group generated \\
\midrule
$\Lat{1}$ & $W_a^2$ & $1{,}169{,}280$ \\
$\Lat{2}$ & $W_a^2$ & $292{,}320$ \\
$\Lat{3},\dots,\Lat{12}$ & $W_b^2$ & $48{,}720$ \\
$\Lat{13},\Lat{14}$ & $W_b^2$ & $24{,}360$ \\
$\Lat{15}$ & $U_{112}$ & $24{,}360$ \\
\bottomrule
\end{tabular}
\end{center}

For every $k$ the group generated is $\Aut(\Lat{k})$ (Theorem~\ref{thm:aut}); for $\Lat{15}$ it is $S$ itself (Proposition~\ref{prop:aut15}). The SHA-256 values of the files \texttt{lattices/L112.$k$/gram.txt} of the record are:
{\footnotesize
\begin{center}
\begin{tabular}{ll}
\toprule
file & SHA-256 of \texttt{gram.txt} \\ \midrule
\texttt{L112.01} & \texttt{a9fe1e1d243506ac4574c5d2bcb5edd9fff21c09cb4b879d2b4b437a8b19c812} \\
\texttt{L112.02} & \texttt{0bc2c8ca50523bcf71dbbea2c06f008e76127a4e8fbf2ac8abf4558afb3d8f0f} \\
\texttt{L112.03} & \texttt{80e0242792989e564513a84e3103d31c1624bd4b7c39259c65e15b529d919eee} \\
\texttt{L112.04} & \texttt{1e623f720a844a718119bfbbf8dae2f8dae18267ba4cd776e3e60129125d4683} \\
\texttt{L112.05} & \texttt{9544dd0072f9b5a1ea9e27f6696b98191927de9148fc2beaa6239d59fa612545} \\
\texttt{L112.06} & \texttt{c3704589470658ca93385d77bb3d927219beab3013cd8aeb249bdc737bf0cd77} \\
\texttt{L112.07} & \texttt{10fb4b95cbd4d067b62f4b53fa4b241368cb96439d9074879b63ded28f860374} \\
\texttt{L112.08} & \texttt{b45537c9cde6e8b860efb00b55f6a0d7017607d6f123dbc5958de52c2ccd465d} \\
\texttt{L112.09} & \texttt{2ad318496ab6d5087b7599b7ee85067c0af49b033f6a4844fe46bf8b3b58ed7f} \\
\texttt{L112.10} & \texttt{2f27db18a45a37fc1220565466bb10bbd739e9d9da38be0f8b4d92842521570b} \\
\texttt{L112.11} & \texttt{79a68ed26e0ca53b577fe1979896e106cac01b4ddf51733bf20bde0117eb3d51} \\
\texttt{L112.12} & \texttt{f40584d42259b85897210670f7ec47fcfe5daf1b23fefcf4b082cd9d0e277824} \\
\texttt{L112.13} & \texttt{d8d424c080fa6bb1af3212fb2265f0fa6a89ab10e55208c6dbd34f53aa20cae9} \\
\texttt{L112.14} & \texttt{3249f6f901992e39a34516952b7396a5c6f688b210ad3a44d92cacd7fb72ed06} \\
\texttt{L112.15} & \texttt{38f0848b259e48269347b7e740d5ca735cb4fe72a5b32abcc185e5db752001fe} \\
\bottomrule
\end{tabular}
\end{center}}

\subsection{The data of the construction of \texorpdfstring{$\Lat{1}$}{L112.01}}\label{app:l01-data}

The directory \texttt{verification/L112.01/construction} holds the Gram matrix \(G\) of \(L_{56}\) (\texttt{L56\_gram.txt}), the generators \(g_1,g_2\) of \(\SL_2(29)\) on \(L_{56}\) (\texttt{L56\_generators.txt}), the matrix \(\tau\) with \(\tau^2=-5\) and \(\tau G\tau^{t}=5G\) (\texttt{tau.txt}), and the unimodular matrix \(U\) with \(U M U^{t}\) equal to \texttt{lattices/L112.01/gram.txt}, where \(M\) is the Gram matrix \eqref{eq:l01-gram} (\texttt{reduction.txt}); \texttt{verification/L112.01/check\_construction.py} checks these identities in integer arithmetic.
Independently of the files, \(L_{56}\) is \(\SL_2(29)\)-equivariantly isometric to Nebe's \(L_{56,2}(\widetilde M)\) \cite{Neb98} and \(\tau\) is right multiplication by an element of \(\widetilde M\) of reduced norm \(5\) and trace \(0\) (\S\ref{ssec:l01-identify}), which with \eqref{eq:l01-def} determines \(\Lat{1}\) up to isometry.

The verification data of Theorem~\ref{thm:l01} (orbit representatives, coset certificates, basis changes) are in \texttt{verification/L112.01/certificates/}; the file \texttt{certificates/SHA256SUMS}, of SHA-256 \texttt{c0a5edbf40f13fa1\-dd99ea8713747444\-d50448adc8e13cd8\-84bfe3eba124c6e7}, fixes all of them. The programs check again every property of these data that the proof uses, so altered data can make a check fail but not pass. The script \texttt{verification/L112.01/code/verify/proof.sh} checks the computational facts (about half an hour on four cores; Section~\ref{sec:computations}).

\section{Extremal theta series}\label{app:theta}

\textbf{Scope.} This appendix gives the sources of the numbers used in
the text; all are exact rational computations. With
\(A = \theta_{E_{8}} = E_{4}\) and
\(B = \theta_{\Lambda_{24}} = E_{4}^{3} - 720\Delta\), by \cite[Ch.
VII]{Ser73}, every modular form of weight \(4k\) is a polynomial in \(A\) and
\(B\), and the extremal theta series in dimension \(n = 8k\) is the
unique one of the form \(1 + O(q^{\lfloor n/24\rfloor + 1})\).

{\begin{longtable}[]{@{}>{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3333}}>{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3333}}>{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3333}}@{}}
\caption{Extremal theta series in dimensions 56 and 112}\\
\toprule\noalign{}
\(n\) & as a polynomial in \(A,B\) & first coefficients \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
56 & \(\frac{1}{240}( - 159A^{7} + 238A^{4}B + 161AB^{2})\) &
\(1 + 15\, 590\, 400q^{3} + 36\, 957\, 286\, 800q^{4} + 15\, 284\, 192\, 071\, 680q^{5} + \cdots\) \\
112 &
\(\frac{1}{37\, 324\, 800}(7\, 883\, 087A^{14} - 18\, 165\, 308A^{11}B - 38\, 110\, 758A^{8}B^{2} + 74\, 301\, 892A^{5}B^{3} + 11\, 415\, 887A^{2}B^{4})\)
&
\(1 + 10\, 888\, 335\, 360q^{5} + 247\, 006\, 775\, 232\, 000q^{6} + \cdots\) \\
\end{longtable}
}

\section{Proofs of auxiliary facts}

\subsection{Injectivity of the coset map on short shells}\label{ssec:l01-injective}

If \(w \neq \pm w'\) have norm \(m \in \{ 6,8 \}\) and lie in
the same coset, the midpoint lemma gives
\(2m + 2\langle w,w'\rangle \geq 24\) and
\(2m - 2\langle w,w'\rangle \geq 24\); adding them gives \(4m \geq 48\),
which is false. So \(L(6)/\{ \pm 1 \} \rightarrow L/2L\) and
\(L(8)/\{ \pm 1 \} \rightarrow L/2L\) are injective, with
disjoint images (odd and even cosets respectively). Consequently an
\(S\)-orbit of norm-8 vectors and its image in \(L/2L\) have sizes in
ratio \(2:1\) (\(- 1 \in S\) acts trivially on \(L/2L\)), and since
different canonical forms mean different orbits, the number of canonical forms of norm-8 classes equals the
number of \(S\)-orbits.

\subsection{\texorpdfstring{Reduction of \((10,6)\) to
\((6,10)\)}{Reduction of (10,6) to (6,10)}}\label{ssec:l01-tau}

If \(v \equiv x\tau\) then
\(v\tau \equiv x\tau^{2} = - 5x \equiv x\:(\operatorname{mod}\: 2L)\).
So the map \(c \mapsto c\tau\) on \(L/2L\) is an involution, and condition (c) of
Lemma~\ref{lem:glue2} for \(w\) is condition (a) for the class \(w\tau + 2L\).

\section{Use of AI}\label{app:ai}

This work was carried out with substantial use of AI systems, under the direction of the author, who chose the problem, set the goal of a complete list, made the decisions on the approach and on what to publish, and takes responsibility for the content.
The systems were Claude by Anthropic and Codex by OpenAI. The models, as recorded in the commit metadata and by the author, were Claude Fable~5.1, Claude Sonnet~5.5 and Claude Opus~5.5 for the construction of $\Lat{1}$, Claude Opus~5.5 and Claude Opus~5.6 for the classification and for this text, and GPT~6.2-Sol and GPT~6.3-Astra in Codex for the proof that $\Lat{15}$ has minimum $10$.

\emph{Construction of $\Lat{1}$.} Claude designed the search, wrote the code, ran the computations and drafted the text. Codex first set up the reduction of extremality to collision types for lattices glued modulo $2$, in an earlier attempt in dimension $96$, and later reviewed and revised the arguments and the text.

\emph{Classification.} Claude and Codex worked out the reductions to the three module types, the classification within each type, the extremality of $\Lat{3},\dots,\Lat{14}$ and the automorphism groups, wrote the programs and drafted the text; Claude wrote the Lean files.
The proof that $\Lat{15}$ has minimum $10$ (Section~\ref{sec:min15}) and its programs were written by Codex; Claude rewrote it as the proof given here.

\emph{Checks.} Reviews were made by AI systems in separate sessions, which did not share a working context. Implementations described as separate were written in such sessions, not by different people.
The computations for $\Lat{15}$ were re-run from scratch, from the published programs and the fixed inputs, on separate hardware, with the same conclusion. In all $56$ intervals the numbers of compatible pairs agree; in $36$ intervals the number of pairs tested after pruning differs, because the largest eigenvalue of the form used for pruning has multiplicity $4$ and the basis of its eigenspace differs between the runs (each choice gives a valid rational lower bound). Separately, one intermediate block of the norm-$7$ data has the same number of vectors but a different hash, and the stages built from it have the same hashes. The searches in both runs are complete, and neither finds a vector.
The full verifications for $\Lat{1}$ and $\Lat{2}$ were repeated, with the same results; Gauvin's independent verification \cite{Gau26v} of $\Lat{2}$ uses a separate implementation of the main checks. The enumerations for $\Lat{3},\dots,\Lat{14}$ were made twice with separately written programs, in floating-point arithmetic and then in interval arithmetic, with the same results; the paper uses only the second, which is the one distributed.

\emph{What the author has checked.} The author understands the statements of the main results and the outline of the proof, but has not checked all proofs in detail and has not read the programs.

The correctness of the results is not meant to rest on trust in these tools: the proofs are written out, the deductions from the computational facts are checked in Lean where stated, the computational facts are checked by the published programs in exact integer or rational arithmetic, or in outward-rounded interval arithmetic, and the data needed to repeat the checks are distributed with SHA-256 hashes.

\section*{Acknowledgements}
We thank Ivan Gauvin for an independent computer-assisted verification that $\Lat{2}$ has minimum $10$ \cite{Gau26v}.

\end{document}